\documentclass[oneside,openany]{report}
\usepackage[letterpaper, margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifdefined\pdfglyphtounicode
  \InputIfFileExists{glyphtounicode-cmr.tex}{}{}
\fi
\usepackage{amsmath,amssymb,mathrsfs}
\usepackage{booktabs,tabularx,array}
\usepackage[shortlabels]{enumitem}
\usepackage[amsmath,thmmarks,framed]{ntheorem}
\usepackage{authblk}
\usepackage{graphicx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,backgrounds,shapes.geometric}
\usepackage{fancyhdr}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage[numbers,square,comma,sort&compress]{natbib}
\usepackage[hyphens]{url}
\definecolor{Ink}{HTML}{192F42}
\definecolor{Accent}{HTML}{285F64}
\definecolor{darkgreen}{rgb}{0.0,0.5,0.0}

\newcommand{\PaperKeywords}{graph canonical labeling, graph isomorphism, topological minors, maximum degree, fixed-parameter tractability, permutation groups}

\makeatletter
\renewcommand{\maketitle}{%
  \begin{titlepage}
    \renewcommand{\thefootnote}{\fnsymbol{footnote}}%
    \centering
    \null\vspace*{.075\textheight}
    \vspace{20pt}
    {\color{Ink}\fontsize{25}{31}\selectfont\bfseries\@title\par}
    \vspace{21pt}
    {\color{Accent}\rule{4em}{.6pt}\par}
    \vspace{19pt}
    {\renewcommand{\Authfont}{\Large}\@author\par}
    \vspace{20pt}
    {\large\@date\par}
    \vfill
    \begin{minipage}{.85\textwidth}
      \centering{\large\bfseries\color{Ink}\abstractname\par}
      \medskip
      \begin{minipage}{\linewidth}
        Given one graph, we deterministically compute a canonical labeled copy, an isomorphism onto it and generators of the full automorphism group. On graphs with $n\Ge2$ vertices containing no subdivision of $K_h$, the algorithm uses $h^{O(\log h)}n^{O(1)}$ bit operations for every $h\Ge3$, without being given $h$. In particular, graph canonical labeling is fixed-parameter tractable with respect to the maximum degree.

        \medskip
        {\raggedright\noindent\textbf{\color{Accent}Keywords}\quad\PaperKeywords.\par}
      \end{minipage}
    \end{minipage}
    \vfill
    \@thanks
  \end{titlepage}
  \setcounter{footnote}{0}%
}
\makeatother

\usepackage[colorlinks=true,linkcolor=Accent,linktoc=all,bookmarksnumbered=true,bookmarksdepth=1,citecolor=Accent,urlcolor=Accent]{hyperref}
\hypersetup{
  pdftitle={Graph Canonical Labeling with an Excluded Topological Minor is FPT},
  pdfauthor={Xuda Ye},
  pdfsubject={Deterministic graph canonical labeling in fixed-parameter time},
  pdfkeywords={\PaperKeywords}
}
\usepackage{bookmark}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newtheorem{maintheorem}{Theorem}
\newtheorem{lemma}{Lemma}[chapter]
\newtheorem{theorem}[lemma]{Theorem}
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theorembodyfont{\normalfont}
\newtheorem{definition}[lemma]{Definition}
\newtheorem{remark}[lemma]{Remark}
\newenvironment{proof}[1][Proof]{\par\medskip\noindent\textit{#1.}\ }{\unskip\nobreak\hfill\enskip\mbox{$\square$}\par\medskip}

\newcommand{\Le}{\leqslant}
\newcommand{\Ge}{\geqslant}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\eps}{\varepsilon}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}

\newcommand{\cL}{\mathcal{L}}

\newcommand{\cP}{\mathcal{P}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cR}{\mathcal{R}}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Alt}{\operatorname{Alt}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Inn}{\operatorname{Inn}}
\newcommand{\Out}{\operatorname{Out}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}

\newcommand{\cl}{\operatorname{cl}}
\newcommand{\rad}{\operatorname{rad}}

\newcommand{\im}{\operatorname{im}}

\newcommand{\Stab}{\operatorname{Stab}}

\newcommand{\rk}{\operatorname{rank}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\cD}{\mathcal{D}}

\newcommand{\cH}{\mathcal{H}}

\newcommand{\cU}{\mathcal{U}}

\newcommand{\cY}{\mathcal{Y}}

\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\Iso}{\operatorname{Iso}}

\newcommand{\Qd}{Q_d}
\newcommand{\Gd}{\widehat\Gamma_d}

\renewcommand{\Authfont}{\large}

\RequirePackage{needspace}
\RequirePackage{placeins}
\RequirePackage{multicol}
\RequirePackage{longtable}
\RequirePackage{tcolorbox}
\tcbuselibrary{skins,breakable}
\tcolorboxenvironment{definition}{
  enhanced,breakable,lines before break=16,
  frame hidden,boxrule=0pt,sharp corners,colback=Accent!7,
  borderline west={1.2pt}{0pt}{Accent!68},
  boxsep=0pt,left=10pt,right=10pt,top=7pt,bottom=7pt,
  before skip=9pt,after skip=9pt,parbox=false
}
\renewcommand{\sectionmark}[1]{}
\makeatletter
\renewcommand{\chaptermark}[1]{\markboth{\@chapapp~\thechapter\quad #1}{}}
\renewcommand{\part}[1]{%
  \clearpage\refstepcounter{part}%
  \addcontentsline{toc}{part}{\protect\numberline{Part \thepart}#1}%
  \pagestyle{fancy}}
\renewcommand{\l@chapter}[2]{%
  \par\addvspace{14pt}\noindent
  {\large\bfseries\color{Ink}\@tempdima=2.6em #1\hfill #2\par}%
  \nobreak\vskip 5pt}
\renewcommand{\l@section}[2]{%
  \@dottedtocline{1}{3.1em}{3.1em}{#1}{#2}\nobreak\vskip 5pt}
\renewcommand{\@makechapterhead}[1]{%
  \begingroup
  \parindent\z@\raggedright
  {\large\scshape\color{Accent}\@chapapp\space\thechapter}\hfill
  \hyperlink{contents.-1}{\small\scshape Contents}\par
  \vspace{10pt}%
  {\color{Ink}\LARGE\bfseries #1\strut\par}%
  \vspace{8pt}\hrule\vspace{18pt}%
  \endgroup}
\renewcommand{\@makeschapterhead}[1]{%
  \noindent{\color{Ink}\Huge\bfseries #1}\hfill
  \hyperlink{contents.-1}{\small\scshape Contents}\par
  \vspace{7pt}\hrule\vspace{13pt}}
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {-3.1ex \@plus -1ex \@minus -.2ex}{1.45ex \@plus .2ex}%
  {\normalfont\Large\bfseries\color{Ink}}}
\renewcommand{\@makecaption}[2]{%
  \vskip\abovecaptionskip
  \begingroup
    \small
    \setbox\@tempboxa\hbox{\textbf{\color{Ink}#1.}\enspace #2}%
    \ifdim\wd\@tempboxa>\hsize
      \noindent\textbf{\color{Ink}#1.}\enspace #2\par
    \else
      \global\@minipagefalse
      \hbox to\hsize{\hfil\box\@tempboxa\hfil}%
    \fi
  \endgroup
  \vskip\belowcaptionskip}
\makeatother
\tikzset{
  gi edge/.style={draw=Ink,line width=.72pt,line cap=round},
  gi point/.style={circle,minimum size=5.5pt,inner sep=0pt,draw=Ink,fill=white,line width=.75pt},
  gi root/.style={diamond,inner sep=0pt,minimum size=9pt,draw=Ink,fill=Accent},
  gi arrow/.style={-{Stealth[length=4pt,width=4pt]},draw=Accent,line width=.7pt},
  gi label/.style={font=\small,text=Ink}
}

\makeatletter
\newlength{\PartIndent}
\newcommand{\NextContentsPage}{%
  \newpage\noindent{\color{Ink}\Huge\bfseries\contentsname\par}
  \vspace{7pt}\hrule\vspace{4pt}}
\renewcommand{\l@part}[2]{%
  \par\addvspace{10pt}\noindent{\color{Ink}\large\bfseries
    \@tempdima=\PartIndent #1\hfill #2\par}\nobreak\vskip2pt}
\renewcommand{\tableofcontents}{%
  \noindent{\color{Ink}\Huge\bfseries\contentsname\par}
  \vspace{7pt}\hrule\vspace{4pt}
  \@starttoc{toc}}
\makeatother
\title{Graph Canonical Labeling with an\\Excluded Topological Minor is FPT}
\author{Xuda Ye\thanks{\href{mailto:ye481@purdue.edu}{\texttt{ye481@purdue.edu}}}}
\affil{Department of Mathematics, Purdue University, West Lafayette, IN 47907, USA}
\date{\today}
\begin{document}
\hypersetup{pageanchor=false}
\maketitle
\pagenumbering{roman}
\hypersetup{pageanchor=true}
\pagestyle{fancy}
\begingroup
  \linespread{1.065}\selectfont
  \chapter*{Preface}
\addcontentsline{toc}{part}{Preface}
\markboth{Preface}{}

Imagine that we wish to put a collection of graphs in alphabetical order. Once the vertices of each graph have numbers, we can write down the neighbors of vertex zero in increasing order, then those of vertex one, and so on. We can sort these lists as we would the entries of a dictionary. There is a difficulty if two people have numbered the same graph differently. Their entries may end up a long way apart.

We could write out all the entries for a graph and keep the first. Even a path on $n\Ge2$ vertices has $n!/2$ different entries. For a path there is a much better rule. Begin at either end and number the vertices consecutively. The two people may begin at opposite ends. They will still write down the same entry.

Here is a tree $T$ for which we can do almost as well. Erase the numbers for a moment. Give number zero to the only vertex with three neighbors. Exactly one of its neighbors is an end of the tree. Give that end number one. Give the two remaining neighbors numbers two and three in either order, then number their respective successors four and five.
\begin{center}
  \begin{tikzpicture}[x=1cm,y=1cm,
  old/.style={gi point,minimum size=14pt,text=Ink,font=\small},
  extra/.style={old,draw=Accent,fill=Accent,text=white},
  added/.style={draw=Accent,line width=1.05pt,line cap=round}]
\foreach \j/\captiontext in {0/T,1/A,2/B}{
  \begin{scope}[xshift=\j*4.65cm]
    \node[old] (c) at (0,0) {$0$};
    \node[old] (s) at (-1,0) {$1$};
    \node[old] (u) at (.8,.73) {$2$};
    \node[old] (v) at (.8,-.73) {$3$};
    \node[old] (w) at (2.05,.73) {$4$};
    \node[old] (z) at (2.05,-.73) {$5$};
    \draw[gi edge] (s)--(c) (c)--(u)--(w) (c)--(v)--(z);
    \ifnum\j=1
      \node[extra] (t) at (1.425,1.64) {$6$};
      \draw[added] (u)--(t)--(w);
    \fi
    \ifnum\j=2
      \node[extra] (t) at (1.425,0) {$6$};
      \draw[added] (u)--(t)--(z);
    \fi
    \node[gi label] at (.55,-1.38) {$\captiontext$};
  \end{scope}
}
\end{tikzpicture}
\space
\end{center}
We obtain the same list of edges in either order. Now add a vertex with two neighbors in the tree. Suppose we are told that one of them could have received number two and the other could have received number four. Which of the two pictures $A$ and $B$ could we have drawn?

Either picture is possible. The point is that in $B$ the two statements about the numbers refer to different numberings. The only nonidentity symmetry of $T$ exchanges two with three and at the same time exchanges four with five. The possible pairs of neighbors in $A$ are therefore
\begin{equation*}
                          \{2,4\},\quad \{3,5\}.
\end{equation*}
In $B$ they are $\{2,5\}$ and $\{3,4\}$. We may choose the first pair in each list. The lists are disjoint. Indeed the new vertex in $A$ lies on a triangle and in $B$ it lies on a cycle of length five, the only cycle in $B$.

The drawings isolate the effect of a symmetry. In our first algorithm we distinguish a vertex in each connected component and grow its neighborhood by a whole distance layer at a time. We allow the edges leaving each old vertex to be numbered in any order. We can try all starting vertices, keep the first entry for the component and sort the entries of the components. Along the way we have two tasks. We must agree on one list for the part already seen, and we must remember all the ways of numbering that part which give this list. Forgetting even one exchange could make our choice at the next step depend on the original numbering.

The ways of attaining a list have a short description. Given one numbering, every other such numbering is obtained by a symmetry followed by the given numbering. The symmetries form a group, and it suffices to give permutations that generate the group. On passing to the next neighborhood we ask which lists of attachments are related by these permutations and which permutations still preserve the chosen list.

\Needspace{8\baselineskip}
Luks~\citep{Luks82} gave a polynomial-time test for isomorphism at each fixed maximum degree. Babai and Luks~\citep{BL83} obtained a polynomial-time algorithm for canonical labeling at each fixed maximum degree. Here we ask how the time for labeling grows when we allow the degree to vary. Can we keep the exponent of the number of vertices the same for every degree?

Theorem~\ref{thm:main} gives an affirmative answer. For maximum degree at most $d\Ge1$ and $n\Ge2$ vertices the running time is $d^{O(\log d)}n^{O(1)}$. The exponent of $n$ is absolute. This is fixed-parameter tractability (FPT) with respect to the maximum degree.

A star shows what the degree can miss. Its center can have arbitrarily many neighbors, but once we have numbered the center we may put the leaves in any order. In fact a tree contains no triangle even if we allow each side of the triangle to be replaced by a path. More generally we can ask for a complete graph on $h$ vertices with its edges replaced by paths whose interiors are disjoint from one another and from the $h$ vertices.

For $h\Ge3$ and $n\Ge2$, Theorem~\ref{thm:topological} gives the bound $h^{O(\log h)}n^{O(1)}$ whenever the graph contains no such subdivision. We need only the graph as input. The bounds agree for $h=d+2$, since each of the $h$ branch vertices would need at least $d+1$ neighbors.

Consider what happens if we try each of several possibilities separately. Suppose we reduce the number of vertices by half but must solve $d\Ge2$ problems on that smaller set. If we repeat this until one vertex remains and $n$ is a power of two, the final number of problems is
\begin{equation*}
                              d^{\log_2 n}=n^{\log_2 d}.
\end{equation*}
Even if each problem costs only one step, the exponent has grown with the degree. In our proof we can afford a substantial cost depending on the degree at each stage. We have to count separately how many times we pass to a smaller problem.

Suppose instead we can reduce a problem of size $s$ to at most $s^c$ problems of size at most $\sqrt s$, where $c$ is fixed. To see the effect on the number of final problems, start at $n$ and stop at size two or less. At successive levels the bounds on the numbers of children multiply to at most
\begin{equation*}
              n^c\, n^{c/2}\,n^{c/4}\cdots\Le n^{2c}.
\end{equation*}
If some branches stop earlier we can count them once at each remaining level. This calculation makes it worthwhile to solve a more complicated problem on fewer points. A large part of the proof will be devoted to arranging a reduction of this kind.

For the bounded-degree isomorphism problem Ye, Chu and Lin~\citep{YCL} obtained a bound with an absolute exponent on the number of vertices. We use their results, including their use of the classification of finite simple groups. Given a proposed list of attachments, we can test whether it is attainable. If it is, we can describe all the permutations attaining it by one such permutation and generators of the symmetries preserving the list. Which list should we propose? Theorem~\ref{thm:strings} answers a general form of this question.

Chapter~\ref{ch:graph} uses the answer to grow a labeled graph one layer at a time. A reader who wishes to see first how the running time is obtained can turn next to Chapter~\ref{ch:degree}. The reductions counted there are proved in Chapters~\ref{ch:blocks}--\ref{ch:short}. They use two algorithms, one for tables of records and the other for points in affine spaces. The first is in Chapters~\ref{ch:records} and~\ref{ch:tables}. The second ends in Chapter~\ref{ch:affine}. Much of the intervening algebra is concerned with the freedom to change several bases at once. Chapters~\ref{ch:moments} and~\ref{ch:refinement} explain how to order color classes when their names can still move.

Return to vertex six in the drawings. Suppose now that we attach a whole graph in its place. There can be several ways to match its points of attachment to the numbered vertices of the tree. A second graph may attach at some of the same vertices. We must use the same numbering of the tree for both. Chapters~\ref{ch:marks} and~\ref{ch:attachments} show how to make this common choice. Chapters~\ref{ch:cores} and~\ref{ch:assembly} find the pieces on which to make it and prove Theorem~\ref{thm:topological}.
\space
  \clearpage
\endgroup
\pagestyle{plain}
\begingroup
\hypersetup{linkcolor=black}
\pdfbookmark[-1]{Contents}{contents}
\tableofcontents
\endgroup
\clearpage
\pagenumbering{arabic}
\linespread{1.065}\selectfont
\part{One graph and its labelings}
\chapter{Introduction}\label{ch:intro}

An isomorphism algorithm can compare two graphs when both are present. Suppose instead that graphs arrive one at a time. We want to label each graph on arrival so that isomorphic graphs receive the same adjacency matrix. The first labeling must already work for every subsequent presentation of the graph.

Even a cycle illustrates a distinction between the matrix and the map used to obtain it. We may start at any vertex and proceed in either direction. Numbering in the order of this walk gives the same edge set in all cases, although every vertex can receive every label. In general we may return any bijection that gives the chosen adjacency matrix.

\section{Two bounds for canonical labeling}

Write $[n]=\{0,\ldots,n-1\}$. All graphs are finite, simple and undirected. A presentation gives the neighbors of each vertex of $[n]$ in any order. The maximum degree $\Delta(G)$ is zero for the empty graph. If $\lambda$ is a bijection of vertex sets, write $G^\lambda$ for the graph obtained by applying $\lambda$ to both endpoints of each edge. We compose maps from left to right.

\begin{maintheorem}\label{thm:main}
There is a deterministic algorithm which, given a graph $G$ on $n$ vertices, returns a graph $C(G)$ on $[n]$, a bijection $\lambda_G$ from $V(G)$ onto $[n]$ and at most $(n+1)^2$ generators of $\Aut(G)$. We have
\begin{equation*}
       G^{\lambda_G}=C(G),\qquad
       C(G)=C(H)\quad\Longleftrightarrow\quad G\simeq H .
\end{equation*}
On graphs of maximum degree at most $d$, for $n\Ge 2$ and $d\Ge 1$, the running time in bit operations is
\begin{equation*}
                        d^{O(\log d)}n^{O(1)} .
\end{equation*}
The algorithm does not require $d$ as input.
\end{maintheorem}

A bound on the degree precludes certain configurations even if their edges are replaced by long paths. A \emph{subdivision} of a graph $F$ has distinct branch vertices, one for each vertex of $F$, and a path for each edge between the corresponding branch vertices. The interiors of the paths are pairwise disjoint and avoid all branch vertices. We say that $G$ contains $F$ as a \emph{topological minor} if it has such a subdivision as a subgraph.

\begin{maintheorem}\label{thm:topological}
There is a deterministic algorithm which, given one graph $G$ on $n$ vertices, returns a canonical labeled copy $C(G)$ on $[n]$, an isomorphism $\lambda_G:G\to C(G)$ and at most $(n+1)^2$ generators of $\Aut(G)$. For every $h\Ge3$, on graphs containing no subdivision of $K_h$ the number of bit operations is
\begin{equation*}
                         h^{O(\log h)}n^{O(1)}\qquad(n\Ge2).
\end{equation*}
The input includes neither $h$ nor a decomposition of the graph.
\end{maintheorem}

Every branch vertex of a subdivision of $K_{d+2}$ has at least $d+1$ neighbors. Taking $h=d+2$ in Theorem~\ref{thm:topological} therefore gives the bound of Theorem~\ref{thm:main}. The converse restriction on the degree fails even for stars, which exclude a subdivision of $K_3$. More generally, if any graph on $h$ vertices is excluded as a topological minor, so is $K_h$. We can delete unwanted paths from a subdivision of $K_h$.

All logarithms have base two and the exponents are absolute. Both algorithms allow disconnected graphs and arbitrary adjacency list orders. Each chooses one graph per isomorphism class, though the two choices may differ. An edgeless graph has a unique labeled edge set. The identity and the adjacent transpositions suffice, with an empty list at orders zero and one. At degree one a power of $n$ absorbs the constant.

The labeled graph is canonical. The entire set of maps onto it is canonical in the following sense. Write $\Iso(G,H)$ for all isomorphisms from $G$ to $H$. Then
\begin{equation*}
                       \Iso(G,C(G))=\Aut(G)\lambda_G .
\end{equation*}
Indeed, $\mu\lambda_G^{-1}$ is an automorphism for every map $\mu$ in the set on the left, and precomposition by an automorphism preserves the image. When two outputs agree on the graph, this gives
\begin{equation*}
       \Iso(G,H)=\Aut(G)\lambda_G\lambda_H^{-1}
                =\lambda_G\lambda_H^{-1}\Aut(H).
\end{equation*}
In particular, neither the witness nor the list of generators has to be independent of the presentation.

\section{From testing to choosing}

The identity for $\Iso(G,H)$ lets us compare graphs once we can label them. Starting with a test for isomorphism poses a different problem. Given a proposed next layer of a rooted graph, we can test whether it is attainable. We need to choose one of the attainable layers from the graph alone, even when there are too many to list.

Luks~\citep{Luks82} proved polynomial-time isomorphism testing at each fixed maximum degree. Babai and Luks~\citep{BL83} obtained polynomial-time canonical labeling at each fixed degree. Ganz~\citep[Theorem~A and Corollary~9.2]{Ganz} gave deterministic canonical labeling in $n^{O(\log h)}$ time for graphs excluding a subdivision of $K_h$, and hence in $n^{O(\log(d+2))}$ time at maximum degree $d$. Theorems~\ref{thm:main} and~\ref{thm:topological} make the exponent of $n$ independent of both parameters. For instance the second algorithm takes polynomial time whenever $\log h=O(\sqrt{\log n})$.

For ordinary minors, Lokshtanov, Pilipczuk, Pilipczuk and Saurabh~\citep[Theorem~1.1]{LPPS22} gave a uniform $f(F)n^{O(1)}$ algorithm for canonical labeling given $F$ and an $F$-minor-free graph. Their proof does not ensure that $f$ is computable. Every topological minor is a minor, so Theorem~\ref{thm:topological} gives an explicit bound here too. Even graphs of maximum degree three have no common excluded minor. Replace each vertex of a large clique by a tree of maximum degree three with one leaf for each incident edge, and join the corresponding leaves. The graph excludes a subdivision of $K_5$, yet contracting the trees recovers the clique.

For isomorphism testing, Ye, Chu and Lin~\citep[Theorem~1]{YCL} obtained the dependence on $d$ in Theorem~\ref{thm:main}, and Ye, Chu and Zhang~\citep[Theorem~1]{YCZ} obtained the dependence on $h$ in Theorem~\ref{thm:topological}. We use the group algorithms of the former paper, in particular the algorithm that gives a coset description of all maps taking one given string to another or reports that none exist~\citep[Corollary~24.12]{YCL}. In the second part of the graph argument we use the idea of expanding each piece just once~\citep[Section~4]{YCZ} and the method of numbering a closure on a single input~\citep[Section~8]{Ganz}.

\section{A choice on strings}

The symmetries of the part already labeled act on possible attachments of the next layer. With fixed color names for attachments, choosing the layer amounts to choosing a string. For a permutation $g$ of a set $\Omega$ and a string $x$ on $\Omega$, define $x^g$ by $x^g(\omega^g)=x(\omega)$. The orbit under a group $J$ is denoted by $x^J$.

For $d\Ge 5$ let $\Gd$ consist of the finite groups each of whose composition factors embeds in $S_d$. Set
\begin{equation}\label{eq:qd}
                 r_d=\lceil\log(d+2)\rceil,\qquad \Qd=2^{r_d^2}.
\end{equation}
A permutation quotient $J=L/R$ is given by generators of the permutation groups $R\unlhd L$ on an ordered set. An action on another ordered set is specified on the generators of $L$ and is trivial on $R$. We use $N$ for the explicit size, counting also the degrees of the supplied actions and the value of $d$. The precise size convention is given in Chapter~\ref{ch:choices}.

\begin{theorem}\label{thm:strings}
Let $J=L/R$ be a permutation quotient in $\Gd$ acting on a finite set $\Omega$. Given a string $x$ on $\Omega$ with fixed color names, one can compute a string $c(x)$, an element $g\in L$ and generators of $L_{c(x)}$ such that
\begin{equation*}
              c(x)=x^g,\qquad c(x^h)=c(x)\quad(h\in L).
\end{equation*}
The deterministic bit cost is $(\Qd N)^{O(1)}$. We return the full preimage in $L$ of the target stabilizer in $J$.
\end{theorem}

For fixed parameter, ordered domain and action, the choice is independent of generating lists. No assumption is made on the composition factors of the kernel $R$ or on faithfulness on $\Omega$. On a permutation domain of size $m$, the bound of Ganz~\citep[Theorem~C]{Ganz} for restricted composition factors has a factor $m^{O(\log d)}$. We use that theorem on small domains. On large domains we must avoid $\log d$ in the exponent of $m$.

\section{Two costs in the recursion}

Consider a permutation group $H$ and subgroups $A,B\Le H$. The question is to choose an element of $AxB$ from $x\in H$ in a way that depends only on the double coset for these fixed groups. This problem intervenes when the same collection of records can be reordered in two ways. The group $A$ can change the description of a record, and the group $B$ can move its entries. After some entries have been fixed, the two changes need no longer be independent. We then replace $A\times B$ by the subgroup preserving the fixed entries.

We first solve this problem when $H$ acts faithfully on $s$ points and belongs to $\Gd$. To obtain Theorem~\ref{thm:strings}, we put one record at each string position. Theorem~\ref{thm:tables} reduces the resulting table to double coset problems, which Theorem~\ref{thm:faithful} solves. In this recursion we use Ganz's string algorithm only on domains of size polynomial in $d+2$ and $1+\log(s+2)$. The strings encode graphs of permutations, record types or tuples of residues.

To see the restriction on the reduction, suppose a call on $s$ points generates calls on at most $s^{3/4}$ points each, and that calls on at most one point are terminal. The cost of producing the calls can be as large as $\Qd^c(s+2)^c$ for an absolute $c$. If their number is at most $(s+2)^c$, the logarithms of the branching bounds sum to $O(\log(s+2))$ along a path. Hence only polynomially many calls occur. A factor $\Qd^c$ in the branching bound would instead be multiplied at successive levels. The proof keeps these two estimates separate, even for calls that can be answered directly.

Two operations account for much of the argument. For a subgroup projecting onto each factor of a product of nonabelian simple groups, we record which coordinates must move together and the isomorphisms identifying them. On an elementary abelian factor, we separate the translations from the linear action. Decomposing that linear action creates many possible choices of bases. Relative changes of basis lie in groups of units of algebras, and keeping all maps to each chosen image permits us to impose the compatibility of the bases successively. The bounds on the number and degree of the resulting permutation actions give the recurrence in Chapter~\ref{ch:degree}, where we give the \hyperref[proof:strings]{proof for strings} and the \hyperref[proof:main]{proof for maximum degree}.

The two partitions in Proposition~\ref{prop:degrees} give two projections with a common outer permutation. The first records the action on the new blocks. The second has small logarithmic order. We choose the first projection while the two sides of the double coset still act independently. Only this choice can require recursion. If its degree fails the test in Chapter~\ref{ch:degree}, Lemma~\ref{lem:graphs} and Proposition~\ref{prop:short} suffice. Corollary~\ref{cor:shortorder} handles the dependent pairs left on the second projection.

\section{When several pieces meet}

Suppose two components meet a labeled part of a graph at the same two vertices. One may allow their exchange while the other distinguishes them. We retain the full group on each boundary and choose all attachments together under the group on the labeled part.

Chapter~\ref{ch:moments} canonizes unordered subset families under a group on the ground set. Its use in color refinement in Chapter~\ref{ch:refinement} gives the bound of Theorem~\ref{thm:main} with $d=\max\{1,t(G)\}$. The computable parameter $t(G)$ can stay bounded as the maximum degrees of $G$ and its complement tend to infinity.

For Theorem~\ref{thm:topological}, Chapters~\ref{ch:marks} and~\ref{ch:attachments} distinguish boundary numberings by successive choices of subset families. Each mark respects all symmetries of an attachment. We store only occupied classes.

Chapter~\ref{ch:cores} finds a threshold for the cuts and core numberings from the graph alone. By the closure theorems of Grohe, Neuen and Wiebking~\citep{GNW} and Neuen~\citep{NeuenTop} it is $O(h^5)$. The \hyperref[proof:topological]{proof of Theorem~\ref{thm:topological}} in Chapter~\ref{ch:assembly} solves each child once for all trials on its parent. Chapter~\ref{ch:extensions} treats large boundaries with small stable color classes and listed relations of arbitrary arity whose Gaifman graph excludes a subdivision of $K_h$.
\chapter{Choosing an image and retaining the maps}\label{ch:choices}

Suppose that the first part of an object has been put in canonical form. Two ways of reaching that form may give different values for the next part. We describe precisely which maps must remain available, and how they can be represented when a group is given on a larger set than the one on which it acts. We first fix the cost of manipulating these representations.

\section{Bit cost and the parameter}

We use adjacency lists at the graph interface. A concrete encoding is useful for specifying the cost of the group output, even when the graph has no edges. Put $u(i)=1^i0$ for a nonnegative integer $i$. Encode a label $i$ by $u(i+1)$ and a list of length $k$ by $u(k)$ followed by the codes of its entries. A vector includes its length. The graph word consists of $u(n)$ and the vector of its rows in vertex order. The output consists of the graph word of $C(G)$ with each row sorted increasingly, the image vector of $\lambda_G$ and a list of image vectors of generators of $\Aut(G)$. No bits follow these fields. The empty graph has input $00$ and output $0000$.

Use a deterministic machine with a fixed finite number of bit stacks and initially zero memory indexed by bit strings. The first stack holds the input initially and the second gives the output at termination. A push, pop, test or elementary control step costs one. Reading or writing a bit at address $w$ costs $|w|+2$. Include both the input and output lengths in the charge.

The bound to be proved for a single program, with absolute positive integers $C_0,a,C$, is
\begin{equation}\label{eq:strict}
         T(n,d)\Le C_0\,2^{a\lceil\log(d+2)\rceil^2}(n+2)^C
                 \qquad(n,d\Ge0).
\end{equation}
Here $T(n,d)$ takes the maximum over all presentations of graphs of order $n$ and maximum degree at most $d$. The program can compute $D=\max\{5,\Delta(G)\}$.

\begin{lemma}\label{lem:coding}
A bound polynomial in $Q_D(n+2)$ for the calculation with binary coordinates suffices for \eqref{eq:strict}. The same bound applies with binary row lengths and labels at the interface.
\end{lemma}

\begin{proof}
The graph word has length at most $2(n+1)+n(n+1)^2$. Each permutation vector uses at most $b=(n+1)^2$ bits. The remaining output needs at most $b+(b+1)+b^2$ bits. Reading the degree, checking reciprocity, sorting the final lists and converting encodings take polynomial time in $n+2$. One can retain $u(n)$ and use $\lceil\log(n+2)\rceil$ bits per label and row length and $\lceil\log(b+1)\rceil$ bits for the generator count. Finally,
\begin{equation*}
             \lceil\log(D+2)\rceil^2\Le 9+\lceil\log(d+2)\rceil^2 .
\end{equation*}
The first summand contributes an absolute factor.
\end{proof}

For the other algorithms take $N$ to be 16 plus the total bit length of the explicit data, the degrees of the permutation covers, the sizes of the sets on which actions are supplied, the dimensions of the spaces and the values of the parameters in the bound. For a finite field include the characteristic $p$ and its absolute degree at value. We count group orders in binary. For a family given by lists we count all the lists. In particular $N\Ge d+2$ for \eqref{eq:qd}. Internal words have binary length fields with a self-delimiting encoding. We compare words lexicographically, sort sets without repetitions, and use the reduced row echelon basis of a subspace in the given coordinates. The description of a field includes a prime-field basis and the coordinates of all products of its basis vectors. Multiplication in these coordinates, powering by repeated squaring and solving linear systems have polynomial bit cost in the given sizes and the bit lengths of the exponents.

When using a procedure whose cost will be established later, distinguish its fixed data from its moving input. On fixed data a canonical choice must use one rule throughout the calculation. A witness for this choice can be arbitrary. Each caller must work for every permitted witness. We include the cost of forming a request and of using its answer in the local work of the caller. Writing the answer belongs to the callee.

\begin{lemma}\label{lem:account}
Suppose a calculation takes local work $w$ and makes at most $b$ requests. If each request is implemented with local work at most $w'$ and at most $b'$ further requests, each of size at most $h'$, the resulting bounds are $w+bw'$ for local work, $bb'$ for the number of requests and $h'$ for their size.
\end{lemma}

\begin{proof}
Fix the choice rules. Insert the actual computations in the order in which the calls occur. Each reply is valid for the continuation reached, even when it determines the next request. Sum the local work and concatenate the lists of further requests, counting every occurrence.
\end{proof}

For a common parameter $d$, a fixed number of such substitutions preserves polynomial cost in $\Qd N$ when the intervening sizes are polynomial in $\Qd N$. We often need the count bound in a smaller variable. In particular a faithful double coset request with groups $H,A,B$ and member $x$ on $s$ points can be sent as three compressed generating lists of at most $(s+1)^2$ permutations each and a single further permutation. Their bit length is $O((s+2)^3\log(s+2))$. The caller keeps the maps to the previous action.

\begin{lemma}\label{lem:paths}
In a rooted tree of height $h$, give the root weight one and divide each internal weight among the children in positive proportions summing to one. If along every path from root to leaf the proportions $q$ satisfy $\sum\log(1/q)\Le B$, there are at most $2^B$ leaves and at most $(h+1)2^B$ vertices.
\end{lemma}

\begin{proof}
The leaf weights sum to one and each is at least $2^{-B}$. Root-to-leaf paths cover the tree.
\end{proof}

For equal shares at a split into $k$ children the summand is $\log k$. In applying this estimate we first add all local costs, including data movement. A computation of total bit cost $B$ on the explicit tables, stacks and subroutine records can be realized on the stated machine with polynomial overhead in $B+1$. Number the records as they are created and keep return addresses and record numbers on stacks. Even a scan of the occupied address-value pairs, comparing addresses bit by bit, has polynomial cost per access since all allocations and all bits written were charged. We apply this simulation once to the entire computation.

\section{Fibers and subgroups}

Let $G$ act on the right on encoded objects. The ambient coordinates, action and distinguished subgroups are fixed while $x$ varies. A canonical image $z=c(x)$ lies in $x^G$ and is constant on that orbit. A \emph{full answer} also includes a map $t$ with $x^t=z$ and generators of either stabilizer. For the set $T_G(x,z)$ of maps from $x$ to $z$,
\begin{equation}\label{eq:transport}
          T_G(x,z)=G_x t=tG_z,\qquad G_z=t^{-1}G_xt .
\end{equation}
Composition with $t^{-1}$ gives both identities. The kernel of the action belongs to both stabilizers.

\begin{lemma}\label{lem:fiber}
Let $f$ be equivariant and let $f(x)^t=z$ be a canonical choice for the projection. Then
\begin{equation*}
                     x^G\cap f^{-1}(z)=(x^t)^{G_z}.
\end{equation*}
A canonical choice in this last orbit with fixed target data gives a canonical image of $x$. Its stabilizer in $G_z$ is its full stabilizer in $G$.
\end{lemma}

\begin{proof}
An element $u$ reaches the fiber if and only if $t^{-1}u\in G_z$. The intersection is the same for $x$ and $x^g$, and a map fixing a point of the intersection fixes its projection. Multiplication on the left by $t$ gives all transporters from $x$ to the final choice.
\end{proof}

We may therefore process a fixed list of projections in order. At every step we move the entire object and retain the stabilizer of all chosen targets. If these projections separate the objects, the last image is determined by its projections.

\begin{lemma}\label{lem:branches}
Fix $K\Le G$ and take one $r$ from each coset $rK$. Compute the same $K$-canonical choice for every $x^r$. Compare only the images and retain all branches attaining the least encoded image. That image is canonical for $G$. From full answers in the tied branches one obtains a full answer for $G$.
\end{lemma}

\begin{proof}
Left multiplication by $g$ permutes the cosets, so the multiset of $K$-orbits reached by $x^g$ is unchanged. A branch can reach the least answer $z$ precisely when it belongs to the same $K$-orbit as a winning branch. Every such branch returns $z$.

Multiply the branch transporters on the left by the respective $r$. Write the resulting cosets as $L_i t_i$ over all winning indices and choose $t$ in their union. This union is $T_G(x,z)$. Translating it on the right by $t^{-1}$ gives $G_x$. Each $t_i t^{-1}$ belongs to $G_x$, so each $L_i$ does as well, and
\begin{equation*}
                        G_x=\langle L_i,t_i t^{-1}:i\text{ wins}\rangle .
\end{equation*}
Conjugation gives the target stabilizer by \eqref{eq:transport}.
\end{proof}

If an object $w$ includes a name $i$ on which the group acts, first send $i$ to the first name in its orbit. Choose the rest under that name stabilizer by Lemma~\ref{lem:fiber}. For $w^t=z$ store the record
\begin{equation}\label{eq:named}
                          \bigl(z,G_z t^{-1}\bigr).
\end{equation}
It determines $w$, since every element of the second entry sends $z$ to $w$. Under $w\mapsto w^g$ this entry becomes $G_z t^{-1}g$. This construction includes an action on the content of the record by the stabilizer of its name.

\begin{definition}\label{def:restriction}
A \emph{strict restriction} for an orbit of size greater than one consists of a coset $C(x)=t_x K_x$ with $K_x<G$ such that
\begin{equation}\label{eq:restriction}
                C(x^g)=g^{-1}C(x)\qquad(g\in G).
\end{equation}
A restriction procedure either reports a singleton orbit correctly or returns such a coset.
\end{definition}

The subgroup $C(x)^{-1}C(x)$ is constant on the orbit. Fixing a canonical value of any equivariant projection that is nonconstant on the orbit gives an example.

\begin{lemma}\label{lem:restart}
A strict restriction on an equivariant projection through a quotient lifts to one on the original object. If restriction is available also for the successive subgroups acting on that object, at most $\lfloor\log |G|\rfloor$ strict steps suffice for a full answer.
\end{lemma}

\begin{proof}
Under a surjection the full preimage of a proper coset is a proper coset. Equivariance gives \eqref{eq:restriction} for this preimage. For a single step we have
\begin{equation*}
             K_{x^g}=K_x,\qquad t_x^{-1}g t_{x^g}\in K_x .
\end{equation*}
Thus $x^{t_x}$ and $(x^g)^{t_{x^g}}$ are in one orbit of the same subgroup. Recompute the fixed data from that subgroup and use the entire object in its new position. Taking $g\in G_x$ shows that the stabilizer of $x^{t_x}$ in $G$ lies in $K_x$. The same holds at every point of its $K_x$-orbit by conjugation. Consequently all maps to a later target lie in $t_xK_x$. Induction gives the full answer, using the identity and the current group for a singleton. Each strict step at least halves the group order.
\end{proof}

\section{Permutation quotients}

An action can have a large kernel. We keep a cover on which the group operations are effective, and apply the hypothesis on composition factors at the quotient where a choice or intersection takes place.

\begin{definition}\label{def:quotient}
A permutation presentation of $H$ consists of $L\Le S_v$ and $R\unlhd L$ given by generators, with $H=L/R$ and quotient map $\pi$. The presentation is faithful if $R=1$. Elements of $H$ are given by lifts and subgroups by their full preimages. A coset is given by its subgroup and one representative. A section $U/B$ of $H$, where $B\unlhd U\Le H$, is presented by lifting both subgroups. A supplied homomorphism gives images of the generators satisfying the relations and killing the denominator.
\end{definition}

The ordered cover, denominator, coordinates and maps describing an action are part of its fixed data. Whenever a new group is determined by the fixed data or by an already chosen target, use the fixed encoding below before making choices with it. A change of generators alone must have no effect on those choices.

\begin{lemma}\label{lem:closure}
The class $\Gd$ is closed under sections, extensions and finite direct products. Every prime divisor of the order of a member is at most $d$.
\end{lemma}

\begin{proof}
For a simple section $T$ of $S_d$ choose $Y\Le S_d$ of least order admitting a surjection onto $T$. The stabilizer in $Y$ of a moved point has proper image, of index at most $d$. The coset action of $T$ is nontrivial and therefore faithful. Intersecting a composition series with a subgroup gives successive factors embedded in the old factors. Refinement now gives simple sections of $S_d$, which embed in $S_d$ by the preceding argument. In a quotient some of the original factors disappear and in an extension the two lists concatenate. The assertion about primes follows from divisibility by $d!$ for the order of each factor.
\end{proof}

\begin{lemma}\label{lem:presentation}
On a permutation cover of degree $v$, membership, order, point orbits, pointwise stabilizers and constructive membership have deterministic polynomial cost. Every subgroup has a computable fixed encoding by at most $(v+1)^2$ generators, and every coset has a fixed encoding. For homomorphisms between permutation presentations we can compute images, kernels, lifts of elements of the image and full preimages of subgroups and cosets contained in the image in polynomial time.
\end{lemma}

\begin{proof}
Use the stabilizer chain and straight-line programs of \citep[Lemmas~3.3 and~3.4]{YCL}. An instruction can use any earlier value, so one can evaluate the programs in a supplied action without expanding words.

At level $i$ of a chain fixing the preceding points, take for each feasible image of point $i$ the lexicographically first permutation having that image. With a prefix fixed, the feasible images at the next point are a point orbit transported by one solution of the prefix. Update that solution by a point transporter and continue with the next pointwise stabilizer. This computes the least completion and works also inside a given coset. To generate the subgroup, cancel the next image by multiplying on the right by the inverse of the representative for that image. This fixes one more point. At most $v^2$ representatives suffice, and an empty chain represents the trivial group. For a quotient apply this procedure to the full preimages. Use the least element of the lifted coset as its representative.

For a map $L/R\to M/S$ form the subgroup on disjoint covers generated by paired generators and by $R\times 1$ and $1\times S$. The second projection is the full preimage of the image. The pointwise stabilizer of the second cover projects onto the full preimage of the kernel on the first. Constructive membership in the second projection gives lifts. For a subgroup in the image lift its generators and adjoin the kernel. Lift a coset representative as well. For a subgroup of the codomain we may first have to intersect it with the image.
\end{proof}

\begin{lemma}\label{lem:index}
Given a membership test for $U\Le H$ of index $b$, generators of $U$ and representatives for all $rU$ can be computed with polynomially many group operations and tests in $b$ and the presentation size. For orbit traversal and stabilizer recovery use the orbit size and the costs of action and comparison.
\end{lemma}

\begin{proof}
Traverse the cosets by left multiplication by a symmetric generating set, starting at $U$ with representative $1$. Test equality of $rU,r'U$ by membership of $r^{-1}r'$ in $U$. For an edge $srU=r'U$ record $r'^{-1}sr$. A word returning to $U$ is a product of these elements by cancellation of successive representatives. For a right action compare the images under the inverse representatives. Lift the recorded generators to the cover, adjoin the generators of the denominator and compress by Lemma~\ref{lem:presentation}.
\end{proof}

A chief series of $H$ is a series of subgroups normal in $H$ with each successive factor minimal normal in the corresponding quotient of $H$. The next results allow any denominator.

\begin{proposition}\label{prop:structure}
On a permutation presentation the following calculations take deterministic polynomial time in the size of the data and supplied actions.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item Compute chief and composition series, the solvable radical, a Sylow subgroup for a specified prime, and the normalizer of a Sylow subgroup of a normal subgroup.
\item Find a minimal normal subgroup of the ambient group in a specified nontrivial normal subgroup. If the radical is trivial, list the minimal normal subgroups and their simple direct factors.
\item Compute the centralizer of a normalized section, the kernel of a given linear action, normal closures, derived series and coordinates and induced actions in elementary abelian sections.
\item Intersect two subgroups when one normalizes the other, and form the group of pairs with equal images under maps onto a common group.
\end{enumerate}
Subgroup answers are returned on the original cover.
\end{proposition}

\begin{proof}
The first two assertions and the centralizer and linear kernel computations are \citep[Proposition~4.17]{YCL}. Let $B\unlhd A$ and suppose $D$ normalizes both $A$ and $B$. The centralizer consists of those $g\in D$ with $[g,A]\Le B$. One can work in $\langle D,A\rangle/B$ and pull back. Homogeneous coordinates give a linear action for affine maps. For a projective action conjugation on the endomorphism space kills exactly the scalars.

The other operations on sections are given in \citep[Lemma~3.4]{YCL}. In particular one can adjoin missing conjugates in forming a normal closure, each enlargement at least doubling the order. Applying this to commutators of generators gives the derived subgroup. For elementary abelian coordinates select a basis by membership tests. Evaluate a straight-line program in the basis and the denominator by adding coefficient vectors modulo the prime, giving the denominator zero coordinates.

If $A$ normalizes $B$, take the kernel of $A\to\langle A,B\rangle/B$. For a common image pair lifts of the same generators and include both independent kernels. Every pair with equal images differs from a word in the paired lifts by these kernels. All lifts and compressions are covered by Lemma~\ref{lem:presentation}.
\end{proof}

\section{Transport to a prescribed target}

We often know which value is required in one projection before making the next choice. To find all lifts of that value we use a result for two given objects. We state it also for constraints on the group elements themselves.

\begin{definition}\label{def:compatible}
Suppose $H$ acts on $\Lambda$. A \emph{compatible table} assigns to $i,j\in\Lambda$ an empty set or a right coset $T_{ij}$ in $H$, subject to
\begin{equation*}
          g\in T_{ij}\ \Longrightarrow\ i^g=j,\qquad
          T_{ij}T_{i'j}^{-1}T_{i'j'}\subseteq T_{ij'} .
\end{equation*}
A solution is a $g$ satisfying $g\in T_{i,i^g}$ for every $i$.
\end{definition}

The inclusion follows a forward, a backward and a forward step. Applied to solutions $a,b,c$ it gives another solution $ab^{-1}c$, so the nonempty solution set is a coset.

\begin{proposition}\label{prop:transport}
For $H=L/R\in\Gd$ the following tasks take deterministic time $(\Qd N)^{O(1)}$ in bit operations. Intersect two cosets in $H$, solve compatible tables, or compute all maps from one given string to another in any supplied action of $H$. A nonempty answer $Kz$ gives a lift of $z$ and generators of $\pi^{-1}(K)$.
\end{proposition}

\begin{proof}
Apply \citep[Corollary~24.12]{YCL} with parameter $d$ and the given denominator. Its size parameter is at most $N$. For $x,y$, use all maps sending $i$ to $j$ when $x(i)=y(j)$ and the empty set otherwise. Three successive color equalities give compatibility. Any nonempty answer gives the full source stabilizer of $x$.
\end{proof}

Repeated intersections in one group can be made successively, compressing each answer. If a constraint is given in a larger group, we first intersect there under the hypotheses for that larger group. The proposition requires the target of a transport computation to be specified.

\section{Double cosets and pairs}

A choice for two independent actions is useful also when the two actions are coupled. The diagonal subgroup converts the latter question into the former on a product.

\begin{definition}\label{def:double}
Fix $A,B\Le H$. Given $x\in H$, the problem $D(H)$ asks for $c_{A,B}(x)$ such that
\begin{equation*}
       c_{A,B}(x)\in AxB,\qquad c_{A,B}(a x b)=c_{A,B}(x)\quad(a\in A,\ b\in B).
\end{equation*}
Fix the rule for each ordered presentation and pair of subgroups. Return only the element.
\end{definition}

\begin{lemma}\label{lem:pullback}
For a section $J=Y/R$ of $H$, one call to $D(H)$ solves $D(J)$ with polynomial additional work.
\end{lemma}

\begin{proof}
Take the full preimages $\widetilde A,\widetilde B$ in $Y$ and any lift $\widetilde x$. The double coset $\widetilde A\widetilde x\widetilde B$ in $H$ lies in $Y$ and is the full inverse image of $AxB$, since $R\Le\widetilde B$. Select a member and project. Lemma~\ref{lem:presentation} applies throughout.
\end{proof}

\begin{lemma}\label{lem:pairs}
Let $P\Le H^2$ act by $x^{(a,b)}=a^{-1}xb$. One call to $D(H^2)$ gives a canonical image. If $P=A\times B$, one call to $D(H)$ suffices. For $H\in\Gd$ a full answer costs an additional $(\Qd N)^{O(1)}$.
\end{lemma}

\begin{proof}
Write $\Delta_H=\{(h,h):h\in H\}$. A pair $(u,v)=(ha,hxb)$ in $\Delta_H(1,x)P$ decodes to $u^{-1}v=a^{-1}xb$. This double coset is unchanged upon replacing $x$ by $a^{-1}xb$ for $(a,b)\in P$, since
\begin{equation*}
               (1,a^{-1}xb)=(a^{-1},a^{-1})(1,x)(a,b).
\end{equation*}
For independent sides the orbit is $AxB$. The pairs reaching $y$ satisfy $a=xby^{-1}$ and form
\begin{equation}\label{eq:diag}
                  P\cap (x,1)\Delta_H(y^{-1},1).
\end{equation}
The second set is a right coset of a conjugate diagonal. In $H^2$ apply Lemma~\ref{lem:closure} and Proposition~\ref{prop:transport}.
\end{proof}

In particular, suppose $H$ embeds by two projections into $J\times M$, with all three presented groups in $\Gd$. Choose the first projection under the image of $P$. Recover all maps to it by \eqref{eq:diag}, lift a witness and take the full preimage of its target stabilizer in $P$. Now choose the second projection under the image of this stabilizer. Lemma~\ref{lem:fiber} applies twice. Injectivity makes the resulting member unique, and the final group in $P$ is its full stabilizer. The extra work takes $(\Qd N)^{O(1)}$ operations. The projections of $P$ may be dependent.

For a group $W\Le S_q$ on $q\Ge1$ positions, use the wreath product with the multiplication
\begin{equation}\label{eq:wreath}
      H\wr W=H^q\rtimes W,\qquad
      ((u_i),\pi)((v_i),\sigma)=((u_i v_{i^\pi}),\pi\sigma).
\end{equation}
If $H$ acts faithfully on $s$ letters, take $q$ copies with a marker in each copy. A letter in copy $i$ is moved by $u_i$ into copy $i^\pi$, and the marker goes to the marker of that copy. The degree $q(s+1)$ is faithful even for $s=0$.

\begin{lemma}\label{lem:wreath}
For a section $Y/R$ of $H$, a request for $D((Y/R)\wr W)$ reduces to one for $D(H\wr W)$ with polynomial work in the explicit sizes including $q$. For $H,W\in\Gd$ the latter group belongs to $\Gd$.
\end{lemma}

\begin{proof}
Coordinate projection and the identity on $W$ give a surjection from $Y\wr W$ with kernel $R^q$ by \eqref{eq:wreath}. Apply Lemma~\ref{lem:pullback}. On the marked copies include the base generators independently at each position and lift $W$ with all local maps trivial. For a quotient base use the product of its denominators. The membership assertion follows from Lemma~\ref{lem:closure}.
\end{proof}

\section{Small permutation domains}

A large group can act on an auxiliary set much smaller than its cover. In that case we can use a canonization algorithm with a quasipolynomial dependence on the size of this set. We will also need small sets on which the automorphisms of nonabelian simple factors act faithfully.

\begin{definition}\label{def:short}
A domain of size $m$ is \emph{short} at $(d,N)$ if, for an absolute $c$ fixed in the application,
\begin{equation*}
                   m\Le\bigl((d+2)(1+\log(N+2))\bigr)^c.
\end{equation*}
The exponent is uniform over the recursion.
\end{definition}

\begin{proposition}\label{prop:short}
For any supplied action of any permutation quotient on $m$ points there is a deterministic algorithm for a canonical string and a full answer on the original cover in time
\begin{equation*}
                    2^{O(\log^2(m+2))}N^{O(1)} .
\end{equation*}
On a short domain this is $(\Qd N)^{O(1)}$.
\end{proposition}

\begin{proof}
Take the actual image $P\Le S_m$ with its fixed generating list. The cases $m\Le 1$ are immediate. By Lemma~\ref{lem:closure}, $P$ belongs to $\widehat\Gamma_b$ for $b=\max\{6,m\}$. For binary strings apply \citep[Theorem~C and Sections~2.1 and~6]{Ganz} at $b$. The binary input length is polynomial in $m+2$, so $m^{O(\log b)}$ gives the first bound.

Although the cited result gives the transporter coset, the choice alone suffices. At a level $U$ of a point stabilizer chain with next group $U'$, a map from $z$ to $w$ in $rU'$ exists precisely when $z^r,w$ have equal $U'$-canonical images. Test the at most $m$ cosets and descend through one successful coset to find a witness. To obtain the stabilizer of $z$, put $w=z$ at each level and obtain one witness per successful coset. In that coset all solutions differ on the right by the stabilizer in $U'$. Induction up the chain gives the generators, with $O((m+2)^4)$ binary calls including a witness to the chosen image.

For general colors sort the set of names that occur. Choose the characteristic strings in that order, moving the whole object and keeping the stabilizer after each step. The indicators separate strings and the color set is invariant, so Lemma~\ref{lem:fiber} applies. Lift a witness and the entire target stabilizer by Lemma~\ref{lem:presentation}. There are at most $m$ full binary problems, hence $O((m+2)^5)$ calls if only binary images are supplied. On a short set,
\begin{equation*}
       \log^2(m+2)=O_c\bigl(r_d^2+\log^2(2+\log(N+2))\bigr)
                  =O_c\bigl(r_d^2+\log(N+2)\bigr),
\end{equation*}
which proves the claim.
\end{proof}

\begin{lemma}\label{lem:graphs}
For $P\Le\Sym(E)\times\Sym(F)$ acting on bijections $x:E\to F$ by $x^{(u,v)}=u^{-1}xv$, a full canonical answer reduces to one binary string problem on $E\times F$. This also applies to a supplied action through $P$.
\end{lemma}

\begin{proof}
The graph of $x$ moves to the set of pairs $(i^u,i^{xv})$ for $i\in E$. This is exactly the graph of $u^{-1}xv$. Decode the selected graph and lift the answer. Keep both coordinates even when $E=F$.
\end{proof}

\begin{lemma}\label{lem:compact}
For explicitly presented nonabelian simple sections $T$ of members of $\Gd$, one can represent $\Aut(T)$ faithfully on sets $Y(T)$ of size at most $3d\log d$. Isomorphisms between copies act by bijections compatible with composition and inversion. A product of $b$ such factors uses at most $3bd\log d$ letters. The cost for a polynomial list of given sections and maps is $(\Qd N)^{O(1)}$.
\end{lemma}

\begin{proof}
Use the identification algorithm and compact action of \citep[Proposition~4.18 and Lemma~4.20]{YCL}. The minimum faithful permutation degree $\mu(T)$ is at most $d$ and equals the least index of a proper subgroup. Indeed, every faithful action has a nontrivial orbit, and every proper subgroup has trivial core by simplicity. For $A_j$ with $j\Ge7$ use the $j$ letters. Otherwise take the orbit under $\Aut(T)$ of a subgroup of index $\mu(T)$. It is maximal and self-normalizing, so its inner orbit has size $\mu(T)$. The bound $|\Out(T)|\Le3\log\mu(T)$ gives the size claim. The action is faithful on the inner group. Its kernel therefore centralizes that normal subgroup, and is trivial since $T$ is centerless.

Fix one model $T_0$ per isomorphism type and identifications $j_T:T\to T_0$ from the fixed data. Represent $f:T\to U$ by the action of $j_T^{-1} f j_U$ with the two copies tagged. Intermediate identifications cancel. If a normal subgroup $M$ of the product projects nontrivially onto $T_i$, it projects onto all of $T_i$ by simplicity. Hence $[M,T_i]=[T_i,T_i]=T_i$ lies in $M$. Thus the simple factors are precisely the minimal normal subgroups. Any isomorphism therefore permutes these factors. Membership tests identify the images, and the restrictions on the disjoint union determine the map.
\end{proof}
\chapter{Growing a labeled graph}\label{ch:graph}

Consider a four-cycle with one vertex marked as the root. After labeling the root and its two neighbors, we have one edge left at each neighbor. They lead to the same vertex. The degrees of the two endpoints alone would leave open whether they coincide. Recording it on the pair of edges also leaves us free to exchange the neighbors. Figure~\ref{fig:cycle} shows the part of the string that records the equality.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}
  \draw[gi edge] (0,0)--(1.25,.78) (0,0)--(1.25,-.78);
  \draw[gi edge,densely dashed] (1.25,.78)--(2.50,0)--(1.25,-.78);
  \node[gi root,label=left:$r$] at (0,0) {};
  \node[gi point,label=above:$a$] at (1.25,.78) {};
  \node[gi point,label=below:$b$] at (1.25,-.78) {};
  \node[gi point,fill=Accent!20,label=right:$w$] at (2.5,0) {};
  \node[gi label] at (1.25,-1.65) {Rooted cycle};
\end{scope}
\begin{scope}[xshift=4.1cm]
  \draw[gi edge] (0,0)--(1.25,.78) (0,0)--(1.25,-.78);
  \draw[gi arrow] (1.25,.78)--(2.27,.78);
  \draw[gi arrow] (1.25,-.78)--(2.27,-.78);
  \node[gi root,label=left:$0$] at (0,0) {};
  \node[gi point,label=above:$1$] at (1.25,.78) {};
  \node[gi point,label=below:$2$] at (1.25,-.78) {};
  \node[gi label,right] at (2.27,.78) {$f$};
  \node[gi label,right] at (2.27,-.78) {$g$};
  \node[gi label] at (1.25,-1.65) {Numbered incidences};
\end{scope}
\begin{scope}[xshift=8.3cm]
  \fill[Accent!9] (.25,-.72) rectangle (1.87,.72);
  \draw[Ink!60] (.25,.72)--(1.87,.72) (.25,-.72)--(.25,.72);
  \foreach \x/\i in {.65/f,1.46/g}{
    \node[gi label] at (\x,1.07) {$\i$};
    \foreach \y in {.36,-.36}{\node[gi label] at (\x,\y) {$1$};}}
  \node[gi label] at (-.05,.36) {$f$};
  \node[gi label] at (-.05,-.36) {$g$};
  \node[gi label] at (.93,-1.65) {Equality of endpoints};
\end{scope}
\end{tikzpicture}
\space
\caption{A cycle rooted at $r$, the two incidences leaving the first ball and the equality matrix of their endpoints. The dashed edges meet the second layer.}
\label{fig:cycle}
\end{figure}

Babai and Luks~\citep[Sections~4.2--4.3]{BL83} permute outgoing edges at each vertex, record equality of their endpoints and order the new vertices by their first incident edge. We combine this construction with the rooted comparison of \citep[Lemmas~3.14--3.16]{YCL}. We retain the action on the old vertices and include degree colors and adjacency within the new layer in the same string. In this chapter we assume Theorem~\ref{thm:strings}. Its proof will use only group algorithms.

\section{One layer of a rooted graph}

Before assigning labels to the new endpoints, we can count the edges leaving each old vertex from its degree and its neighbors in the labeled ball. Fix $D=\max\{5,\Delta(G)\}$ for the entire graph. The order of color names and the parameter of the choice procedure will be the same in every component. We may include given vertex colors with fixed names. In a connected component choose a root $r$, mark it, and give each vertex its degree in the original graph as an additional color. Write $\chi$ for the resulting color, including any given color.

Let $B_i$ be the colored subgraph induced on the vertices at distance at most $i$ from $r$. At this stage we want a canonical colored copy on $[|B_i|]$ with the root at $0$, a map onto it and generators of its full root- and color-preserving automorphism group $K$. For $i=0$ this is immediate and the group is trivial. Identify the old vertices with their chosen labels. The colors give the numbers of edges leaving them,
\begin{equation}\label{eq:flags}
      k_v=\deg_G(v)-\deg_{B_i}(v),\qquad
      F=\{(v,j):v\in B_i,\ 0\Le j<k_v\}.
\end{equation}
Here the first degree is read from the color. Order $F$ by the displayed coordinates and call its elements \emph{flags}. At each vertex $v$ assign the leaving edges bijectively to its flags in any order. For a flag $f$ write $w_f$ for the new endpoint of its edge. All such endpoints are at distance $i+1$.

On the disjoint union of the old vertices and $F$, lift $K$ with the local index $j$ unchanged. Adjoin the symmetric group on the flags at each vertex. Put the old labels before the ordered flags and use the trivial denominator. The resulting group $L$ acts on the positions of the following string,
\begin{align*}
     L&=\Bigl(\prod_{v\in B_i} S_{k_v}\Bigr)\rtimes K,\\
     X(f,g)&=\bigl([w_f=w_g],\ [\{w_f,w_g\}\in E(G)],\ \chi(w_f)\bigr)
                  \qquad(f,g\in F).
\end{align*}
Order $F^2$ lexicographically and put $(f,g)^u=(f^u,g^u)$ for $u\in L$. Brackets denote truth values. In particular, the diagonal positions give the colors even for a single flag.

\begin{lemma}\label{lem:extend}
If the old group $K$ belongs to $\widehat\Gamma_D$, one canonical string calculation with full answer in this class suffices for the next rooted copy, map and group. The new group still belongs to the class. If there are no flags the entire component is present.
\end{lemma}

\begin{proof}
Every member of $K$ preserves the numbers in \eqref{eq:flags}. Since $k_v\Le D$, Lemma~\ref{lem:closure} gives $L\in\widehat\Gamma_D$. Both the ordered set of positions and the group depend only on the chosen old copy. Use Lemma~\ref{lem:presentation} to give $L$ its fixed list. If a vertex in the component of $r$ lies outside $B_i$, a shortest path from $r$ to it gives a leaving edge.

An isomorphism between two rooted colored balls of radius $i+1$ restricts to one between their old balls. Conjugating the restriction by the two old maps gives an element of $K$ on the common copy. The bijection on the leaving edges extends this element to one of $L$, since all local numberings are allowed. Endpoints, adjacency and colors correspond. Thus the two strings lie in one orbit. This argument includes a change of the old labeling or of the numbering of the flags.

Choose $X_*=X^t$ by Theorem~\ref{thm:strings}, retaining $t$ and $L_{X_*}$. Partition the flags by the equality coordinate of $X_*$. After the old vertices append one vertex for each class, in order of its least flag. Join $v$ to each class containing one of its flags. Read edges within the new layer and the new colors from the other coordinates. All entries are consistent because $X_*$ is an actual image. Compose the old map with the action of $t$ on old vertices. Send a new vertex to the class of $f^t$ for any flag $f$ reaching it. Each new vertex has such a flag on a shortest path, and the equality coordinate makes the resulting map well defined and bijective. It preserves the edges, colors and root.

Every element of $L_{X_*}$ induces an automorphism of this reconstruction. Conversely, a rooted automorphism preserves distances since shortest paths from the root stay in the ball. Its restriction belongs to $K$, and its action on the two ends of a crossing edge specifies a unique flag because the graph is simple. This gives a member of $L_{X_*}$ inducing the automorphism. Hence the induced group is the full one. It belongs to $\widehat\Gamma_D$ by Lemma~\ref{lem:closure}. Compress its generators on the reconstructed vertices.
\end{proof}

Keeping the old vertices in the domain of $L$ retains automorphisms invisible on the flags. For example, attach two leaves and a path of length two to the root. In the first ball the leaves can be interchanged while every flag is fixed. The full preimage of the string stabilizer retains this interchange.

\section{Removing the root}

The root was chosen to control composition factors. To remove it, we compare the resulting labeled graphs for all roots. Ties now give the maps needed to move the root within its orbit.

\begin{lemma}\label{lem:roots}
For a connected graph at fixed $D$, one rooted calculation at each vertex gives an unrooted canonical colored copy, a labeling and the full color-preserving automorphism group.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:extend} through the last layer for every root. Forget the root mark and compare the vector of given colors followed by the upper triangular adjacency entries in row order. Degrees can be read from the adjacency entries. Any isomorphism pairs trials with identical words, so their minimum is invariant.

Choose a winning root $r$, with map $\lambda_r$ onto the minimizing copy and rooted group $K_r$ on that copy. On the original component take the subgroup $\lambda_r K_r\lambda_r^{-1}$ and the elements
\begin{equation*}
                   \lambda_r\lambda_s^{-1}\qquad(s\text{ a winning root}).
\end{equation*}
The subgroup is the full stabilizer of $r$. Each displayed map sends $r$ to $s$ since both map to zero in their trials. Conversely an automorphism sends $r$ to a winning root by rooted invariance. Composing with the inverse of the corresponding map fixes $r$. This proves generation.
\end{proof}

\begin{lemma}\label{lem:disconnected}
Given the copies, labelings and full groups of the components, the corresponding data for their disjoint union can be computed in polynomial time.
\end{lemma}

\begin{proof}
Sort the components by order and then by the words of Lemma~\ref{lem:roots}. Assign consecutive intervals of labels, shifting each chosen map. A tie has no effect on the labeled graph, since the tied words coincide and no edge joins different components. The multiset of words is invariant and equal words give isomorphic components by their maps.

Extend all internal generators by the identity. For adjacent components in a run of equal words exchange the vertices having the same local canonical labels, fixing everything else. These maps generate the full permutation action on the run. Each automorphism permutes components of equal word. Undoing these permutations leaves independent internal automorphisms. This includes isolated vertices. Compress on the original vertex set by Lemma~\ref{lem:presentation}.
\end{proof}

\section{Size of the string requests}

Neither the unrooted automorphism group nor the permutations of repeated components need satisfy the composition factor bound. These groups are computed directly at the end. Only the groups in Lemma~\ref{lem:extend} enter the string calculations.

\begin{proposition}\label{prop:graphcost}
Assume Theorem~\ref{thm:strings}. For all $n,d\Ge0$ a single program reading only the graph $G$ computes a canonical labeled copy, a labeling and at most $(n+1)^2$ generators of $\Aut(G)$ within the bound \eqref{eq:strict}.
\end{proposition}

\begin{proof}
Measure the maximum row length. If it is zero, use the edgeless construction of Chapter~\ref{ch:intro}, including the empty map and list at order zero. Otherwise run Lemmas~\ref{lem:roots} and~\ref{lem:disconnected} with the measured $D$. Isomorphic inputs use the same $D$. The resulting graph is invariant and isomorphic to the input, so equality of the outputs on the graph implies isomorphism as well.

There are at most $n$ root trials and at most $n$ steps per trial. At a step, $|F|\Le n\Delta(G)$. The faithful group acts on at most $n+n\Delta(G)$ points and the string has at most $n^2\Delta(G)^2$ positions. Construct the group from the compressed generators of $K$ and transpositions of flags. Its action on ordered pairs can be written in polynomial time. Build each request from a new generating list on the reconstructed ball. No previous string or map evaluation program is passed along. Each request has size polynomial in $n+2$.

By Theorem~\ref{thm:strings} the summed cost is $Q_D^{O(1)}(n+2)^{O(1)}$. Each reply has bit length bounded by the cost of producing it. Reading it, inducing the generators on the new vertices and compressing the resulting lists on the whole ball take polynomial time in $Q_D(n+2)$ by Lemma~\ref{lem:presentation}. Applying the bit simulation and Lemma~\ref{lem:coding} gives \eqref{eq:strict}.
\end{proof}

\begin{corollary}\label{cor:colored}
Under the same hypothesis, vertex colors with fixed names of total bit length $B$ are allowed at cost $Q_D^{O(1)}(n+B+2)^{O(1)}$. The output preserves the colors and gives the full color-preserving group.
\end{corollary}

\begin{proof}
Sort the occurring names, use their ranks throughout the construction and restore the names on output. The layer and component calculations already use these colors. For an edgeless graph sort the color classes and take adjacent exchanges within each one. This extra work, including dictionary storage, is polynomial.
\end{proof}

The remaining task for Theorem~\ref{thm:main} is to construct the canonical string procedure with an absolute exponent of $N$. We begin with tables in which several records can occupy a row. This additional freedom will be needed when group factors are permuted.

\addtocontents{toc}{\protect\NextContentsPage}
\part{Choosing under a group action}
\chapter{Tables of cosets}\label{ch:records}

When several objects move under the same group element, choosing their images separately can give incompatible witnesses. We record an object by one fixed image and the coset of all maps back to the object. A common right multiplication then moves an entire family of such records. This will let us combine choices made in different parts of a permutation domain.

\section{Encoding the contents of a row}

Fix an explicit permutation quotient $H$ and $G\Le H$ acting on $m$ ordered rows $\Omega$. The order specifies coordinates only. The action need extend neither to $H$ nor to the groups used in the contents of a row.

\begin{definition}\label{def:table}
A \emph{record} consists of a type $\tau$ specifying a subgroup $U_\tau\Le H$, and a right coset $U_\tau a$ in $H$. A table $X$ has one record at each row. Its action is
\begin{equation}\label{eq:table}
    X_i=(\tau_i,U_{\tau_i}a_i)
    \quad\Longrightarrow\quad
    (X^g)_{i^g}=(\tau_i,U_{\tau_i}a_i g)\qquad(g\in G).
\end{equation}
We also allow a row to carry an ordered tuple of records, with every entry multiplied by the same $g$. The tuple length moves with the row.
\end{definition}

A fixed color has $U_\tau=H$. In general $U_\tau$ need not lie in $G$. We seek a canonical image and the full answer in $G$. For no rows the answer consists of the empty table, the identity and $G$.

For the reduction to double cosets assume $H\in\Gd$ and use requests for
\begin{equation}\label{eq:table-request}
              D(H\wr W),\qquad W\Le S_q,\qquad W\in\Gd,\qquad
              1\Le q\Le(d+2)^c,
\end{equation}
with an absolute constant $c$. For $H=Y/R$ the quotient is $(Y\wr W)/R^q$ on the marked copies in Chapter~\ref{ch:choices}. We count requests separately from the local bit work. The final table reduction will have local cost polynomial in $\Qd N$. Intermediate estimates retain the row image order or the weight of a subdivision until those quantities are bounded. Each request gives only a member of a double coset, with one rule for fixed group data.

\begin{lemma}\label{lem:ordered}
For $B\Le H$, the choice of a coset in the orbit of $Ua$ under $B$ with all maps to it takes one request for $D(H)$ and one internal coset intersection. An ordered tuple of $s$ records under $B$ takes at most $s$ such operations and polynomial extra work.
\end{lemma}

\begin{proof}
For a selected member $c\in UaB$, choose $Uc$. The transporter is
\begin{equation*}
       T_B(Ua,Uc)=B\cap a^{-1}Uc=B\cap(a^{-1}Ua)a^{-1}c .
\end{equation*}
It gives the full target stabilizer $B\cap c^{-1}Uc$ and a witness by Proposition~\ref{prop:transport}. For the tuple move all entries by this witness and continue in the retained subgroup. Lemma~\ref{lem:fiber} gives the assertion, including an empty tuple with subgroup $B$. The case $q=1$ of \eqref{eq:table-request} suffices throughout.
\end{proof}

\begin{lemma}\label{lem:encode}
Suppose $P\Le H$ acts on objects with a fixed encoding, and a full canonical answer is available for an object $w$ under $P$. Then $w$ admits an injective equivariant encoding by a single record under $P$. This applies to an object with a moving name and to a tuple.
\end{lemma}

\begin{proof}
For $w^b=z$ the chosen image, put $U=P_z$ and use
\begin{equation*}
                         \bigl((z,U),U b^{-1}\bigr),
\end{equation*}
with the kind of object and the action included in the type. Every member of the coset sends $z$ to $w$. For $p\in P$ it becomes $U b^{-1}p$ by \eqref{eq:named}. If there is a moving name, first send it to the first name in its orbit and work under the reference stabilizer. Include that reference in $z$. For tuples in fixed order use Lemma~\ref{lem:ordered}. Injectivity and equivariance identify all transporters, so any witness for a chosen encoded target gives the same decoded target when applied to the original input.
\end{proof}

\begin{lemma}\label{lem:marker}
Let $L\Le P\Le H$. Suppose $e$ encodes $L$-objects injectively and $L$-equivariantly in a nonempty table for $P$, with an additional distinguished record $L$ in each row. A full canonical answer under $P$ for this table gives one under $L$ for the object.
\end{lemma}

\begin{proof}
Write $Y=e(X)^h$ for the chosen table and $T$ for its transporter from $e(X)$. All markers are $Lh$. Let $r$ be the fixed representative of that coset from Lemma~\ref{lem:presentation}. Then $hr^{-1}\in L$ and $Y^{r^{-1}}=e(X^{hr^{-1}})$. Decode this table to $Z$. Equivalent inputs give the same $Y$ and $r$. Every member of $Tr^{-1}$ lies in $L$ by its effect on the markers and sends $X$ to $Z$. Conversely, if $g\in L$ sends $X$ to $Z$, then $e(X)^{gr}=Y$. Thus $T_L(X,Z)=Tr^{-1}$. If tuples were compressed, first undo their encoding to read the markers.
\end{proof}

\begin{lemma}\label{lem:forest}
Suppose $G$ acts on a fixed rooted forest with the rows as leaves, preserving the parent relation and fixing the roots individually. Fix a reference in each node orbit. A full canonical procedure at a reference leaf, and one for the table of child records at an internal reference, each under the reference stabilizer, suffice for the whole table. Use one application per node and at most one single-record operation per root.
\end{lemma}

\begin{proof}
Work upwards. At a node send its name to the reference, moving its data. At a leaf use the given calculation. At an internal node the named restrictions to the children have already been encoded under $G$ by Lemma~\ref{lem:encode}. Move the existing records by the preliminary map. The reference stabilizer acts on the resulting rows by \eqref{eq:table}. The child restrictions determine the data on all descendant leaves, so the answer for the child table gives a full answer for this named restriction. Encode it under $G$ for use at the parent.

The root records in fixed order determine the whole table. Impose one common map on them by Lemma~\ref{lem:ordered}. Each passage to records preserves the full transporter.
\end{proof}

We must compare types from different nodes. At entry to a procedure sort the distinct types by their fixed encodings, assign consecutive indices and keep the inverse dictionary. Translation preserves the set of types. For an intermediate node store the name, the selected translate of its restriction in the entrance dictionary and its compressed stabilizer. To obtain the translate, apply a returned witness directly to the retained restriction. Its entries use original type indices and cosets normalized on the original cover.

When grouping several nodes, restore types in a common dictionary before comparing them and assign indices for the entire layer. Each caller retains the inverse table for the child and can discard all deeper dictionaries on return. Unordered arrays are sorted by actual names and records. Thus the size of each new type is polynomial in the array length with type indices, the name length and the cover degree. A type never has to contain the sequence of intermediate descriptions that produced its target.

\section{A table with few rows}

When the number of rows is polynomial in $d+2$, one wreath product can express the whole problem. The columns of the base group describe changes of coset representative. The top group must preserve the subgroup associated with each row after that row is moved. For this reason we choose the type string first.

\begin{proposition}\label{prop:smalltable}
Suppose $G\Le H\in\Gd$ acts on $q$ rows, with $1\Le q\Le(d+2)^c$ and one record per row. One request of the form \eqref{eq:table-request} and $(\Qd N)^{O(1)}$ local work suffice for a canonical table and a full answer. The top group is the row image of a subgroup of $G$.
\end{proposition}

\begin{proof}
Apply Proposition~\ref{prop:short} to the type string, using the ordered dictionary of types. Move the table by the witness $p$ and let $B\Le G$ be the full stabilizer of the chosen type string, including the row kernel. By Lemma~\ref{lem:fiber} equivalent tables now lie in one $B$-orbit. Write the moved records as $(\tau_i,U_i a_i)$ and the row permutation of $b\in B$ as $\sigma_b$. For $W=\{\sigma_b:b\in B\}$ we have $U_{i^\pi}=U_i$ for every $\pi\in W$. In $H\wr W$ put
\begin{align*}
            A&=\Bigl(\prod_i U_i\Bigr)\rtimes W,& x&=((a_i)_i,1),\\
       \psi(b)&=((b)_i,\sigma_b),& R&=\psi(B).
\end{align*}
The map $\psi$ is an injective homomorphism by \eqref{eq:wreath} and $q>0$. Generate $A$ by the separate base groups and the pure top permutations, and $R$ by applying $\psi$ to generators of $B$. If $H=Y/D$, include $D^q$ in both subgroup preimages. The group $W$ belongs to $\Gd$ by Lemma~\ref{lem:closure}.

Decode $z=(v,\delta)$ by placing $U_i v_i$ at row $i^\delta$ with its prescribed type. In the double coset
\begin{equation*}
        z=(u,\pi)x\psi(b)=\bigl((u_i a_{i^\pi}b)_i,\pi\sigma_b\bigr).
\end{equation*}
Thus the record from $i^\pi$ is acted on by the same $b$ as in every other row. More generally, $z'=(v',\delta')$ decodes to the same table as $z$ precisely when
\begin{equation*}
      v'_i\bigl(v_{i^{\delta'\delta^{-1}}}\bigr)^{-1}\in U_i
             \quad\text{for all }i,\qquad\text{equivalently}\qquad z'z^{-1}\in A .
\end{equation*}
Indeed $z$ fills row $i^{\delta'}$ from $i^{\delta'\delta^{-1}}$, and the two subgroups coincide. This proves that every encoding with trivial top of the table moved by $b$ lies in $Ax\psi(b)$. Consequently $AxR$ is unchanged by all choices of representatives and by the preliminary map to the type string.

Select $z\in AxR$ and decode it. The full transporter from the original table is
\begin{equation*}
                      p\,\psi^{-1}\bigl(R\cap x^{-1}Az\bigr).
\end{equation*}
In fact $b$ is successful after $p$ exactly when $x\psi(b)\in Az$. The intersection is internal to $H\wr W$ and $x^{-1}Az=(x^{-1}Ax)x^{-1}z$. Apply Proposition~\ref{prop:transport} and read the inverse of $\psi$ on its image from any base coordinate. The cover degree and the lengths of the constructed lists are polynomial in the input size and $q$.
\end{proof}

\begin{lemma}\label{lem:roworder}
On $q$ rows with one record each and row image of order $h$, at most $hq$ operations on one record and polynomial work in $hN$ besides these operations suffice. This holds without a composition factor restriction if the single-record operation is supplied.
\end{lemma}

\begin{proof}
List the row image with one lift per element and compute the kernel $K$. For each lift $r$ move the table by $r$ and process the rows in order under $K$. Apply Lemma~\ref{lem:branches} to the cosets $rK$, keeping all ties. When $q=0$ the transporter is the whole group.
\end{proof}

\section{Ordered coordinates with small images}

Some groups are large because they act on a long list of small sets without permuting the sets. In this situation the coordinates can be processed in order. We include the case in which the group seen in the calculation is a quotient of the one given on those sets.

\begin{lemma}\label{lem:liftpairs}
Let $\eta:Y\to H$ be onto and let $P\Le H^2$ act on $H$ as in Lemma~\ref{lem:pairs}. Take the full preimage $\widetilde P$ under $\eta\times\eta$. A full canonical answer for any lift of $x$ under $\widetilde P$ projects to one for $x$ under $P$.
\end{lemma}

\begin{proof}
For $D=\ker\eta$ the group $\widetilde P$ contains $D\times D$. The second copy acts transitively on each fiber, so an orbit lifts to one orbit. For a chosen target $z$ in $Y$, a lift of any successful pair in $P$ reaches $zn$ for some $n\in D$. Follow it by $(1,n^{-1})$ without changing the projected pair. This gives the full transporter.
\end{proof}

Two special cases admit direct algorithms. On short permutation domains we choose coordinates in order after lifting. For arbitrary objects with small coordinate orbits we enumerate the values of each coordinate.

\begin{proposition}\label{prop:orderedfactors}
Suppose $Y\Le\prod_{i=1}^s S_{a_i}$ is given faithfully with the factors in fixed order, each $a_i$ short. For $H=Y/D$ and $P\Le H^2$, canonical selection and full transport under $P$ take $(\Qd N)^{O(1)}$ bit operations with no double coset requests or composition factor assumption.
\end{proposition}

\begin{proof}
Use Lemma~\ref{lem:liftpairs}. At coordinate $i$ encode the current permutation by its graph. The image of the current subgroup of pairs acts on the two columns, so Lemma~\ref{lem:graphs} and Proposition~\ref{prop:short} apply on $a_i^2$ points, still a short set. Move every coordinate by the lift of the witness and take the full preimage of the target stabilizer. Lemma~\ref{lem:fiber} gives one orbit after every prefix. At the end the coordinates determine the element of $Y$ by faithfulness. Project the answer. There are at most $N$ explicit coordinates, and all subgroups are compressed on two copies of the original cover.
\end{proof}

\begin{corollary}\label{cor:enumerate}
Let a presented group act on an explicit ordered list of equivariant coordinates jointly distinguishing the objects. Suppose each coordinate action factors through a supplied group of order at most $M$. If multiplication, evaluation, comparison and application of a witness to the object cost a polynomial in $MN$, then a full canonical answer takes $(MN)^{O(1)}$ bit operations.
\end{corollary}

\begin{proof}
At each coordinate traverse the orbit of its value under the current subgroup. It has size at most $M$. Lemma~\ref{lem:index} gives the source stabilizer on the cover and a map to the least value. Move the object by this map and conjugate the stabilizer to obtain the entire subgroup for the next step. Lemma~\ref{lem:fiber} gives the assertion, also when the coordinates distinguish only the elements of an equivariant quotient and we apply the procedure to that quotient.
\end{proof}

\section{Sparse sets of labels}

In a transitive action a row can have many possible names but few occupied ones. Listing all possible names can cost too much. We adapt the restricted injections of \citep[Definition~6.2 and Lemmas~6.3--6.4]{YCL} to a single set of occupied names. The common restriction of the injections is itself allowed to move.

\begin{definition}\label{def:label}
Fix $P\Le H$, a surjection $\pi:P\to Q\Le\Sym(E)$ on an ordered set $E$, disjoint sets $A,C\subseteq E$ and a subgroup $\bar M\Le Q$ preserving each of them. Put $\Delta=A\cup C$. For a $\bar M$-invariant $B\subseteq\Delta$ a \emph{label} is the set of injections
\begin{equation}\label{eq:labels}
           L_B(\gamma)=\{(m\gamma)|_B:m\in\bar M\},\qquad \gamma\in Q .
\end{equation}
An input is a set of $t$ distinct labels on $\Delta$, each carrying one record in $H$. Their restrictions to $C$ must coincide. Call $A$ the active set. An element $g\in P$ postcomposes the injections by $\pi(g)$ and multiplies the records on the right by $g$.
\end{definition}

Order objects by sorting their labels and contents in fixed coordinates. The action can change the occupied names. Neither the common value on $C$ nor the set of occupied names is fixed in advance.

\begin{lemma}\label{lem:labelrecord}
Two labels on $B$ are disjoint or equal. Represent $L_B(\gamma)$ by the record with coset
\begin{equation*}
                U_B\widetilde\gamma,\qquad
                U_B=\pi^{-1}(\bar M Q_{(B)}),\qquad \pi(\widetilde\gamma)=\gamma,
\end{equation*}
where $Q_{(B)}$ fixes $B$ pointwise. Restriction, comparison and translation have polynomial cost.
\end{lemma}

\begin{proof}
If $(m\gamma)|_B=(n\delta)|_B$ then $m\gamma\delta^{-1}n^{-1}\in Q_{(B)}$. Since $\bar M$ normalizes this subgroup, $\gamma\delta^{-1}\in\bar M Q_{(B)}$. Conversely write $\gamma=u m\delta$ with $u\in Q_{(B)}$ and $m\in\bar M$. For $n\in\bar M$, restriction of $nu m\delta$ to $B$ gives the same injection as $nm\delta$. This proves equality of the labels and the coset criterion. Postcomposition gives right multiplication. For restriction keep the representative and change the domain in \eqref{eq:labels}. Lemma~\ref{lem:presentation} constructs the cosets and their fixed encodings.
\end{proof}

\begin{lemma}\label{lem:grouping}
For a fixed partition $A=A_1\sqcup A_2$ into nonempty $\bar M$-invariant sets, group the labels by their restriction to $B=C\cup A_1$. Use one problem per group with active and common sets $A_2,B$, followed by one on the groups with sets $A_1,C$. These choices and full transporters give a full answer to the original problem.
\end{lemma}

\begin{proof}
Let $X_r$ consist of the entries with restriction $r$. For $g\in P$ we have $(X^g)_{r^g}=X_r^g$. In each lower problem use the whole group $P$ and the original labels. The nonempty subcollection determines its common restriction. Encode the subcollection by Lemma~\ref{lem:encode} with the type written in the common dictionary. No enumeration of the orbit of $r$ is needed.

In the upper problem the labels are the distinct $r$, agreeing on $C$, with these subcollections as records. The assignment is equivariant and injective, since decoding the records and taking their union recovers the original set. Hence the transporter to the chosen upper image gives precisely the transporter to its decoding. Moving an existing record requires no new lower problem.
\end{proof}

When $\bar M$ is transitive on $A$, we divide each label into smaller sets of injections. A branch must still contain enough information to reconstruct every original row. We achieve this by attaching the whole parent label to each part of it.

\begin{lemma}\label{lem:fragments}
Let $t\Ge2$, $|A|\Ge2$ and suppose $\bar M$ is transitive on $A$. Write $L=\bar M^\Delta$ for the induced group. Fix $L'<L$ and let $\bar M'$ be its full preimage. Put
\begin{equation*}
                     I=[L:L'],\qquad J=[L^C:(L')^C].
\end{equation*}
There is a reduction to $J$ problems with the same $A,C$ and subgroup $\bar M'$, each with $tI/J$ labels. Besides listing the $I$ cosets with lifts and polynomial work on the expanded arrays, it takes at most $2t$ single-record operations. The reduction returns the full transporter.
\end{lemma}

\begin{proof}
For each right coset $L'\tau$ take a lift $\widetilde\tau$ in $\bar M$. Subdivide $L_\Delta(\gamma)$ into the labels for $\bar M'$ represented by the $\widetilde\tau\gamma$. Restriction to $\Delta$ identifies the original choices with $L$, and postcomposition preserves distinctness. A change of the parent representative permutes these parts. Call them fragments. Distinct parents have disjoint fragments by Lemma~\ref{lem:labelrecord}.

Let $K$ be the kernel of $L\to L^C$. The restriction of fragments to $C$ has $J=[L:L'K]$ possible values with $[L'K:L']=I/J$ fragments per value in each parent. The family $\cR(X)$ of these values is common to all parents. It is the partition of the common set of injections on $C$ into orbits by precomposition with $(L')^C$.

For every $r\in\cR(X)$ retain all fragments restricting to $r$. Attach to each a pair consisting of its complete parent label and the record at that parent. Regard the parent label as a record and encode the pair under $P$ by Lemmas~\ref{lem:ordered} and~\ref{lem:encode}. Use the same rule for all parents. This costs at most two operations per parent and the result is reused. In particular the parent label moves with the record.

Write $F_r(X)$ for the resulting array and $D$ for decoding the attached pairs and discarding repetitions. Precomposition commutes with postcomposition, and every parent occurs at least once for every $r$. Thus
\begin{equation}\label{eq:fragment}
       \cR(X^g)=\cR(X)^g,\qquad F_r(X)^g=F_{r^g}(X^g),\qquad D(F_r(X))=X .
\end{equation}
Use one canonical procedure on all $F_r(X)$, treating $r$ as moving data. With targets $Y_r$ and transporters $T_r$, choose the least of the decoded targets $D(Y_r)$ as $X^*$. Each is an actual translate of $X$, and translating the input merely reindexes the branch orbits.

Take one winning branch with complete target $Y$ and let $s$ be its common restriction on $C$. By equivariance $Y=F_s(X^*)$. We claim that
\begin{equation*}
                        T_P(X,X^*)=\bigcup_{r:\,Y_r=Y} T_r .
\end{equation*}
Decoding proves one inclusion. If $X^g=X^*$, set $r=s^{g^{-1}}$. Then $F_r(X)^g=Y$ by \eqref{eq:fragment}. The same procedure selected $Y$ on this orbit, so $Y_r=Y$ and $g\in T_r$. Compare complete fragment targets.

For $h$ in the union and $T_r=h_r S_r$, left multiplication by $h^{-1}$ gives the target stabilizer. It is generated by the $h^{-1}h_r$ and the $S_r$ from the indicated branches. Compress on the original cover.
\end{proof}

\section{Counting the subdivisions}

The number of fragments in one step can exceed the original number of labels. We charge this increase to the index of the chosen subgroup. The estimate below follows the count in \citep[Proposition~6.6]{YCL} and separates the choice of subgroups from the calculation on a single input.

Fix a rule on the fixed data of each problem. For an intransitive active set it supplies the two parts in Lemma~\ref{lem:grouping}, and for a transitive active set of size at least two it supplies the subgroup and lifted cosets in Lemma~\ref{lem:fragments}. Require polynomial cost in the current description and, for subdivision, in $I$. A nonnegative weight $w$ on problems with nonempty active set is admissible if it does not increase at grouping and decreases by at least $\log I$ at subdivision.

\begin{proposition}\label{prop:sparse}
Given such a rule and weight, the label problem reduces to operations on single records and tables on all of $E$ under $P$ via $\pi$. For entrance values $a=|A|\Ge1$, $t\Ge1$, the visit count is at most
\begin{equation}\label{eq:sparse}
                      B(w,a,t)=2^{4w}(2a-1)t^3 .
\end{equation}
At a visit there are at most $2^w t$ labels, even counting all fragments together, at most one full table call and $O(2^w t+|E|+1)$ single-record operations. Other work per visit and lengths passed to the operations are polynomial in $N+2^w t$ for the original size $N$.
\end{proposition}

\begin{proof}
If $t=0$ return the empty set and $P$. For $t=1$ treat the label and its content as an ordered pair of records. An empty active set permits at most one label. If $A=\{a_0\}$, then $\bar M$ fixes $a_0$. The value $a_0^\gamma$ and the common restriction determine the label, since its injections all extend by that value at $a_0$. Distinct labels thus have distinct values. At each occupied point of $E$ place a record encoding the complete label and its content, using at most two operations. At every unused point use a distinguished dummy type with subgroup $H$. This gives an equivariant injection into the stated table, so its full answer suffices.

In all other cases apply Lemma~\ref{lem:grouping} or~\ref{lem:fragments}. The active size decreases at grouping and otherwise the weight drops by at least one. Induction gives correctness. For grouping let $a_i=|A_i|$ and let the $h$ lower groups have sizes $t_j$. Since $\sum_j t_j=t$, the sum of the child bounds in \eqref{eq:sparse} is at most
\begin{equation*}
       2^{4w}\Bigl((2a_2-1)\sum_j t_j^3+(2a_1-1)h^3\Bigr)
            \Le 2^{4w}(2a-2)t^3 .
\end{equation*}
At subdivision the sum is at most
\begin{equation*}
        J\,2^{4(w-\log I)}(2a-1)(tI/J)^3
                     =B(w,a,t)/(I J^2).
\end{equation*}
Both bounds allow for the parent, since at subdivision $I\Ge2$ and $a,t\Ge2$. Terminal cases are clear.

At every edge the product of the current label count and two to the current weight cannot increase. Before distributing the fragments, the current weight is already at least $\log I$, giving the simultaneous bound as well. All restrictions and comparisons use Lemma~\ref{lem:labelrecord}. Restore the complete child targets in the parent dictionary before comparing them. The representation after Lemma~\ref{lem:forest} keeps only the moved subarrays and compressed subgroups on the original cover. Every domain is a subset of the original one. The array lengths, sorting costs and sizes of passed records have the asserted bounds. The single-record counts follow from the pair constructions above.
\end{proof}
\chapter{Arbitrary actions on rows}\label{ch:tables}

The table of a string has one fixed color at each position. The more general tables of Chapter~\ref{ch:records} arise even for this input, since the restriction to a block of positions will be represented by a coset. Our aim is to bound the number of double coset choices in terms of the number of rows and $d$, independently of the size of a description of a record.

\begin{theorem}\label{thm:tables}
Let $H\in\Gd$ be a permutation quotient and $G\Le H$ have any supplied action on $m$ rows. For a table with one record per row there is a deterministic reduction computing a canonical table and a full answer in $G$ with at most $(d+m+2)^{O(1)}$ requests
\begin{equation*}
            D(H\wr W),\qquad W\Le S_q,\quad W\in\Gd,\quad
            1\Le q\Le(d+2)^{O(1)} .
\end{equation*}
Each request asks only for a chosen member of a double coset. The local work and the length of every request are at most $(\Qd N)^{O(1)}$.
\end{theorem}

In this reduction local polynomial work means $(\Qd N)^{O(1)}$ bit operations. We prove the theorem first for a simple transitive image and then for primitive actions using one fixed chief series. A forest of blocks gives the general case. We finish the chapter with a direct algorithm for a different range, in which position groups can be listed but composition factors are unrestricted.

\section{A simple transitive group}

Suppose $P\Le H$ has row image a transitive nonabelian simple group $T$ of degree $\ell>1$, with row map $\pi:P\to T$. For a reference row $o$ put $V=T_o$. The row $o^\gamma$ corresponds to $V\gamma$. We shall use small auxiliary sets to describe these cosets, even if the row action itself is far from a smallest action of $T$.

Write $\mu(T)$ for the least index of a proper subgroup. A nontrivial orbit of the embedding into $S_d$ gives $\mu(T)\Le d$. For $T\simeq A_v$ with $v\Ge7$ use the natural letters, regardless of the row action. Otherwise use the multiplication table. By \citep[Lemma~4.11 and Proposition~4.18]{YCL} the former case has $v=\mu(T)$, and in the latter
\begin{equation*}
                  \log|T|\Le512\log^2\mu(T),\qquad |T|\Le\Qd^{512}.
\end{equation*}
The cited construction gives the identifications in local polynomial time. It allows $A_5$ and $A_6$ in the listed case. Compute $V$ and the maps between the row and model actions by Lemma~\ref{lem:presentation}. All choices of models and references use only the ordered group data.

\begin{lemma}\label{lem:listedsimple}
Outside the natural alternating case, $O(\ell^\beta)$ requests of top degree at most $d^\beta$ and local polynomial work give a full answer, for an absolute integer $\beta\Ge1$.
\end{lemma}

\begin{proof}
Apply \citep[Theorem~6.15]{YCL} to the multiplication table and $V$. In time polynomial in the table size it gives, after removing repetitions, a chain
\begin{equation*}
              T=T_0>T_1>\cdots>T_f=B,\qquad B\Le V,\qquad
              [T:B]\Le\ell^\beta,\qquad [T_i:T_{i+1}]\Le\mu(T)^\beta .
\end{equation*}
Make $T_i\gamma$ the parent of $T_{i+1}\gamma$. Pull each row record back to all leaves above it under $B\gamma\mapsto V\gamma$. This surjection makes the encoding injective and equivariant. The tree has fewer than $2[T:B]$ nodes. At the leaves use Lemma~\ref{lem:ordered}, at the internal references Proposition~\ref{prop:smalltable} under their stabilizers, and combine by Lemma~\ref{lem:forest}. Pulling back did not change the transporter. Constructing the multiplication table and the chain has contributed only to local work.
\end{proof}

\begin{lemma}\label{lem:alternating}
For the natural alternating model a full answer takes $O((d+2)\ell^{15\alpha+5})$ requests of top degree at most $d$ and local polynomial work, for an absolute integer $\alpha\Ge1$.
\end{lemma}

\begin{proof}
Let $E$ be the $v$ natural letters. Apply \citep[Lemma~6.10]{YCL} to $V\Le A_v$ of index $\ell$. It gives a set $X\subseteq E$ with
\begin{equation*}
                A_X\Le V,\qquad |E\setminus X|\Le\alpha(1+\log\ell),
\end{equation*}
where $A_X$ fixes the complement pointwise. The choice is equivariant under relabeling, hence $V$-invariant. It takes polynomial work in $v$ with membership tests in $V$.

Use Definition~\ref{def:label} with $Q=T$ on $E$, $\bar M=V$, $A=E\setminus X$ and $C=\varnothing$. Since $T_{(A)}=A_X\Le V$, Lemma~\ref{lem:labelrecord} identifies the labels $L_A(\gamma)$ bijectively with the cosets $V\gamma$. The active set is nonempty as $\ell>1$. Take a map from $o$ to each original row to construct the label and attach its record. This equivariant injection retains the row kernel on the contents.

At an intransitive step separate the orbit of the first active letter from its complement. For a transitive active set of size $a\Ge2$ take the stabilizer of its first $\lfloor a/2\rfloor$ letters as a set in $L=\bar M^\Delta$. The index satisfies $2\Le I\Le2^a$. Traverse the subset orbit and lift by Lemmas~\ref{lem:index} and~\ref{lem:presentation}. Use three times the largest active orbit size as weight. Grouping cannot increase it. Each orbit after subdivision has size at most $\lceil a/2\rceil$, so the decrease is at least $3\lfloor a/2\rfloor\Ge a\Ge\log I$.

Apply Proposition~\ref{prop:sparse}. At the single-point terminals the table on all $v\Le d$ letters uses Proposition~\ref{prop:smalltable}. Initially $w\Le3\alpha(1+\log\ell)$. The visit and label bounds are
\begin{equation*}
        2^{4w}(2|A|-1)\ell^3=O(\ell^{12\alpha+4}),\qquad
        2^w\ell=O(\ell^{3\alpha+1}).
\end{equation*}
Multiplying the visit bound by $O(2^w\ell+d+1)$ gives the claim. These estimates also control the subset traversals and the sizes of the arrays.
\end{proof}

Let $\gamma_0=\max\{\beta,15\alpha+5\}$. If a row image $Y$ only contains $T$ as a transitive normal subgroup, we may pass to its preimage at a small cost. Indeed the preimage of $\Inn(T)$ under conjugation is $T C_Y(T)$. An element of $C_Y(T)$ fixing a row fixes its entire $T$-orbit. Hence by \citep[Lemma~4.20]{YCL},
\begin{equation}\label{eq:simple-index}
           [Y:T]\Le |C_Y(T)|\,|\Out(T)|\Le 3\ell\log d .
\end{equation}
Enumerate the cosets of the preimage of $T$ and apply Lemma~\ref{lem:branches}, using the same procedure of Lemma~\ref{lem:listedsimple} or~\ref{lem:alternating} after every preliminary move. Each branch takes $O((d+2)\ell^{\gamma_0})$ requests. The construction on natural letters thus involves only the action of $T$ itself.

\section{Combining simple factors}

A transitive product may have many useful partitions into orbits of subproducts. We use the nodes in the proof of \citep[Lemma~6.17]{YCL}, where maps between pairs of nodes were computed for the listed case. Here we store one canonical record on each orbit together with the set of factor names that defined it. This avoids paying for the possible orders of the factors.

\begin{lemma}\label{lem:merge}
Suppose $J'\Le H$ acts on $t\Ge2$ rows. In the actual row image let a transitive normal subgroup $P=T_1\times\cdots\times T_k$ be given, with isomorphic nonabelian simple factors. A full answer under $J'$ takes local polynomial work and at most $O((d+2)^2t^{\gamma_0+4})$ requests of top degree at most $d^\beta$.
\end{lemma}

\begin{proof}
The action of $P$ is faithful and transitive. By \citep[Lemma~4.5]{YCL}, $2^k\Le t$, with no need for transitivity on factor indices. For each subset $I$ of indices take one node $(I,O)$ for each orbit $O$ of $P_I=\prod_{i\in I}T_i$. There are at most $2^k t\Le t^2$ nodes. The group $J'$ acts on them by conjugating the factors and moving the rows. Conjugation permutes the minimal normal subgroups of $P$ and we can identify their images by membership tests. Compute node stabilizers on this explicit list.

Process nodes in order of increasing $|I|$. Encode the node name and the restriction of the original table to $O$ under $J'$ by Lemma~\ref{lem:encode}. For $I=\varnothing$ a reference stabilizer has a single record to process. For a nonempty reference $(I,O)$ put $G_0=J'_{(I,O)}$, choose $i_0\in I$ and set $G_1=(G_0)_{i_0}$. For each $i$ in the $G_0$-orbit of $i_0$ take a map $r_i$ carrying $i$ to $i_0$. These give all cosets $r_i G_1$, as the source for $g\in G_0$ is $i_0^{g^{-1}}$.

After applying $r_i$, partition $O$ into the orbits of $P_{I\setminus\{i_0\}}$. Each piece has a previously computed record. Transport these records by the preliminary maps to the reference and to $i_0$. The table of pieces is equivariant under $G_1$ and determines the whole restriction to $O$. Its records are still moved by elements of $J'$.

For a single piece use Lemma~\ref{lem:ordered}. Otherwise let $\ell>1$ be the number of pieces. Lifts of $P_I$ to $J'$ fix the factor names by inner conjugation and preserve $O$, so lie in $G_1$. They act transitively on the pieces, with all factors of $P_I$ except $T_{i_0}$ acting trivially. Thus $T_{i_0}$ acts nontrivially and faithfully by simplicity. It is normal in the image of $G_1$ since $G_1$ fixes $i_0$. Apply the procedure of \eqref{eq:simple-index} and the preceding lemmas.

Use the resulting witnesses on the original restriction and combine all alignments by Lemma~\ref{lem:branches}. Include the map to the reference when encoding a node. At the node of all factors the orbit is the whole set, giving the required answer. Per node there are at most $k\Le t$ alignments, each with at most $3\ell\log d$ simple-group branches using $O((d+2)\ell^{\gamma_0})$ requests apiece. Multiply by $t^2$ and use $\ell\Le t$. Existing records can be used by several parents by right multiplication alone. Their types contain only restrictions of at most $t$ original entries, reference names and compressed groups.
\end{proof}

\section{One chief series for a primitive action}

At an abelian chief factor we will introduce new rows on which the group acts by conjugation. Their action can look different from the one that produced them. We keep the original series for these rows, following the fixed series argument of \citep[Lemma~6.9]{YCL}. A common subgroup marker will make the choice on the auxiliary rows usable in the original action.

Fix $J\Le H$ with a primitive image of degree $b\Ge 2$. By Proposition~\ref{prop:structure} lift a chief series of the image to
\begin{equation}\label{eq:fixed-series}
             J=R_0\triangleright R_1\triangleright\cdots\triangleright R_u,
                       \qquad F_i=R_{i-1}/R_i ,
\end{equation}
where $R_u$ is the kernel. A \emph{visit at $j$}, for $0\Le j\Le u$, is a calculation on $t\Ge1$ rows for any $J$-action factoring through $J/R_j$. All records are acted on by $J$ itself. Each $R_i$ is normal in $J$.

The partitions into $R_i$-orbits for $i=j,j-1,\ldots,0$ give a forest, using the level in each name even when successive orbits coincide. The leaves are individual rows and the roots are $J$-orbits. In a parent $B$ at level $i-1$ the children are its $R_i$-orbits. The group $R_{i-1}$ acts transitively on them through $F_i$. Every $F_i$ is elementary abelian or a direct power of a nonabelian simple group by \citep[Lemma~4.2]{YCL}.

For a nonabelian link with several children, use Proposition~\ref{prop:structure} on the radical-free group $F_i$ to obtain its factors and compute their actions by lifts. The kernel on the children is a product of factors by the commutator argument in Lemma~\ref{lem:compact}. Remove the trivial factors from this row action. The rest give a transitive faithful product normal in the image of the parent stabilizer $J_B$. Apply Lemma~\ref{lem:merge} under $J_B$, retaining the action of all kernels on the records.

\begin{lemma}\label{lem:abelianrows}
If $F_i$ is abelian of order $f_i$ and $B$ has several children, their table under $J_B$ takes at most $f_i$ visits at $i-1$, with $f_i$ rows each, and $O(f_i^2)$ additional requests in $H$.
\end{lemma}

\begin{proof}
Fix a child $C_0$ and let $L=(J_B)_{C_0}$. For every child $C$ choose $r_C\in J_B$ taking $C$ to $C_0$. These represent the left cosets of $L$ and there are at most $f_i$ of them. Move the table by one such $r_C$.

For each $f\in F_i$ choose a lift $\widehat f\in R_{i-1}$. At auxiliary row $f$ put the record at $C_0^{\widehat f}$ and a marker with coset $L$. The child is independent of the lift and every child occurs. Let all of $J$ act on the rows by
\begin{equation*}
                 f^h=(h^{-1}\widehat f h)R_i\qquad(h\in J).
\end{equation*}
Normality makes this well defined. It factors through $J/R_{i-1}$ since $F_i$ is abelian. For $h\in L$ one has $(C_0^{\widehat f})^h=C_0^{h^{-1}\widehat f h}$. Hence the marked array gives an injective $L$-equivariant encoding.

Compress each pair of records under $J$ by Lemmas~\ref{lem:ordered} and~\ref{lem:encode}. Use a visit at $i-1$ on the resulting array, and apply its witness to the original marked pairs. Lemma~\ref{lem:marker} now gives an $L$-image with exactly its transporter. Once the marker is restored, all repeated occurrences of a child agree. Read one record per child. This uses the same rule in every alignment and Lemma~\ref{lem:branches} gives the answer under $J_B$. There is one visit and at most $2f_i$ single-record operations per alignment.
\end{proof}

\begin{proposition}\label{prop:visits}
For a visit at $j$ on $t$ rows, the total number of visits, including itself, is at most
\begin{equation*}
            t^2\prod_{\substack{i\Le j\\F_i\ {\rm abelian}}}(1+|F_i|^3)
                        \Le t^2 b^{16}.
\end{equation*}
Every new visit has at most $b^4$ rows. Besides the leaves, a visit processes at most $ut$ parents and $t$ roots.
\end{proposition}

\begin{proof}
At $j=0$ use the ordered list. In general use Lemma~\ref{lem:forest} on the partitions of \eqref{eq:fixed-series}. Leaves and parents with one child use a single-record operation. For several children use the nonabelian calculation above or Lemma~\ref{lem:abelianrows}. The latter calls a strictly smaller index, so induction proves correctness. There are at most $t$ parents at any level. Writing $V_j(t)$ for the visit count and $c_j$ for the product in the statement, we get, summing only over abelian links,
\begin{align*}
       V_j(t)&\Le 1+\sum_{i\Le j}t f_i V_{i-1}(f_i)
               \Le 1+t\sum_{i\Le j}f_i^3 c_{i-1}\Le t^2 c_j,\\
       c_j&=1+\sum_{i\Le j}f_i^3 c_{i-1}.
\end{align*}
The second identity follows by telescoping, and the first line uses induction and $t\Ge1$.

Abelian links refine into cyclic factors and the other links into nonabelian simple factors. The product of the abelian orders is at most $b^4$ by \citep[Lemma~4.12]{YCL} on the original primitive image. Since $1+f_i^3\Le f_i^4$, this gives $c_j\Le b^{16}$. At an abelian link list $F_i$ by traversing at most $b^4$ elements, even if the action on the children has a kernel. Compute the conjugation action by quotient membership.
\end{proof}

\section{Passing from primitive to arbitrary actions}

We now arrange the original rows in a forest whose child actions are primitive. All partitions in this step depend only on the given action. This allows the same child procedure to be used whenever a restriction is moved to a reference node.

\begin{lemma}\label{lem:blockforest}
For $m>0$ there is an invariant forest on the rows with fewer than $2m$ nodes, rooted at the $G$-orbits, such that each internal node stabilizer acts primitively on its children. The forest, stabilizers, induced actions and maps to references can be constructed in polynomial time.
\end{lemma}

\begin{proof}
Work on a transitive orbit. A singleton is a leaf. Otherwise start at equality and look for two distinct classes that can be joined without forcing the universal relation. For each pair of points in different classes close the enlarged relation under generators, inverses and equivalence. Keep the first enlargement with at least two classes and repeat. This takes polynomial time since each enlargement decreases the number of classes. At termination no proper invariant coarsening is possible, so the action on the classes is primitive.

Use these classes as children. A child stabilizer acts transitively on that child since a map between two points in it preserves the class. Construct the lower tree in a reference child under its stabilizer and transport it to all the others. Its invariance under the reference stabilizer makes the transported trees independent of the preliminary maps. There are fewer than $2m$ nodes as each internal node has at least two children. Use Lemma~\ref{lem:presentation} on the resulting explicit list to obtain the stabilizers with their original lifts.
\end{proof}

Once a target table is given we can recover all maps directly. For source and target records $(\tau_i,U_{\tau_i}a_i)$ and $(\sigma_j,U_{\sigma_j}b_j)$ put an empty constraint if the types differ. For equal types use
\begin{equation}\label{eq:entrytransporter}
               E_{ij}=\{g\in G:i^g=j\}\cap a_i^{-1}U_{\tau_i}b_j .
\end{equation}
Use Proposition~\ref{prop:transport} for the intersection in $H$. For ordered tuples require equal lengths and matching types. Intersect the row transporter with each coordinate coset. For empty tuples keep the row transporter alone. If $g\in E_{ij}$, $h\in E_{i'j}$ and $k\in E_{i'j'}$, then $gh^{-1}k$ sends $i$ with its contents to $j'$. The table is compatible, so the same proposition in $G$ gives the full transporter with no canonical choice requests.

\begin{proof}[Proof of Theorem~\ref{thm:tables}]
For $m=0$ return the empty table and $G$. Otherwise apply Lemma~\ref{lem:forest} to the forest of Lemma~\ref{lem:blockforest}. At a leaf use Lemma~\ref{lem:ordered}. At each internal reference take its stabilizer $J$ and apply Proposition~\ref{prop:visits} to the primitive child action of degree $b$, starting at the kernel of that action. The resulting record of the named node is under $G$. The ordered list of root records gives the full answer.

Put $m_0=m+2$. Each primitive calculation has at most $m_0^{18}$ visits. There are at most $m_0^4$ rows per visit and at most $\log(b!)\Le m_0^2$ levels. Thus a visit handles at most $m_0^6$ parents. For $s\Le m_0^4$ children, a nonabelian link uses at most $O((d+2)^2 m_0^{4(\gamma_0+4)})$ requests by Lemma~\ref{lem:merge}. At an abelian link the $O(m_0^8)$ requests for record pairs are within this bound, and the other visits have already been counted. The leaves and roots take at most $2m_0^4$ additional requests per visit. Including the outer forest, the total is
\begin{equation*}
       O\bigl((d+2)^2m_0^{1+18+6+4(\gamma_0+4)}\bigr)
                  =O\bigl((d+2)^2m_0^{4\gamma_0+41}\bigr).
\end{equation*}

We check the sizes independently of this count. Each nonabelian merge uses at most $m_0^8$ nodes. The simple group models cost a polynomial in $\Qd N$, the coset trees have polynomial size in $m_0$ and the alternating subdivisions have polynomially many simultaneous labels in $m_0$. Full letter sets there have size at most $d$. The wreath products occur only in the individual requests and their transporter calculations, with the original base group $H$ and top degree at most $d^\beta$. The result is returned to the original coordinates.

At each new calculation retain its entrance dictionary as in Chapter~\ref{ch:records}. Node types use restrictions of the entrance array and a stabilizer on the original cover. For conjugation rows or label fragments, compress the pairs of records before the next calculation and restore their types in common coordinates before comparing targets. Thus the data passed on use a bounded number of indices and cosets per entry on the stated domains. There is no iterated substitution of the lengths of the earlier descriptions. All local calculations and request lengths are polynomial in $\Qd N$, and summing over the visits preserves this bound.
\end{proof}

\begin{corollary}\label{cor:tupletables}
For ordered tuples of at most $s$ records per row the reduction takes at most $ms$ additional requests. If $H$ is a section of a given $K\in\Gd$, we may use $K$ as the base group of every request. An equivariant injective table encoding gives a full answer for the encoded object.
\end{corollary}

\begin{proof}
Encode each tuple without its row name under the full acting group using Lemmas~\ref{lem:ordered} and~\ref{lem:encode}. Its record moves correctly when the row changes. Apply Theorem~\ref{thm:tables} and, for a section, Lemma~\ref{lem:wreath} to each request. For an injective encoding apply a table witness to the original input. The target is uniquely determined and the transporter unchanged. If the table map factors through an equivariant quotient and induces an injection on it, this argument gives a full answer for the quotient.
\end{proof}

\section{Listed groups on movable positions}

A later calculation produces a small number of positions, each carrying an action of a group given by a list. The number of letters within a position can be much larger than the group order. We give a direct algorithm whose exponential cost depends on the number of positions.

Let the ordered sets $I_j$ of positions of type $j$ have total size $k$. Each fiber of type $j$ is identified with a fixed set $E_j$ with a listed faithful group $A_j$ of order at most $M$, where $M\Ge1$. Let
\begin{equation}\label{eq:listed}
                Y\Le\prod_j(A_j\wr\Sym(I_j)),\qquad H=Y/D,\qquad D\unlhd Y .
\end{equation}
Give each fiber a marker fixed by its local group. Let $E$ be the ordered union of enlarged fibers. The action on $E$ is faithful. Write $\bar y$ for the position permutation and $y_i$ for the map from fiber $i$ to fiber $i^{\bar y}$ in the fixed coordinates. Include all lists, identifications and generators in $N$. Composition factors are unrestricted.

\begin{lemma}\label{lem:halves}
Let a presented group permute $r$ positions, each carrying an object. The move of a named object depends only on it and the group element. Suppose that at each position we can compute a full canonical answer for its object under every current subgroup fixing the position. A full array answer takes at most $2^{4r}$ visits, including single-position calls. The other work is $2^{O(r)}$ times a polynomial in the explicit sizes, the maximum object lengths in the orbits and the costs of acting and comparing.
\end{lemma}

\begin{proof}
For an empty array return the whole group, and for one position use the assumption. For $r\Ge2$ fix a target set $J$ of $\lfloor r/2\rfloor$ positions. Enumerate its orbit under the acting group $P$ by Lemma~\ref{lem:index}. For each possible source $I$ take $p_I$ sending it to $J$. These give exactly the cosets $p_I P_J$ since the source of $p$ is $J^{p^{-1}}$.

Move the full array by $p_I$. Under $P_J$ first process $J$ with witness $a$ and target stabilizer $S$. Move the array by $a$ and process the complement under $S$. For the latter transporter $T$ the whole branch has transporter $p_I aT$ by Lemma~\ref{lem:fiber}. Apply Lemma~\ref{lem:branches} over the source sets. The visit bound follows from
\begin{equation*}
        C(1)=1,\qquad
        C(r)\Le1+2^r\bigl(C(\lfloor r/2\rfloor)+C(\lceil r/2\rceil)\bigr).
\end{equation*}
Indeed $C(2)\Le9$, $C(3)\Le81$ and $r+1+4\lceil r/2\rceil\Le4r-1$ for $r\Ge4$. Traversal and compression on the original group and the unions of tied answers have the asserted cost.
\end{proof}

\begin{theorem}\label{thm:listed}
For the presentation \eqref{eq:listed} the following problems admit deterministic full canonical answers in $2^{O(k)}M^{O(1)}N^{O(1)}$ bit operations without external requests.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item Choose an image of $x\in H$ under $x\mapsto a^{-1}xb$ for any $P\Le H^2$.
\item Choose an image of a table of records in $H$ under $G\Le H$ with any explicit row action.
\end{enumerate}
\end{theorem}

\begin{proof}
If $k=0$ the group is trivial. For either problem return the input, the identity and the whole acting group. Assume $k\Ge1$.

For the first assertion use Lemma~\ref{lem:liftpairs} and let $a,b,x$ denote lifts in $Y$. Begin with the position permutation $\sigma=\bar x$. At position $i$ put $i^\sigma$. A pair sends the row to $i^{\bar a}$ and the value to $(i^\sigma)^{\bar b}$, giving $\bar a^{-1}\sigma\bar b$. Apply Lemma~\ref{lem:halves}. At a fixed position compute the least value and all transporters in a point orbit on at most $k$ letters.

Move the whole member and retain the stabilizer of the new position permutation, again written $\sigma$. Its pairs satisfy $\bar a\sigma=\sigma\bar b$. The remaining maps on fibers transform by
\begin{equation*}
               i\longmapsto i^{\bar a},\qquad
               x_i\longmapsto a_i^{-1}x_i b_{i^\sigma}.
\end{equation*}
A point at $i^{\bar a}$ goes back along $a_i$ and ends at $(i^{\bar a})^\sigma$. Apply Lemma~\ref{lem:halves} again. At a fixed $i$ the partner $i^\sigma$ is fixed on the other side. Enumerate the joint image on these two fibers, of order at most $M^2$, and choose the least map in the local orbit. Lift the entire answer, including the joint kernel. The position permutation and the maps determine the member of $Y$. Lemmas~\ref{lem:fiber} and~\ref{lem:liftpairs} now give the answer in the quotient.

This argument supplies the single-record operation without a composition factor hypothesis. For $Ux$ under $B$ use $P=U\times B$. From a chosen $z\in UxB$ take $Uz$. The second projection of the pair transporter is exactly $B\cap x^{-1}Uz$. For prescribed $x,y$ compare their canonical members. On equality, multiply the transporter from $x$ to the common member on the right by the inverse of one pair from $y$ to that member. The second projection is $B\cap x^{-1}Uy$. Taking $x=1$, $y=uv^{-1}$ and multiplying the projection on the right by $v$ computes $Uu\cap Bv$. All these operations are available also in $Y$ and its subgroups.

We next solve tables on the entire set $E$ with record subgroups in $Y$, under any subgroup of $Y$ in the given action. Regard a fiber with its table as a position object and apply Lemma~\ref{lem:halves}. At a fixed fiber the current subgroup has image of order at most $M$ on its letters. Use Lemma~\ref{lem:roworder} there with the direct single-record operation. This has the claimed cost even when the fiber has more than $M$ letters.

For any row action of $G\Le Y$ apply the label algorithm of Chapter~\ref{ch:records} on $E$. We use the listed weight of \citep[Proposition~6.6]{YCL}. Put $u=\lceil\log(2M)\rceil$ and let $s(O)$ count the fibers meeting an active orbit $O$. Use
\begin{equation*}
          w=\max_O\bigl(3(s(O)-1)+u\,\mathbf 1_{\{|O|>1\}}\bigr)
                     \Le 3(k-1)+u .
\end{equation*}
In the intransitive case split off the first orbit, which cannot increase the weight. For a transitive active set $A$ of size at least two meeting $s>1$ fibers, stabilize in $\bar M^\Delta$ the part of $A$ in the first $\lfloor s/2\rfloor$ such fibers. The nonempty intersections are permuted transitively. The index $I$ is between two and $2^s$, and every resulting orbit meets at most $\lceil s/2\rceil$ fibers. The weight drops by at least $3\lfloor s/2\rfloor\Ge\log I$. For $s=1$ take the pointwise stabilizer of $A$. The action on $A$ lies in the image of the group on that fiber, so $2\Le I\Le M$ and the weight drops by $u$. Use subset or ordered-tuple orbits and Lemma~\ref{lem:index} to obtain the subgroups and cosets in polynomial time in $I$ and the explicit data.

For each row orbit take a reference with stabilizer $V\Le G$. Apply Definition~\ref{def:label} with $P=Q=G$, $\pi$ the identity, $\bar M=V$, $A=E$ and $C=\varnothing$. By faithfulness the labels are exactly the right cosets $V\gamma$, which identify the rows by maps from the reference. Thus even a row action depending on the local maps is allowed. Use Proposition~\ref{prop:sparse} with the preceding weight and the two direct terminal procedures. Apply the answer to the original orbit table and encode it by Lemma~\ref{lem:encode}. Process the fixed list of orbit records under $G$ in order to impose one common map on them all.

For orbit sizes $m_i$ of sum $m$, putting $w_0=3(k-1)+u$ gives at most $2^{4w_0}(2|E|-1)m^3$ visits since $\sum_i m_i^3\Le m^3$. There are at most $2^{w_0}m$ simultaneous labels. At each visit use at most one table on $E$ and $O(2^{w_0}m+|E|+1)$ single-record operations. These calculations use no sparse label recursion. The lengths are polynomial in $N+2^{w_0}m$ by the dictionary construction. Since $2^u\Le4M$ and $|E|,m\Le N$, the costs multiply to the asserted bound.

Finally for $H=Y/D$ take the full inverse image of $G$ and lift the row action by the quotient map $\eta$. Replace $Ua$ in each record by $\eta^{-1}(U)\widetilde a$ for any lift $\widetilde a$, keeping the original type. This is the full inverse image of the coset and its translation depends only on the quotient element. Work on the cover throughout the intermediate label problems, where the denominator can move fragments. At return the chosen table again consists of full preimages and its transporter is the full preimage of the transporter to the projected table. Project the answer by Lemma~\ref{lem:presentation}. Ordered tuples can first be encoded under the lifted group using the direct single-record operation. Empty tables return the full group.
\end{proof}

\begin{corollary}\label{cor:smalldomain}
On a permutation group on $k$ letters or any explicit section of it the two tasks of Theorem~\ref{thm:listed} take $2^{O(k)}N^{O(1)}$ bit operations. More generally the listed calculation has cost $(\Qd N)^{O(1)}$ whenever $k+\log M=O(\log^2(d+2)+\log N)$.
\end{corollary}

\begin{proof}
Use $k$ positions with trivial local groups in the first case. The second bound follows by substitution.
\end{proof}
\chapter{Canonical conjugation on a bimodule}\label{ch:algebras}

When a vector is described in several smaller spaces, one algebra may constrain all changes of basis. Its unit group can be large even when a basis of the algebra is short. We choose an image under the full unit group in polynomial time. One consequence is a simultaneous choice for a tuple of subspaces.

Let $F$ be a finite field of characteristic $p$ and absolute degree $e$. An algebra $A$ is finite dimensional, associative and unital over $F$, unless stated otherwise. We write $J(A)$ for its Jacobson radical and $A^\times$ for its group of units. All modules are finite dimensional and unital. A unital subalgebra contains the identity of its ambient algebra. An $A$-bimodule $V$ has bilinear actions with $(ax)b=a(xb)$. We keep the bases, multiplication and both actions fixed. The right action on $V$ is $x^g=g^{-1}xg$.

\begin{theorem}\label{thm:units}
From $x\in V$ compute $x_*\in V$, $g\in A^\times$ and a basis of $C_A(x_*)=\{a\in A:ax_*=x_*a\}$ such that
\begin{equation*}
            x_*=g^{-1}xg,\qquad (h^{-1}xh)_*=x_*\qquad(h\in A^\times).
\end{equation*}
The witnesses form $gC_A(x_*)^\times$. Given structure constants and actions on bases, the deterministic bit cost is
\begin{equation*}
                     (p+e+\dim_F A+\dim_F V+2)^{O(1)} .
\end{equation*}
For a matrix basis of $A$ include the length of the ambient representation in the polynomial bound.
\end{theorem}

Even for a semisimple algebra, splitting all its centers in a common field could require a large extension. We will choose a residue in a simple bimodule quotient using only two centers. After descending this choice, the stabilizer algebra may acquire new centers. We control their degrees on both sides of the bimodule.

\section{Finding units by linear calculations}

For an algebra given in a matrix space, first express the identity and basis products in the basis by elimination. In a unital subalgebra every element invertible in the ambient algebra has its inverse in the subalgebra. The minimal polynomial expresses the inverse as a polynomial in the element.

We use the algorithms of \citep[Lemmas~5.2--5.3 and Proposition~5.16]{YCL} for field factorizations, extensions and embeddings, for the radical and the matrix blocks over their individual centers, and for composition series, endomorphism fields of simple modules and witnesses of module isomorphism. Their cost is polynomial in the explicit data with $p$ and the requested extension degree charged at value. When only operators are given, start with the identity and close a basis span under multiplication by these operators to form their algebra. Each enlargement raises the dimension, at most the square of the module dimension. A maximal proper submodule of a nonzero module is obtained from the penultimate term of an ascending composition series.

\begin{lemma}\label{lem:unitlift}
If $I$ is a right ideal of $A$ and $aA+I=A$, one can find a unit in $a+I$ in polynomial time. Units lift under surjective unital homomorphisms. In a right $A$-module, $xA=yA$ if and only if $y=xc$ for a unit $c$, which can be found in the same bound.
\end{lemma}

\begin{proof}
We recall the argument of \citep[Lemma~6.31]{YCL}. Reduce modulo $J(A)$. An element invertible there is a unit because the radical is nilpotent. The image of $I$ splits over the central projections. In a block $M_r(E)$ it consists of all matrices with columns in a common space $Y\Le E^r$, since right multiplication by matrix units copies any column into any position and zeros the others.

Keep columns of the image of $a$ giving a basis modulo $Y$. From the remaining columns subtract combinations of the chosen ones to leave vectors in $Y$. Adjust those original remaining columns by vectors in $Y$ so that their residuals form a basis of $Y$. This gives an invertible matrix. Combine the block corrections and lift within $I$ by linear equations. Taking the kernel of a surjection as $I$ gives unit lifting.

If $xA=yA$, solve $xa=y$ and $yb=x$. Then $1-ab$ lies in the right ideal $I=\{u:xu=0\}$. Thus $aA+I=A$ and any unit in $a+I$ works. The converse follows by multiplication by the inverse.
\end{proof}

\begin{lemma}\label{lem:idempotent}
Idempotents lift modulo $J(A)$. Idempotents $u,v$ are conjugate by a unit exactly when their images have equal ranks in each simple block of $A/J(A)$. Both constructions take polynomial time.
\end{lemma}

\begin{proof}
For a lift $a$ of an idempotent, $a^2-a\in J(A)$. The radical powers decrease strictly until zero, so $J(A)^{\dim_F A+1}=0$. Take the least $k$ with $p^k\Ge\dim_F A+1$. As the terms commute,
\begin{equation*}
                     (a^{p^k})^2-a^{p^k}=(a^2-a)^{p^k}=0 .
\end{equation*}
The image is unchanged. Compute the power by repeated squaring.

Conjugation preserves ranks. Conversely in each block choose bases of image and kernel to form a unit $\bar b$ with $\bar u\bar b=\bar b\bar v$. For any lift $b_0$ the element $b=u b_0 v+(1-u)b_0(1-v)$ still maps to $\bar b$ and satisfies $ub=bv$.
\end{proof}

\begin{lemma}\label{lem:unitcoset}
For a unital matrix algebra $D$ and an ambient invertible matrix $t$, the spaces $D$ and $Dt$ determine a polynomial-time choice in $D^\times t$. The analogous statement holds for $tD^\times$.
\end{lemma}

\begin{proof}
Compute a left $D$-module isomorphism $D\to Dt$ in fixed bases. Composing it with the inverse of $a\mapsto at$ gives a left regular module automorphism, hence right multiplication by a unit. Thus the computed image of $1$ lies in $D^\times t$ and depends only on the given spaces. For the other side use right modules.
\end{proof}

\section{A witness and descent of an image}

Given an image over the original field we can find a conjugating unit using two idempotents. When an image has been chosen over a larger field, we first recover a point of the original orbit using only the chosen image. This last condition prevents the descent from reintroducing dependence on the input.

\begin{lemma}\label{lem:conjugacy}
For $x,y\in V$ we can find or rule out $g\in A^\times$ with $g^{-1}xg=y$ in deterministic polynomial time.
\end{lemma}

\begin{proof}
Matrix multiplication makes $M_2(V)$ an $M_2(A)$-bimodule. Form $Z=\diag(x,y)$ and compute $B=C_{M_2(A)}(Z)$ by linear equations. The two diagonal coordinate projections $u,v$ belong to $B$. The equation $ub=bv$ makes both diagonal entries of $b$ zero. If $b$ is a unit, both off-diagonal entries are units by multiplication with the inverse on both sides. The upper right entry $g$ satisfies $gy=xg$. Conversely the anti-diagonal matrix with entries $g$ and $g^{-1}$ is such a unit of $B$. Apply Lemma~\ref{lem:idempotent} in $B$.
\end{proof}

\begin{lemma}\label{lem:descent}
Let $L/F$ be a fixed extension of degree $m$ and write $A_L,V_L$ for extension of scalars. Suppose $y\in V_L$ is conjugate under $A_L^\times$ to $x\otimes 1$ for some $x\in V$. From $y$ and the fixed data alone one can choose a member of $x^{A^\times}$ in polynomial time including $m$.
\end{lemma}

\begin{proof}
Replace each scalar of $y$ by its regular matrix in a fixed $F$-basis of $L$, giving $Z\in M_m(V)$. By bilinearity and multiplicativity of the regular representation, $Z$ is conjugate under $M_m(A)^\times$ to $x I_m$. Compute
\begin{equation*}
                   B=C_{M_m(A)}(Z)\simeq M_m(C_A(x)).
\end{equation*}
The isomorphism is needed only for the proof.

For $D=C_A(x)$ the radical of $M_m(D)$ is $M_m(J(D))$, a nilpotent ideal with semisimple quotient. Hence each matrix size in $B/J(B)$ is divisible by $m$. In each computed block $M_{mj}(E)$ take the standard diagonal projection of rank $j$. The right ideal of this projection has dimension $1/m$ times the block dimension, a fraction preserved by algebra isomorphisms even when blocks are permuted. Lift the combined idempotent to $u\in B$ by Lemma~\ref{lem:idempotent}. The projection $E_{11}$ transported from $x I_m$ to $Z$ has precisely those ranks, since in $M_m(M_j(E))$ its rank is $j$. Thus it is conjugate to $u$ in $B^\times$. Consequently there exists $b\in M_m(A)^\times$ such that
\begin{equation*}
                   b^{-1}u b=E_{11},\qquad b^{-1}Zb=xI_m .
\end{equation*}

Compute only a unit $b_0$ satisfying the first equation by Lemma~\ref{lem:idempotent} in $M_m(A)$. The unit $b^{-1}b_0$ commutes with $E_{11}$, so it is block diagonal with first block a unit of $A$. Thus $(b_0^{-1}Zb_0)_{11}$ belongs to $x^{A^\times}$. All computed choices use only $y$ and the fixed data. The temporary dimensions grow by a factor at most $m^2$.
\end{proof}

\section{Choosing one residue}

As residues are chosen, the new group will still be the full unit group of a subalgebra. This lets us repeat the same operation with smaller unresolved space.

\begin{definition}\label{def:partial}
Keep a unital subalgebra $C\Le A$, a $C$-subbimodule $U\Le V$, a reference point $z$ and a current conjugate $w$ of $x$, with
\begin{equation}\label{eq:partial}
                   w-z\in U,\qquad za-az\in U\quad(a\in C).
\end{equation}
For inputs in the same initial orbit, $C,U,z$ must coincide and the current points must be conjugate under $C^\times$. Start with $(C,U,z,w)=(A,V,0,x)$.
\end{definition}

\begin{lemma}\label{lem:residue}
For $U\ne0$ choose a maximal proper $C$-subbimodule $U'$ by the fixed data. Canonically selecting a coset $w^g+U'$ with a witness $g\in C^\times$ takes polynomial work and at most one ordinary conjugation problem on the simple bimodule $W=U/U'$ for $C/J(C)$.
\end{lemma}

\begin{proof}
Compute $U'$ using the algebra generated by the two commuting actions. In $W$ put $v=w-z+U'$ and $\delta(a)=za-az+U'$, using \eqref{eq:partial}. The induced action on the affine space in these coordinates satisfies
\begin{equation*}
      \delta(ab)=\delta(a)b+a\delta(b),\qquad
      v^g=g^{-1}\bigl(vg+\delta(g)\bigr)\qquad(g\in C^\times).
\end{equation*}
Put $J=J(C)$. By simplicity and nilpotence $JW$ and $WJ$ vanish. Hence $\delta(J)$ is stable under both actions. If nonzero it is $W$, and $1+j$ acts by $v\mapsto v+\delta(j)$ for $j\in J$. Solve $\delta(j)=-v$ and take zero.

Otherwise $\delta$ descends to $S=C/J$. For the inner derivation formula take a separability element with
\begin{equation*}
          \sum_i a_i b_i=1,\qquad
          \sum_i s a_i\otimes b_i=\sum_i a_i\otimes b_i s\qquad(s\in S).
\end{equation*}
Over a splitting field every block is a full matrix algebra, since finite fields are perfect. In each block use $\sum_i E_{i1}\otimes E_{1i}$ and sum over blocks. These linear equations therefore have a solution over $F$. Applying $a\otimes b\mapsto a\delta(b)$ to the second identity gives $\delta(s)=d_0s-sd_0$ for $d_0=-\sum_i a_i\delta(b_i)$.

Solve directly for $d_0$ by fixed linear equations over $F$. We have $v^g+d_0=g^{-1}(v+d_0)g$. Choose the canonical conjugacy image of $v+d_0$ under $S^\times$ and subtract $d_0$. Any lift of a witnessing unit to $C$ is invertible modulo the nilpotent radical and thus invertible.
\end{proof}

\begin{lemma}\label{lem:update}
Move $w$ by the computed unit. For a fixed linear lift $u_*$ of the chosen coordinate in $W$ set
\begin{equation}\label{eq:update}
                z'=z+u_*,\qquad C'=\{a\in C:z'a-az'\in U'\}.
\end{equation}
The new data satisfy Definition~\ref{def:partial}, with $(C')^\times$ the full stabilizer of the chosen residue in $C^\times$.
\end{lemma}

\begin{proof}
The commutator identity gives a unital subalgebra since $U'$ is a bimodule for $C$. A unit of $C$ fixes $z'+U'$ exactly when it lies in $C'$, which then contains its inverse. The moved point lies in the new coset. If the old points were related by $h\in C^\times$ and moved by $g_1,g_2$, the new ones are related by $g_1^{-1}hg_2$. This unit fixes the chosen residue and so lies in $(C')^\times$. The common data agree and $\dim U'<\dim U$.
\end{proof}

\section{The two centers involved in a simple quotient}

A simple bimodule sees just one block on the left and one on the right. We use this observation twice, first to choose a splitting field and then to bound any nonsplit centers appearing during the next calculation.

\begin{lemma}\label{lem:centers}
Let $W$ be a nonzero simple bimodule for $S=\prod_k M_{n_k}(E_k)$ and put $e_k=[E_k:F]$. Let $i,j$ be its left and right active blocks. For $e_i=e_j=1$ ordinary conjugation on $W$ has a polynomial-time canonical choice. Otherwise one canonical conjugation problem on a bimodule over an extension of degree $m=\lcm(e_i,e_j)$ suffices, with other work polynomial in the data and $m$. Its algebra is a product of full matrix algebras over the new field and its relative module dimension is $\dim_F W$.
\end{lemma}

\begin{proof}
The central projections on each side decompose $W$ into subbimodules. Simplicity leaves a unique ordered pair of blocks. Retain their product $S_0$, using only one copy if $i=j$, and put identities on omitted blocks when lifting units.

In the split case take $v_0$ to be the first vector of the reduced row echelon basis of $E^{(i)}_{11} W E^{(j)}_{11}$, where superscripts denote blocks of matrix units. A nonzero corner can be moved to this one by matrix units. The vectors $E^{(i)}_{a1}v_0 E^{(j)}_{1b}$ are independent, as multiplication back isolates each coefficient. They span a nonzero subbimodule and hence all of $W$. Let $X$ be the matrix of coordinates of the input in this basis. We obtain ordinary matrix equivalence for $i\ne j$ and similarity for $i=j$. Use rank normal form in the first case. In the second take an ordered sum of companion blocks for the elementary divisors. For each irreducible factor $f$ of the characteristic polynomial the differences of successive nullities of $f(X)^k$ divided by $\deg f$ count the blocks for $f$ of length at least $k$, by cyclic decomposition over $F[t]$. This determines the matrix in fixed order. Lemma~\ref{lem:conjugacy} gives a unit.

Otherwise construct the extension $L/F$ of degree $m$. Each active $E_k\otimes_F L$ is a product of $e_k$ copies of $L$ by the distinct embeddings into $L$. Use one recursive problem for all of $W_L$ under $(S_0)_L^\times$, using the same element on the two sides if $i=j$. Descend the chosen image by Lemma~\ref{lem:descent} and recover a witness by Lemma~\ref{lem:conjugacy}. Scalar extension preserves relative dimensions.
\end{proof}

A subalgebra of a split algebra need not be split. The kernels of the two projections in our calculation have extra structure, which we now establish.

\begin{lemma}\label{lem:onesided}
Let a possibly nonunital finite dimensional $L$-algebra $D$ have a nilpotent ideal $I$ such that $D/I$ is a product of full matrix algebras over $L$, allowing the zero product. Each left or right ideal regarded as an algebra has the same property. After any sequence of these operations every nonzero simple unital algebra quotient is a full matrix algebra over $L$.
\end{lemma}

\begin{proof}
A left ideal has image in $D/I$ separated by the central projections. In a matrix block its rows range independently over a common row space by left multiplication by matrix units. After conjugation these matrices have the form
\begin{equation*}
                       \begin{pmatrix}X&0\\Y&0\end{pmatrix}.
\end{equation*}
Projection to $X$ is onto a full matrix algebra with square-zero kernel, omitting blocks of size zero. Combining and pulling back gives an ideal whose square lies in $I$. It is nilpotent. For right ideals transpose the description. The argument iterates, and a nonzero simple unital quotient kills any nilpotent ideal.
\end{proof}

\begin{lemma}\label{lem:blocksize}
If a unital algebra $C$ embeds in $\prod_a M_{b_a}(L)$ and has an algebra quotient $M_r(E)$ for a field extension $E/L$, then $r[E:L]\Le\max_a b_a$.
\end{lemma}

\begin{proof}
Restrict each natural module to $C$ and take a composition series. The ideal annihilating all their factors strictly lowers every series and is nilpotent by faithfulness of the sum. It equals the radical, since the radical kills every simple module. Each block of $C/J(C)$ must therefore occur on a composition factor of some natural module. For $M_r(E)$ the simple module has $L$-dimension $r[E:L]$, giving the bound.
\end{proof}

\begin{lemma}\label{lem:twocenters}
In the extension problem of Lemma~\ref{lem:centers}, let $C$ be any current subalgebra obtained by the updates \eqref{eq:update} in that problem. Every simple algebra quotient $M_r(E)$ of $C$ with $[E:L]>1$ satisfies
\begin{equation*}
                           r[E:L]\Le\min(n_i,n_j).
\end{equation*}
\end{lemma}

\begin{proof}
If $i=j$ use Lemma~\ref{lem:blocksize}. Otherwise the initial split algebra is $P\times Q$, with blocks of sizes $n_i,n_j$ respectively. On the whole bimodule $P$ acts only on the left and $Q$ only on the right. The ideals $K_P=C\cap(P\times0)$ and $K_Q=C\cap(0\times Q)$ start as split products. In an update they become
\begin{equation*}
       K'_P=\{a\in K_P:a z'\in U'\},\qquad K'_Q=\{a\in K_Q:z'a\in U'\}.
\end{equation*}
The first is a left ideal of $K_P$, since $(ba)z'=b(az')\in U'$ for $a\in K'_P$, $b\in K_P$. The second is a right ideal of $K_Q$. Here $U'$ is stable under the previous algebra. Exactly this update follows each recursive choice.

By Lemma~\ref{lem:onesided}, neither kernel can map onto a nonsplit simple algebra. Each is a two-sided ideal of the current $C$, so the given quotient kills both. It factors through each projected algebra. Apply Lemma~\ref{lem:blocksize} separately to the two projections.
\end{proof}

\section{The extension degrees and the cost}

The smaller of the two matrix sizes bounds the new nonsplit centers even if one of the old centers was already split. This gives a product bound for the successive extension degrees.

\begin{proof}[Proof of Theorem~\ref{thm:units}]
Start with Definition~\ref{def:partial}. As long as $U\ne0$ apply Lemma~\ref{lem:residue}, using Lemma~\ref{lem:centers} for ordinary conjugation. If that lemma calls for scalar extension, invoke the same procedure on the indicated bimodule. Then move the current point and apply Lemma~\ref{lem:update}. At $U=0$ return the common point $z$, the product of the units in order and the centralizer computed by linear equations. A zero module uses the identity, and the zero unital algebra admits only the zero unital module.

At an extension step set
\begin{equation*}
             R=\max\{e_k n_k:k\in\{i,j\},\ e_k>1\}.
\end{equation*}
Some active degree is at least $\sqrt m$ since $m\Le e_i e_j$. Hence $\min(n_i,n_j)\Le R/\sqrt m$. At the next extension on the same descending path Lemma~\ref{lem:twocenters} bounds the new $R$ by this minimum. At the last step of any finite prefix we still have $1\Le R/\sqrt m$. The initial $R$ is at most $\dim_F A$ by the size of the corresponding simple quotient. Multiplying along any nonempty descending prefix gives
\begin{equation*}
                    \prod_{\text{extension steps}}m\Le(\dim_F A)^2 .
\end{equation*}
Since $m\Ge2$, this bounds the depth without presupposing termination. Within a call each completed update strictly decreases $\dim U$, so the whole calculation terminates.

Induct up the resulting tree. By Lemma~\ref{lem:descent} each recursive choice gives an invariant attainable residue over the previous field, after the change of origin in Lemma~\ref{lem:residue} when needed. Lemma~\ref{lem:update} keeps the reference data identical and the points related for equivalent inputs. At termination $w=z$, so equivalent inputs give the same image $x_*$. Their witnessing units may differ. The stabilizer is the unit group of the centralizer, so \eqref{eq:transport} gives the asserted set of witnesses.

At one node the successive simple quotient dimensions sum to its relative module dimension. Each quotient gives at most one child of precisely that dimension. At any level the sum of module dimensions is therefore at most $\dim_F V$, and all children have positive dimension. The relative algebra dimension never increases under passage to subalgebras, quotients, active blocks or scalar extension. The absolute field degree on a nontrivial path is at most $e(\dim_F A)^2$. Use fresh prime-field coordinates for each field and basis tables for each algebra and module. The $m$ by $m$ matrices for descent are temporary. Each node now costs a fixed polynomial in the original parameters and there are polynomially many nodes.
\end{proof}

\begin{corollary}\label{cor:subspaces}
For a unital matrix algebra $C\Le\End_F(T)$ one can choose a canonical image of an ordered tuple of subspaces under $C^\times$, with a witnessing unit and a basis of the target stabilizer algebra, in deterministic polynomial time with $p$ charged at value.
\end{corollary}

\begin{proof}
For a $k$-dimensional subspace take a row basis $X$ of width $s=\dim T$. Use the algebra and bimodule
\begin{equation*}
         A=M_k(F)\times C,\qquad V=M_{k\times s}(F),\qquad
         (L,c)\cdot X\cdot(R,b)=LXb .
\end{equation*}
Conjugation gives $L^{-1}Xc$. A basis change is absorbed by the first factor. Take the row space of the selected matrix and the second component of the witness. For a tuple use independent left factors, a common right factor and a direct sum of the rectangles. Omit zero subspaces and restore them in their original positions, using the identity if all are zero. For each target space $U$ solve $Ua\subseteq U$ in $C$ by linear equations and intersect the resulting algebras. Invertibility preserves dimensions, so the unit group is exactly the stabilizer.
\end{proof}

If $q$ denotes this choice and $h$ normalizes $C$, we have $q(q(U)h)=q(Uh)$. Indeed $q(U)=Uc$ implies $q(U)h=Uh(h^{-1}ch)$. The conjugated unit is in $C^\times$. Thus normalizing after each move gives an action on the chosen representatives. This also holds for projective lifts since the scalar discrepancy of two lifts belongs to $C^\times$. Keep the normalizing unit used at every step.
\chapter{Solvable actions and separation}\label{ch:solvable}

The algebra algorithm of Chapter~\ref{ch:algebras} permits all units of a subalgebra. A group acting on the same vectors may be given instead by permutations and a list of matrices. For solvable groups we can choose points and subspaces in polynomial time even when the permutation degree is large. The construction fixes a tree of summands before taking the subgroups that occur in successive choices.

All vector spaces here are finite dimensional over explicit finite fields of characteristic $p$. An explicit linear action of $H$ on $V$ over $F$ gives generator matrices of a homomorphism $\rho:H\to\GL(V)$. We use row vectors. In a projective action the product law holds up to nonzero scalars, so subspaces have a well-defined action. For a genuine affine action write
\begin{equation}\label{eq:affine}
        v^g=v\rho(g)+f(g),\qquad f(gh)=f(g)\rho(h)+f(h).
\end{equation}
For an affine action supply $f$ on generators as well as the matrices. In dimension zero return the unique object, the identity and the entire group before any normalization. Use straight-line programs on the original permutation cover to evaluate the actions. For projective classes normalize the first nonzero entry of a representative to one.

\begin{theorem}\label{thm:solvable}
Let $H$ be a solvable permutation group on an ordered domain. A point under a supplied affine action, or a subspace under a supplied projective action, has a deterministic canonical image with full transporter in polynomial bit time with $p$ charged at value.
\end{theorem}

\section{The scalar on a chosen line}

A line can have a small orbit while the vector on it has many possible multipliers. We reduce the remaining choice to orbits whose sizes are bounded by the permutation degree. This works for arbitrary groups.

\begin{lemma}\label{lem:scalar}
In a genuine linear action of a permutation quotient, suppose we have moved a nonzero vector to a canonical line and kept its full stabilizer. A full canonical answer on vectors now takes polynomial time.
\end{lemma}

\begin{proof}
Let $v$ be the representative of the line with first nonzero entry one. Write the moved vector as $av$. The line stabilizer, lifted to a subgroup $K$ on the cover of degree $s$, acts by a character $\chi:K\to F^\times$. Starting with $e_0=|K|$, divide by primes in fixed order with repetitions down to $e_j=1$. Trial division through $s$ suffices since the order divides $s!$.

The value $a^{e_0}$ is fixed. After choosing $a^{e_i}$ traverse the orbit of $a^{e_{i+1}}$ under multiplication by $\chi(g)^{e_{i+1}}$ in the current subgroup. Every value is an $\ell$-th root of the selected power for $\ell=e_i/e_{i+1}$, so the orbit has at most $\ell$ points. Choose the least, update $a$ by the actual multiplier and retain the full target stabilizer by Lemma~\ref{lem:index}. The final scalar determines all preceding powers. Lemma~\ref{lem:fiber} therefore gives the full answer. There are at most $\log(s!)$ divisions and powering uses repeated squaring. For $e_0=1$ no step is needed.
\end{proof}

\section{A fixed decomposition into summands}

Once we choose a line, Lemma~\ref{lem:scalar} chooses a vector on it. We decompose the module so that the stabilizer of each final summand has small projective image there. Consider an absolutely simple module of dimension $m$ over $E$, meaning that it remains simple over an algebraic closure. Fix a chief series $1=N_0\unlhd\cdots\unlhd N_c=H$ and put $A_i=\Span_E\rho(N_i)$. Following \citep[Definition~7.5]{YCL}, call the action homogeneous for this series if each $Z(A_i)$ has dimension one over $E$.

\begin{lemma}\label{lem:solleaf}
For a homogeneous solvable action the projective image has order at most $m^{10}$. For every subgroup of $H$ one can choose vectors and subspaces with full transporters in polynomial time.
\end{lemma}

\begin{proof}
By \citep[Lemmas~7.7 and~7.8]{YCL}, the module is a tensor product with factor dimensions $d_i$ of product $m$. The action is a tensor product of projective actions up to a common scalar. For $d_i>1$, the chief factor $M_i=N_i/N_{i-1}$ acts projectively on the corresponding space, with lifts spanning the full matrix algebra. Conjugation induces the action of $H$ on $M_i$. Solvability makes $M_i$ elementary abelian. The elementary abelian case of \citep[Lemma~7.8]{YCL} gives $|M_i|=d_i^2$.

The conjugation action on $M_i$ is irreducible by minimal normality. Its image together with translations is a solvable primitive permutation group on $M_i$, since a block containing zero is an invariant additive subgroup. Its order is at most $|M_i|^4$ by \citep[Lemma~4.12]{YCL}, since all composition factors are abelian.

In the common kernel of these conjugation actions, a lift on factor $i$ conjugates each representative matrix of $a\in M_i$ to a scalar multiple of itself. The scalar is multiplicative in $a$, since the representative of a product differs from the product by a scalar. There are at most $|M_i|$ such characters, as the image of each basis element of order $r$ has at most $r$ choices. The map from the common kernel to the list of characters is a homomorphism. In its kernel the lifts commute with a spanning set on every factor, and the tensor action is scalar. The projective image therefore has size at most
\begin{equation*}
                         \prod_{i:d_i>1}|M_i|^5=m^{10}.
\end{equation*}
For any subgroup, traverse the orbit of a subspace or line and use Lemma~\ref{lem:index} to choose the least object with all maps. Apply Lemma~\ref{lem:scalar} for a nonzero vector. Zero is fixed, and the argument includes $m=1$.
\end{proof}

\begin{lemma}\label{lem:centersplit}
Let $H$ be a finite group acting absolutely simply on an $m$-dimensional space over a finite field $E$. For $N\unlhd H$ put $A=\Span_E\rho(N)$ and $z=\dim_E Z(A)$. Over an extension of degree $a\mid z$ the primitive central idempotents of the extended algebra give $z$ summands of dimension $m/z$. The group permutes them transitively and each is absolutely simple for its stabilizer.
\end{lemma}

\begin{proof}
We recall the construction of \citep[Lemma~7.6]{YCL}. The translates of a simple $N$-submodule span the whole space, so the restriction to $N$ and hence its image algebra $A$ are semisimple. The primitive central idempotents form one orbit, since the sum of the images over any orbit is invariant under $H$. Thus the center is a product of $t$ isomorphic fields of degree $a$ with $ta=z$.

Extend scalars by degree $a$. The center splits into $z$ copies of the new field. Absolute simplicity again gives transitivity, hence equal dimensions. If a summand had a proper nonzero subspace over the algebraic closure invariant under its stabilizer, the translates of that subspace to the other summands would be well defined. Their direct sum would contradict absolute simplicity.
\end{proof}

\begin{lemma}\label{lem:soltree}
For a solvable permutation group on an absolutely simple module of dimension $m$ over a field of absolute degree $e$, we can construct a tree of summands in polynomial time. Each internal node stabilizer has primitive image of order at most $b^4$ on its $b$ children. The leaves are homogeneous for their full stabilizers. The product of the branching degrees on any path is at most $m$. The absolute field degrees are at most $em$ and every temporary sum has prime-field dimension at most $em^2$.
\end{lemma}

\begin{proof}
At an inhomogeneous node choose the first $Z(A_i)$ of dimension $z>1$. Apply Lemma~\ref{lem:centersplit} with $N=N_i$ to split the space into $z$ summands over an extension of degree $a\mid z$.

The next step is the only one in the splitting construction that uses solvability.

Insert a tree of blocks for this transitive action on $z$ summands using Lemma~\ref{lem:blockforest}, assigning to each block the corresponding direct sum. The child images are primitive and solvable, so have order at most $b^4$ by \citep[Lemma~4.12]{YCL}. At the original summands continue under their full stabilizers, transporting the construction from a reference to its translates. The intermediate direct sums need no simplicity property.

At a genuine split the field degree increases by a factor $a\Le z$ and the dimension is divided by $z$. The intervening branching degrees have product $z$ along a path since sizes are equal at each split into blocks. This proves the product bound and the bound $em$ on field degrees. Even during grouping, relative dimension is at most $m$. Giving the root weight $m$ and dividing equally at each split leaves weight at least one at every leaf. Thus there are at most $m$ leaves and $2m-1$ nodes. The computations of the series, centers and induced actions have polynomial cost by Proposition~\ref{prop:structure} and the algebra algorithms of Chapter~\ref{ch:algebras}.
\end{proof}

\begin{lemma}\label{lem:solvector}
On the tree of Lemma~\ref{lem:soltree}, a vector has a polynomial-time full canonical answer under every subgroup of the full node stabilizer.
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:solleaf} at a leaf. At an internal node take the kernel $K$ of the current subgroup on its $b$ children. Enumerate the image, of order at most $b^4$, with representatives for the cosets $rK$. After applying $r$, choose the components in fixed order under $K$, retaining the stabilizer of earlier targets and moving the remaining components as well. Each subgroup passed down is contained in the corresponding full child stabilizer. Apply Lemma~\ref{lem:fiber} within a branch and Lemma~\ref{lem:branches} across the cosets.

On return from a field extension apply the witness to the vector in the original coordinates. Scalar extension is injective and equivariant. The number of occurrences of a fixed node is at most the product of the $b^4$ over its ancestors, hence at most $m^4$. Reevaluate actions and compress subgroups on the original cover. The size bounds of Lemma~\ref{lem:soltree} prove the assertion.
\end{proof}

\section{Affine points and subspaces}

For an affine point we can restrict scalars to the prime field. A subspace requires more information, since its intersection with an invariant subspace and its projection to the quotient need not determine it. The remaining information will itself be an affine point.

The following calculation applies to arbitrary groups. A normal subgroup of the linear kernel can suffice to supply all translations.

\begin{lemma}\label{lem:translations}
Let a presented group $H$ act as in \eqref{eq:affine} on a nonzero simple $\F_p H$-module $V$. Let $J\unlhd H$ be a given subgroup of $\ker\rho$. If $f(J)\ne0$, translations by $J$ give a full canonical answer for points. Otherwise the affine action descends to $H/J$, with faithful linear part if $J=\ker\rho$. Both reductions take polynomial time with $p$ charged at value.
\end{lemma}

\begin{proof}
As in \citep[Lemma~7.4]{YCL}, for $j,j'\in J$ and $g\in H$,
\begin{equation*}
              f(g^{-1}jg)=f(j)\rho(g),\qquad f(jj')=f(j)+f(j').
\end{equation*}
The additive image is an invariant prime-field subspace, hence all of $V$ or zero. In the full case choose zero and find $j\in J$ with $f(j)=-x$ for the given point $x$. For each generator $g$ of $H$ find $j_g\in J$ with $f(j_g)=-f(g)$. The elements $gj_g$ fix zero and generate modulo $J$. Together with $\ker(f|_J)$ they generate the stabilizer of zero, since this kernel is its intersection with $J$.

For preimages and the kernel impose one prime-field coordinate at a time by translation on $p$ points. After each coordinate the candidates form a coset. Subtract the representative's image and continue under its subgroup. When $f(J)=0$ use the preimage of $J$ as denominator on the existing permutation cover. Matrices and translations on generators are independent of the lift. The transporter pulls back with all of $J$.
\end{proof}

\begin{lemma}\label{lem:solaffine}
For a solvable permutation group acting as in \eqref{eq:affine}, a full canonical answer for a point takes deterministic polynomial time with $p$ charged at value.
\end{lemma}

\begin{proof}
Restrict scalars to $\F_p$. If the linear part is reducible choose a maximal proper submodule $W$ and first choose the image modulo $W$. Take a fixed linear lift of the selected image as origin in its fiber. The full target stabilizer acts affinely on $W$, so Lemma~\ref{lem:fiber} applies. The dimensions of the simple quotients sum to the original prime dimension. A zero dimensional space needs no choice.

On a simple quotient compute $J=\ker\rho$ by Proposition~\ref{prop:structure}. If $f(J)\ne0$, Lemma~\ref{lem:translations} settles this quotient.

Otherwise $f(J)=0$. For the existence argument pass to the faithful linear image. A trivial image fixes the point. In a nontrivial image a minimal normal subgroup $M$ is elementary abelian. Its linear fixed space is invariant under the whole group, hence zero by faithfulness and simplicity. Therefore $p$ does not divide $|M|$, since a $p$-group has a nonzero fixed vector by counting orbits modulo $p$.

The average of the affine images of any point under $M$ is fixed by $M$. It is unique since the linear fixed space is zero, and normality makes it fixed by the whole group. Compute this point by affine equations on the generators and use it as origin. No listing of $M$ is required.

Over the endomorphism field of the simple module the action is absolutely simple on the same additive set, by the full matrix description of its action algebra. Apply Lemma~\ref{lem:solvector} and translate back. Retain the cover kernel at every step and write the affine actions on remaining fibers in bases of the original subquotients. The costs are polynomial in the original prime dimension and the other input sizes.
\end{proof}

\begin{lemma}\label{lem:glue}
For a solvable linear action on $V$ preserving $W$, a full choice of a subspace $U$ reduces to one subspace choice on $W$, one on $V/W$ under the remaining subgroup and polynomial work.
\end{lemma}

\begin{proof}
Choose $A=U\cap W$, then $B=(U+W)/W$ in the stabilizer of the first target, updating $U$ throughout. Write $A,B$ for the chosen spaces. Fix a linear section $s:B\to V$ and define
\begin{equation*}
          F_U:B\to W/A,\qquad F_U(v)=w+A\quad\text{if }s(v)+w\in U .
\end{equation*}
Such $w$ exist and differ exactly by $A$. The map is linear and determines $U$. Every such map occurs, by taking all the indicated pairs.

The current group acts by
\begin{equation*}
       F_{U^g}(v^g)= F_U(v)^g+\bigl(s(v)^g-s(v^g)+A\bigr).
\end{equation*}
This is an affine action on $\Hom(B,W/A)$ with a correction independent of the map. Composition follows from the bijection with subspaces having these two prescribed data. Apply Lemma~\ref{lem:solaffine} and use Lemma~\ref{lem:fiber} for the full transporter.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:solvable}]
Lemma~\ref{lem:solaffine} gives the first assertion. For linear actions on subspaces use Lemma~\ref{lem:glue} whenever the module is reducible, choosing an invariant subspace from the action alone. The two smaller dimensions add to the original one. A zero space is immediate.

For a simple module of dimension $u$ over $F$ which is not absolutely simple, let the endomorphism field have degree $a$ over $F$. Extend scalars to that field. The center of the action algebra then splits into $a$ components by the distinct embeddings. The full matrix description gives $a$ invariant absolutely simple summands of dimension $u/a$. Extend the subspace too. Apply Lemma~\ref{lem:glue} to the first summand and the remaining sum, continuing on the quotient. Scalar extension is injective on subspaces by reduced row echelon bases. Apply the returned group element in the original coordinates.

For every absolutely simple summand construct its fixed tree under the full group acting on it before taking further stabilizers. Use the kernel on the children as in Lemma~\ref{lem:solvector}. Within each coset branch apply Lemma~\ref{lem:glue} successively to the first child and the remaining sum, solving the affine problems on return. This makes exactly one subspace call per child in the branch. For every smaller subgroup retain the same tree and apply Lemma~\ref{lem:solleaf} at its leaves.

For initial dimension $m$ over a field of absolute degree $e$, the initial reducible splits have only a linear number of nodes. The first extension on a simple piece gives field degree $ea$ and relative dimensions $u/a$. Lemma~\ref{lem:soltree} bounds temporary sums by $em^2$ prime coordinates and field degrees by $em$. The spaces of graph maps have relative dimension at most $m^2$, hence prime dimension at most $em^3$. The occurrence bound $m^4$ still applies within each fixed tree. Each additional affine calculation has polynomial cost in these sizes.

For a projective action use linear conjugation on $\End_F(V)$ and encode $U$ by the subspace
\begin{equation*}
                   \{a\in\End_F(V):\im a\subseteq U\}.
\end{equation*}
Its images span $U$ by rank-one maps, including the immediate zero case. The encoding is injective and equivariant for $a\mapsto\rho(g)^{-1}a\rho(g)$ since scalar discrepancies cancel. The single dimension increase is quadratic. The linear result now supplies the full answer.
\end{proof}

\section{Tests for a commuting perfect group}

After handling solvable actions we will need a way to detect the action of a perfect group in the presence of other changes of coordinates. We record the separation argument of \citep[Lemma~6.28 and Proposition~6.30]{YCL}, including the case where the algebra of allowed changes has a radical.

\begin{definition}\label{def:tests}
Let $Y,L\Le\Pi$ with $\Pi$ finite, $Y$ perfect and $[Y,L]=1$. Let $\cL$ be a family of subgroups of $L$ with $L\in\cL$. It is separating if for each $D\Le L$ and each surjection $\phi:D\to T$ onto a nonabelian simple group, some $L'\in\cL$ satisfies $\phi(D\cap L')<T$.
\end{definition}

\begin{lemma}\label{lem:perfectorbit}
For a separating family in any right action of $\Pi$, if $i^Y\subseteq i^{L'}$ for every $L'\in\cL$, then $Y$ fixes $i$.
\end{lemma}

\begin{proof}
Let $O=i^Y$ and let $D$ be its setwise stabilizer in $L$. By commutation every $\ell\in L$ with $i^\ell\in O$ preserves $O$. Hence each $D\cap L'$ acts transitively on $O$. The commuting transitive images of $Y$ and $D$ are regular, since a permutation centralizing a transitive group is determined by the image of one point. They are each other's full centralizers and are isomorphic by the two regular actions and inversion.

Thus the image of $D$ is perfect and each $D\cap L'$ maps onto it by regularity. If $|O|>1$ take a maximal proper normal subgroup of the image to obtain a nonabelian simple quotient. This contradicts Definition~\ref{def:tests}.
\end{proof}

Let $A\Le\End_F(U)$ be a unital matrix algebra. For $g\in\Pi$ let $s(g)$ be invertible, normalizing $A$, with
\begin{equation}\label{eq:liftlaw}
                  s(g)s(h)\in s(gh)A^\times,\qquad B_D=\sum_{\ell\in D}s(\ell)A
                        \quad(D\Le\Pi).
\end{equation}
The law at the identity gives $s(1)\in A^\times$. By normalization each $B_D$ is a unital algebra containing $A$.

\begin{proposition}\label{prop:separation}
For a separating family as above, if $s(Y)\subseteq B_{L'}$ for every $L'\in\cL$, then $s(Y)\subseteq A^\times$.
\end{proposition}

\begin{proof}
For the proof extend to a splitting field $k$ for the centers of the blocks of $A/J(A)$. The ideal $J=J(A)\otimes_F k$ in $A_k$ is nilpotent with split semisimple quotient, so is its radical. The lifts preserve the filtration by $U_kJ^j$. Form the associated graded space
\begin{equation*}
                   M=\bigoplus_{j\Ge0}U_kJ^j/U_kJ^{j+1} .
\end{equation*}
The kernel of the action of $A_k$ on $M$ contains $J$ and is nilpotent since its elements lower the filtration and $A_k$ acts faithfully on $U_k$. Thus $\bar A=A_k/J$ acts faithfully. In coordinates for its natural modules and their multiplicity spaces write
\begin{equation*}
             M=\bigoplus_i X_i\otimes_k Z_i,\qquad
             \bar A=\bigoplus_i\End_k(X_i)\otimes 1_{Z_i}.
\end{equation*}
Each lift normalizes $\bar A$, permuting its primitive central idempotents and their images on $M$. The discrepancies in \eqref{eq:liftlaw} fix those images, giving an action of $\Pi$ on the summands. Express $s(y)$ in $B_{L'}$. It maps summand $i$ onto the nonzero summand at $i^y$ inside the sum over $i^{L'}$. Lemma~\ref{lem:perfectorbit} shows that $Y$ fixes every name.

A lift fixing a summand name acts there as $c_g\otimes d_g$. Indeed an automorphism of the matrix algebra is induced by a basis change on the first space and the commutant acts on the second. The classes of the $d_g$ give a projective representation by \eqref{eq:liftlaw}. For $\ell\in L$ preserving this name, $d_\ell$ commutes with $d_y$ up to a scalar. At fixed $\ell$ that scalar is a character of $Y$, by multiplying the conjugation equations, and so is trivial.

Since $L\in\cL$, expand $s(y)$ in $B_L$. Only elements fixing the name contribute to this diagonal block, so
\begin{equation*}
                    c_y\otimes d_y=\sum_\ell b_\ell\otimes d_\ell .
\end{equation*}
The right side commutes with $1\otimes d_{y'}$ for all $y'\in Y$. Hence the $d_y$ commute and their projective image is both perfect and abelian. They are scalar. On the graded space the lifts of $Y$ therefore belong to $\bar A^\times$.

Lift these units to $A_k^\times$ by Lemma~\ref{lem:unitlift}. After correction, each lift acts trivially on the graded quotients and still normalizes $A_k$. Such normalizers form a subgroup of a block unitriangular group and are solvable. Their image modulo $A_k^\times$ contains the image of $Y$, which is perfect and hence trivial there. Thus $s(y)\in A_k^\times$. Membership of an $F$-matrix in $A$ is a linear system over $F$, so $s(y)\in A$, and invertibility gives $s(y)\in A^\times$. The splitting field was used only for the proof.
\end{proof}

\addtocontents{toc}{\protect\NextContentsPage}
\part{Two commuting algebras}
\chapter{One label and two unit groups}\label{ch:components}

A permutation can act on a vector through matrices determined only up to scalar. In several applications there is also a choice of basis on each side of a matrix. We will allow two unit groups to correct the result of applying a permutation. Chapter~\ref{ch:algebras} handles the two corrections once a permutation has been prescribed. The problem is to select a common permutation while retaining the possible corrections.

\section{Choices on unit classes}

Over an explicit finite field $F$, the two unit groups absorb scalar discrepancies in the lifts. This lets us choose the unit class before choosing a vector in it. We use the actions in \citep[Definition~13.1]{YCL}. For the next four chapters the parameter is the number $s$ of letters of a permutation group $H\Le S_s$. Local work means $2^{O(s)}N^{O(1)}$ deterministic bit operations excluding only the indicated recursive requests. When passing from $F$ to an extension $F'$, the dimension $m'$ of a request over $F'$ is charged as $m'[F':F]$ over $F$.

\begin{definition}\label{def:units}
Fix an $m$-dimensional space $V$ over $F$, a projective right action of $H$ with matrix lifts $\rho$ on its generators, and unital algebras $A,B\Le\End_F(V)$ given by bases. Members of different families among $A,B,\rho(H)$ commute elementwise. For $x\in V$ put
\begin{equation}\label{eq:unitclass}
                [x]=x A^\times B^\times,\qquad [x]^h=[x\rho(h)].
\end{equation}
A \emph{label} is an element of $H$. We retain distinct labels even when they act identically on the classes. The action is genuine since scalar discrepancies belong to the unit groups.
\end{definition}

Only $x$ varies. An exact answer consists of a canonical vector $x^*=x\rho(h)ab$ with a witness $(h,a,b)$ and the full coset of labels taking $[x]$ to $[x^*]$. We require recovery of $a,b$ for any such label and specified lift. In particular $x^*$ can be the fixed representative of its unit class.

Call $x$ \emph{full} when the class in \eqref{eq:unitclass} is fixed by every $h\in H$. A restriction procedure either certifies fullness or gives a proper nonempty coset $C(x)=gL$ of labels satisfying
\begin{equation}\label{eq:unitrestriction}
                   C(x\rho(h)ab)=h^{-1}C(x).
\end{equation}
The type of answer agrees on equivalent inputs. These alternatives are exclusive by Definition~\ref{def:restriction}. Zero is full, and for the zero space all labels work.

\begin{theorem}\label{thm:twounits}
The problem of Definition~\ref{def:units} has a deterministic exact algorithm of bit cost $2^{O(s)}N^{O(1)}$. The matrix action need not be faithful.
\end{theorem}

The proof ends in Chapter~\ref{ch:layers}. We start with calculations in which the label is fixed.

\begin{lemma}\label{lem:pure}
One can choose a canonical representative of a unit class with witnesses, test a specified label between two vectors and test fullness in polynomial time. The same bound covers canonicalizing ordered tuples of maps under one domain unit and independent range units in given algebras, or with these roles exchanged. One can compute the full stabilizer algebra of a tuple, project it and lift units of the projection.
\end{lemma}

\begin{proof}
Make $V$ a bimodule for $B^{\mathrm{op}}\times A$ by letting $(b,a)$ act on the left by right multiplication by $b$ and on the right by right multiplication by $a$. Conjugation gives exactly the two independent corrections. Apply Theorem~\ref{thm:units}. To test a label, apply its lift and compare the unit representatives, composing the witnesses. For fullness test all the generators from $x$ to itself. Only the aggregate test is invariant, since a particular failing generator can change on moving $x$.

For maps $N_i:P\to Q_i$ use $\bigoplus_i\Hom(P,Q_i)$ over the product of the domain algebra and the range algebras. Precomposition and postcomposition give $S^{-1}N_i T_i$. This works on stable subbimodules, including a fixed semilinear type when its field map fixes the ground field and the two coefficient algebras act linearly over their respective extension fields. Work over that ground field. Interchanging common and independent factors gives the other case. For tuples of subspaces use Corollary~\ref{cor:subspaces}.

All solutions of $S N_i=N_i T_i$, including singular ones, form a unital algebra by composition. Compute a basis by linear equations. Projection is a homomorphism, so each unit of its image lifts by Lemma~\ref{lem:unitlift}. Prescribing several coordinates requires the joint image. For subspaces use the equations $Ua\subseteq U$. A fixed representative of $D^\times t$ from the given algebra $D$ and coset is supplied by Lemma~\ref{lem:unitcoset}. We retain the algebra itself. Over $\F_2$ the diagonal and scalar algebras in dimension two already have the same unit group.
\end{proof}

\section{Restricting the permutations}

A direct search on $s$ letters could cost $s!$. The normalization of \citep[Definitions~13.6 and~13.9 and Proposition~13.10]{YCL} limits the cumulative cost of the changes of subgroup for which cosets have to be enumerated. Cuts obtained by \eqref{eq:unitrestriction} have a different role. At such a cut we keep just the indicated coset.

\begin{definition}\label{def:normalized}
A large alternating series is a subnormal series whose nontrivial factors are alternating groups of degrees at least $1024$. The trivial group is allowed. A normalized group on $s$ letters is presented as an internal direct product of groups with large alternating series supported on disjoint sets of at most $s/12$ letters each. Keep the remaining letters as fixed points.
\end{definition}

Such a group is perfect, since extensions of perfect groups are perfect. We will use the following consequence of the quoted normalization result.

\begin{proposition}\label{prop:normalization}
Starting on $s\Ge1$ letters one can reach a normalized subgroup by enumerated subgroup changes and repeat after arbitrary strict cuts to subgroups on the same letters. Along any such path the sum of the logarithms of the indices of all enumerated changes is $O(s)$. A nontrivial normalized output can be grouped into three independent parts of sizes in $[s/4,s/2]$. The calculations take local work.
\end{proposition}

\begin{proof}
Use \citep[Proposition~13.10]{YCL} at $1/12$, retaining its forest even at a vertex where the local action has become trivial. The bound there holds for the entire path. Invert the right transversal elements to obtain representatives of cosets $rK$. Multiply representatives of successive changes in order to partition into left cosets of the last subgroup. For the grouping add factors and fixed singletons until the first part reaches $s/4$. Repeat for the second. Each has size at most $s/3$ and the remainder lies between $s/3$ and $s/2$.

All choices use the group and its retained forest. A subgroup given by membership at locally bounded index is recovered by Lemma~\ref{lem:index}. Use straight-line programs to evaluate new generators on lifts, retaining the actual words whenever the scalar or unit discrepancy matters.
\end{proof}

\begin{definition}\label{def:probes}
At a nontrivial normalized group in positive dimension $m$, a restriction calculation can use local work, including specified-label tests. Only a strict restriction may use recursive requests, in at most one family of the following forms, with $c$ an absolute positive integer.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item One restriction for the same normalized group in charged dimension strictly less than $m$. Return it directly, allowing a deterministic translation, with no continuation on the intermediate problem.
\item For an integer $b\Ge2$, at most $b^c$ exact requests on subgroups on the same letters in charged dimensions at most $m/b^{1/16}$.
\item At most $2^{cs}$ exact requests on groups on at most $3s/4$ letters, in charged dimensions at most $2^{cs}m$.
\end{enumerate}
Count every submission, including repetitions. Zero dimensions are handled locally. Requests on the same letters inherit the forest.
\end{definition}

In (ii) a row class may require a normalized group for its conversion to a vector. Each submitted row question counts once in the family bound, including each repetition. Inside this question count a separate normalization split against the inherited forest, with at most one converted vector problem per coset. In each coset $rK$ first move the row by $r$ and then convert under $K$ with fixed data. Require the same dimension bound and the equivalence below. Normalization and conversion are part of the calculation. A direct local answer is always permitted. This defines a reduction whose termination and cost remain to be proved.

\begin{lemma}\label{lem:decode}
Let $K$ act on the unit classes of legal rows with prescribed movements and representatives under the units alone computable locally. A row answer here consists of a representative and its full label coset. Suppose an encoding $E$ with fixed action data satisfies for all legal rows $z,w$ and $k\in K$
\begin{equation}\label{eq:decoding}
                   [z]^k=[w]\quad\Longleftrightarrow\quad
                   [E(z)]^k=[E(w)] .
\end{equation}
An exact vector answer gives an exact row answer even if the chosen vector is outside the encoding image. A strict restriction on the encoding gives a strict restriction on the row.
\end{lemma}

\begin{proof}
Take any realizing label $g$ and normalize the original row after movement by $g$, using only its units. A label $k$ reaches this class precisely when $kg^{-1}$ stabilizes $[z]$, equivalently when it stabilizes $[E(z)]$. If two encoded inputs reach the same class by $g,g'$, apply \eqref{eq:decoding} to $g(g')^{-1}$ between the original rows. Thus the decoded class is invariant and we recover its full label set. The same equivalence transfers nonfullness and covariance for a restriction. Raw encodings may vary if the equivalence holds for all choices.

In each coset $rK$ use the same conversion for $K$ after the move and compare the recovered row representatives. Lemma~\ref{lem:branches} combines all ties after left multiplication of their label sets by $r$.
\end{proof}

\begin{lemma}\label{lem:rowtable}
Let $F(x)$ be an equivariant table under the labels of $H$, with contents taken modulo independent units. Suppose prescribed transitions and representatives under units alone can be computed locally. If the table is fixed by $H$, then at each fixed name the same representative is obtained on all equivalent inputs. Otherwise the first nonfixed row orbit in fixed order gives a strict restriction, given exact choices and label sets for its rows under a reference stabilizer. All other work is local.
\end{lemma}

\begin{proof}
Test all generators on each row orbit. The property of being fixed as an entire orbit table is invariant. In the fixed case the table is identical on equivalent inputs. Its individual models can be chosen independently, even if the moves to all those models cannot be realized simultaneously.

For the first nonfixed orbit, transfer each row to the reference and choose its class under the reference stabilizer. For a total move $b$ and final stabilizer $U$, use the named record with coset $U b^{-1}$ of Lemma~\ref{lem:encode}. It determines the row class and moves by right multiplication. Canonize this table of records by Corollary~\ref{cor:smalldomain} on the original $s$ letters. The coset of maps to its chosen target is nonempty, proper and transforms by left multiplication by the inverse label. For a moving row at a fixed name the exact row coset gives a strict restriction. If we have an encoding satisfying \eqref{eq:decoding} and a strict vector restriction, Lemma~\ref{lem:decode} also suffices.

If a row orbit under the reference stabilizer has locally bounded size, traverse it on the chosen unit representatives by Lemma~\ref{lem:index}. This includes actions through abelian images, since every abelian image of a group on $s\Ge1$ letters has order at most $2^{s-1}$ by \citep[Lemma~14.22]{YCL}.
\end{proof}

\section{Two normalizing systems}

Passing to an algebra quotient can leave a different choice of units above each permutation. We formalize the resulting problem using the normalizing systems of \citep[Definition~14.25]{YCL}. A reduction can now give information about the units on just one side even when every label is still possible.

\begin{definition}\label{def:component}
Fix a nontrivial normalized $H$ in three parts as in Proposition~\ref{prop:normalization} and a finite dimensional unital $F$-algebra $W$ with semisimple unital subalgebras $A,B$. Take the following subgroups of $H\times W^\times$
\begin{equation*}
     \Pi_A=\{(h,a p_h):a\in A^\times,\ h\in H\},\qquad
     \Pi_B=\{(h,b r_h):b\in B^\times,\ h\in H\}.
\end{equation*}
The lifts $p_h,r_h$ normalize the respective algebras and are supplied on generators, with identity lifts at the identity. Let $V\Le W$ be a fixed $F$-space with
\begin{equation}\label{eq:component}
        BVA\subseteq V,\qquad r_h^{-1}Vp_h=V,\qquad
        \mu=\dim_F V\Ge\max\{\dim_F A,\dim_F B\}.
\end{equation}
A transition on $x\in V$ has the form
\begin{equation}\label{eq:transition}
           x'=R^{-1}xP,\qquad (h,P)\in\Pi_A,\quad(h,R)\in\Pi_B.
\end{equation}
The choices over the common label are independent. The labels act on the classes $B^\times x A^\times$. Fullness means the class is fixed by every label.
\end{definition}

\begin{definition}\label{def:side}
A component calculation may certify fullness, strictly restrict labels or restrict one side while retaining all labels. On the right the last answer consists of a fixed subgroup $\Pi_A^0\Le\Pi_A$ over $H$, a fixed proper unital subalgebra $A_1<A$ and a member $y_x$ of $\Pi_A$ over the identity, with
\begin{equation}\label{eq:side}
 \ker(\Pi_A^0\to H)=\{1\}\times A_1^\times,\qquad
 Y(x)=y_x\Pi_A^0,\qquad Y(x')=(h,P)^{-1}Y(x).
\end{equation}
All lifts in the subgroup normalize $A_1$. Supply lifts on generators and a basis of $A_1$. On the left use $B,R$ in place of $A,P$. The answer type, side and fixed data agree on equivalent inputs.
\end{definition}

Only a strict label restriction may make recursive requests in this calculation. Measured against $\mu$ in \eqref{eq:component}, the permitted alternatives are as follows.
\begin{enumerate}[label=\textup{(C\arabic*)},leftmargin=2.5em]
\item\label{case:component1} One restriction on $H$, known nonfull, of charged dimension at most $\mu$, returned directly. The caller will ensure $\mu$ is strictly below its own dimension.
\item\label{case:component2} For a row orbit of length $t\Ge2$, at most $t^2$ exact requests on subgroups on the same letters of charged dimension at most $\mu/\sqrt t$, with conversion as in Definition~\ref{def:probes}.
\item\label{case:component3} For $b\Ge 2^{Cs}$ with $C\Ge8$ a sufficiently large absolute integer, at most $b^3$ exact requests on subgroups on the same letters of charged dimension at most $\mu/b^{1/16}$.
\item\label{case:component4} At most $2^{O(s)}$ exact requests on at most $3s/4$ letters of charged dimension at most $2^{O(s)}\mu$.
\end{enumerate}

\begin{lemma}\label{lem:change}
A restriction of one side allows a unit change of the input and replacement of that side by its subgroup. Every old transition retains its label after the change, and every new transition gives an old transition with the same label.
\end{lemma}

\begin{proof}
Suppress the identity tag of $y_x$. On the right replace $x$ by $xy_x$ and $x'$ by $x'y_{x'}$. The new right matrix is $y_x^{-1}P y_{x'}$ and belongs with its tag to $\Pi_A^0$ by \eqref{eq:side}. The left matrix is unchanged. On the left use $y_x^{-1}x$ and the matrix $y_x^{-1}R y_{x'}$. Undo the unit changes for the converse. The new lifts may depend on the entire label.
\end{proof}

\section{Endpoint maps}

Each matrix block of $A$ or $B$ has its own natural module. A lift of a permutation acts between these modules up to scalar. In order to impose several conditions on the same block, we must keep track of the scalar produced by changing the word for a permutation.

Let $e_i$ and $f_j$ be the primitive central idempotents of $A$ and $B$, giving separate sets of right and left vertices. Fix matrix coordinates on each block. At a vertex $i$ denote its natural row space by $P(i)=K_i^{p_i}$, with $K_i$ a finite extension of $F$. The corresponding algebra is $\End_{K_i}P(i)$. The movements of $e_i,f_j$ by conjugation with $p_h,r_h$ respectively and the induced field isomorphisms $\gamma_{i,h}:K_i\to K_{i^h}$ are genuine actions on these data since discrepancies are inner. Each field map fixes $F$.

Use words $g$ in generators and inverse letters. Write $h$ for the permutation of $g$ and $p_g,r_g$ for the actual products of the chosen lifts. Use inverse matrices for inverse letters, so $p_{gg'}=p_g p_{g'}$ and similarly for the left side. A word and its permutation will have different subscripts when the distinction matters.

\begin{lemma}\label{lem:physical}
For every word $g$ there are maps $s_{i,g}:P(i)\to P(i^h)$ of semilinear type $\gamma_{i,h}$ implementing the block conjugations and multiplying exactly on words. For a right lift $P=a p_g$ the endpoint maps are $S_i=a_i s_{i,g}$, where $a_i$ is the block of $a$. At a fixed word all these maps can be prescribed independently among invertible maps of the indicated types. The analogous assertions hold for $R=b r_g$ on the left. At an identity word $d$ the actual identity matrix on the right induces the scalar
\begin{equation}\label{eq:identityword}
                          c_{i,d}=(p_d^{-1})_i s_{i,d}\in K_i^\times .
\end{equation}
On the left use $r_d$ in this formula.
\end{lemma}

\begin{proof}
Remove the specified field map on entries. A center-fixing automorphism of a matrix algebra is inner, with implementing matrix unique up to scalar and computable by matrix units by \citep[Lemma~14.26]{YCL}. Do this on generators, use inverse maps at the moved vertices for inverse letters and multiply along words. Thus
\begin{equation*}
       s_{i,g}^{-1}a_i s_{i,g}=(p_g^{-1}a p_g)_{i^h},\qquad
       (a_i s_{i,g})(a'_{i^h}s_{i^h,g'})
        =a_i(s_{i,g}a'_{i^h}s_{i,g}^{-1})s_{i,gg'}.
\end{equation*}
The second identity is the endpoint product rule. An invertible map of the required type followed by $s_{i,g}^{-1}$ gives an invertible linear choice, and the choices assemble in the product algebra. For $d$ the matrix $p_d$ belongs to $A^\times$. Taking $a=p_d^{-1}$ gives a linear endpoint map centralizing a full matrix algebra, hence a scalar. The computation with $r_g$ has the same order of multiplication.
\end{proof}

\section{Conditions at one vertex}

Several occurrences of the same endpoint need not give the same constraint. We represent them separately as leaves over that vertex. A necessary condition on each occurrence is enough, provided every actual transition satisfies all the conditions with its original endpoint map.

\begin{definition}\label{def:leaf}
Take a transitive orbit of $u$ vertices on one side as centers. Write $p$ for their common rank and $\ell=[K_i:F]$ for their field degree. Let a transitive set of leaves project equivariantly onto these centers, with $w$ leaves per center. A leaf $z$ over $i$ carries a fixed proper unital $F$-subalgebra $C_z<\End_{K_i}P(i)$ and reference maps $U_{z,g}$ of type $\gamma_{i,h}$ satisfying
\begin{equation}\label{eq:reference}
     U_{z,g}^{-1}C_z U_{z,g}=C_{z^h},\qquad
     U_{z,g}U_{z^h,g'}\in C_z^\times U_{z,gg'},\qquad U_{z,\varnothing}=1 .
\end{equation}
For every identity word $d$ require $c_{i,d}\in C_z^\times U_{z,d}$ at every leaf over $i$. It suffices to give the maps on generators, using inverses at the moved leaves and products on words.
\end{definition}

The variable at $z$ is a coset $C_z^\times V_z$ with $V_z$ an invertible $K_i$-linear map. For every actual transition of word $g$, with its particular endpoint maps $S_i$, require
\begin{equation}\label{eq:leaf}
                  C_z^\times V_z S_i=C_z^\times U_{z,g}V'_{z^h}.
\end{equation}
Here the prime denotes the new input. The same $S_i$ occurs for all leaves over $i$. Put $v=uw$. For some absolute $D_0$ we shall need the bounds
\begin{equation}\label{eq:leafsize}
                \ell p^2\Le\mu,\qquad \ell p^2\sqrt v\Le 2^{D_0s}\mu .
\end{equation}
The count $v$ is taken before any pairing of leaves at a center.

\begin{lemma}\label{lem:models}
Let $D_z(x)$ be the collection at a name $z$ over a center $i$ in a transitive family. Its permitted witnesses use one endpoint map and independent auxiliary maps. Require compatibility for every actual transition \eqref{eq:transition} of word $g$. For each $z$ over $i$ there must be a permitted witness from $D_z(x)$ to $D_{z^h}(x')$ whose endpoint is exactly the given $S_i$. Only the auxiliary maps may vary independently across occurrences of $i$.

Suppose the table of classes under the units is fixed by $H$. Assume we can choose representatives under units, test prescribed words and find witnesses locally, with composition on words and inverses. Suppose the stabilizer at the empty word is the unit group of a computable tuple $F$-algebra whose endpoint coordinate lies in $\End_{K_i}P(i)$. Require that maps between objects conjugate the entire stabilizer algebras and that the scalars of \eqref{eq:identityword} are allowed on the corresponding words. Then projection to the endpoint of a fixed model gives \eqref{eq:reference} and \eqref{eq:leaf}. If its projected algebra is proper, this gives a leaf.
\end{lemma}

\begin{proof}
Compatibility makes the collection table equivariant. Use the given unit calculation and Lemma~\ref{lem:rowtable} to choose the model at each name. These models agree across equivalent inputs. Use only the models to choose coordinates and witnesses between them on generators. Write $U_{z,g}$ for the endpoint of a model-to-model witness, and $V_z$ for the endpoint of a witness from the model to the current object.

For a fixed word all maps between the two models form the source stabilizer times any one witness. This follows by composition with its inverse and holds also from the model to the current object at the empty word. By joint unit lifting their projections are the cosets of units of the projected algebra $C_z$. Conjugation and composition give \eqref{eq:reference}.

For a given actual transition take at $z$ the permitted witness with the prescribed $S_i$. Compose the model-to-object map, this witness and the inverse of the new model-to-object map. The resulting map has endpoint $V_z S_i(V'_{z^h})^{-1}$. It is a map between models, giving \eqref{eq:leaf}. Conjugation of an identity-word scalar by the linear model-to-object map leaves it unchanged. For repeated endpoints the table may have allowed independent maps in distinct collections. The actual transition still uses the same $S_i$ in each of them.
\end{proof}

\begin{lemma}\label{lem:oneleaf}
One leaf with a proper algebra at each center gives a restriction of the corresponding side in the sense of Definition~\ref{def:side}. It requires local work and no recursive requests.
\end{lemma}

\begin{proof}
On the right write the data as $D_i,U_{i,g},V_i$. In the selected orbit require for $(h,a p_g)\in\Pi_A^0$ that
\begin{equation*}
                       a_i s_{i,g}\in D_i^\times U_{i,g}
                       \quad\text{at every selected }i .
\end{equation*}
Elsewhere leave all freedom unchanged. At another word $dg$ for $h$ the same actual matrix is $a p_d^{-1}p_{dg}$. Its endpoint becomes $c_{i,d}a_i s_{i,g}$ by \eqref{eq:identityword}. By the scalar condition and \eqref{eq:reference} the model coset becomes $c_{i,d}D_i^\times U_{i,g}$. This proves word independence since any change of word is of this form up to cancellation.

The endpoint product rule and \eqref{eq:reference} give closure under products and inverses. For each generator insert $U_{i,g}s_{i,g}^{-1}$ in its block to obtain a lift, giving full projection. At the empty word the kernel is the unit group of the product of the $D_i$ and the unchanged blocks, tagged by the identity. The product algebra is proper since each selected block shrinks to a proper subalgebra. All tagged lifts normalize it by the conjugation identities.

Choose $y_x$ with blocks $V_i^{-1}$ at selected centers and the identity elsewhere. Membership in $y_x\Pi_A^0$ requires $V_i S_i\in D_i^\times U_{i,g}$. Given an actual transition over $g$ and subsequent maps $T_{i^h}$ over $g'$, the leaf condition gives
\begin{equation*}
       V_i S_i T_{i^h}\in D_i^\times U_{i,gg'}
          \quad\Longleftrightarrow\quad
       V'_{i^h}T_{i^h}\in D_{i^h}^\times U_{i^h,g'}.
\end{equation*}
Taking all selected centers proves \eqref{eq:side}. On the left the computation uses the actual $R$ in the same order since its inverse already occurs in \eqref{eq:transition}.
\end{proof}
\chapter{Rectangles and paths}\label{ch:paths}

A unit in a product of matrix algebras gives one invertible map per block. We first allow a separate map at every occurrence of the block. If all labels preserve the resulting table of entry classes, there may still be a proper algebra at one endpoint or an incompatibility between two paths. We will use these obstructions either to restrict the labels or to obtain conditions of the form \eqref{eq:leaf}.

\section{Independent choices on rectangles}

Fix a component as in Definition~\ref{def:component}. Every pair $(j,i)$ of left and right vertices gives a rectangle and an entry
\begin{equation*}
                         V_{ji}=f_j V e_i,\qquad x_{ji}=f_j x e_i .
\end{equation*}
The rectangles sum directly to $V$ by the decompositions of the identity and \eqref{eq:component}. The maps $x\mapsto r_g^{-1}x p_g$ move them bijectively. For the table of rectangles, take the class of each entry under independent units of $f_jB$ and $e_i A$. These units absorb the lift discrepancies. A nonzero entry is an edge joining its two vertices. Once the table of classes is fixed, its nonzero support gives a fixed bipartite graph.

\begin{lemma}\label{lem:signs}
Suppose a subgroup $K$ with a large alternating series fixes specified vertices. On restriction to $K$ we can adjust the lifts within the given label fibers so that on each selected block they centralize its matrix algebra and multiply up to signs. The implementing maps on these blocks can be taken as identities on generator words, and the scalars of \eqref{eq:identityword} are signs.
\end{lemma}

\begin{proof}
Consider a right block $e=e_i$. The corner units $ep_h=p_he$ normalize $eA$ in $eWe$. Their induced action on the center is genuine and cyclic, hence trivial by perfection of $K$. By \citep[Lemma~14.26]{YCL} a left adjustment by a unit of $eA$ makes each generator lift centralize $eA$. Products above the same label now differ in the corner by a unit of $eA$ centralizing $eA$, hence a field scalar.

Adjoin all center units over the identity to the group of pairs of labels and adjusted corner products. This is a central extension of $K$ by the multiplicative group of a finite field. Apply \citep[Lemma~14.24]{YCL}, using the regular matrix representation of the corner if needed. The resulting central adjustment on generators makes each identity word a sign, equal to one in characteristic two. Each adjustment uses only one factor. Repeat on the left with $fr_h$ and $fB$. Taking identity implementing maps now gives the assertion by \eqref{eq:identityword}.
\end{proof}

\begin{lemma}\label{lem:rectangle}
If the rectangle table is nonfixed, a strict restriction uses case~\ref{case:component1} or~\ref{case:component2}. If fixed, each entry admits a fixed model $x^0_{ji}$ with maps to the actual entry and generator maps between models, all in local work without recursive requests.
\end{lemma}

\begin{proof}
For each generator apply its lifts and test equivalence by Lemma~\ref{lem:pure}, using left and right multiplication as commuting actions of the coefficient algebras or their opposites. On the first nonfixed row orbit of length $t$, the common dimension over $F$ is at most $\mu/t$ by directness. A zero space cannot cause failure.

Move to a reference rectangle. For $t=1$ the given normalized group fixes its endpoints. Otherwise normalize inside its stabilizer and on each coset move the original row before conversion. At conversion apply Lemma~\ref{lem:signs} at the two vertices. The resulting action
\begin{equation*}
                     z\longmapsto(f_j r_g)^{-1}z(e_i p_g),\qquad z\in V_{ji},
\end{equation*}
uses corner inverses. It commutes with both coefficient algebras and multiplies up to a ratio of signs in $F^\times$. This restricts \citep[Proposition~14.27]{YCL} to the invariant space $V_{ji}$. We charge only for $V_{ji}$, even if $f_jWe_i$ is much larger. Adjusting by coefficient units preserves each label's classes.

For $t=1$ return the nonfull restriction directly. Otherwise use at most $t^2$ exact row calculations of dimension at most $\mu/t$ and apply Lemmas~\ref{lem:decode} and~\ref{lem:rowtable}. For a fixed table choose the models at each name using only units. The prescribed tests recover the generator transitions between these models.
\end{proof}

\section{A proper projection at an endpoint}

Suppose the rectangle table is fixed. At an edge $z=(j,i)$ the algebra of the model is
\begin{equation}\label{eq:edgealgebra}
                E_z=\{(b,a)\in f_jB\times e_iA:b x^0_{ji}=x^0_{ji}a\}.
\end{equation}
Write $V_{z,j},V_{z,i}$ for the endpoint maps of a witness from the model to the current entry at the empty word. Thus $x_{ji}=V_{z,j}^{-1}x^0_{ji}V_{z,i}$ in block notation. A zero entry imposes no condition. We need a collection of leaves of controlled size when a projection of the edge algebra is proper. We first recall a way to group incidences without selecting one of them.

\begin{lemma}\label{lem:cover}
Suppose $J\Le S_s$, $s\Ge1$, acts transitively on $n$ explicit objects. For an integer $1\Le R\Le n$ one can construct in local work an equivariant cover indexed by a transitive set of size $k$ with
\begin{equation*}
                R\Le k\Le s^2 R,\qquad
                \text{size of each subset}\Le 2^s n/k .
\end{equation*}
Each index stabilizer is transitive on its subset. Different indices may give the same subset. The construction extends equivariantly over a transitive family of parents.
\end{lemma}

\begin{proof}
Following \citep[Lemma~15.13]{YCL}, at $z$ set $K=J_z$. For an initial segment $D$ of letters put
\begin{equation*}
            J(D)=\{g\in J_D:g|_D\in K_D|_D\},
\end{equation*}
with setwise stabilizers. The indices start at one and end at $n$. To append a letter, first fix it in $J(D)$ and then require the restriction on $D$ to come from a member of $K_D$ fixing it. Both changes cost index at most $s$ and the resulting subgroup lies in the new $J(D)$. Thus the first index at least $R$ is at most $s^2R$.

At the crossing put $U=J(D)$. Assign $(z^U)^g$ to $Ug$. Its stabilizer acts transitively on this set of size
\begin{equation*}
                [U:U\cap K]=n[K:K_D]/[J:U]\Le 2^s n/k .
\end{equation*}
If $J$ stabilizes a parent in a larger group, use the same cosets of $U$ in that group with their projection to the parents. To compute $J_D$ and $K_D$ traverse the orbits of the letter subset $D$, each of size at most $2^s$. Test the restrictions by membership in the images. Lemma~\ref{lem:index} up to the first crossing gives the stated cost.
\end{proof}

\begin{lemma}\label{lem:properend}
If an edge algebra has a proper projection at some endpoint, local work without recursive requests gives a strict label restriction or a transitive family of leaf conditions satisfying \eqref{eq:leafsize}.
\end{lemma}

\begin{proof}
We adapt the endpoint construction of \citep[Lemmas~15.28 and~15.29]{YCL} to fixed models of the entries. Choose the first edge orbit and side with proper projection. A model transition sends every solution $(b,a)$ of \eqref{eq:edgealgebra} to $(R^{-1}bR,P^{-1}aP)$ in the next model, including singular solutions. Thus the property is constant on the orbit. Every actual transition restricts to the corresponding entry with both of its actual endpoint maps. Keep the chosen side as center and allow independent opposite endpoints at different occurrences. The restriction just described still uses exactly the original map at the center. Thus Lemma~\ref{lem:models} gives the leaf equations. The actual identity pair is available at each identity word.

Let $u$ be the number of centers, $w$ the number of chosen edges per center, and $p,\ell$ the rank and center degree. The rectangle as a module on the chosen side consists of $r\Ge1$ copies of the natural module, by splitting with diagonal matrix units and identifying their images by the other units. This multiplicity is constant on the orbit. The rectangle and coefficient dimensions give
\begin{equation}\label{eq:edgebudget}
                     uw\ell pr\Le\mu,\qquad u\ell p^2\Le\mu .
\end{equation}
If $r\Ge p$ keep all $uw$ leaves. This gives \eqref{eq:leafsize} immediately.

Suppose $r<p$. At a right endpoint replace an actual entry by the span of its $r$ rows. This is the set of rows killed by its right annihilator. At a left endpoint write the entry as $r$ columns and take their common kernel on rows. It is the sum of the row images of all matrices in the left annihilator, since each of their rows is in the kernel and every such row can occur. These descriptions are intrinsic. The opposite endpoint is invertible, so each annihilator moves by conjugation by the indicated endpoint map. The subspace therefore moves by that same map. Its dimension on the right or codimension on the left lies between one and $r$.

Set $R_*=\lceil2^{s+1}\max(1,wr/p)\rceil$. For $R_*\Le w$ apply Lemma~\ref{lem:cover} at a center stabilizer with this threshold. At each index take the sum on the right or the intersection on the left. The dimension or codimension, respectively, is positive and at most $2^s wr/R_*\Le p/2$. For $R_*>w$ use the $w$ singletons with bound $r<p$. Every resulting subspace is nonzero and proper.

Test the dimension table. If it moves, Lemma~\ref{lem:rowtable} on the integer marks gives a strict restriction without further requests. Otherwise use coordinate subspaces of the specified dimensions with the given field maps between them. The algebra preserving such a subspace is proper and contains the center scalars. Take a linear witness to the current subspace. The original endpoint moves the actual subspace, giving \eqref{eq:leaf}.

In the cover case $k\Le s^2 R_*$ and for singletons $k=w<R_*$. By \eqref{eq:edgebudget} the new leaf count $v=uk$ satisfies
\begin{equation*}
       \ell p^2 v\Le s^2 2^{s+2}\max\{u\ell p^2,uw\ell pr\}\Le s^2 2^{s+2}\mu .
\end{equation*}
Together with $\ell p^2\Le\mu$ this gives \eqref{eq:leafsize}, for example with $D_0=5$.
\end{proof}

\section{Transport along an edge}

We compare inputs with the same fixed rectangle table, using the same models and model implementers at each name. Suppose every nonzero entry has two full algebra projections. We use the edge equation of \citep[Lemma~15.5]{YCL}. The endpoint maps are then tied by a semilinear isomorphism. To compare different paths we keep the scalar in this equation even when the two maps it relates would have the same projective class. Figure~\ref{fig:edge} places the scalar at the output of the moved edge.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\node[gi label] (v) at (0,1.7) {$P(v)$};
\node[gi label] (w) at (4.1,1.7) {$P(w)$};
\node[gi label] (vp) at (0,0) {$P(v^h)$};
\node[gi label] (wp) at (4.1,0) {$P(w^h)$};
\draw[gi arrow] (v)--node[above,gi label] {$M_e$} (w);
\draw[gi arrow] (v)--node[left,gi label] {$S_v$} (vp);
\draw[gi arrow] (vp)--node[below,gi label] {$M'_{e^h}\lambda_{e,g}$} (wp);
\draw[gi arrow] (w)--node[right,gi label] {$S_w$} (wp);
\end{tikzpicture}
\space
\caption{The two endpoint maps on an oriented edge $e$ for a word $g$ representing $h$.}
\label{fig:edge}
\end{figure}

\begin{lemma}\label{lem:edgemaps}
On each connected component of the edge graph the ranks $p$ and field degrees $\ell$ agree. Each edge accounts for at least $\ell p^2$ dimensions of its rectangle. On each orientation $e:v\to w$ we can compute an invertible semilinear map $M_e:P(v)\to P(w)$ from the actual entry, with reverse map $M_e^{-1}$. There are fixed output scalars $\lambda_{e,g}\in K_{w^h}^\times$ such that the exact condition at the edge for a transition of word $g$ and label $h$ is
\begin{equation}\label{eq:edge}
                       M_e S_w=S_v M'_{e^h}\lambda_{e,g}.
\end{equation}
At an identity word $d$ the simultaneous scalars $c_{v,d},c_{w,d}$ satisfy it with the same entry on both sides.
\end{lemma}

\begin{proof}
The kernel of either projection of $E_z$ projects to an ideal of the other simple algebra by surjectivity. A nonzero such ideal contains the identity and would force the entry to vanish. Thus $E_z$ is the graph of an algebra isomorphism. This gives equality of ranks and field degrees. Also $b\mapsto b x^0_{ji}$ is injective, since $(b,0)\in E_z$ forces $b=0$. Summing these lower bounds over unoriented edges costs at most $\mu$ dimensions.

Implement the model isomorphism by $U_e^0:P(v)\to P(w)$ with $bU_e^0=U_e^0a$ on the graph for the left-to-right orientation. Take its inverse for the reverse. Use the edge name also for its endpoint witnesses and put
\begin{equation*}
                      M_e=V_{e,v}^{-1} U_e^0 V_{e,w}.
\end{equation*}
Changing the witnesses inserts a model graph unit pair which cancels. For a generator choose endpoint maps $T_v,T_w$ taking the model edge to the moved model. They transport the whole graph algebra. Hence $U_e^0 T_w$ and $T_v U_{e^h}^0$ implement the same isomorphism, giving a unique output scalar by
\begin{equation*}
                         U_e^0 T_w=T_v U_{e^h}^0\lambda_{e,g}.
\end{equation*}
A different witness differs by a model graph unit pair, so the scalar is unchanged. Use the analogous equation with inverse model maps for the reverse orientation. This takes the inverse of the whole transported map, including the scalar in its proper field. Passing the output scalar through the next endpoint map gives
\begin{equation}\label{eq:lambdas}
       \lambda_{e,gg'}=\lambda_{e^h,g'}\,\gamma_{w^h,h'}(\lambda_{e,g}),
\end{equation}
where $h'$ is represented by $g'$.

For an actual transition substitute $V_{e,v}S_v(V'_{e^h,v^h})^{-1}$ and its counterpart at $w$ as model witnesses. This gives \eqref{eq:edge}. Conversely, take any pair of the prescribed types satisfying this equation. Transport back to the models and follow by the inverse of a known model witness. The resulting pair is linear and satisfies the graph equation, hence is a pair of units of $E_z$. This proves sufficiency. For an identity word the actual identity is an allowed transition, proving the last assertion.
\end{proof}

\section{Retaining only a shortest prefix}

Paths may revisit vertices or edges. Multiplying \eqref{eq:edge} along a path cancels the internal endpoint maps. We use the last-edge construction of \citep[Lemmas~15.7--15.9]{YCL}. The scalar in a shortened path has to be fixed on the entire orbit before it is used to define a new action.

For a path $Q$ from $v$ to $w$ write $M_Q$ for the ordered product of its edge maps. Proportional maps have the same field type and differ by an output scalar. Put
\begin{equation}\label{eq:patheq}
        L_g(Q)=\prod_{e\in Q}(M_{e^h}\lambda_{e,g}),\qquad
        M_Q S_w=S_v L'_g(Q),
\end{equation}
using primes for the second input. Fix a shortest path $C_{vw}$ for each reachable ordered pair, empty on the diagonal. The choices use the ordered graph and need not be invariant as paths.

At the beginning of stage $k\Ge1$ require the following for paths of length at most $k-1$ with the same endpoints. Their products are proportional and the ratios are individually fixed across equivalent inputs. Moreover on the current input, for every word $g$,
\begin{equation}\label{eq:pathratio}
             M_Q=M_R a\quad\Longrightarrow\quad
             L_g(Q)=L_g(R)\gamma_{w,h}(a).
\end{equation}
Both assertions hold at length zero.

\begin{lemma}\label{lem:options}
For $(v,w)$ retain $C_{vw}$ with an old mark if its length is at most $k-1$. For each last edge $e:z\to w$ with $\operatorname{dist}(v,z)\Le k-1$ also take $C_{vz}e$, marked by $e$. The option indices $l$ move by endpoints and marks. Writing $M_l$ for their products, we can compute fixed scalars with
\begin{equation}\label{eq:options}
\begin{aligned}
          L_g(l)&=M_{l^h}\mu_{l,g},&
          \mu_{l,gg'}&=\mu_{l^h,g'}\gamma_{w^h,h'}(\mu_{l,g}),\\
          M_l S_w&=S_v M'_{l^h}\mu_{l,g},&
          M_l c_{w,d}&=c_{v,d}M_l\mu_{l,d}\quad(d\text{ an identity word}).
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Move the edges of an old path, pass output scalars to the end and substitute the shortest path at the moved endpoints. The ratio is fixed by the stage hypothesis. For a marked last edge do this just on the prefix. If the prefix gives $M_{C_{v^h z^h}}b$, the new scalar is $\theta_{e^h}(b)\lambda_{e,g}$, where $\theta_e$ denotes the field type of $M_e$.

Under a second movement each prefix replacement remains valid with its scalar transported by the field map by \eqref{eq:pathratio}. Passing the scalar through the last edge gives the same value in either order since
\begin{equation}\label{eq:fieldpath}
       \gamma_{w^h,h'}\bigl(\theta_{e^h}(b)\bigr)
              =\theta_{e^{hh'}}\bigl(\gamma_{z^h,h'}(b)\bigr).
\end{equation}
This follows from the types in \eqref{eq:edge} and with \eqref{eq:lambdas} gives the product rule for $\mu_{l,g}$. The transition follows from \eqref{eq:patheq}, using the same fixed ratios on the other input. The last formula uses the actual identity.

For an arbitrary path of length at most $k$ shorten its prefix before the last edge. Compute any required shorter ratio from left to right, retaining a shortest prefix and one scalar and applying the next edge field map at each step. Thus only option products, their ratios and shorter prefix rules are stored. The generator calculations have polynomial size and the product rule permits straight-line words.
\end{proof}

\begin{lemma}\label{lem:proportional}
In local work without recursive requests we can return a strict restriction, advance the stage if all options at each ordered pair are proportional, or identify a fixed orbit of pairs with nonproportional options. If the stage advances through the number of vertices, the component is full.
\end{lemma}

\begin{proof}
Mark each ordered pair with options according to whether they are all proportional. The mark moves by the endpoint permutation by \eqref{eq:options}. If the marks move as a table use Lemma~\ref{lem:rowtable}. If fixed and some pair fails, the first failing pair orbit is common to equivalent inputs.

Otherwise write $M_l=M_n a$ for each ordered option pair with common endpoints. The transition gives
\begin{equation}\label{eq:ratiomove}
       (l,n,a)\longmapsto
       \bigl(l^h,n^h,\mu_{n,g}\gamma_{w,h}(a)\mu_{l,g}^{-1}\bigr).
\end{equation}
At an identity word the two $\mu$ values coincide, since the two types agree and the same endpoint scalars occur in \eqref{eq:options}. The product rule gives a genuine label action. The stabilizer of the pair of options has cyclic field image. The kernel on the field acts by multipliers and has abelian image. Applying \citep[Lemma~14.22]{YCL} first to the field action and then to this kernel bounds the orbit of the ratio at a reference name under its stabilizer by $2^{2s}$. Apply Lemma~\ref{lem:rowtable} without listing the field. A nonfixed table gives a strict restriction.

If this table too is fixed, every ratio is fixed across equivalent inputs and \eqref{eq:ratiomove} says
\begin{equation*}
         M_{l^h}\mu_{l,g}=M_{n^h}\mu_{n,g}\gamma_{w,h}(a).
\end{equation*}
For any paths of length at most $k$, shorten prefixes as in Lemma~\ref{lem:options}. Each prefix replacement remains valid after movement by the old hypothesis and \eqref{eq:fieldpath}. Both stage requirements now extend to length $k$.

Let $k$ reach the number of vertices and fix a word for any label. In each connected component choose a root $v$ and an arbitrary invertible root map $S_v$ of the required field type to the moved root. Put
\begin{equation*}
                    S_w=M_{C_{vw}}^{-1}S_v L_g(C_{vw}).
\end{equation*}
Field compatibility gives the required type. Any path of length at most $k$ with product $M_{C_{vw}}a$ gives the same map by \eqref{eq:pathratio}, since $a$ passes through $S_w$ as $\gamma_{w,h}(a)$. A shortest path to a neighbor followed by one edge has length at most $k$. Thus all edge equations hold simultaneously. Isolated vertices allow arbitrary maps. Lemma~\ref{lem:physical} realizes these maps, and sufficiency in Lemma~\ref{lem:edgemaps} gives a stabilizing transition for this label.
\end{proof}

\section{The first nonproportional paths}

Suppose the marks are fixed and some pair fails at stage $k$. Choose a failing pair orbit in fixed order. Reverse direction if needed to have $|w^H|\Ge|v^H|$ for its ordered endpoints. This is possible since reverse paths have inverse products and shortening proper prefixes changes only output scalars. Write $t$ for the number of pairs in this orbit. At each pair put
\begin{equation*}
             z_{vw}=(M_l)_l\in Z_{vw}
                =\bigoplus_l\Hom_{\theta_l}(P(v),P(w)),
\end{equation*}
where $\theta_l$ is the prescribed field type of the option. Use simultaneous left and right units at the two endpoints of a pair, allowing independent choices between different pairs.

\begin{proposition}\label{prop:pairrows}
Each $Z_{vw}$ has $F$-dimension at most $\mu/\sqrt t$. The rows form a genuine table of unit classes. A nonfixed table gives a strict restriction using case~\ref{case:component1} or~\ref{case:component2}. A fixed table gives leaf conditions with the first endpoints as centers, the ordered pairs as leaves and the bounds \eqref{eq:leafsize}.
\end{proposition}

\begin{proof}
We give the dimension argument of \citep[Lemma~15.9]{YCL}. The distance at a failing pair is $k$. Otherwise some path of length $k$ would fail to be proportional to a shortest one, since shorter paths already agree up to scalars. Bipartiteness gives a shortest path of length at most $k-2$. Append the reverse of the last edge of the length $k$ path to that shortest path. The result and the length $k-1$ prefix have proportional products. Appending the last edge gives a contradiction.

Thus $v\ne w$ and there are no old options. There are at most $\deg(w)$ last edges. The vertices in $w^H$ lie on the same side, so their incident unoriented edges are disjoint as sets. Each costs at least $\ell p^2$ dimensions. Our orientation gives $t\Le |v^H|\,|w^H|\Le |w^H|^2$, so
\begin{equation}\label{eq:pairdimension}
      \dim_F Z_{vw}=(\#\text{options})\ell p^2
                  \Le \mu/|w^H|\Le\mu/\sqrt t .
\end{equation}

For a word over $h$ take arbitrary endpoint maps $S_v^0,S_w^0$ of the indicated types and move a tuple $N$ by
\begin{equation*}
              (N^h)_{l^h}=(S_v^0)^{-1}N_l S_w^0\mu_{l,g}^{-1}.
\end{equation*}
Changing maps affects only the two common unit corrections. The types match by \eqref{eq:fieldpath} and composition follows from \eqref{eq:options}. For an identity word use the actual identity's simultaneous scalars. Their equation for $M_l$ holds for every map of the same type since a source scalar crosses by $\theta_l$. Thus identity words act trivially on classes. The third relation in \eqref{eq:options} gives row equivariance. Use Lemma~\ref{lem:pure} for prescribed tests.

For the nonfixed case consider a reference pair and normalize in its stabilizer as in Lemma~\ref{lem:rectangle}. Apply Lemma~\ref{lem:signs} at both endpoints. If the two endpoints are on the same side they are distinct blocks. We verify the effect of these changes as in \citep[Proposition~15.10]{YCL}. Multiplying a generator lift by a block unit and adjusting its implementing map accordingly leaves the map of an actual transition unchanged, by the inverse change of the free coefficient. Changing the implementation of the same block isomorphism then replaces $S_i$ by $S_i\eta_{i,g}$ for a fixed output scalar. These rules extend to words. In the path equation this replaces $\mu_{l,g}$ by
\begin{equation*}
           \mu_{l,g}\eta_{w,g}\theta_{l^h}(\eta_{v,g})^{-1}.
\end{equation*}
Internal scalars cancel. The rule is the same for every path of a given type, so preserves the previous replacements. On row classes the changes are absorbed by two common endpoint units.

With identity implementations at the fixed endpoints, $c_{v,d},c_{w,d}$ are signs. The new $\mu_{l,d}=c_{w,d}/c_{v,d}$ is common to all options even of different types and belongs to $F^\times$. The movement on tuples now permutes the summands and multiplies their outputs by $\mu_{l,g}^{-1}$. It is projective over $F$ and commutes with the two coefficient algebras. This gives Definition~\ref{def:units} in the dimension of \eqref{eq:pairdimension}. For $t=1$ return its nonfull restriction. For $t\Ge2$ use at most $t^2$ exact row submissions, moving before conversion on each normalization branch as in Lemma~\ref{lem:decode}. Apply Lemma~\ref{lem:rowtable}.

Finally suppose the table is fixed. Canonize each tuple under its two common units by Lemma~\ref{lem:pure}. For a model $(N_l)_l$ compute the entire algebra of pairs with $aN_l=N_l b$ for all $l$. Its first projection is proper. Otherwise every $a$ commutes with all $N_lN_n^{-1}$. Commuting with center scalars forces these semilinear maps to be linear. Commuting with the matrix units then forces them to be scalars, contradicting nonproportionality.

Model witnesses satisfy $N_l T_w=T_v N'_{l^h}\mu_{l,g}$. Conjugating the endpoint coefficients by $T_v,T_w$ carries all solutions to solutions since output scalars commute with the linear coefficients. The inverse gives equality. Identity-word scalars work on the models by the field-type argument above. For an actual transition, cancellation at internal vertices gives \eqref{eq:options} simultaneously for every option, with exactly its original $S_v$ at every occurrence of $v$. Thus the tuple witnesses meet the compatibility requirement of Lemma~\ref{lem:models}. Apply it to the first endpoint. There are $t$ leaves and $\ell p^2\sqrt t\Le\mu$ by \eqref{eq:pairdimension}. All work in this fixed case is local.
\end{proof}
\chapter{One map at every occurrence}\label{ch:synchronization}

A vertex can occur in many pairs in Chapter~\ref{ch:paths}. Each pair may give a good condition, yet the endpoint map has to be the same in all of them. We combine conditions by temporarily separating copies of the vertex. Whenever the resulting table is fixed, a calculation with units places a new condition on the original map. A table that moves gives a restriction on the labels.

There are two sources of savings. For a large orbit of conditions we charge the calculation to a smaller dimension. For the few conditions left at the end, we divide the letters of the permutation group. The latter step requires a separate argument even for one center.

\section{Eliminating the ambiguity on words}

Start with the leaves of Definition~\ref{def:leaf} satisfying \eqref{eq:leafsize}. Keep $u,w,v=uw,p,\ell$ throughout this chapter for the original parameters. The center field at $i$ is $K_i$. At first the reference cosets may depend on the word representing a permutation. The discrepancy is common to all leaves at a center and will cancel when we compare two of them.

\begin{lemma}\label{lem:leafpairs}
In local work without recursive requests one can restrict the labels, restrict one side, or obtain a transitive family of leaf conditions with the same centers and at most $w^2$ leaves per center, whose algebras contain the center fields and whose reference cosets depend only on the permutation. For the size estimates we retain \eqref{eq:leafsize} with the original $v$.
\end{lemma}

\begin{proof}
At a leaf $z$ over $i$ write $K=K_i$. If $KC_z$ is proper in $\End_K P(i)$, replace $C_z$ by this span at all leaves. The test is uniform by transitivity and \eqref{eq:reference}. The equations still hold. Since identity words now have the trivial reference coset, the new cosets descend to permutations.

Suppose $KC_z$ is full. We recall the subfield argument of \citep[Lemma~15.16]{YCL}. The $K$-span of the radical of $C_z$ is a nilpotent ideal of the full matrix algebra and hence zero. The center of $C_z$ centralizes its span, so is contained in $K$ and is a field $K_0$. Thus $C_z$ is a matrix algebra over $K_0$. Its rank $r$ satisfies $r\Le p$ by the orthogonal diagonal idempotents, and $r^2\Ge p^2$ by spanning. The matrix units therefore give $K$-coordinates in which $C_z=\Mat_p(K_0)$. Every leaf over $i$ has the same $K_0$ by transitivity and uniqueness of a subfield of given order. The bases can differ.

For each ordered pair $q=(z,y)$ over $i$, form the class
\begin{equation*}
                    C_z^\times V_z V_y^{-1} C_y^\times .
\end{equation*}
This is a complete invariant of the two leaf cosets under a common linear change on the right. Setting the second matrix to the identity leaves precisely its left units acting on the first from the right. Use Lemma~\ref{lem:pure} over $F$ for a representative. Modulo the new units, the word $g$ acts on a middle matrix $D$ by
\begin{equation*}
                        D\longmapsto U_{z,g}^{-1}D U_{y,g}.
\end{equation*}
The two reference maps have the same field type. The original common map $S_i$ cancels in \eqref{eq:leaf}, and the common scalar at every identity word cancels as well. We have a genuine action on the table.

Let $J$ stabilize the ordered pair. Its commutator subgroup $J'$ acts trivially on $K$. A reference map over $J'$ is linear and normalizes the appropriate subfield matrix algebra. It fixes $K_0$ pointwise. Remove an inner automorphism of that algebra by matrix units. The remaining map commutes with the $K$-span, hence is scalar. Thus $J'$ acts on the pair classes by scalar multipliers. Its commutator subgroup $J''$ acts trivially. By two applications of \citep[Lemma~14.22]{YCL}, $[J:J'']\Le 2^{2s}$. We may traverse every row orbit at a reference name. If the table moves, apply Lemma~\ref{lem:rowtable} and stop with a strict restriction.

In a fixed table choose a model $(F_z^q,F_y^q)$ at each pair, for example the chosen middle matrix and the identity, using two identities on the diagonal. Its projected algebra on the common right coordinate is
\begin{equation*}
             D_q=(F_z^q)^{-1} C_z F_z^q\cap(F_y^q)^{-1} C_y F_y^q .
\end{equation*}
This follows by intertwining the right endomorphism with the two independent left endomorphisms, allowing singular maps as well. Every witness conjugates this intersection to the new one, by the two intertwining equations. In particular the actual map $S_i$ works simultaneously in both equations of each pair by \eqref{eq:leaf}. The identity-word scalars work with the same choices as in the original leaves. Apply Lemma~\ref{lem:models} separately on each orbit of ordered pairs. Each such orbit projects onto all centers.

If the two factors of an intersection differ, then $\dim_{K_0} D_q<p^2$, so $KD_q$ is proper. Use the first such pair orbit and enlarge its projected algebras to their spans over the center fields. We obtain the last alternative with at most $w^2$ leaves per center.

Otherwise, transporting each model back to the actual pair shows that all $V_z^{-1}C_z V_z$ over $i$ are equal. For a word $g$ with permutation $h$, consider all the sets
\begin{equation*}
                    V_z^{-1} C_z^\times U_{z,g} V_{z^h}
                       \qquad(z\text{ over }i).
\end{equation*}
Every two meet, since the pair table is fixed. They are translates of one subgroup acting on the left on maps of the given type. Hence they coincide. Thus the whole tuple at a center, modulo independent left units and one common right unit, gives a fixed table. Take its model by Lemma~\ref{lem:pure}. The same calculation with the full intersection shows that its projected algebra is proper. Again the actual endpoint in \eqref{eq:leaf} and the scalars in \eqref{eq:identityword} work at every entry with exactly that common map. Lemmas~\ref{lem:models} and~\ref{lem:oneleaf} give a side restriction.
\end{proof}

\section{An indexed cover at each level}

It may already be too expensive to put all leaves at a center into one recursive request. We will merge smaller collections first. We use overlapping subsets from Lemma~\ref{lem:cover}, counting distinct occurrences even when they refer to the same underlying leaf.

Let $n\Le w^2$ be the number of leaves per center after Lemma~\ref{lem:leafpairs}. For the constant $C$ in case~\ref{case:component3}, set
\begin{equation*}
                      R_0=2^{Cs},\qquad R_1=2^{8s}.
\end{equation*}
Make the centers the roots of a forest. At a root with $u<R_0$ use threshold $R_0$. Elsewhere use $R_1$. If a parent contains at most the threshold number of leaves, make the individual occurrences its children and stop, even for a singleton. Otherwise apply Lemma~\ref{lem:cover} at the threshold to its stabilizer on the leaves it contains. Make each index a child with the corresponding subset, and continue. Each child has only one parent.

\begin{lemma}\label{lem:levelsize}
Each level is transitive and every node stabilizer is transitive on the subset it carries. The number $b$ of nodes at any level satisfies
\begin{equation}\label{eq:levelsize}
                       b\Le u n^{8/7}\Le v^{16/7}.
\end{equation}
Except for the roots with $u<R_0$, each internal level has at least $R_0$ nodes and each parent there has at most $s^2 R_1$ children. At the exceptional roots the child bound is $s^2 R_0$.
\end{lemma}

\begin{proof}
Transitivity follows by induction from the coset indices of Lemma~\ref{lem:cover}. All members of a level make the same kind of step. In a cover step with $k$ children the subset size drops from $n_0$ to at most $2^s n_0/k$, with $k$ between the threshold and $s^2$ times the threshold. The decrease factor is at least $2^{7s}$, while the product of level size and subset size grows by at most $2^s$. The final subdivision preserves this product. Thus at most $(\log n)/(7s)$ cover steps give the first inequality, as in \citep[Lemma~15.20]{YCL}. The second uses $n\Le w^2$ and $v=uw$. A small root either finishes with individual occurrences or has at least $R_0$ children. Level size never decreases. There is one more internal level than cover steps, then a level of singleton occurrences.
\end{proof}

\section{Replacing children by maps}

At each parent over $i$ we use a copy of $P(i)$. Temporarily allow independent maps on these copies. We describe the data to be attached to a parent whose children already have leaf conditions over the center fields. These conditions can be the ones at singleton occurrences, or the output of a previous step.

\begin{definition}\label{def:arrow}
An arrow indexed by $z$ at a parent over $i$ has a target $Q_z\otimes_{E_z} D_z$ with nonzero factors over an extension $E_z/K_i$. It is given by a fixed surjection $\pi_z$ and a current $K_i$-linear map
\begin{equation*}
               N_z=V_z^{-1}\pi_z:P(i)\longrightarrow Q_z\otimes_{E_z} D_z,
\end{equation*}
where $V_z$ is the matrix of the associated child. A label $h$ moves $E_z$ to $E_{z^h}$ by a specified isomorphism extending $\gamma_{i,h}$. These isomorphisms multiply exactly. Invertible semilinear maps $d_{z,h}:D_z\to D_{z^h}$ of the specified types are prescribed up to scalar and multiply up to scalar, with $d_{z,1}=1$. For the list of all arrows at the parent require
\begin{equation}\label{eq:arrow}
                     N_z(T_z\otimes d_{z,h})=S_i N'_{z^h},
\end{equation}
where $S_i$ is common to the list and the $T_z:Q_z\to Q_{z^h}$ are independent invertible maps of the prescribed types. We call such a list a \emph{batch}.
\end{definition}

\begin{lemma}\label{lem:arrows}
Local work gives a transitive family of arrows covering all children. At each child the target dimensions over $K_i$ sum to at most $p$. Each arrow has a proper projected algebra on the domain. The prescribed data depend only on the child models. Every actual transition satisfies \eqref{eq:arrow} with its original $S_i$.
\end{lemma}

\begin{proof}
We give the construction of \citep[Lemma~15.14]{YCL} in the coordinates of the leaf models. Initially $z$ denotes a child. If $J_z=\rad C_z\ne0$, the subspace $P(i)J_z$ is nonzero by faithfulness and proper by nilpotence. Take $Q_z=P(i)/P(i)J_z$ and $E_z=K_i$. Give the one-dimensional second factor the entrywise field motion. Reference maps take radicals to radicals. A homogeneous endomorphism of the domain must preserve the kernel of the quotient, giving a proper algebra.

In the semisimple case use matrix units to decompose the action as
\begin{equation}\label{eq:child}
 P(i)=\bigoplus_a Q_{z,a}\otimes_{E_{z,a}} D_{z,a},\qquad
 C_z=\prod_a\bigl(\End_{E_{z,a}}Q_{z,a}\otimes 1\bigr).
\end{equation}
Each $E_{z,a}$ is the center of a simple factor and $D_{z,a}$ is the image of its first diagonal matrix unit. Every factor occurs by faithfulness. Reference maps transport factors and centers. Remove the field map and an implementation of the matrix algebra isomorphism on the first factor. The remaining map commutes with the matrix units. It preserves the diagonal images and is the same on all of them under the identifications by off-diagonal units. Restoring the field map gives a tensor of two semilinear maps of the indicated type.

The first implementation is unique up to scalar, so the second map is determined projectively. A change by a child unit changes only the free first factor. This proves the required multiplication rules on permutations. Take a fixed orbit on the pairs $(z,a)$ and use the corresponding summand projections. The orbit meets every child and the sum of target dimensions at each child is at most $p$. If there is more than one summand, the domain endomorphisms preserve a nonzero proper kernel. For a single summand their algebra in reference coordinates is exactly the given proper $C_z$.

Finally \eqref{eq:leaf} gives $V_z S_i=c U_{z,h}V'_{z^h}$ with $c\in C_z^\times$. In either case we have
\begin{equation*}
       S_i (V'_{z^h})^{-1}\pi_{z^h}=V_z^{-1}c U_{z,h}\pi_{z^h}.
\end{equation*}
This gives \eqref{eq:arrow}, since $cU_{z,h}$ induces the requisite quotient or tensor map. Replacing $V_z$ by a different representative changes only the free output map. Conjugating the proper domain algebra by the coordinate change preserves properness.
\end{proof}

\begin{lemma}\label{lem:batchfixed}
For the arrows constructed in Lemma~\ref{lem:arrows}, the batch classes at the parents form an equivariant table. A fixed table gives new leaf conditions at the parents with proper algebras over the center fields and reference cosets on permutations. This takes local work without recursive requests.
\end{lemma}

\begin{proof}
For a prescribed movement use arbitrary maps of the correct types on the common domain and the free first factors. Two choices differ by the independent output units and the common domain unit. The first factors absorb the scalar discrepancies of the second ones. Thus the classes have genuine movement, and \eqref{eq:arrow} proves equivariance. After the indicated movement, tests and representatives use Lemma~\ref{lem:pure} with the full domain algebra and the separate first-factor algebras.

For a fixed table take a model at every parent. Its homogeneous equations and the transport of their solutions under a batch witness are
\begin{equation*}
          aN_z=N_z(b_z\otimes 1),\qquad
          a\longmapsto S^{-1}aS,\qquad
          b_z\longmapsto T_z^{-1}b_z T_z .
\end{equation*}
Substitution works also for singular solutions, and the inverse gives equality of the algebras. On the domain the projection is the intersection of the individual proper algebras since the $b_z$ are independent. It contains the center field. Every projected unit lifts by Lemma~\ref{lem:unitlift}. An identity-word scalar works by taking the same scalar on every first factor. Lemma~\ref{lem:arrows} supplies the original $S_i$ on every arrow at every copy. Hence the full hypothesis of Lemma~\ref{lem:models} holds, even for overlapping subsets. The new cosets descend to permutations since the algebras contain the scalars.
\end{proof}

\section{A moving table on a large level}

A failure of the test in Lemma~\ref{lem:batchfixed} calls for canonical representatives under a row stabilizer. The free maps in \eqref{eq:arrow} need not commute with the label action. We make them part of a larger conjugation problem, with a single variable operator describing all the current arrows.

\begin{lemma}\label{lem:batchvector}
For the family of Lemma~\ref{lem:arrows}, fix a reference parent over $i$ and let $G$ be the kernel of its stabilizer on $K=K_i$. Let $L$ be the total target dimension over $K$ at that parent. In local work one can encode the batch for $G$ by a vector as in Definition~\ref{def:units} over $K$ of dimension at most $2^{O(s)}(p+L)^2$. The data of the action are fixed. The equivalence \eqref{eq:decoding} holds for each label of $G$.
\end{lemma}

\begin{proof}
Put $W_1=\bigoplus_z Q_z\otimes_{E_z}D_z$ at this parent. The maps of $G$ on the $E_z$ are over $K$ and the second factors have prescribed projective motion by Lemma~\ref{lem:arrows}. This is precisely the motion in \citep[Definitions~14.10 and~14.11]{YCL}. By \citep[Proposition~14.15]{YCL} obtain a space $U$ with summand $W_1$, a permutation module $B$ and fixed operators $\eps:B\to\End_K U$ with
\begin{equation*}
              \dim_K U\Le 2^{O(s)}L,\qquad
              \dim_K B\Le 2^{O(s)}+\lceil\log q\rceil ,
\end{equation*}
where $q$ is the number of $G$-orbits of arrows at the parent. The arrows belong to one transitive family under $H$, so $q\Le |H|\Le s!$. Fixed parameters specify the identity and the projection onto $W_1$. For each $h\in G$, consider the intertwining equations
\begin{equation*}
                       \eps(t)D=D\eps(t^h)\qquad(t\in B).
\end{equation*}
Restriction to $W_1$ maps their solutions bijectively onto the maps $\bigoplus_z T_z\otimes d_{z,h}$ with arbitrary first factors of the given types. This includes singular factors and preserves invertibility in both directions. The construction has not used the current values of the arrows.

On $P(i)\oplus U$ extend the operators by zero and add three fixed parameters. They specify the identity, the projection onto $P(i)$ and a map with sole nonzero block given by the list of arrows from $P(i)$ to $W_1$. Only the value at the last parameter varies. The new operator map $E_N$ is a vector in
\begin{equation*}
                  \Hom_K\bigl(B\oplus K^3,\End_K(P(i)\oplus U)\bigr).
\end{equation*}
Let $G$ fix the three new parameters and put $(E^h)(t)=E(t^{h^{-1}})$. Then $(E^h)^k=E^{hk}$. It commutes with both matrix actions on values, with opposite multiplication on the left.

The identity parameter forces the two units to be inverses. For right unit $S_*$ we get
\begin{equation*}
                 E_N(t) S_*= S_* E_{N'}(t^h)\qquad(t\in B\oplus K^3).
\end{equation*}
The projection forces $S_*=S\oplus D$. The operators on $U$ give precisely the allowed output maps and the last parameter imposes \eqref{eq:arrow}. Conversely the output map of a batch witness has an invertible extension to $U$, giving such an $S_*$. This proves the equivalence. The dimension is $(\dim_K B+3)(p+\dim_K U)^2$, as required.
\end{proof}

\begin{proposition}\label{prop:largelevels}
For a sufficiently large absolute integer $C$ process internal levels of size at least $R_0$ from the bottom up. A moving table gives a strict restriction within case~\ref{case:component3}. Success through the roots gives a side restriction. If only the small roots remain, each of the $u<R_0$ roots has at most $s^2R_0$ children with proper algebras over the center fields, transitive as a single family. Successful levels use no recursive requests.
\end{proposition}

\begin{proof}
Start each singleton occurrence with its underlying leaf. At a level of $b\Ge R_0$ parents use Lemmas~\ref{lem:arrows} and~\ref{lem:batchfixed}. Upon success keep only the new conditions. Inductively every actual transition uses its original map at all copies. If the roots succeed use Lemma~\ref{lem:oneleaf}. Lemma~\ref{lem:levelsize} bounds the small roots.

At the first moving table choose a reference parent. Its stabilizer acts on the field with cyclic image of size at most $2^s$ by \citep[Lemma~14.22]{YCL}. Test the field map on a basis to compute the kernel $G$ and the cosets $rG$ by Lemma~\ref{lem:index}. On each coset first move the batch by $r$ and then use Lemma~\ref{lem:batchvector} with the same action data. Apply Lemmas~\ref{lem:decode} and~\ref{lem:rowtable}, comparing the recovered batch classes in the original reference coordinates and retaining all attaining labels. Even allowing a calculation per ordered pair of parents, there are at most $2^s b^2\Le b^3$ exact requests.

Here $L\Le s^2 2^{8s}p$ by the child bound, independent of $C$. After charging the degree $\ell$ over $F$, the requested dimension $m'$ satisfies, by \eqref{eq:leafsize} and \eqref{eq:levelsize},
\begin{equation*}
    m'\Le 2^{D_1 s}\ell p^2
       \Le 2^{(D_0+D_1)s}\mu v^{-1/2}
       \Le 2^{(D_0+D_1)s}\mu b^{-7/32},
\end{equation*}
for an absolute $D_1$ independent of $C$. Choose $C\Ge8$ with $5C\Ge32(D_0+D_1)$. Since $b\Ge 2^{Cs}$ we get $m'\Le\mu b^{-1/16}$. The possible squaring of the number of leaves was charged only once, in \eqref{eq:levelsize}.

The level sizes are polynomial in the original number of leaves. At every level the models use the original center spaces. Discard the temporary arrow spaces after each step. The level count in Lemma~\ref{lem:levelsize} therefore keeps the remaining work local.
\end{proof}

\section{The small roots}

There are now $u<2^{Cs}$ centers with $n\Le s^2 2^{Cs}$ children per center, relabeling $n$ to count these children. We still have $\ell p^2\Le\mu$. A dimension decrease is no longer assured. We shall use the three independent parts of the permutation domain in Proposition~\ref{prop:normalization}.

At a reference center $i_0$ put $K=K_{i_0}$ and
\begin{equation*}
          J=H_{i_0},\qquad J_0=\ker(\gamma:J\to\Aut_F K).
\end{equation*}
For any product $X$ of the three parts put $X_0=X\cap J_0$, normal in $J$. For a split $H=X\times Y$ we have
\begin{equation}\label{eq:rootindex}
 [H:J_0]\Le u2^s,\qquad [X:X_0]\Le u2^s,\qquad [H:X_0Y_0]\Le(u2^s)^2.
\end{equation}
Indeed the field image is abelian and the last index is the product of the two factor indices. Membership is tested on the support, the center and a field basis. Lemma~\ref{lem:index} gives the needed generators and cosets in the indicated ambient groups.

Fix $g_j$ taking $i_0$ to $j$, with $g_{i_0}=1$. Identify fields by the given transports and natural spaces by fixed semilinear isomorphisms of these types. For spaces with genuine prescribed motion use the maps of $g_j$. For $h$ taking $j$ to $l$ the local label is $g_j h g_l^{-1}\in J$. Consecutive changes of coordinates cancel.

\begin{lemma}\label{lem:smalloperators}
Suppose the child algebras are semisimple. At each center one can construct a fixed space $D_i$ over $K_i$ of dimension $2^{O(s)}$ with genuine semilinear movement and a distinguished vector $1$ preserved by movement. There is a current linear map
\begin{equation*}
               \eps_i:D_i\longrightarrow\End_{K_i}P(i),
\end{equation*}
which takes $1$ to the identity and has a nonscalar value. Every actual transition satisfies
\begin{equation}\label{eq:evaluation}
                  \eps_i(t) S_i=S_i\eps'_{i^h}(t^h)\qquad(t\in D_i).
\end{equation}
This calculation is local and uses no recursive requests.
\end{lemma}

\begin{proof}
Let $E_z$ be the centralizer of $C_z$ in $\End_{K_i}P(i)$. In \eqref{eq:child} it is the product of full matrix algebras on the multiplicity spaces over the corresponding extensions. Indeed a commuting map preserves the summands, respects each center and acts identically on the diagonal images under their identifications. Thus $E_z$ is semisimple. If it consisted only of $K_i$-scalars, there would be one summand, its field would be $K_i$ and its multiplicity one. This would make $C_z$ full.

Conjugation by $U_{z,h}$ transports $E_z$ genuinely and semilinearly since the discrepancies in $C_z^\times$ centralize $E_z$. At a reference child the kernel of the stabilizer on $K_i$ has index at most $2^s$ and acts on $E_z$ by $K_i$-algebra automorphisms. Apply \citep[Lemma~14.28]{YCL} with $E_z$ and the one-dimensional scalar algebra, with the same identity. It gives an invariant subspace of dimension $2^{O(s)}$ containing a nonscalar. Take the $K_i$-span of its images under a transversal for the kernel to obtain a stabilizer-invariant space $T_z$ within the same bound. Transport it to all children.

Use the direct sum and linear evaluation
\begin{equation*}
      D_i=K_i\oplus\bigoplus_{z\text{ over }i}T_z,\qquad
      \eps_i(1)=1,\qquad
      \eps_i(t)=V_z^{-1}tV_z\quad(t\in T_z).
\end{equation*}
Use the field movement on the first summand and the model conjugations on the others. The $T_z$ centralize $C_z$, so this is independent of the left unit choice in $V_z$. Substitute $V_z S_i=c U_{z,h} V'_{z^h}$ from \eqref{eq:leaf} to obtain \eqref{eq:evaluation}. A nonscalar remains nonscalar, and $n\Le 2^{O(s)}$ gives the bound.
\end{proof}

\section{Two ways to split the letters}

The evaluations may still depend on all the letters. We seek a test in which the allowed changes of basis absorb the action of one part of the group. The choice of this part must agree on equivalent inputs.

Write $D=D_{i_0}$, $a=\dim_K D$, $C_*=\Mat_p(K)$, and use common coordinates at the centers. On $Z=\Hom_K(D,C_*)$ we have the genuine semilinear right action
\begin{equation*}
                 (z\rho(h))(t)=\gamma_h\bigl(z(t^{h^{-1}})\bigr)
                      \qquad(h\in J),
\end{equation*}
where $\gamma_h$ acts entrywise. Let $R_c,L_b$ act by right and left multiplication of values, so $(zL_bR_c)(t)=b z(t)c$. Denote the current evaluations in common coordinates by $z_j$. For an actual transition with local label $h$ and map given by field movement followed by a linear matrix $S$, equation \eqref{eq:evaluation} gives
\begin{equation}\label{eq:local}
               z'_l=S^{-1}(z_j\rho(h))S,\qquad
               (h,S)(k,R)=(hk,\gamma_k(S)R).
\end{equation}

In what follows we may replace $Z$ by a fixed subspace stable under $\rho(J)$ and both multiplication algebras and containing all the evaluations. The evaluation map $\Lambda:Z\to C_*$, given by $\Lambda(z)=z(1)$, satisfies
\begin{equation*}
        \Lambda(z_j)=1,\qquad
        \Lambda(zL_bR_c)=b\Lambda(z)c,\qquad
        \Lambda(z\rho(h))=\gamma_h(\Lambda(z)).
\end{equation*}
Both multiplication actions remain faithful by applying them to $z_j$. Moreover the two independent units in a transition between evaluations must be inverse matrices.

\begin{lemma}\label{lem:rootsplit}
In local work without recursive requests we can restrict the labels or one side, or choose two splits $H=X\times Y$ into products of the three parts. Each side uses between $s/4$ and $3s/4$ letters. For each split define the unital algebras on the current $Z$ by
\begin{equation}\label{eq:rootut}
  A_0=R_{C_*},\quad B_0=L_{C_*},\quad
  U=\langle A_0,\rho(X_0)\rangle_K,\quad
  T=\langle B_0,\rho(Y_0)\rangle_K .
\end{equation}
Then $U$ and $T$ commute and are normalized semilinearly by $\rho(J)$. For every nonzero $z\in Z$ at least one of the two splits has $zU\cap zT\ne Z$.
\end{lemma}

\begin{proof}
We adapt the two splits of \citep[Proposition~15.3]{YCL}, choosing both from fixed data. For each part $H_d$ inspect $\rho(H_d\cap J_0)$ on the current space. If all three images are abelian, each has order at most $2^s$ by \citep[Lemma~14.22]{YCL}. Their joint source has index at most $(u2^s)^3$ in $H$ by \eqref{eq:rootindex}. Hence $|\rho(J)|\Le 2^{6s}u^3$.

In this case form the table of evaluations modulo simultaneous conjugation at each center. Its movement is given by \eqref{eq:local}. Conjugation can be handled by Theorem~\ref{thm:units} on the full map space with its two actions of $C_*$. Traverse the row orbits by Lemma~\ref{lem:rowtable}, using the original labels, including the kernel. A moving table gives a strict restriction. In a fixed table take conjugation models. The stabilizer algebra centralizes all model values, so is proper by Lemma~\ref{lem:smalloperators}. The whole algebra is transported by semilinear conjugation by \eqref{eq:local}. Every actual endpoint intertwines all values by \eqref{eq:evaluation} and every identity-word scalar does so at the identity. Lemmas~\ref{lem:models} and~\ref{lem:oneleaf} give a side restriction.

Otherwise select a part $H_d$ with nonabelian image of $H_d\cap J_0$. For the first $X$ take another part alone. For the second $X$ add $H_d$ to it. Each $Y$ is the complementary product. The groups $X_0,Y_0$ commute, act linearly with trivial field motion and are normal in $J$. The multiplication algebras are preserved by semilinear conjugation. These facts give the claimed properties of \eqref{eq:rootut}.

If both intersections were full, evaluation at $z$ on the larger first algebra would be injective. As in \citep[Proposition~14.23]{YCL}, $zf=0$ for an element $f$ of this algebra implies $(zT)f=0$ by commutation and $zT=Z$. The smaller first algebra is contained in the larger one and already has image $Z$ at $z$. They must coincide. But the added nonabelian image lies in the larger algebra and centralizes the smaller one. It would therefore be abelian, a contradiction.
\end{proof}

\begin{lemma}\label{lem:rootfeatures}
For a split in Lemma~\ref{lem:rootsplit} form the two tables on centers with rows
\begin{equation*}
                z_jT\pmod{R_{C_*^\times}},\qquad
                z_jU\pmod{L_{C_*^\times}} .
\end{equation*}
These tables have genuine movement. A moving table gives a strict restriction in case~\ref{case:component4}. If both are fixed, local work alone gives a side restriction or one common subspace equal to both $z_jT$ and $z_jU$ at every center, stable under both multiplication algebras and $\rho(J)$ and fixed across equivalent inputs.
\end{lemma}

\begin{proof}
By \eqref{eq:local} the actual subspaces move as
\begin{equation}\label{eq:rootfeatures}
              z'_lT=(z_jT)\rho(h)R_S,\qquad
              z'_lU=(z_jU)\rho(h)L_{S^{-1}} .
\end{equation}
In the first identity $L_{S^{-1}}\in T^\times$ and $R_S$ commutes with $T$. The other identity exchanges the roles. The semilinear action preserves each multiplication algebra, so the classes have genuine motion. Specified tests use Corollary~\ref{cor:subspaces} after the known movement.

If the first table moves use left cosets $r(X_0Y_0)$ in $J$. First apply $\rho(r)$. For $\sigma\in X_0$ and $\tau\in Y_0$,
\begin{equation*}
            (zT)\rho(r\sigma\tau)R_S
                    =\bigl((z\rho(r))\rho(\sigma)R_S\bigr)T.
\end{equation*}
Indeed $\rho(r)$ normalizes $T$, $\rho(\sigma)$ and $R_S$ commute with $T$ and $\rho(\tau)\in T^\times$. By Lemma~\ref{lem:unitlift} two vectors generate the same cyclic $T$-space precisely when they differ by a unit of $T$. Thus a vector problem on $Z$ with group $X_0$, coefficients $A_0,T$ and vector $z\rho(r)$ preserves equivalence for each $\sigma$. The group acts linearly and commutes with both algebras. A different generator of the subspace gives the same unit class. For the second table use $Y_0$ and coefficients $B_0,U$.

Apply Lemma~\ref{lem:decode}. For an exact transporter $D_r$ in the retained group the whole label set of the branch is $rD_rY_0$ for the first table and $rX_0D_r$ for the second. In each case the omitted factor is restored in full. Compare the recovered classes by Lemma~\ref{lem:branches} and use Lemma~\ref{lem:rowtable}. By \eqref{eq:rootindex} there are at most $u^2(u2^s)^2$ exact requests, allowing one calculation per ordered pair of centers. Each uses a faithful permutation representation on the retained part, at most $3s/4$ letters, and charged dimension at most $\ell p^2a\Le 2^{O(s)}\mu$.

Suppose both tables are fixed. At an actual position the two homogeneous algebras are
\begin{equation*}
        C_{j,1}=\{c\in C_*:z_j R_c\in z_jT\},\qquad
        C_{j,2}=\{b\in C_*:z_j L_b\in z_jU\}.
\end{equation*}
These are the full preserving algebras because the multiplications commute with the respective cyclic algebras. Formula \eqref{eq:rootfeatures} transports either coefficient algebra by $a_0\mapsto S^{-1}\gamma_h(a_0)S$, including the singular elements. Properness of either algebra is uniform over the centers by fixedness.

If one is proper take the corresponding subspace models by Corollary~\ref{cor:subspaces}. Read the endpoint as the field motion followed by $S$. In the second table one must invert the coefficient acting on the left to read $S$. This convention respects composition, since $L_aL_b=L_{ba}$ and
\begin{equation*}
                 L_{\gamma_k(S^{-1})} L_{R^{-1}}
                          =L_{(\gamma_k(S)R)^{-1}} .
\end{equation*}
The algebra itself is computed by the displayed inclusions, and inverting units preserves the stabilizer. Both algebras contain the center field. Equation \eqref{eq:rootfeatures} supplies the original endpoint in either convention, including on identity words. Apply Lemmas~\ref{lem:models} and~\ref{lem:oneleaf}.

If both are full, all the corresponding pure units preserve the two subspaces. The tables are fixed. The move $g_j^{-1}g_l$ from $j$ to $l$ has trivial local label, so in the chosen coordinates all $z_jT$ agree and all $z_jU$ agree. Each common space is stable under $\rho(J)$ by the same argument with arbitrary local labels. Thus $z_jT$ is stable under $U$ as well as $T$, and $z_jU$ under $T$ as well as $U$. Each contains $z_j$, giving the two inclusions and equality. The subspace is unchanged on equivalent inputs by \eqref{eq:rootfeatures}.
\end{proof}

\begin{proposition}\label{prop:semisimpleroot}
For small roots with semisimple children one can restrict one side or give a strict label restriction within case~\ref{case:component4}. All other work is local.
\end{proposition}

\begin{proof}
Use Lemma~\ref{lem:smalloperators} and common coordinates. At every current space apply Lemma~\ref{lem:rootsplit} afresh. If it supplies two candidates try them in fixed order. For each candidate test the two entire tables of Lemma~\ref{lem:rootfeatures}. A moving table or a proper preserving algebra ends the calculation. Otherwise pass to the common subspace if it is proper, and try the next candidate if it is all of $Z$.

These choices depend only on fixed data and invariant table outcomes. In particular we do not select a split by inspecting one source evaluation before the tests. If neither candidate gave an answer or a proper subspace, both intersections in Lemma~\ref{lem:rootsplit} would be full at the same nonzero evaluation. This is impossible. In a smaller space use a fixed basis and retain the evaluations and identity coordinate. The image of $\rho$ can shrink, which accounts for the repeated test.

Every repetition strictly lowers the dimension, initially $p^2 a$ with $a\Le2^{O(s)}$. All work remains local apart from the possible requests on exit at the first moving table.
\end{proof}

\section{Children with a nonzero radical}

When the child algebras have a radical, a single invariant subspace per child replaces the small spaces of operators. We first relax the common map separately on blocks of children. We can then remove one entire factor of the group in each of two successive table tests.

\begin{lemma}\label{lem:subspacetuple}
Let a group act trivially on $K_i$ and permute $n'$ indices. A tuple of subspaces $L_z\Le P(i)$ modulo a common linear unit has an encoding satisfying \eqref{eq:decoding} for every label, with the total dimension of the subspaces as a mark and charged vector dimension at most $\ell(n')^2p^2$.
\end{lemma}

\begin{proof}
Take a row basis $D$ of the external direct sum $\bigoplus_z L_z$ in $n'$ copies of $P(i)$. Keep the rank $r$ as the mark. At rank zero no further condition is needed. Otherwise the vector transitions are
\begin{equation*}
               D\longmapsto B D P_h\diag(S,\ldots,S),
               \qquad B\in\GL_r(K_i),\quad S\in\GL_p(K_i),
\end{equation*}
where $P_h$ permutes the blocks. The left algebra uses opposite multiplication. Both algebras commute with the label action and with each other. A basis change is absorbed in $B$. Equality of row spaces gives equality of all their projections, and conversely equality of the moved subspaces gives equality of the direct sums. The charged dimension is $\ell r n'p$ with $r\Le n'p$.
\end{proof}

\begin{proposition}\label{prop:radicalroot}
Proposition~\ref{prop:semisimpleroot} extends to small roots with nonsemisimple child algebras.
\end{proposition}

\begin{proof}
At a child $z$ over $i$ use
\begin{equation*}
                         L_z=P(i)(\rad C_z)V_z .
\end{equation*}
This subspace is nonzero by faithfulness and proper by nilpotence. The radical is an ideal, so the choice of left unit on $V_z$ has no effect. Conjugation transports radicals, giving $L_z S_i=L'_{z^h}$ by \eqref{eq:leaf}.

Take $H=X\times Y$ with one part for $X$. At $i$ let $X_i,Y_i$ be the subgroups of the two factors fixing $i$ with trivial field motion. They commute and $[H:X_iY_i]\Le(u2^s)^2$ by \eqref{eq:rootindex} at $i$. The two families transport by conjugation. The $X_i$-orbits $B$ of children at $i$ therefore form, over all $i$, a transitive family of blocks.

First use the tuple of subspaces in each block modulo one common unit per block. For specified tests apply the known permutation and field movement and then Corollary~\ref{cor:subspaces}. If the table moves, fix a reference block $B$ at $i$ and $z_0\in B$. In its stabilizer $H_B$ use
\begin{equation*}
                        N_B=X_i(Y_i)_{z_0}.
\end{equation*}
The second factor fixes every $z=z_0^x$ for $x\in X_i$ by commutation. Both factors fix the field pointwise and $[H_B:N_B]\Le(u2^s)^2 n$. On a coset $rN_B$ move the row by $r$ first. Apply Lemma~\ref{lem:subspacetuple} on $X_i$ alone. An exact label set $D_r$ gives the branch set $rD_r(Y_i)_{z_0}$. Restore and merge rows by Lemmas~\ref{lem:decode} and~\ref{lem:rowtable}.

If the block table is fixed, choose subspace models $(L_z^0)_{z\in B}$ with preserving algebras
\begin{equation*}
       C_B=\{a\in\End_{K_i}P(i):L_z^0a\subseteq L_z^0
                                      \text{ for all }z\in B\}.
\end{equation*}
They are proper since each subspace is nonzero and proper. The equations transport by conjugation, including singular solutions. The original $S_i$ works on the entire tuple in every block, and scalars preserve all subspaces. Lemma~\ref{lem:models} gives new leaf conditions at the blocks with witnesses $V_B$. If the $C_B$ are semisimple, apply Proposition~\ref{prop:semisimpleroot} with these children. Their number has not increased.

Otherwise form $P(i)(\rad C_B)V_B$ for each block. Test the table at the centers with a common map for all blocks at a center. If it moves, take cosets $rX_iY_i$ in $H_i$ at a reference center. After the move by $r$, the group $X_i$ fixes every block and acts trivially on the field. Use Lemma~\ref{lem:subspacetuple} on $Y_i$ and restore the label set as $rX_iD_r$. For a fixed table the same subspace calculation gives a proper preserving algebra, this time one per center. The original map still works on every block by \eqref{eq:leaf} for $V_B$. Lemmas~\ref{lem:models} and~\ref{lem:oneleaf} give the side restriction.

Transitivity makes each radical test uniform. At most one step uses recursive requests. In either subspace test, even for all row pairs, there are at most $(un)^2(u2^s)^2 n=2^{O(s)}$ requests. Each has charged dimension at most $\ell n^2p^2\Le 2^{O(s)}\mu$ and uses at most $3s/4$ letters.
\end{proof}

\section{The component calculation}

The three tests require different information. A restriction needs a condition respected by all actual transitions. A recursive computation of a row class needs equivalence for every label in the row group. A certificate of fullness requires the simultaneous realization of all the conditions used in the test.

\begin{proposition}\label{prop:synchronize}
A leaf family satisfying \eqref{eq:leafsize} gives a side restriction or a strict label restriction within case~\ref{case:component3} or~\ref{case:component4}, possibly without requests. All other work is local.
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:leafpairs} and then Proposition~\ref{prop:largelevels} to the forest of occurrences. At any remaining small roots all child algebras are semisimple or all have nonzero radical, by conjugacy and transitivity. Use Proposition~\ref{prop:semisimpleroot} or~\ref{prop:radicalroot}. At every successful step the new condition still holds with the original map in all occurrences. Only the first moving table needing recursive row calculations uses any requests.
\end{proof}

\begin{theorem}\label{thm:component}
For a component in Definition~\ref{def:component} one can deterministically certify fullness, give a strict restriction on the labels or restrict one side as in Definition~\ref{def:side}. The requests obey cases~\ref{case:component1}--\ref{case:component4}. All remaining work takes $2^{O(s)}N^{O(1)}$ bit operations.
\end{theorem}

\begin{proof}
Zero is full. Otherwise apply Lemma~\ref{lem:rectangle}. For a fixed table inspect the edge algebras of its models in fixed order. A proper projection gives Lemma~\ref{lem:properend}. If all projections are full, use Lemmas~\ref{lem:edgemaps}, \ref{lem:options} and~\ref{lem:proportional}. Unless this gives a strict restriction or proves fullness, apply Proposition~\ref{prop:pairrows} to the first failing orbit. Both constructions of leaves give \eqref{eq:leafsize} with a common absolute constant. Apply Proposition~\ref{prop:synchronize}.

In the fullness test the simultaneous equations suffice by independence of endpoint choices at a fixed word. For side restrictions we used necessity with the original maps. Graph and model choices come from fixed data or tables already fixed as indexed classes. Only previously fixed ratios enter the motion of an option prefix. A step using requests always gives a strict restriction and ends the calculation. In particular a direct singleton request is known nonfull, and all other recursive comparisons recover the complete label sets.

There are at most as many path stages as vertices and polynomially many options and pairs at a stage. Leaf pairs and the forest of occurrences have polynomial total size in the explicit dimensions. In \eqref{eq:child} every extension has degree at most $p$ over its center field $K_i$. Enlarged spaces serve only for local work and the specified requests. The stated bound follows from the preceding estimates and Lemmas~\ref{lem:pure} and~\ref{lem:rowtable}.
\end{proof}
\chapter{Choosing through the radical layers}\label{ch:layers}

We return to the vector problem of Definition~\ref{def:units}. For a normalized group we shall either certify fullness or find a strict restriction. The main step is to put an algebra structure on a smaller space containing the current vector. Its identity must be chosen independently of the vector. We choose the vector first modulo the radical, then modulo successive powers. At each layer the component calculation of Theorem~\ref{thm:component} can restrict one side while leaving every label possible. We show how to use such information even when the two sides have become linked.

\section{Independent projections}

Fix a nonzero vector $x$ on an $m$-dimensional space $V$ with a nontrivial normalized group $H$. Throughout the restriction calculation we change $x$ only by units of the original $A,B$. Fixed data must agree on equivalent inputs. Each label relating two original inputs must still give a transition between the current vectors in the current systems. This includes two copies of the same input. The particular unit witnesses can change. By this requirement a strict restriction on the current data gives \eqref{eq:unitrestriction} on the input.

Partition the normalized factors and fixed letters into two parts and write $H=X\times Y$. On the original space take the two groups
\begin{align*}
    \cP&=\{(\sigma,P):\sigma\in X,\ P=\rho(\sigma)a,\ a\in A^\times\},\\
    \cQ&=\{(\tau,Q):\tau\in Y,\ Q=\rho(\tau)b,\ b\in B^\times\}.
\end{align*}
Discrepancies in products of lifts are scalars and are absorbed by the units. Moreover lifts on distinct factors commute. Their commutator is scalar, hence multiplicative in either variable and independent of lift scalars. Perfection of the factors makes this character trivial. Thus $P,Q$ commute, and the two groups give exactly the transitions $x'=xPQ$ with label $(\sigma,\tau)$. The following unital algebras commute.
\begin{equation*}
              D_0=\langle A,\rho(X)\rangle_F,\qquad
              E_0=\langle B,\rho(Y)\rangle_F.
\end{equation*}
Lifts of generators suffice to construct them.

\begin{definition}\label{def:stage}
At stage $i$ we have fixed unital algebras $D_i\Le D_0$, $E_i\Le E_0$ and fixed spaces
\begin{equation*}
                          U_i=xE_i,\qquad V_i=xD_i.
\end{equation*}
Let $\cP_i$ stabilize $U_i$ in $\cP$ and $\cQ_i$ stabilize $V_i$ in $\cQ$. Require full projections onto $X,Y$ respectively, with matrices in $D_i^\times,E_i^\times$, and
\begin{equation*}
  A_i=\{a\in A:U_i a\subseteq U_i\}\Le D_i,\qquad
  B_i=\{b\in B:V_i b\subseteq V_i\}\Le E_i .
\end{equation*}
Every label relating the original inputs must still relate the current vectors via $\cP_i,\cQ_i$.
\end{definition}

The kernel matrices of each stabilizer are exactly the units of the corresponding preserving algebra. An invertible matrix preserving a space into itself preserves it onto itself. Its inverse remains in the same algebra. A matrix $P$ in $\cP_i$ normalizes $A$ and preserves $U_i$, so it normalizes $A_i$, including its singular elements. The other side is identical. Lifts on generators can be chosen afresh in fixed coordinates by the subspace calculations of Corollary~\ref{cor:subspaces}. In calculations with the matrices we suppress the tags when clear.

\begin{lemma}\label{lem:cyclictest}
Suppose $D'\Le D_0$ is fixed and unital, and every original label $(\sigma,\tau)$ between two inputs still admits a transition $x'=xPQ$ with $P\in(D')^\times$ and $(\tau,Q)\in\cQ$. One can test locally whether every $\tau\in Y$ has a lift $Q$ preserving $xD'$. On failure a single exact request on the letters of $Y$ in dimension $m$ gives a strict restriction on the original problem. On success the $B^\times$-class of $xD'$ agrees across equivalent inputs. The analogous statements hold with $E'\Le E_0$, $X$ and $A$.
\end{lemma}

\begin{proof}
Since $D'$ commutes with $B$ and the lifts of $Y$, the new space is $(xD')Q$. Test the generators of $Y$ for preservation modulo $B^\times$ by Corollary~\ref{cor:subspaces}. The successful labels form a subgroup. For a specified $\tau$ the condition is equivalent by Lemma~\ref{lem:unitlift} to
\begin{equation*}
                 x\rho(\tau)bd=x\qquad
                 \text{for some }b\in B^\times,\ d\in(D')^\times .
\end{equation*}
Thus failure means the vector problem on $Y$ with coefficients $B,D'$ is nonfull. The whole transporter to its canonical unit class is a proper coset. Its preimage under $X\times Y\to Y$ is covariant on the input since $P$ is absorbed in $(D')^\times$. Only the aggregate failure determines this branch. On success every label preserves the class, which therefore agrees between equivalent inputs. The proof with the factors interchanged uses the other commutation relation.
\end{proof}

\begin{lemma}\label{lem:initialstage}
We can certify fullness, return a strict restriction using one exact request on at most $2s/3$ letters in dimension $m$, or establish a stage with
\begin{equation}\label{eq:firststage}
            s/3\Le|\Omega_X|,|\Omega_Y|\Le 2s/3,\qquad
                         \dim_F(U_0\cap V_0)<m,
\end{equation}
where $\Omega_X,\Omega_Y$ are the two parts of the letter set. Success and initialization require only local work.
\end{lemma}

\begin{proof}
If all generator lifts are scalar, the class is full. Otherwise choose a normalized factor $G_*$ with a nonscalar lift by evaluating words for factor generators. Use the split of \citep[Proposition~14.23]{YCL}. Outside $G_*$ accumulate factors and fixed singletons until $X'$ has at least $s/3$ letters. Each contribution is at most $s/12$, so the total is at most $5s/12$. Try first $X=X'\times G_*$ and then $X=X'$, with complementary $Y$ each time. Both partitions meet the size bounds.

In a transition $x'=xPQ$ the spaces $xE_0,xD_0$ move by the same invertible $PQ$, since the two sides normalize both algebras. The intersection dimension is invariant. If the first split gives full intersection then $xE_0=xD_0=V$. Evaluation at $x$ on $D_0$ is injective, since $xd=0$ implies $(xE_0)d=0$. If the smaller first side still generated all of $V$ at $x$, its algebra would equal the larger $D_0$ by injectivity. The lifts of $G_*$ centralize the smaller algebra and belong to the larger one. Thus they would commute with one another. The projective image of a perfect group would be abelian and hence trivial, contradicting the choice of $G_*$. Take the first partition with proper intersection.

Apply Lemma~\ref{lem:cyclictest} to $D_0$ on $Y$ and to $E_0$ on $X$, stopping on the first failure. On success canonize $xE_0$ by $A^\times$ and $xD_0$ by $B^\times$, applying the units to $x$. The first change preserves $xD_0$ and the second preserves $xE_0$, so the two resulting spaces are fixed. Conjugation by the changes preserves full projection over the same labels. For transitions after the changes,
\begin{equation*}
                         x'E_0=U_0P,\qquad x'D_0=V_0 Q .
\end{equation*}
Thus the matrices belong to the stabilizers. The algebra inclusions follow from the definitions of $D_0,E_0$.
\end{proof}

\section{A common algebra with a fixed identity}

The intersection in \eqref{eq:firststage} is cyclic under each of the preserving algebras $D_*$ and $E_*$ defined below. Using $x$ itself as the identity would make the multiplication depend on the input. We construct an isomorphism from fixed data to avoid this dependence.

\begin{lemma}\label{lem:commonalgebra}
At a stage put $M_{\rm vec}=U_i\cap V_i$ and
\begin{equation*}
 D_*=\{d\in D_i:U_i d\subseteq U_i\},\qquad
 E_*=\{e\in E_i:V_i e\subseteq V_i\}.
\end{equation*}
There is a computable fixed algebra structure $M$ on $M_{\rm vec}$ in which $x$ is a unit. The right and left multiplications come from two surjective homomorphisms
\begin{equation*}
                 \pi_D:D_*\to M,\qquad \pi_E:E_*\to M^{\mathrm{op}}.
\end{equation*}
A stage transition becomes $x'=qxp$ with $p=\pi_D(P)$ and $q=\pi_E(Q)$ viewed in $M$. At a fixed label the choices are independent. Their kernel images are the full unit groups of $A'=\pi_D(A_i)$ and $B'=\pi_E(B_i)$, viewed as subalgebras of $M$. Each side normalizes its kernel algebra and its unit corrections lift to stage units.
\end{lemma}

\begin{proof}
Set $R=D_*|_{U_i}$. For $d\in D_i$, $xd\in U_i$ is equivalent to $U_i d\subseteq U_i$, since $U_i=xE_i$ and the algebras commute. Also $xd=0$ implies $U_i d=0$. The map $r\mapsto xr$ therefore identifies the regular right $R$-module with $M_{\rm vec}$. From $R,U_i,V_i$ alone compute a fixed such isomorphism $\phi$ by the module algorithms in Chapter~\ref{ch:algebras}. Relative to the first it has the form $\phi(r)=xtr$ for $t\in R^\times$, since a right regular automorphism is left multiplication by a unit.

Transport multiplication by $\phi$. Its identity $z=\phi(1)$ is fixed and $x$ corresponds to $t^{-1}$. Lift $t$ to a unit of $D_*$ by Lemma~\ref{lem:unitlift}. Then $zD_i=V_i$ and $zE_i=U_i$, since the lift preserves $U_i$ and commutes with $E_i$. Restriction to $U_i$ followed by $\phi$ gives $\pi_D$.

Every $e\in E_*$ acts on $M_{\rm vec}$, commuting with regular right multiplication. It acts by left multiplication by its value $ze$ at the identity. This gives $\pi_E$ with opposite multiplication. It is onto since $zE_i=U_i$, and $ze\in V_i$ is equivalent to $V_i e\subseteq V_i$ by $zD_i=V_i$.

The stage stabilizer matrices lie in $D_*^\times,E_*^\times$ respectively. Conjugate before projection and lift units through each surjection onto its image to obtain the kernel assertions. The stage choices are independent at a given pair $(\sigma,\tau)$. With the labels retained, the product on their displayed matrices is
\begin{equation}\label{eq:stageproduct}
                         (p,q)(p',q')=(pp',q'q).
\end{equation}
The construction does not require the tagged matrices to span $M$.
\end{proof}

\section{Restoring independence after a restriction}

While lifting through a quotient we shall impose temporary restrictions that can link the two sides. A proper subalgebra containing all surviving right matrices allows us to recover independent sides on a smaller common space. In the following lemma the original stage groups remain available.

\begin{lemma}\label{lem:stagecut}
Suppose the two parts have the sizes in \eqref{eq:firststage}. Let all current changes be by units of the stage kernels. Suppose every original transition label still admits a stage transition $x'=qxp$ with
\begin{equation*}
                       p\in L^\times,\qquad F1\subseteq L<M,
\end{equation*}
for a fixed proper unital subalgebra $L$. Then we can give a strict restriction using one exact request on at most $2s/3$ letters in dimension $m$, or establish a new stage with common dimension $\dim_F L$. The same holds for a condition on $q$. The remaining work is local.
\end{lemma}

\begin{proof}
Take $D'=\pi_D^{-1}(L)$ in $D_*$. In the original space $V'=xD'=xL$. A retained $P$ is a unit in $D'$ since $\pi_D(P^{\pm1})=p^{\pm1}$. Apply Lemma~\ref{lem:cyclictest} on $Y$ with $B,D'$. On failure use its restriction. On success take $b\in B^\times$ carrying $V'$ to a fixed representative $\widetilde V$. As $V'D_i=V_i$,
\begin{equation*}
                         \widetilde V D_i=V_i b .
\end{equation*}

Using only these fixed spaces solve for $b_0\in B^\times$ with $(\widetilde V D_i)b_0=V_i$. Existence follows from $b^{-1}$. Corollary~\ref{cor:subspaces} supplies a witness. To make the choice explicit take the representative of Lemma~\ref{lem:unitcoset} in the solution coset $B_{\rm fix}^\times b_0$, where
\begin{equation*}
               B_{\rm fix}=\{a\in B:(\widetilde V D_i)a\subseteq\widetilde V D_i\}.
\end{equation*}
Apply the combined correction $bb_0$ to $x$. It belongs to the kernel of $\cQ_i$ and hence preserves $U_i$ as well. The right matrix $p$ in a retained transition is unchanged. Now $V'=\widetilde V b_0$ is fixed. When $V'$ is already known to be fixed, the correction can be omitted.

In $M$ compute a fixed regular right module isomorphism $L\to V'=xL$. Its value $z'$ at $1$ equals $x\ell$ for a unit $\ell\in L^\times$. Hence the following algebras are fixed,
\begin{equation*}
             K=z'L(z')^{-1}=xLx^{-1},\qquad
             E'=\pi_E^{-1}(K^{\mathrm{op}}).
\end{equation*}
We have $xE'=Kx=xL=V'$. For a retained transition, $x'L=xL$ and $p\in L^\times$ imply $q xL=xL$, so $q\in K^\times$. Thus $Q\in(E')^\times$. Apply Lemma~\ref{lem:cyclictest} on $X$ with $A,E'$ and return its restriction on failure.

On success put $D_{i+1}=D'$, $E_{i+1}=E'$ and $U_{i+1}=V_{i+1}=V'$. Both stabilizers project fully by the tests, the first remaining full after the pure $B$-change by conjugation. We have
\begin{equation*}
                         V'E_i=U_i,\qquad V'D_i=V_i .
\end{equation*}
A right matrix preserving $V'$ therefore preserves $U_i$ by commutation with $E_i$, and a left matrix preserves $V_i$. This includes singular preserving elements of $A,B$. For $d\in D_*$, preservation into $V'$ is $L\pi_D(d)\subseteq L$, equivalent to $\pi_D(d)\in L$ since $1\in L$. For $e\in E_*$ it is $\pi_E(e)K\subseteq K$ in ordinary multiplication, equivalent to $\pi_E(e)\in K$. Thus the smaller algebras contain the new stabilizing matrices and the full kernel algebras.

All retained labels still have transitions by their $p,q$ conditions. We may now allow the two stabilizers independently. Since $x$ is a unit, the common space $xL$ has dimension $\dim_F L<\dim_F M$. For a condition on $q$ use the opposite algebra and interchange the original sides and tests.
\end{proof}

\begin{lemma}\label{lem:idealcut}
Let $J=\rad M$, $W=M/J$. For unital $D\Le W$ with $N_0=\rad D\ne0$ put
\begin{equation*}
                  L=\{z\in M:(W N_0)\bar z\subseteq W N_0\}.
\end{equation*}
Bars denote residues. The proper unital $L$ contains $J$. Units of $M$ whose residues normalize $D$ lie in $L^\times$.
\end{lemma}

\begin{proof}
Use the ideal argument of \citep[Lemma~16.5]{YCL}. If $I=W N_0$ were two-sided, semisimplicity of $W$ would give it a central identity $e$. Then $eN_0=N_0$, so $I N_0$ would be a left ideal containing $N_0$ and hence $I$. The converse inclusion follows from $N_0\subseteq I$ and the left ideal property. Iterating $I N_0=I$ contradicts nilpotence and $I\ne0$. Thus some right multiplication fails to preserve $I$. This proves properness, and the other algebra assertions follow directly. A normalizing residue $t$ satisfies $I t=W t(t^{-1}N_0 t)=I$, as does its inverse.
\end{proof}

\section{Choosing the first residue}

We first put the semisimple quotient $W$ itself in the role of the component space. Subgroups of the original tagged systems may depend on both label coordinates. Within a fixed label fiber the two choices will still be allowed independently.

\begin{proposition}\label{prop:firstresidue}
At a stage with $\dim_F M<m$ and the part sizes of \eqref{eq:firststage}, one can give a strict restriction, pass to a strictly smaller stage or choose a common value of $x\bmod J$ by stage units with a stabilizing stage lift over every label. In the last case every original transition label is retained. Only a strict restriction may use requests, within Definition~\ref{def:probes}. If $J=0$, the last outcome certifies fullness.
\end{proposition}

\begin{proof}
At a label in $H=X\times Y$ use all possible $\bar p$ on the right and $\bar q^{-1}$ on the left. By \eqref{eq:stageproduct} both tagged systems are groups with ordinary multiplication. The coefficient algebras start at $\overline{A'},\overline{B'}$. Their full unit groups are the kernels by Lemma~\ref{lem:unitlift}, and the lifts normalize them. For applications of Theorem~\ref{thm:component} use the three parts of Proposition~\ref{prop:normalization}, independently of the partition into $X,Y$.

At each iteration test both current coefficient algebras for semisimplicity. If one fails, apply Lemma~\ref{lem:idealcut} to that fixed algebra. Every retained transition has the corresponding $p$ or $q$ in $L^\times$ since the test applies also to the inverse. Apply Lemma~\ref{lem:stagecut} in the original stage. Otherwise use Theorem~\ref{thm:component} with input $\bar x$ and space all of $W$. Its dimension $\mu=\dim_F W\Le\dim_F M<m$ justifies even the single smaller restriction request. For a row orbit of size $t\Ge2$ take $b=t$ in Definition~\ref{def:probes}. The other bounds follow directly.

A strict label restriction applies to the input by retention of all original labels. For a side restriction use Lemma~\ref{lem:change}. Lift the identity-label correction through the original residue kernel and the stage kernel, with inversion on the left since the lift there is $\bar q^{-1}$. This changes the current vector by original stage units. Restrict the indicated system to the returned subgroup. For each returned generator matrix $T$ with new kernel algebra $A_1$ first take the fixed representative of $A_1^\times T$ from $A_1,A_1T$ by Lemma~\ref{lem:unitcoset}. Do the same on the left. This makes subsequent generator data independent of a particular witness. The systems remain independent over a fixed label and are contained in the initial ones. The covariance \eqref{eq:side} retains every original label. Such a step strictly lowers the sum of the coefficient dimensions.

For a full component each label admits a pair of current lifts jointly preserving $\bar x$ after kernel corrections. Both belong to the initial systems. Thus the original pure class of $\bar x$ is fixed by all labels and agrees across equivalent inputs by retention. Canonize this class under the original images of $A',B'$ by Lemma~\ref{lem:pure}, lift the witnesses and apply them on the original space. Conjugating the transitions preserves every label. Discard the temporary subgroups. When $J=0$ each label preserves the vector itself with these lifts, giving fullness of the original class. Strict dimension drops and the component bound give local work on success.
\end{proof}

\section{Aligning a higher residue}

Fixing a residue links the right and left corrections. Aligning the residue with the identity expresses this link as a congruence between coefficients. Continue at a stage with $\dim_F M<m$ and the part sizes of \eqref{eq:firststage}.

Let $r\Ge1$. Suppose the current $x\bmod J^r$ is common across equivalent inputs, obtained by stage units and admitting a stabilizing stage lift at every label. All original transition labels remain. A fixed linear section gives a lift $c\in M$, a unit by its invertible first residue. Use the coordinates
\begin{equation*}
                 u=c^{-1}x,\qquad q_c=c^{-1}qc,\qquad B_c=c^{-1}B'c .
\end{equation*}
Then $u\equiv1\bmod J^r$. Write $\Gamma$ for the group of tagged stage lifts with $q_c p\equiv1\bmod J^r$ acting by $u\mapsto q_c u p$ with the order of \eqref{eq:stageproduct}. Set
\begin{equation}\label{eq:joint}
      \cR=\{(a,b)\in A'\times B_c:a-b\in J^r\},\qquad
      C=\{\bar a:(a,b)\in\cR\}\Le W .
\end{equation}
The algebra $\cR$ uses ordinary multiplication in both coordinates. We give the lift construction in these coordinates, following \citep[Lemmas~16.2 and~16.3]{YCL}.

\begin{lemma}\label{lem:aligned}
The group $\Gamma$ projects onto $H$ and contains every current stage transition between aligned values. Its kernel matrices are $(a,b^{-1})$ for $(a,b)\in\cR^\times$. All first kernel residues in $C^\times$ occur. Lifts on permutation generators and the unit witnesses take polynomial time. Every $\bar p$ from $\Gamma$ normalizes $C$.
\end{lemma}

\begin{proof}
The congruence defines the stabilizer of $1$ in the quotient. The projection is full by hypothesis and both aligned endpoints are one there. The independent stage kernels and the congruence give exactly the stated pairs. Lemma~\ref{lem:unitlift} applied to the joint algebra in \eqref{eq:joint} gives every unit of $C$.

For any label take independent lifts $p_*,q_{c,*}$. For a preceding stage kernel pair $(a,b^{-1})$ solve
\begin{equation*}
                 b^{-1}a\equiv q_{c,*}^{-1}p_*^{-1}\pmod {J^r},
                 \qquad a\in(A')^\times,\quad b\in B_c^\times .
\end{equation*}
At this point the two units need not agree modulo $J^r$. Apply Lemma~\ref{lem:pure} at the vector $1$ in the quotient using the coefficient images for independent left and right multiplication. Lift the two units independently to the original stage. All solutions in a given label fiber differ by a kernel element of $\Gamma$.

Conjugation by a member of $\Gamma$ acts on the algebra of matching pairs by
\begin{equation*}
                    (a,b)\longmapsto(p^{-1}ap,q_c b q_c^{-1}).
\end{equation*}
This preserves both algebras and, by $q_c\equiv p^{-1}\bmod J^r$, the congruence. Thus it normalizes $C$ in $W$.
\end{proof}

\section{Two embeddings of the residue algebra}

The layer $J^r/J^{r+1}$ alone loses the identity. We retain it together with both coefficient actions, then factor out changes attainable by corrections of first residue one. Write
\begin{equation*}
         R_0=M/J^{r+1},\qquad I=J^r/J^{r+1},\qquad J_*=J/J^{r+1}.
\end{equation*}
Let $N_r$ be the preimage in $R_0$ of the intersection of the images of $A',B_c$ in $R_0/I$. Let $A_N,B_N$ be their respective images in $R_0$ intersected with $N_r$. Put
\begin{equation*}
               K_r=(A_N\cap J_*)+(B_N\cap J_*),\qquad Z_r=N_r/K_r .
\end{equation*}
Write $[z]_r$ for the image of $z$ in this quotient, also using a lift to $M$ as the argument.

\begin{lemma}\label{lem:twoembeddings}
The algebra $Z_r$ has two unital embeddings $j_L,j_R$ of $C$, induced by $B_N,A_N$ respectively, with a common left inverse $\pi:Z_r\to C$. We have
\begin{equation}\label{eq:layerdim}
           \dim_F C\Le\dim_F Z_r\Le\dim_F C+\dim_F I\Le\dim_F M.
\end{equation}
There is a genuine linear right action $T_g$ of $\Gamma$ with
\begin{equation}\label{eq:layeraction}
 \begin{aligned}
       {}[z]_r T_g&=[q_c z p]_r,\qquad \alpha_g(a)=\bar p^{-1}a\bar p,\\
       \pi(v T_g)&=\alpha_g(\pi(v)),\\
       \bigl(j_L(b)vj_R(a)\bigr)T_g
          &=j_L(\alpha_g(b))(v T_g)j_R(\alpha_g(a)),
 \end{aligned}
\end{equation}
for $v\in Z_r$ and $a,b\in C$. A kernel element of first residue $a$ acts by $v\mapsto j_L(a^{-1})v j_R(a)$.
\end{lemma}

\begin{proof}
We have $N_r=A_N+I=B_N+I$. Since $I J_*=J_* I=0$, both summands in $K_r$ are two-sided ideals in $N_r$. Multiplying an element of $A_N\cap J_*$ on either side by $n=a+z$ with $a\in A_N$, $z\in I$ uses only the $a$ term.

The first residue of $N_r$ is exactly $C$. Lifts of a common element in $R_0/I$ to both coefficients agree modulo $J^r$, and each such pair gives an element of the intersection. Both $A_N,B_N$ map onto $C$ and their zero-residue elements vanish in $Z_r$. Thus their images give the embeddings and the kernel of the reduction $\pi$ is the image of $I$. This proves \eqref{eq:layerdim} since $C\Le W$ and $I$ is a quotient of a subspace of $J$.

Modulo $I$ the map $z\mapsto q_c z p$ is conjugation by $p$. It preserves the intersection of the coefficient images by Lemma~\ref{lem:aligned}. On $A_N\cap J_*$ one may replace $q_c$ by $p^{-1}$ because their difference lies in $I$. On $B_N\cap J_*$ one may replace $p$ by $q_c^{-1}$. Both ideals are preserved, with equality by the inverse maps. The product law gives a genuine action. For lifts of the coefficients we have
\begin{equation*}
                  q_c b z a p=(q_c b q_c^{-1})(q_c z p)(p^{-1}a p).
\end{equation*}
Here the outer factors reduce through their own embeddings with the same $\alpha_g$. This proves \eqref{eq:layeraction}. A kernel pair has coefficients in $A_N,B_N$ with matching first residues, giving the kernel formula. The two embeddings can differ and $[1]_r T_g$ can move.
\end{proof}

\begin{lemma}\label{lem:layercorrection}
For $u,u'\equiv1\bmod J^r$ and $g\in\Gamma$, the equality $[u]_r T_g=[u']_r$ holds precisely when one can append to $g$ a kernel element of first residue one so that the corrected matrices satisfy $q_c u p\equiv u'\bmod J^{r+1}$. The correction can be found in polynomial time.
\end{lemma}

\begin{proof}
In $R_0$ put $\delta=q_c u p-1\in I$. Under the equality in $Z_r$ solve linear equations for
\begin{equation*}
            \eta=u'-q_c u p=a_0-b_0\in I\cap K_r,\qquad
              a_0\in A_N\cap J_*,\quad b_0\in B_N\cap J_*.
\end{equation*}
The terms $a_0,b_0$ need not individually belong to $I$. The annihilations $I J_*=J_* I=0$ give
\begin{equation*}
           (1+\delta)(1+a_0)=1+\delta+a_0=(1+b_0)(1+\delta+\eta).
\end{equation*}
Lift $a_0,b_0$ to $A',B_c$. They have zero first residue and agree modulo $J^r$, so their sums with $1$ lift as a pair in $\cR^\times$ of first residue one. The appended kernel member multiplies the value on the left by $(1+b_0)^{-1}$ and on the right by $1+a_0$, giving $u'$ in $R_0$. Conversely the kernel formula of Lemma~\ref{lem:twoembeddings} makes every such correction trivial on $Z_r$.
\end{proof}

\section{Realizing the layer by matrices}

The component calculation allows independent choices of matrices on the two sides. We must be able to recover a single common residue from such a choice. Maintain a fixed subgroup $\Gamma_0\Le\Gamma$ projecting onto $H$, with lifts specified on generators. It must retain all original labels between equivalent current inputs. Its kernel consists of exactly the kernel elements of $\Gamma$ of first residue in $C_0^\times$, for a fixed unital $C_0\Le C$ normalized by the $\bar p$ of $\Gamma_0$. Start with $\Gamma,C$. Every such subgroup contains all corrections of Lemma~\ref{lem:layercorrection}.

\begin{lemma}\label{lem:faithful}
Suppose $C,C_0$ are semisimple. In a common matrix algebra one can construct a faithful algebra representation $a\mapsto R_a$ of $C$, a linear injection $\lambda$ of $Z_r$ and a representation $S_g$ of $\Gamma$ satisfying
\begin{equation}\label{eq:faithful}
 \begin{aligned}
      R_b\lambda(v)R_a&=\lambda(j_L(b)vj_R(a)),\\
      S_g^{-1}\lambda(v)S_g&=\lambda(vT_g),\qquad
      S_g^{-1}R_aS_g=R_{\alpha_g(a)} .
 \end{aligned}
\end{equation}
A kernel element with first residue $a$ maps to $R_a$. Use $\lambda(Z_r)$ as component space. Both tagged systems are the image of $\Gamma_0$ by $g\mapsto(h,S_g)$ with its label $h$. For aligned endpoints $u,u'$ the component admits a transition by independent choices from $\lambda([u]_r)$ to $\lambda([u']_r)$ exactly for the labels giving a transition in $\Gamma_0$ modulo $J^{r+1}$.
\end{lemma}

\begin{proof}
Use the balanced tensor product of \citep[Lemma~16.6]{YCL}. Take $P_0=W$ as a right $C$-module and $Q_0=W\otimes_C Z_r$ with balancing through $j_L$. Use right multiplication $R_a$ on both summands of $P_0\oplus Q_0$, through $j_R$ on $Z_r$. It is faithful on $P_0$. Let $\lambda(v)$ take $l\in P_0$ to $l\otimes v$ and vanish on $Q_0$. The inclusion $C\hookrightarrow W$ splits as right $C$-modules by semisimplicity. Tensoring a retraction sends $1\otimes v$ back to $v$, proving injectivity. The first identity is balancing,
\begin{equation*}
                         lb\otimes v j_R(a)=l\otimes j_L(b)vj_R(a).
\end{equation*}
Define $S_g$ on the two summands by
\begin{equation*}
            l\longmapsto l\bar p,\qquad
            l\otimes v\longmapsto l\bar p\otimes(vT_g).
\end{equation*}
Since $(lb)\bar p=(l\bar p)\alpha_g(b)$, equation \eqref{eq:layeraction} makes this well defined. The pair law and the action $T$ give a representation. Applying the inverse on $P_0$, then $\lambda(v)$ and then the forward action on $Q_0$ gives the second identity of \eqref{eq:faithful}. Its last identity follows from the right coefficient rule. For a kernel element,
\begin{equation*}
                   la\otimes j_L(a^{-1})v j_R(a)=l\otimes v j_R(a).
\end{equation*}

Thus for a lift $g\in\Gamma_0$ over $h$ the matrices in that fiber are exactly $R_a S_g$ with $a\in C_0^\times$. The summand $P_0$ distinguishes first residues even when the action on $Z_r$ has a kernel. Use the full endomorphism algebra as ambient algebra with both coefficients $R(C_0)$. The stability conditions follow from \eqref{eq:faithful}. The component dimension $\dim_F Z_r$ is at least $\dim_F C_0$ by \eqref{eq:layerdim}. All tensor spaces, quotient coordinates and matrices can be computed in polynomial dimensions by linear algebra.

For $a,b\in C_0^\times$ the independent choice equation is
\begin{equation*}
              (R_b S_g)^{-1}\lambda([u]_r) R_a S_g=\lambda([u']_r).
\end{equation*}
Use \eqref{eq:faithful} and injectivity, then apply $\pi$. Both endpoints reduce to one, so
\begin{equation*}
                        \bar p^{-1} b^{-1}a\bar p=1 .
\end{equation*}
Hence $a=b$. Realize the common residue by a joint kernel lift through $\cR^\times$ using Lemma~\ref{lem:aligned}. It belongs to $\Gamma_0$. Precede $g$ by this lift and then use Lemma~\ref{lem:layercorrection} inside $\Gamma_0$ to obtain the required congruence. Conversely an actual transition in $\Gamma_0$ gives the independent equation with a common matrix. No equality of the original two coefficient lifts is required.
\end{proof}

\begin{proposition}\label{prop:advancelayer}
In local work, with requests as in Definition~\ref{def:probes} only on return of a strict restriction, we can give such a restriction, pass to a strictly smaller stage, or obtain the alignment hypotheses at $r+1$. These choices are invariant on equivalent inputs and all original transition labels survive the changes of vector.
\end{proposition}

\begin{proof}
If $C_0$ has nonzero radical, apply Lemma~\ref{lem:idealcut} inside $W$. Every retained $p$ lies in $L^\times$. Moreover $xL=cL$ since $u\equiv1\bmod J^r$ and $J\subseteq L$. Use Lemma~\ref{lem:stagecut}. This includes a failure of semisimplicity for $C$ at the start.

Otherwise $C,C_0$ are semisimple. Apply Theorem~\ref{thm:component} with the two identical systems of Lemma~\ref{lem:faithful} and input $t=\lambda([u]_r)$. Every actual transition belongs to this component with the same label. A strict label restriction applies directly. By \eqref{eq:layerdim} the dimension $\mu=\dim_F Z_r\Le\dim_F M<m$ meets even the strict decrease requirement.

Suppose the answer on either side is a coset $Y(t)=y_t\Pi'$ with identity-label matrix $y_t=R_a$. Take a joint kernel lift $g_t$ of first residue $a$ by Lemma~\ref{lem:aligned}. It belongs to $\Gamma_0$. Apply it on both sides, changing $u$ to $q_{c,t}u p_t$ with the corresponding pure changes on the original space. The new component vector is $\lambda([u]_r T_{g_t})$. This simultaneous update can differ from changing just one side of $t$ by $R_a$.

For an actual transition $g$ to the other input the new transition is $g_t^{-1}g g_{t'}$. Its matrix is the same in both component systems. Including the tags, \eqref{eq:side} gives
\begin{equation*}
                       y_t^{-1}(h,S_g)y_{t'}\in\Pi'.
\end{equation*}
Write $A_1$ for the kernel algebra returned on the selected side and keep
\begin{equation*}
       \Gamma_1=\{g\in\Gamma_0:(h,S_g)\in\Pi'\},\qquad
       C_1=\{a\in C_0:R_a\in A_1\}.
\end{equation*}

This preimage projects onto $H$ since $\Pi'$ lies inside the tagged image and projects onto $H$. Its kernel consists precisely of the kernel members of $\Gamma$ with first residue in $C_1^\times$. In particular it contains every first-residue-one correction. Faithfulness and the last conjugation equation in \eqref{eq:faithful} give normalization of $C_1$ and strict decrease of its dimension.

For each generator first choose the fixed representative of its returned fiber by Lemma~\ref{lem:unitcoset} and divide this representative on the right by the stored $S_g$ over that label. Read the resulting $R_b$ on $1\in W$ and precede $g$ by a joint kernel lift of $b$ computed deterministically in the fixed coordinates. Thus the new generator lifts can be obtained using only fixed target data. The same lifting operation gives $g_t$ for the current input. The updated $u$ remains one modulo $J^r$. Repeat with $\Gamma_1,C_1$.

If the component is full, Lemma~\ref{lem:faithful} gives a stabilizing lift at every label modulo $J^{r+1}$. Undo the alignment to obtain this assertion for $x$. The pure stage class in $M/J^{r+1}$ is fixed by all labels and common across equivalent inputs by retention. Canonize it under the original $A',B'$ images, lift the units and apply them on the original space. This gives a common value and preserves all labels by conjugating transitions with the two changes. Discard the temporary restrictions. The new value need not reduce to the previous representative. At the next layer start again with the independent systems and this new common value.

Every temporary restriction strictly lowers $\dim_F C_0$. The spaces have polynomial dimension, and successful iterations need no recursive requests. This proves the cost bound.
\end{proof}

\section{From a restriction to a canonical vector}

We can now describe the complete algorithm. There are two distinct uses of smaller problems. A calculation on a smaller vector space may suggest a restriction on the labels. Once we have this restriction, we continue on the original space with all the original coefficients and a smaller group.

\begin{proposition}\label{prop:unitrestriction}
For a nontrivial normalized group there is a deterministic restriction procedure within the local bound and request allowances of Definition~\ref{def:probes}.
\end{proposition}

\begin{proof}
The zero vector is full. Use Lemma~\ref{lem:initialstage} to get an answer or a proper intersection. Apply Proposition~\ref{prop:firstresidue} and then Proposition~\ref{prop:advancelayer} at successive nonzero radical powers. Restart at a new stage whenever Lemma~\ref{lem:stagecut} applies. Once a power vanishes, the congruence is equality in $M$, so every label admits an actual stabilizing lift. All vector changes were by original units, giving fullness at the input. Every strict restriction is covariant there since every original label between equivalent inputs has survived.

There are at most $m$ strict stage decreases. At a stage the first residue requires at most $2m$ coefficient decreases. Nilpotence and strict decrease give at most $m+1$ radical powers before zero. Each layer has at most $m$ temporary decreases. Only a terminating strict restriction can require recursive requests. The cyclic space tests use at most one exact request on at most $2s/3$ letters in dimension $m$.

A component uses a single strictly smaller restriction only for immediate return. Its requests at row orbit size $t\Ge2$ satisfy $\mu/\sqrt t\Le m/t^{1/16}$ and their number is at most $t^2$. The large-level and small-root bounds apply directly. We charge all dimensions over the field of this call. Thus cases~\ref{case:component1}--\ref{case:component4} give (i), (ii), (ii) and (iii) of Definition~\ref{def:probes}, respectively, with one common absolute $c$.
\end{proof}

\begin{lemma}\label{lem:unitsearch}
The restriction procedure gives a terminating exact vector algorithm for any $H\Le S_s$. The target is constant on each orbit for the given fixed data, and the algorithm recovers all its labels.
\end{lemma}

\begin{proof}
Use the ordered letters for fixed presentations of groups and cosets by Lemma~\ref{lem:presentation} and reduced bases for linear spaces. Evaluate lifts of generator words by straight-line programs. Scalar choices give the same action on unit classes in an ordinary vector problem. When needed normalize a lift by scaling its first nonzero entry to one. For whole unit cosets use Lemma~\ref{lem:pure}. The inherited forest, action coordinates and any row conversion must be common to inputs compared under the same subgroup.

For dimension zero or vector zero return zero and all labels. For a trivial group take the pure representative. Otherwise normalize by Proposition~\ref{prop:normalization}. For the resulting subgroup $K$ take all left cosets $gK$, moving first by $g$ and then solving under the same $K$. If $K=H$ go directly to the normalized procedure. For a row requiring conversion move the row first and convert on $K$, using Lemma~\ref{lem:decode} to recover the original class.

In the normalized calculation use Proposition~\ref{prop:unitrestriction}. A same-group request for a smaller restriction invokes only that procedure and returns its answer directly. Solve other recursive requests exactly. On a known nonfull instance an exact transporter to its canonical unit class supplies a strict restriction since the transporter is proper and has the required covariance.

On a full answer at the enclosing exact problem use the pure representative and all labels. On $C(x)=gL$ continue once on the enclosing original instance, moving by $g$ and using $L$ with its inherited lifts. Retain the original field, dimension and coefficient algebras even if the restriction came at the end of a chain of smaller dimensions. Take the returned target and multiply the returned labels on the left by $g$.

All submitted subgroups on the same letters, including $L$, inherit the forest as a cut. An unchanged normalized group retains its normalization. Only a drop in the number of letters starts a fresh forest. Each nonlocal descent strictly decreases the lexicographic measure
\begin{equation*}
             \bigl(s,|H|,m[F:F_{\rm initial}]\bigr).
\end{equation*}
Nonidentity enumerated splits and continuations decrease the order on the same letters. Same-group requests decrease the charged dimension. Conversions on a translated row terminate locally before the vector request and do not normalize the same group again.

For correctness use induction on this measure. In a continuation, moving the input by $h$ changes $C(x)$ to $h^{-1}gL$, leaving $L$ unchanged. The two continuation inputs are therefore equivalent under $L$ with the same fixed data. The targets coincide by induction. If $g_*\in gL$ attains this target and $k$ attains its unit class, then $kg_*^{-1}$ stabilizes $[x]$. Hence by \eqref{eq:unitrestriction}
\begin{equation*}
                           (kg_*^{-1})C(x)=C(x),
\end{equation*}
so $k\in gL$. The one continuation recovers every label, as in Lemma~\ref{lem:restart}.

At a split compare pure representatives of the recovered targets in the original coordinates. A branch $gK$ at a moved input corresponds to $hgK$ at the old one. A branch able to reach the selected minimum lies in the same $K$-orbit as a winning branch, hence returns that minimum. Lemma~\ref{lem:branches} combines all ties. This applies also after row conversion since Lemma~\ref{lem:decode} recovers the original class and its entire label set.

The union is a transporter for an action, hence a coset. Given a member $w$ multiply the union on the right by $w^{-1}$ and generate the resulting source subgroup by the branch subgroups and translated representatives. Compression on the original letters retains any action kernel. Recover the units for any requested attaining label by Lemma~\ref{lem:pure} on the original instance.
\end{proof}

\section{The total cost}

The continuation keeps the original dimension even alongside many exact requests. We count these as siblings in a tree, so the weight of a continuation can be bounded independently of their number.

\begin{lemma}\label{lem:unitcount}
For initial $s_0,m_0\Ge1$ and field $F_0$, the exact search visits at most $2^{O(s_0)}m_0^{O(1)}$ instances, including restriction calculations. The charged dimension over $F_0$ at every positive-dimensional visit is at most $M_*=m_0 2^{4cs_0}$ for the constant in Definition~\ref{def:probes}.
\end{lemma}

\begin{proof}
We adapt the count of \citep[Lemma~13.14]{YCL}. Keep one child per coset at each nonidentity normalization. Contract a chain of single smaller restrictions into its enclosing calculation. Attach its exact requests and the possible original continuation as siblings. The request bounds remain valid relative to the initial dimension of the chain because intervening dimensions can only decrease. No intermediate restriction gets a continuation.

On a path let $s_j$ be the letter counts at which fresh forests start, including $s_0$, and write $b_e$ for the parameter on an edge to an exact request on unchanged letters. Each new forest has at most three quarters as many letters as its predecessor. Relative extension degrees multiply, so a positive-dimensional visit satisfies
\begin{equation*}
            \sum_j s_j\Le 4s_0,\qquad
            1\Le m[F:F_0]
                 \Le \frac{m_0 2^{c\sum_j s_j}}{\prod_e b_e^{1/16}}
                 \Le M_*.
\end{equation*}
Consequently $\sum_e\log b_e\Le16\log M_*$. Each contracted chain has length at most $M_*$ by strict decrease of a positive integer. For a translated row request admitting positive dimension one may charge a locally answered terminal branch as dimension one over the caller's field. Where no positive dimension fits, handle the row locally, including its at most $2^{O(s)}$ normalized translates.

On any fixed set of $s_j$ letters there are at most $10s_j$ strict subgroup inclusions by \citep[Proposition~4.27]{YCL}. Thus at most $40s_0$ strict continuations and nonidentity normalization steps occur on a path. By Proposition~\ref{prop:normalization} the logarithms of all enumerated indices sum to $O(s_0)$ irrespective of the indices at cuts. Since $b_e\Ge2$ there are at most $16\log M_*$ exact request edges on unchanged letters. There are at most $4s_0$ degree drops. The contracted depth is $O(s_0+\log M_*)$.

Give the root weight one and divide equally among the children at a normalization. When both a continuation and requests occur, give half to the continuation and half to the requests. When only one kind occurs give it the whole weight. Divide the request weight equally among requests. The logarithm of the reciprocal weight at a leaf is bounded by the depth plus
\begin{equation*}
              O\Bigl(\sum_j s_j\Bigr)+c\sum_e\log b_e+c\sum_j s_j .
\end{equation*}
The three terms pay for normalization, requests on unchanged letters and requests on fewer letters. A continuation costs at most one bit even with many siblings. The weights at the leaves sum to one, so there are at most $2^{O(s_0+\log M_*)}$ leaves. Multiply by one plus the depth and then by $1+M_*$ to restore the contracted chains. This gives the bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:twounits}]
Lemma~\ref{lem:unitsearch} gives the algorithm and its correctness. Handle trivial groups, zero dimensions and the empty letter set directly. For the remaining cases use Lemma~\ref{lem:unitcount}. We give the representation bound explicitly as in \citep[Lemma~13.5 and Proposition~13.15]{YCL}.

At extensions use fresh prime-field coordinates. Products of an extension basis over the old field with the old prime-field basis give a new basis, with structure constants by multiplication. One may return to a power basis in time polynomial in the absolute degree and characteristic. The absolute degree is at most $M_*$ times the initial one, and the characteristic never changes.

Transmit a vector and bases in the actual requested space, at most $m^2$ matrices per algebra in dimension $m$. Use compressed permutation generators with a lift per generator and a forest of linear size. Evaluate word circuits before passing the matrices. Return the vector, compressed coset and requested witnesses. Keep larger tensor, operator and row representations, coordinate changes and recovery data at the caller. In particular when a row is converted after normalization, the conversion is local on each translate and only the converted space is sent.

Thus the bit length of each ordinary input and reply is polynomial in $M_*,s_0$ and the original size with an absolute exponent. A child's size is bounded directly in these quantities, independently of the lengths of its parent's temporary representations. Since $m_0\Le N$, the local work per visit, including witness recovery, is $2^{O(s_0)}N^{O(1)}$ in the original data. Summing over the visits proves the theorem.
\end{proof}

\begin{corollary}\label{cor:commonsubspace}
Let $H\Le S_s$ act projectively on a finite dimensional $F$-space $V$ with a commuting unital algebra $C\Le\End_F(V)$. For a subspace $U$ put $[U]_C=\{Uc:c\in C^\times\}$. In deterministic $2^{O(s)}N^{O(1)}$ bit operations one can choose an actual subspace $U^0$ constant on the orbit of $U$ under the labels and units, find $h,c$ with $U\rho(h)c=U^0$ and return the full coset
\begin{equation*}
                         \{k\in H:[U\rho(k)]_C=[U^0]_C\}.
\end{equation*}
A common unit is recoverable for each successful label and specified lift.
\end{corollary}

\begin{proof}
For rank zero use all labels and the identity witnesses. Otherwise take a row basis $X$ of rank $r$ and apply Theorem~\ref{thm:twounits} to the single vector $X$ in the space of $r$ by $\dim_F V$ matrices with transitions
\begin{equation*}
                    X\longmapsto L X\rho(h)c,\qquad
                    L\in\GL_r(F),\quad c\in C^\times .
\end{equation*}
The opposite full matrix algebra acts on the left, commuting with the right coefficients and row action. Its units absorb the initial basis choice. The returned matrix has rank $r$ and its row space is constant on the required orbit. Equality of the row spaces for a given $h,c$ is equivalent to the matrix equation for some $L$, so the label set and witnesses are exact. The dimension $r\dim_F V$ is used only on entry.
\end{proof}

\addtocontents{toc}{\protect\NextContentsPage}
\part{Subspaces at fixed positions}
\chapter{Subspaces at fixed positions}\label{ch:cyclic}

A direct product can act at many positions without permuting their names. Even then its subgroup need not allow a change at a single position. For instance the diagonal subgroup of two equal groups requires the same change in both. We retain the actual subgroup in the answer, even when we can choose an image by computing with smaller spaces or quotients.

\section{The two subspace problems}

The next three chapters treat named positions as in \citep[Definition~19.1]{YCL}. A single vector can generate a subspace of large rank. Stacking its basis would multiply the ambient dimension by that rank. We will bound the sum of these products over smaller ordinary problems by the prime dimension of the original space.

\begin{definition}\label{def:namedlabels}
Let $P$ be a solvable permutation group on an ordered domain $\Omega$. Let $G_1,\ldots,G_s$ be individually listed groups, represented by their regular permutations. We are given joint generators for
\begin{equation*}
                        H\Le P\times\prod_{i=1}^s G_i .
\end{equation*}
The positions have fixed names. A label is an element of $H$. Give an explicit finite field $F$ of characteristic $p$, a space $V$ over $F$ and a projective right action of $H$ on $V$ by generator lifts. On a nonzero space write
\begin{equation*}
            \rho(1)=1,\qquad
            \rho(g)\rho(h)=\omega(g,h)\rho(gh),\qquad \omega(g,h)\in F^\times .
\end{equation*}
Only $H$ needs an action. The size counts the individual lists, the domains, the field degrees, the matrices and $p$ at value. The \emph{prime dimension} is $m=\dim_{\F_p} V$.
\end{definition}

In the \emph{cyclic problem} also give a unital algebra $C\Le\End_F(V)$ commuting elementwise with the lifts. The input $x\in V$ represents the cyclic subspace $X=xC$. The action $X^g=X\rho(g)$ is genuine. Choose a canonical image $X^*$ for this action, with the entire transporter
\begin{equation*}
                  T_H(X,X^*)=\{g\in H:X^g=X^*\}=H_X h_0=h_0 H_{X^*}.
\end{equation*}
Return also a generator $x^*$ depending only on $X^*$ and the fixed data, with $c_0\in C^\times$ such that $x\rho(h_0)c_0=x^*$ for the lift used. In particular the chosen generator must be constant under changes $x\mapsto x\rho(g)c$, $c\in C^\times$.

In the \emph{ordinary problem} choose a canonical image of a subspace under $H$ with all transporting labels. There is no extra motion by units. At the zero subspace return the whole label group. On a zero space use the unique linear map and the trivial unit group.

\begin{definition}\label{def:named}
At \emph{named matrix positions} the listed groups are faithful matrix groups $G_i\Le\GL_{a_i}(q_i)$, $a_i\Ge1$, with $q_i$ powers of $p$. Omit trivial zero-dimensional positions. Put
\begin{equation}\label{eq:namedweights}
       w_i=a_i\lceil\log q_i\rceil,\qquad W=\sum_i w_i,\qquad
       \mathfrak r\Ge\max\bigl(\{3,\lceil\log(s+2)\rceil\}
                              \cup\{w_i:1\Le i\Le s\}\bigr).
\end{equation}
Take an integer $\mathfrak r$, say the least allowed. The empty product has $W=0$. Auxiliary representations may have central kernels where specified. Labels still belong to the actual subgroup.
\end{definition}

\begin{theorem}
At named matrix positions\label{thm:named} cyclic and ordinary problems have deterministic bit cost
\begin{equation*}
                            2^{O(W+\mathfrak r^2)}N^{O(1)} .
\end{equation*}
The answers include one transporter and generators for both stabilizers, and in the cyclic case the fixed generator and a correcting unit.
\end{theorem}

The proof ends in Chapter~\ref{ch:widths}. For comparison, enumerating the joint image on all the listed positions by the bound $|\GL_{a_i}(q_i)|\Le q_i^{a_i^2}$ would allow an exponent of order $\mathfrak r W$.

\section{Changing coordinates and labels}

Use the presentations of Lemma~\ref{lem:presentation} and reduced bases in fixed coordinate order, transposing first for column spaces. Compute generator matrices by membership programs, dividing a projective matrix by its first nonzero entry when needed. Decompositions and sections may depend on a target already chosen. They must be independent of the temporary transporter to that target.

\begin{lemma}\label{lem:cycliccoordinates}
A cyclic image subspace and one attaining label suffice to choose its generator and recover a correcting unit in polynomial time. The same holds in invariant subquotients for the coefficients and lifts. After choosing an intermediate cyclic target, one may keep its whole label stabilizer even when its different elements require different correcting units.
\end{lemma}

\begin{proof}
For a cyclic target $T$ put $J=\rad C$. Decompose $T/TJ$ over $C/J$. On a block $\Mat_e(K)$ use arrays with $z$ rows and $e$ columns, acted on by right multiplication. A generator has column span $K^z$, so $z\Le e$. Choose $[I_z\ 0]$ in each block, and lift by a fixed linear section to $t\in T$. The equality $T=tC+TJ$ implies $T=tC+TJ^j$ for every $j\Ge1$ by substitution. Nilpotence gives $T=tC$.

By Lemma~\ref{lem:unitlift} the generators of $T$ are exactly $tC^\times$. From $X\rho(h_0)=T$ find $c_0$ with $x\rho(h_0)c_0=t$. For an image algebra first compute the unit there and lift it through the algebra epimorphism. A scalar change on the label lift is absorbed by the inverse scalar on the unit.

In positive dimension use the multiplication on $H\times C^\times$ given by
\begin{equation}\label{eq:correctedpair}
                   (g,c)(h,d)=(gh,\omega(g,h)cd).
\end{equation}
Associativity of the lifts gives the scalar identity for this group law. It acts by $x\mapsto x\rho(g)c$. The stabilizer of $t$ projects onto $H_T$ by the unit calculation and its kernel consists of the units in $1+\{b\in C:tb=0\}$. Keep the projected subgroup and recompute corrections as needed. The corrections need not form a homomorphism.
\end{proof}

\begin{lemma}\label{lem:stack}
An ordinary problem of rank $k>0$ in prime dimension $m$ needs one cyclic problem of prime dimension $km$ with the same labels. Both the image and all transporting labels are recovered from the answer.
\end{lemma}

\begin{proof}
As in \citep[Lemma~19.3]{YCL} put a row basis of the subspace $Z$ in $V^{\oplus k}$, using the same lift on every copy and the full matrix algebra on the copies to take linear combinations of the rows. This algebra commutes with the lifts and the cyclic subspace is exactly $Z^{\oplus k}$, independently of the basis. Projection to the first copy recovers $Z$ and commutes with the labels.
\end{proof}

\begin{lemma}\label{lem:changecover}
Let $L$ act through a supplied epimorphism $\pi:L\to L'$ and let $\alpha:\widetilde L\to L'$ be a second epimorphism, all in permutation presentations. An image and full transporter under $D\Le L$ can be obtained by pulling the action of $\pi(D)$ back to $\widetilde D=\alpha^{-1}(\pi(D))$. The transfer uses polynomial time apart from this call and preserves the dimension for points and subspaces.
\end{lemma}

\begin{proof}
The reachable points coincide, and for each $x,y$,
\begin{equation*}
              T_D(x,y)=(\pi|_D)^{-1}\bigl(\alpha(T_{\widetilde D}(x,y))\bigr).
\end{equation*}
Every image label lifts to $\widetilde D$ and all lifts give the same action. Project the answer and take all preimages in $D$. Lemma~\ref{lem:presentation} applies since every preimage here is for a subgroup of the known image or its coset. The canonical choice may depend on the fixed cover and $D$. Only $\widetilde D$ needs to act in the new calculation.
\end{proof}

\section{Tables with few permutations of the rows}

We will use small permutation images on some lists of subspaces. The objects in the rows can have much larger orbits. A full answer in the stabilizer of one row permits us to perform all the row calculations before enumerating any permutations of the list.

\begin{lemma}\label{lem:namedcosets}
For $A,B\Le H$ and $z\in H$ we can canonize $Az$ under right translation by $B$, with all transporting elements of $B$, in polynomial time in the data of Definition~\ref{def:namedlabels}.
\end{lemma}

\begin{proof}
Use the right action $(a,b):z\mapsto a^{-1}zb$ of $A\times B$. At position $i$ enumerate the image of the current subgroup in $G_i^2$, of size at most $|G_i|^2$. Choose the least reachable coordinate, apply a joint lift to all coordinates and retain the full preimage of its stabilizer. By Lemma~\ref{lem:fiber} we pay a sum of local enumeration costs.

For the last coordinate $f\in P$ write $a,b$ for the projected permutations. The graph moves to
\begin{equation*}
                  \{(\omega^a,(\omega^f)^b):\omega\in\Omega\},
\end{equation*}
the graph of $a^{-1}fb$. The actual remaining image in $P^2$ is solvable. Apply Theorem~\ref{thm:solvable} to the binary indicator vector on $\Omega^2$ and pull back the full pair transporter with the kernel of the projection.

For the resulting $c\in AzB$ take $Ac$. Changing the representative $z$ preserves the pair orbit. A label $b\in B$ carries $Az$ to $Ac$ precisely when $a^{-1}zb=c$ for some $a\in A$. Project the whole pair answer to $B$.
\end{proof}

\begin{lemma}\label{lem:namedtable}
Suppose $L\Le H$ acts on an explicit row set and transports objects with their row names by a genuine action. A table has one object per row. Assume a given label can be applied in polynomial time, standard named objects have fixed comparable encodings and the row permutation image has order at most $D$. The objects may be classes if the action respects the equivalence. After one full canonical answer per source row in a reference row stabilizer, one can canonize the table with all its transporters in time polynomial in $D$, the explicit data and the row answers.
\end{lemma}

\begin{proof}
In each orbit fix a reference row and a canonical procedure for its stabilizer. Move each named object there and apply this procedure. For a standard named target $a$, total transporter $h$ and final stabilizer $L_a$, Lemma~\ref{lem:encode} gives the faithful record with tag $(a,L_a)$ and coset $L_a h^{-1}$. Movement preserves the tag and right translates the coset. The first row transporter has no effect on the code.

Enumerate the attainable row permutations with one actual lift each. In the kernel on rows process the moved records in fixed row order by Lemma~\ref{lem:namedcosets}, restricting each time to the target stabilizer in the current subgroup. The left subgroup of each record stays fixed. Use the same kernel procedure across branches and combine all ties by Lemma~\ref{lem:branches}. Decode the records or apply a winning transporter to the original table. Each row calculation is used for all row permutations.
\end{proof}

\section{Decomposing a subspace}

A cyclic subspace can have large dimension even though we specify it by just one vector. We will reduce it to ordinary problems with a bound on the sum of the products of rank and prime dimension. First we develop the affine and ordinary reductions used in that argument.

\begin{definition}\label{def:charge}
For a space of dimension $n$ over $K$ of characteristic $p$ put $m=n[K:\F_p]$. Charge $m$ for a cyclic problem, $km$ for an ordinary subspace of rank $k$ and $m$ for a point of a genuine affine action. An \emph{irreducible ordinary request} is on a nonzero space with no proper nonzero subspace over the current field invariant under all projective lifts. A zero charge needs no request. Count every call, including different branches. Each call asks for a canonical image and all transporting labels in the current subgroup.
\end{definition}

\begin{lemma}\label{lem:namedaffine}
Under Definition~\ref{def:namedlabels} an affine point reduces to irreducible ordinary requests without increasing total charge. Only lines on simple genuine linear modules are needed. All other work is polynomial.
\end{lemma}

\begin{proof}
Use prime coordinates and write the action as $v^g=vR_g+f(g)$ as in \eqref{eq:affine}. Take a submodule $T$ for the linear part with simple quotient. Canonize the quotient point first and apply a successful label to the whole vector. If $z$ is a fixed section value of the chosen quotient target, the moved point is $z+w$ with $w\in T$. Its quotient stabilizer acts on $T$ by
\begin{equation*}
                     w\longmapsto wR_g+zR_g+f(g)-z .
\end{equation*}
The offset belongs to $T$ and the origin uses only the quotient target. Continue by Lemma~\ref{lem:fiber}. The dimensions of the successive simple quotients sum to the initial prime dimension.

On a simple quotient compute the linear kernel $J$ by Proposition~\ref{prop:structure}. If $f(J)\ne0$ apply Lemma~\ref{lem:translations} to get the full answer on the quotient.

When $f(J)=0$ the action descends to the linear image. Test for a common fixed point by linear equations on generators. In its absence the descended cocycle is nonprincipal. We have a simple prime-field module and a subgroup of a solvable factor times individually listed groups. Thus by \citep[Lemma~7.36]{YCL} the affine action factors through the actual image on one listed coordinate. Find one by testing projection kernels. Enumerate that image, choose the least reachable point and pull back all attaining labels, including the kernel. This case is impossible with no listed coordinates.

If there is a common fixed point choose one by a fixed linear solver and subtract it. Zero is finished. For a nonzero vector canonize its line on the simple module. Move the vector by a successful label and impose its scalar in the full line stabilizer on the original labels by Lemma~\ref{lem:scalar}. Undo the change of origin and combine the transporters by Lemma~\ref{lem:fiber}. The line charge is the prime dimension of this quotient.
\end{proof}

\begin{lemma}\label{lem:ordinary}
An ordinary problem reduces to irreducible ordinary requests with no increase in total charge and with polynomial additional work. The requests arise either by invariant subspaces and quotients over the given field, or through the affine calculation of Lemma~\ref{lem:namedaffine}.
\end{lemma}

\begin{proof}
In the reducible case fix a proper nonzero invariant subspace $B$ of the lift algebra. For the input subspace $X$ canonize $(X+B)/B$ in $V/B$, apply a transporter and canonize the intersection with $B$ in the full target stabilizer. Write $A,T$ for the quotient and intersection targets, and $X$ for the twice moved space.

In the inverse image of $A$ modulo $T$, projection onto $A$ has kernel $B/T$. Its restriction to $X/T$ is an isomorphism. The inverse is a section, and $X$ is determined by that section as the preimage of its range. Select a linear section from the fixed spaces alone. Relative to this origin the section for $X$ is a point on the affine space with difference space $\Hom_F(A,B/T)$. A lift acts inversely on the argument of a section and directly on its value. Scalars cancel, giving a genuine affine action. Lemma~\ref{lem:namedaffine} applies. With the projections fixed, sections agree exactly when the subspaces agree. Use Lemma~\ref{lem:fiber} throughout.

Set $n=\dim_F V$, $\ell=\dim_F B$, $k_1=\dim_F A$, $k_2=\dim_F T$ and $k=k_1+k_2$. In units of $[F:\F_p]$ the total is
\begin{equation*}
     k_1(n-\ell)+k_2\ell+k_1(\ell-k_2)
         =k_1 n+k_2(\ell-k_1)\Le kn,
\end{equation*}
as in \citep[Lemma~19.5]{YCL}. Recurse on the two ordinary parts, omitting zero ranks. Their ambient dimensions add to the previous one and both decrease, so the number of splits is polynomial.
\end{proof}

\section{A cyclic subspace one layer at a time}

The ordinary reduction charges the rank. To avoid charging the full rank of a cyclic subspace we will extract one column span and one affine point in each matrix block of a layer. The pure unit orbit has to be determined by these data, since the whole stabilizer of that orbit is needed at the next layer.

\begin{definition}\label{def:cycliclayer}
Put $J=\rad C$, $V_i=VJ^i$. Suppose a target cyclic subspace $X_i$ in $V/V_i$ has been chosen. Fix its generator by Lemma~\ref{lem:cycliccoordinates} and lift it by a fixed linear section to $a$. Put $H_0=H_{X_i}$. At $i=0$ we have $V_0=V$, $a=0$. In the step to $V/V_{i+1}$ write
\begin{equation*}
 \begin{aligned}
      B&=V_i/V_{i+1},& I&=\{c\in C:ac\in V_i\},\\
      W_0&=a(I\cap J)\bmod V_{i+1},&
      \bar B&=B/W_0,\qquad \bar C=C/J,\qquad \bar I=(I+J)/J .
 \end{aligned}
\end{equation*}
The label to the prefix $X_i$ and a correcting unit give a current generator $w\equiv a\bmod V_i$. A corrected lift over $g\in H_0$ is $\rho(g)c_g$ with $c_g\in C^\times$ and $a\rho(g)c_g\equiv a\bmod V_i$. It is pure when the label is the identity.
\end{definition}

\begin{lemma}\label{lem:offset}
Within an input orbit the possible aligned generators form one orbit of the corrected lifts in $a+B$. The pure orbits there correspond bijectively to cyclic subspaces in $V/V_{i+1}$ with prefix $X_i$. After factoring out translations by $W_0$ one can choose coordinates $z\in\bar B$ from the prefix alone in which the pure action is right multiplication by
\begin{equation*}
                         (1+\bar I)\cap\bar C^\times .
\end{equation*}
Every corrected lift acts affinely in these coordinates, with offset fixed by all pure corrections.
\end{lemma}

\begin{proof}
Use the fiber of \citep[Definition~19.6 and Lemma~19.7]{YCL}. The pairs giving corrected lifts form a subgroup for \eqref{eq:correctedpair}. It maps onto $H_0$ by Lemma~\ref{lem:cycliccoordinates} and has kernel $(1+I)\cap C^\times$. Two aligned vectors in one orbit are connected by a corrected pair since reducing their equation modulo $V_i$ gives its defining condition. Conversely a corrected pair keeps the prefix generator fixed. At identity label the same argument shows that two aligned vectors generate the same cyclic subspace precisely when they belong to one pure orbit. Every cyclic subspace with this prefix has an aligned generator by unit lifting.

We have $BJ=0$. For $c\in C$,
\begin{equation*}
       ac\in V_i\quad\Longleftrightarrow\quad
       a\rho(g)c_g c\in V_i\quad\Longleftrightarrow\quad ac_g c\in V_i,
\end{equation*}
by the prefix condition, commutation with $C$ and invariance of $V_i$. Thus $c_g I=I$ and $c_g(I\cap J)=I\cap J$. The right ideal $I\cap J$ maps to a right submodule $W_0$ preserved by $\rho(g)$ since $(a\rho(g)c_g-a)(I\cap J)\subseteq V_{i+1}$. The units $1+(I\cap J)$ translate $a+B$ by exactly $W_0$.

On the quotient we have a well-defined right module map
\begin{equation*}
                  \bar I\longrightarrow\bar B,\qquad
                  \bar c\longmapsto ac+W_0\quad(c\in I).
\end{equation*}
By semisimplicity it extends to the regular right module $\bar C$. Solve the extension equations in fixed coordinates and let $u$ be its value at $1$. Put
\begin{equation*}
                           z=(w-a)+W_0+u.
\end{equation*}
Right multiplication by a unit $1+c$ with $c\in I$ changes $w-a$ by $(w-a)c+ac$. The last term becomes $u\bar c$, giving $z\mapsto z(1+\bar c)$. All the indicated residue units lift since invertibility modulo $J$ suffices. A corrected lift acts affinely with linear part induced by $\rho(g)c_g$. The pure group is normal and fixes zero in the new coordinates, so it fixes every image of zero as well.
\end{proof}

\begin{lemma}\label{lem:twocolumns}
In a block $\Mat_e(K)$ of $\bar C$ write its summand of $\bar B$ as arrays of $z_0$ rows and $e$ columns. A pure orbit in this block can be canonized by an ordinary and a genuine affine problem of total charge at most $z_0e[K:\F_p]$. We get a target array and all transporting labels in the current subgroup of $H_0$.
\end{lemma}

\begin{proof}
As in \citep[Lemma~19.8]{YCL}, the right ideal $\bar I$ on the block consists of matrices with all columns in a common subspace of $K^e$. Matrix units can move a single column into any position. In a fixed basis taking this subspace to the first $k$ coordinates the pure group is
\begin{equation*}
             \Bigl\{\begin{pmatrix}A&D\\0&1\end{pmatrix}:
                     A\in\GL_k(K),\quad D\in\Mat_{k\times(e-k)}(K)\Bigr\}.
\end{equation*}
By Lemma~\ref{lem:offset} the residue of $c_g$ preserves the same column subspace. Denote its lower right block by $E_g$. The uncorrected lift commutes with $\bar C$, hence fixes each block name and acts by left multiplication by one invertible matrix $L_g$ over $K$ on all columns. The maps $u\mapsto L_g u$ give a projective right action on columns, written on rows as $u^{\mathsf T}\mapsto u^{\mathsf T}L_g^{\mathsf T}$.

Write the current array as $[U,V']$ with $k$ columns in $U$. If $k=e=1$ and $|K|=2$ the pure group is trivial here. The corrected action gives a genuine affine problem on the whole column. Its charge is the claimed one.

In all other cases an offset fixed under the pure group has zero first $k$ columns. For $0<k<e$ vary $D$ freely. For $k=e>0$ the full linear group has no nonzero fixed row outside the exception. For $k=0$ this is vacuous. Write the offset as $[0,f_g]$. Varying the pure correction after a fixed corrected lift gives exactly
\begin{equation*}
                    [L_g U A',\ L_g V'E_g+L_g U D'+f_g],
\end{equation*}
with $A'$ arbitrary invertible and $D'$ arbitrary. The invertible upper left block of the chosen correction permits both independent choices.

The pure orbit is determined by the column span of $U$ and the columns of $V'$ modulo that span. Indeed two first arrays with the same span are related by invertible column operations by matching bases of the kernels and then complements. The free block $D'$ can add any column in the first span at every remaining position. These conditions are also necessary by the displayed action.

First canonize the column span of $U$ and apply a successful label with a correcting unit. With $S$ the chosen span, its full label stabilizer acts on the remaining coordinate by
\begin{equation*}
          [V']\longmapsto [L_g V'E_g+f_g]\qquad
                     \text{in }(K^{z_0}/S)^{e-k}.
\end{equation*}
The expression is independent of the chosen corrected lift and the column representatives. For fixed $S$ every tuple of classes occurs, so the action on pure orbits gives the group law on this affine space. Use Lemma~\ref{lem:fiber} for the two coordinates. A target array uses a fixed basis of $S$ padded with zero columns and fixed section values for the remaining classes. For $j=\dim_K S\Le k$ the total charge is
\begin{equation*}
           \bigl(z_0 j+(z_0-j)(e-k)\bigr)[K:\F_p]\Le z_0 e[K:\F_p].
\end{equation*}
A zero-dimensional summand needs no calculation. Outside the exceptional case, $k=0$ or $k=e$ gives an empty first or second calculation, respectively.
\end{proof}

\begin{proposition}\label{prop:primedimension}
A cyclic problem of prime dimension $m$ reduces to irreducible ordinary requests in actual label subgroups with total charge at most $m$. The additional deterministic work is polynomial. All answers are recovered on the original labels.
\end{proposition}

\begin{proof}
Start at the zero quotient in Definition~\ref{def:cycliclayer}. On each layer use Lemma~\ref{lem:offset} and process the blocks of Lemma~\ref{lem:twocolumns} in fixed order. Pure units of the residue algebra can be chosen independently across blocks since $\bar I$ splits over central idempotents. The labels preserve the names. Keep the entire label stabilizer of each chosen block orbit. Apply a corrected lift of a successful label to the other blocks. Lemma~\ref{lem:fiber} on the product of the pure orbit coordinates shows that any such choice leaves the same orbit of remaining data.

Combine the target arrays, subtract $u$, lift through the fixed section of $B\to\bar B$ and add $a$. This is attainable since the residue units lift and pure translations remove the remaining $W_0$ error. Its cyclic subspace gives $X_{i+1}$. The label stabilizer obtained is exactly that of $X_{i+1}$ within $H_0$ by the description of the pure orbits. It is also the full stabilizer in $H$ since every label stabilizing $X_{i+1}$ stabilizes $X_i$.

For a chosen transporter of the new prefix find the unit anew by Lemma~\ref{lem:cycliccoordinates} in $V/V_{i+1}$. Before the next step select the generator from $X_{i+1}$ itself. At the final layer this gives the answer in $V$.

The charge at layer $i$ before decomposing its ordinary and affine problems is at most $\dim_{\F_p}\bar B_i$, where the subscript denotes the quotient at that layer. Lemmas~\ref{lem:namedaffine} and~\ref{lem:ordinary} do not increase the sum. Thus
\begin{equation*}
             \sum_i\dim_{\F_p}\bar B_i
                  \Le\sum_i\dim_{\F_p}(V_i/V_{i+1})=m .
\end{equation*}
The radical vanishes in at most $1+\dim_F C$ powers. The decompositions, corrections, restrictions and fixed sections use polynomial time. This gives the dimension estimate of \citep[Proposition~19.9]{YCL} for a canonical choice with its whole transporter.
\end{proof}

\section{A kernel with a central quotient}

A normal $p$-subgroup can move lines in characteristic $p$. For instance upper unitriangular matrices in dimension two move the lines spanned by $(1,b)$ by translating $b$. We will pass to irreducible spaces before taking a quotient. Irreducibility also gives a short way of bounding the degree of a common splitting field.

\begin{definition}\label{def:centralkernel}
In the cyclic problem take a supplied epimorphism of permutation presentations $\pi:H\twoheadrightarrow H'$ with $N_1=\ker\pi$. Assume
\begin{equation}\label{eq:centralkernel}
   D\unlhd H,\quad D\Le N_1,\quad D\text{ a }p\text{-group},\quad
   N_1/D\Le Z(H/D),\quad |N_1/D|\Le M .
\end{equation}
The bound $M\Ge1$ concerns only the central part. The original action need not descend through $\pi$.
\end{definition}

\begin{lemma}\label{lem:centralpairing}
For an irreducible ordinary request on a space over $K$ under a subgroup $L\Le H$, the group $D\cap L$ acts projectively trivially. We can compute $L_0\unlhd L$ of index at most $M$ such that the lifts of $N_1\cap L_0$ commute with all lifts of $L_0$. The cost is polynomial in the data and $M$.
\end{lemma}

\begin{proof}
We recall the pairing of \citep[Lemma~19.10]{YCL}. In the group of labels paired with all their scalar lifts, the preimage of $D\cap L$ is an extension of a $p$-group by the central scalars $K^\times$ of order prime to $p$. A Sylow $p$-subgroup maps isomorphically to $D\cap L$ and together with the scalars generates this preimage. It is therefore unique and normal in the whole lift group. Orbit counting on vectors modulo $p$ gives a nonzero fixed vector. The fixed space is invariant under all lifts, hence is the whole space.

Put $A=(N_1\cap L)/(D\cap L)$. The commutator of a lift of $g\in L$ with one representing $a\in A$ is scalar by \eqref{eq:centralkernel} and the preceding paragraph. It is independent of the lifts and of the representative of $a$. Centrality makes this pairing multiplicative in each variable, giving a homomorphism
\begin{equation*}
                         L\longrightarrow\Hom(A,K^\times).
\end{equation*}
There are at most $|A|$ such characters. Indeed in a shortest nonzero linear dependence among distinct characters, translate by an element separating two characters and subtract a multiple of the original dependence to eliminate one of them. The shorter nonzero dependence is impossible. Thus the characters are linearly independent among functions on $A$.

Take the kernel as $L_0$. Compute $N_1\cap L=\ker(\pi|_L)$ and evaluate the commutators on its generators. Their classes generate $A$ and the pairing kills $D\cap L$, so these tuples distinguish all characters in the image. The subgroup $D$ need not be supplied. Traverse their image of size at most $|A|\Le M$. This supplies the kernel and a transversal by Lemma~\ref{lem:index} without listing $K^\times$.
\end{proof}

\begin{lemma}\label{lem:centralsplit}
In Lemma~\ref{lem:centralpairing} all lifts of $N_1\cap L_0$ split over a single extension of $K$ of degree at most
\begin{equation*}
                    |(N_1\cap L_0)/(D\cap L_0)|\Le M.
\end{equation*}
We can construct this extension containing all eigenvalues in time polynomial in the data and $M$.
\end{lemma}

\begin{proof}
Let $V'$ be the space of the irreducible request. Take the $K$-span $R$ of all lifts of $N_1\cap L_0$ on $V'$. It is a commutative unital algebra by the projective product rule and Lemma~\ref{lem:centralpairing}. Lifts in one coset of $D\cap L_0$ differ by scalars. Hence $\dim_K R$ is at most the displayed index.

The full group $L$ normalizes $R$ by conjugation since $N_1\cap L_0$ is normal in $L$. Thus $V'\rad(R)$ is invariant under $L$. Nilpotence excludes $V'$, so irreducibility forces zero. Faithfulness of the matrix algebra on $V'$ gives $\rad(R)=0$. Consequently $R$ is a product of finite fields. Its primitive idempotents form one orbit under $L$, since the sum of their images on $V'$ over one orbit is nonzero and invariant, and proper if another orbit exists.

All the factors are therefore isomorphic over $K$. Take any one of them as the extension $E$. If $f=[E:K]$, then $f\Le\dim_K R$. Every element of $R$ satisfies $t^{|E|}=t$, so every eigenvalue belongs to $E$. Generate $R$ from lifts of subgroup generators and compute one field factor by Chapter~\ref{ch:algebras}. No enumeration of $E$ is needed.
\end{proof}

\begin{proposition}\label{prop:centraldescent}
Under \eqref{eq:centralkernel}, a cyclic problem of prime dimension $m$ reduces to cyclic problems on subgroups of $H'$ with prime dimensions $m_\nu$ satisfying
\begin{equation}\label{eq:centralcharge}
                         \sum_\nu m_\nu\Le M^2 m .
\end{equation}
One recovers the canonical image, generator, correcting unit and full transporter on $H$. The remaining work is polynomial in the data and $M$. Under a second supplied epimorphism onto $H'$ one may use full preimages of the requested subgroups there without increasing the charge. These output problems use the supplied permutation presentations. The named-position bound requires separate named data for them.
\end{proposition}

\begin{proof}
We follow \citep[Proposition~19.12]{YCL}, using Lemma~\ref{lem:centralsplit} to save a factor $M$ in the field degree.

Apply Proposition~\ref{prop:primedimension}. For each irreducible ordinary request under $L$ compute $L_0$ by Lemma~\ref{lem:centralpairing}. In each coset $aL_0$ move the input by $a$ and apply Lemma~\ref{lem:ordinary} over the extension of Lemma~\ref{lem:centralsplit}. Extension preserves rank, hence distinguishes subspaces. Any returned label applied in the original coordinates therefore recovers the same branch image.

On every invariant subquotient the surviving kernel lifts still commute with the current group lifts and split, since their characteristic polynomials divide the original ones. Rescaling preserves both properties. On an irreducible space a nonzero invariant eigenspace is the whole space, so each kernel lift is scalar. The projective action thus descends through $\pi$. Evaluate it on lifted generators, apply Lemma~\ref{lem:stack} on the image and pull the answer back with the full kernel.

Affine calculations can return to prime coordinates. The translation and nonprincipal cases of Lemma~\ref{lem:namedaffine} are settled on the original labels. In the remaining case consider the genuine simple linear module just before requesting a line through a nonzero vector. Let $L_1\Le L_0$ be its current group. The normal $p$-subgroup $D\cap L_1$ acts trivially by the fixed-vector argument. Hence $N_1\cap L_1$ acts by endomorphisms commuting with the whole group, by centrality modulo $D$.

Compute the endomorphism field by Chapter~\ref{ch:algebras}. Taking it as scalar field leaves the prime dimension unchanged and makes the kernel act by scalars. Ask for the cyclic image of the line under $\pi(L_1)$ with scalar algebra. Pull all labels back to $L_1$ and impose the scalar in the original genuine action by Lemma~\ref{lem:scalar}. Only this vector calculation uses the endomorphism field.

For example let a group of order two act on a one-dimensional space over $\F_3$ by the generator $-1$, with $\pi$ trivial. Both labels transport the line to itself. Only the identity fixes the vector $1$. This is why we recover the scalar after pulling back the line answer.

Restore the affine origins, sections and prefixes by Lemma~\ref{lem:fiber}. Merge tied cosets by Lemma~\ref{lem:branches}, comparing in the original coordinates, and recover the correcting unit by Lemma~\ref{lem:cycliccoordinates}. Use a second cover only for the actual image subgroups by Lemma~\ref{lem:changecover}. Project these answers before the pullbacks and scalar corrections.

The initial charge is at most $m$. Each term is copied at most $M$ times and scaled by at most $M$. Neither the vector calculation nor the second reduction raises this charge, and stacking counts exactly the rank already charged. This proves \eqref{eq:centralcharge} even for adaptive choices. There are at most $M^2m$ positive-dimensional calls. Extensions, compression and the other direct operations cost polynomial time in $M$ and the data.
\end{proof}
\chapter{Frames and complementary positions}\label{ch:frames}

When we remove positions, their labels can still constrain the others. We choose a common span and inside it subspaces indexed by short lists of vectors and forms. In the stabilizer of these data, every perfect subgroup acting trivially on passive positions and with small movement on active ones fixes the aligned cyclic subspace. This leaves one more problem on the same positions.

The group order pays for local enumeration. The maximum element order bounds the number of field identifications that require separate recursive calls. To separate these costs we call the algorithm on the complement after choosing the span and before enumerating row permutations.

\section{A batch of named positions}

Labels supported on opposite sides of a batch commute. Their projective lifts may commute only up to scalar. For the span retain complementary labels whose lifts commute exactly with every lift supported in the batch.

Use Definition~\ref{def:namedlabels}, with a cyclic input $X=xC$ of ambient prime dimension $m$. The zero case is immediate, so assume $x\ne0$. We use the two projections of \citep[Definition~20.1]{YCL} on the actual group $H$.

\begin{definition}\label{def:batch}
For a nonempty set $B$ of listed positions put
\begin{equation*}
 \begin{aligned}
     u_i&=1+\lceil\log|G_i|\rceil,& b_i&=\log\max_{g\in G_i}|g|,\\
     u(B)&=\sum_{i\in B}u_i,& b(B)&=\sum_{i\in B}b_i .
 \end{aligned}
\end{equation*}
Here $|g|$ denotes element order. A batch on $B$ uses an explicit set of $R_0$ row names with $H$ acting through the projection onto $B$. Define
\begin{equation*}
 \begin{aligned}
     K_B&=\ker\Bigl(H\to P\times\prod_{i\notin B}G_i\Bigr),\qquad
     D_B=\ker\Bigl(H\to\prod_{i\in B}G_i\Bigr),\\
     D_B^0&=\{d\in D_B:\rho(d)\rho(k)=\rho(k)\rho(d)
                                   \text{ for all }k\in K_B\},\\
     U_x&=\Span_F\{x\rho(d):d\in D_B^0\}.
 \end{aligned}
\end{equation*}
Both kernels refer to full listed coordinates even when auxiliary representations have kernels.
\end{definition}

\begin{lemma}\label{lem:batchorder}
The subgroup $D_B^0$ is normal in $H$, computable in polynomial time and satisfies
\begin{equation}\label{eq:batchorder}
             |H/D_B^0|\Le 2^{2u(B)},\qquad
             \max_{h\in H/D_B^0}|h|\Le 2^{2b(B)} .
\end{equation}
\end{lemma}

\begin{proof}
The two projection kernels are normal and commute on labels. Their scalar commutators on lifts are independent of choices and multiplicative in each variable. Conjugation preserves their being one. This gives normality and the injection of \citep[Lemma~20.2]{YCL},
\begin{equation*}
                         D_B/D_B^0\hookrightarrow\Hom(K_B,F^\times).
\end{equation*}
Independence as in Lemma~\ref{lem:centralpairing} gives at most $|K_B|$ characters. Each has order at most the largest element order in $K_B$ since a generator of its cyclic image lifts to $K_B$. Both $K_B$ and $H/D_B$ embed in the batch product of order at most $2^{u(B)}$ and element orders at most $2^{b(B)}$. For the second bound in \eqref{eq:batchorder} raise each element to the order of its image in $H/D_B$ and apply the bound in $D_B/D_B^0$.

To find $D_B^0$ form the span of the lifts of $K_B$ by closing the identity under right multiplication by generator lifts. Projective scalar factors leave the span unchanged. Conjugation by $D_B$ acts genuinely and linearly on it with kernel $D_B^0$. Use Proposition~\ref{prop:structure}.
\end{proof}

\begin{lemma}\label{lem:alignspan}
The $C^\times$-class of $U_x$ is equivariant in $xC$. In $2^{O(u(B))}N^{O(1)}$ bit operations we can find a canonical class representative $U$, all labels $h$ with $U_x\rho(h)c=U$ for some $c\in C^\times$, and one successful pair. Put
\begin{equation*}
 \begin{aligned}
    H_1&=\{g\in H:U\rho(g)c_g=U\text{ for some }c_g\in C^\times\},\\
    A_0&=\{a|_U:a\in C,\ Ua\subseteq U\},\qquad s(g)=(\rho(g)c_g)|_U .
 \end{aligned}
\end{equation*}
Then $H_1$ is the full target stabilizer and contains $D_B^0$. The corrected lifts $s(g)$ normalize $A_0$, are determined modulo right multiplication by $A_0^\times$ and satisfy $s(g)s(g')\in s(gg')A_0^\times$. We may use $s(d)=\rho(d)|_U$ on $D_B^0$.
\end{lemma}

\begin{proof}
By normality and commutation with $C$,
\begin{equation*}
                       U_{x\rho(h)c}=U_x\rho(h)c
                   \qquad(h\in H,\ c\in C^\times).
\end{equation*}
Lemma~\ref{lem:unitlift} gives the assertion on generators of $xC$. Find $U_x$ by closing $Fx$ under generator lifts of $D_B^0$. Every translate of this span is $D_B^0$-invariant. Enumerate $H/D_B^0$ by Lemma~\ref{lem:batchorder}, canonize the subspace by units at each value using Corollary~\ref{cor:subspaces}, choose the least and combine all attaining cosets. The union is the entire transporter to the chosen unit class and gives $H_1$. Apply a successful pair to get $w=x\rho(h)c$ with $U_w=U$.

From $U$ alone find correcting units on generators of $H_1$ by normalizing $U\rho(g)$ and $U$ to the same space and composing the witnesses. The subalgebra of $C$ preserving $U$ maps onto $A_0$, with surjection on units by Lemma~\ref{lem:unitlift}. The full corrected matrices preserve $U$ and normalize $C$, hence their restrictions normalize $A_0$. Two choices at one label differ on the right by the restriction of a preserving unit. The product rule follows, absorbing the projective scalar. On $D_B^0$ no correction is needed. The uncorrected restriction commutes with $A_0$ and with every corrected lift of $H_1\cap K_B$. These are the corrected lifts of \citep[Lemma~20.3]{YCL}.

If $w_i=x\rho(h_i)c_i$ are two successful choices and $g=h_1^{-1}h_2$, then $g\in H_1$. There is a nonzero scalar $\zeta$ with
\begin{equation*}
            w_2=w_1s(g)a,\qquad
            a=(\zeta c_g^{-1}c_1^{-1}c_2)|_U\in A_0^\times .
\end{equation*}
The remaining unit preserves $U$ since both choices align the whole span. One alignment suffices.
\end{proof}

\section{The full object at a batch}

The first span need not determine $xC$. To retain more information we close the current vector under the lifts supported inside the batch that fix each row in turn. The other labels then act on the resulting submodules.

\begin{definition}\label{def:batchobject}
At any span $U=U_w$ use the stabilizer, restriction algebra and corrected lifts of Lemma~\ref{lem:alignspan}. For each row name $\xi$ put
\begin{equation*}
          L_\xi=(H_1)_\xi\cap K_B,\qquad
          A_\xi^U=\sum_{\ell\in L_\xi}s(\ell)A_0 .
\end{equation*}
Write $A_\xi$ when $U$ is clear. The batch object before alignment is
\begin{equation*}
            \cB_B(x)=\bigl[U_x,\ (\xi,xA_\xi^{U_x})_\xi\bigr]_{C^\times}.
\end{equation*}
Brackets denote simultaneous right multiplication by one unit of $C$ on the span and all the indicated subspaces. A unit fixes the names. A label moves the spaces by its lift and the names by $\xi\mapsto\xi^g$.
\end{definition}

\begin{lemma}\label{lem:batchaction}
The batch object is well defined on $xC$ and equivariant under $H$. At a fixed span $U$ equality in its fiber is equality of the tables $(\xi,wA_\xi)_\xi$. The group $H_1$ acts genuinely on these tables by the corrected lifts. At a reference row $\xi$ the action on its submodules factors through the actual complementary projection
\begin{equation*}
                         E=(H_1)_\xi/L_\xi ,
\end{equation*}
including the solvable factor. For $A=A_\xi$ lifts of $E$ normalize $A$ and multiply modulo $A^\times$. The image $R$ of $D_B^0$ is normal in $E$ and fixes all block centers pointwise in $A/\rad A$. Then $E/R$ is a section of $H/D_B^0$.
\end{lemma}

\begin{proof}
We use the row algebras of \citep[Definition~20.4 and Lemma~20.5]{YCL}. The product rule of Lemma~\ref{lem:alignspan} gives a unital algebra $A_\xi$. Indeed the summands for $\ell,\ell'$ multiply into the summand for $\ell\ell'$ since $s(\ell')$ normalizes $A_0$. Generate the algebra from $A_0$ and lifts of generators of $L_\xi$. Changing the lifts by $A_0$-units has no effect.

Take $T=\rho(g)c$, $c\in C^\times$. It sends $U$ onto $UT$. The stabilizers of the two unit classes are conjugate by $g$, and $K_B$ is normal. Conjugation by $T$ transports the restriction algebras, and corrected lifts become corrected lifts at the new span up to restriction units. This follows since $T$ normalizes $C$ and the labels are conjugated by $g$. Hence, between span coordinates,
\begin{equation*}
                         T^{-1}A_\xi^U T=A_{\xi^g}^{UT}.
\end{equation*}

This proves equivariance and independence of the generator by Lemma~\ref{lem:unitlift}. At fixed $U$ a preserving unit restricts to a unit of $A_0$, so preserves each $A_\xi$-submodule. Thus the tables determine the objects in that fiber. The discrepancies in products of corrected lifts preserve the submodules, giving a genuine action.

The kernel on complementary labels in the row stabilizer is $L_\xi$. Its lifts lie in $A^\times$ since a unital matrix algebra contains the inverses of its invertible elements. They fix all $A$-submodules. Thus changing a lift from $E$ changes the operator by a right $A$-unit, proving multiplication and normalization.

The subgroup $D_B^0$ fixes every row name and its original lifts commute with the generators of $A$. Other choices give at most an inner automorphism on $A$, which fixes the block names and centers modulo the radical. The remaining quotient is a quotient of $(H_1)_\xi/D_B^0$. For any $E'\Le E$ the quotient by $E'\cap R$ therefore obeys the same order and element order bounds.
\end{proof}

\section{One calculation per field identification}

A lift on a semisimple subquotient may permute blocks and move their fields. Once a block and the identification of its center are fixed, the remaining action is projective on a single column space. We need to count calls for the distinct identifications, even if several give the same final image.

\begin{lemma}\label{lem:rowblocks}
Use $E,R,A$ from Lemma~\ref{lem:batchaction} and $I=\rad A$. Let a subgroup $E'\Le E$ preserve an $A$-subquotient of prime dimension $m_0$ killed by $I$. Suppose the submodule to be canonized there embeds in a cyclic semisimple $A/I$-module. For each source block $\Mat_e(K)$ with ambient and submodule multiplicities $c,j$ one needs at most $2^{2b(B)}$ cyclic requests of dimension $cj[K:\F_p]$ on actual complementary subgroups. The prime dimensions $m_\nu$ satisfy
\begin{equation*}
             m_\nu\Le m_0,\qquad \sum_\nu m_\nu\Le 2^{2b(B)}m_0 .
\end{equation*}
The other work for the image and full transporter is polynomial in $2^{u(B)}$ and the explicit data.
\end{lemma}

\begin{proof}
On a block $\Mat_e(K)$ the module component consists of $c$ by $e$ arrays. A submodule consists of all arrays with columns in one subspace $S\Le K^c$ since matrix units can copy any column to any position. Its simple multiplicity is $j=\dim_K S$. A cyclic semisimple module has at most $e$ independent columns, so the embedding gives $j\Le e$ even when the submodule is supplied without a generator.

Treat the blocks as names and their submodules as contents. First move each source block to the reference block in its orbit with the induced field identification. The sizes and multiplicities correspond because the lift gives compatible isomorphisms on the blocks and module components. In the reference block let $L\Le E'$ be its stabilizer and $L_0$ the kernel on its center.

For $L_0$ the induced automorphism of the matrix algebra is inner by \citep[Lemma~14.26]{YCL}. Compose the operator on the right with a block unit to make it commute with the matrix units. Extend by the identity in the other blocks and lift to an $A$-unit by Lemma~\ref{lem:unitlift}. Such a unit preserves every submodule. The corrected operator is $K$-linear with the same transformation on every column. Freedom in the inner correction is scalar. A change of lift by an $A$-unit is absorbed, and products give corrections for product labels. Thus $L_0$ acts projectively over $K$ on the column space.

The group $L/L_0$ is cyclic and a quotient of $L/(L\cap R)$. Lift a generator of this cyclic group through the relevant sections of $H/D_B^0$. Its order divides that of an element of $H/D_B^0$, so by \eqref{eq:batchorder}
\begin{equation*}
                                [L:L_0]\Le 2^{2b(B)} .
\end{equation*}
Determine the field action on a basis. One may enumerate the image modulo $E'\cap R$ of order at most $2^{2u(B)}$ to get the required kernels and lifts. Use one coset $rL_0$ for each distinct field map. First move the submodule by $r$, then canonize the column space under $L_0$ in common reference coordinates.

By Lemma~\ref{lem:stack} a positive rank costs one cyclic request of prime dimension $cj[K:\F_p]\Le ce[K:\F_p]$. At rank zero use no request. Recover all ties by Lemma~\ref{lem:branches} and restore the initial move. The column calculation is that of \citep[Lemma~20.6]{YCL}. Sending each source to just one reference and retaining its full record avoids a second sum over target blocks. Use Lemma~\ref{lem:namedtable} after completing every block record. The name permutation image factors through $E'/(E'\cap R)$ and combination requires no new cyclic calls. Since the block dimensions $ce[K:\F_p]$ sum to $m_0$, we obtain both bounds.
\end{proof}

\section{A linear sum for one row}

We now lift an entire row through the radical of $A$. The intersection with a layer need not be cyclic. We first remove a common submodule as in \citep[Proposition~20.7]{YCL}. To bound the sum of the dimensions themselves we use a shared multiplicity bound for the intersection and the remaining section.

\begin{lemma}\label{lem:rowcost}
At one reference row, a cyclic submodule of $U$ can be canonized under its row stabilizer with all transporting labels by cyclic requests only on subgroups of the complementary product. For prime dimension $m$ at the start of the batch their prime dimensions satisfy
\begin{equation}\label{eq:rowlinear}
                  m_\nu\Le m,\qquad \sum_\nu m_\nu\Le 2^{2b(B)}m .
\end{equation}
The other work is polynomial in the data and $2^{u(B)}$.
\end{lemma}

\begin{proof}
Work in $E$ with $A=A_\xi$ and $I=\rad A$. Canonize the successive images of the row submodule in $U/UI^l$, beginning with the zero quotient. The lifts normalize $A$ and preserve the filtration. In the complete stabilizer of the preceding target, work in $U/UI^{l+1}$. Write $X$ for the current cyclic row image and put
\begin{equation*}
                   B_0=UI^l/UI^{l+1},\qquad Z=X+B_0,\qquad
                   T=ZI\cap B_0 .
\end{equation*}

The submodule $Z$ is the preimage of the preceding target, so $Z,T$ are fixed. As $B_0 I=0$ we have $T=XI\cap B_0\Le X\cap B_0$. The intersection $X\cap B_0$ alone need not embed into a cyclic semisimple module. For example, in the regular module $X=U=F[a,b]/(a,b)^2$ the radical has two simple copies over a single block of size one. Removing $T$ always gives an injection
\begin{equation*}
                      (X\cap B_0)/T\hookrightarrow X/XI .
\end{equation*}
Canonize this submodule in $B_0/T$ by Lemma~\ref{lem:rowblocks}. Move $X$ by a successful label. The inverse image of the chosen target in $B_0$ is now the fixed $B_1=X\cap B_0$. Work in its full stabilizer.

With $Y=Z/B_0$ the remaining data determine a section of
\begin{equation*}
             0\longrightarrow B_0/B_1\longrightarrow Z/B_1
                 \longrightarrow Y\longrightarrow0 .
\end{equation*}
Indeed the projection on $X/B_1$ is an isomorphism onto $Y$, whose inverse is an $A$-linear section. Choose an origin among all such sections by fixed linear equations for the sequence. It exists by the current $X$, but is chosen independently of its section. The difference space is
\begin{equation*}
                            \Hom_A(Y,B_0/B_1).
\end{equation*}
Move a section by the inverse lift on its argument and the direct lift on its value. Both lifts have the same twist on $A$, so this preserves $A$-linearity. An $A$-unit acts trivially on sections, giving a genuine affine action independent of lift choices. The group lies in the solvable factor times the remaining listed groups. Apply Lemma~\ref{lem:namedaffine} to this action. Its line requests are cyclic problems with scalar algebra. Their total charge is at most the prime dimension of the difference space. The section determines $X$ as the preimage of its range in $Z$. Use Lemma~\ref{lem:fiber} at both refinements of every layer and pull the final answer in $E$ back with the kernel $L_\xi$.

To add the two costs use the exact sequence of semisimple modules
\begin{equation*}
             0\longrightarrow B_1/T\longrightarrow X/XI
                    \longrightarrow Y/YI\longrightarrow0 .
\end{equation*}
Indeed the inverse image of $YI$ in $X$ is $B_1+XI$ and $B_1\cap XI=T$. At a block $\Mat_e(K)$ let $c,j,t$ be the multiplicities in $B_0/T,B_1/T,Y/YI$, respectively. Since $X/XI$ is cyclic, exactness gives $j+t\Le e$. The multiplicity in $B_0/B_1$ is $c-j$. This last module is killed by $I$, so every difference map factors through $Y/YI$. The block contributes $t(c-j)[K:\F_p]$ to the prime dimension of the difference space by the matrix-unit description of simple modules.

For the intersection Lemma~\ref{lem:rowblocks} used at most $q=2^{2b(B)}$ calls of dimension $cj[K:\F_p]$ at this block. A move to the chosen intersection may have permuted the blocks. Their sizes and multiplicities correspond, so sum the costs in the new coordinates. The two contributions sum to at most
\begin{equation*}
           \bigl(qcj+t(c-j)\bigr)[K:\F_p]
                \Le q c(j+t)[K:\F_p]\Le qce[K:\F_p].
\end{equation*}
Here we sum the section dimensions across all blocks before applying the affine lemma. No independent action on individual section components is needed.

The sum is at most $q\dim_{\F_p}(B_0/T)$ on this layer. Each individual intersection request is bounded by its ambient block dimension, and each section request by the layer dimension. Summing over the filtration gives \eqref{eq:rowlinear} since the dimensions of the layers sum to $\dim_{\F_p}U\Le m$. The polynomial number of layer calculations and local enumerations give the other work bound.
\end{proof}

\begin{proposition}\label{prop:onebatch}
The object $\cB_B(x)$ admits a canonical image and full transporter with the complementary requests of at most $R_0$ source rows, each obeying \eqref{eq:rowlinear}. Apart from these requests the bit cost is
\begin{equation*}
                       2^{O(u(B))}\bigl((R_0+1)N\bigr)^{O(1)} .
\end{equation*}
\end{proposition}

\begin{proof}
Take the first entry and one alignment by Lemma~\ref{lem:alignspan}. By Lemma~\ref{lem:batchaction} the remaining data form a genuine table in a fixed $H_1$. Encode them by the fixed $U$ and the row subspaces themselves. Canonize each source row once by moving it to its reference name, applying Lemma~\ref{lem:rowcost} and restoring the preliminary row move. The row permutation image has order at most $|H_1/D_B^0|\Le 2^{2u(B)}$. Apply Lemma~\ref{lem:namedtable} and restore the initial alignment label. Different alignments leave the same $H_1$-orbit.

The enumeration for the first entry ends before the first row calculation. Enumeration of row permutations starts only after all row records are complete. Neither multiplies the number of complementary calls.
\end{proof}

\section{Small movement and a family of frames}

We now select the rows. We will require all short lists of vectors and linear forms at active positions, each accompanied by an additional test at one position. A small movement subgroup can be detected by one of the lists. The extra tests separate the possible actions of that subgroup by Proposition~\ref{prop:separation}.

\begin{definition}\label{def:frames}
Choose a set $I$ of active listed positions. All other positions and the solvable domain are passive. At each active position take a representation
\begin{equation*}
           \eta_i:G_i\to\GL(V_i),\qquad
           V_i=\F_{Q_i}^{\,n_i},\qquad \ker\eta_i\Le Z(G_i),
\end{equation*}
where $Q_i$ is a power of $p$ and $n_i\Ge1$. For integers $r_0,t$ and an absolute constant $C_*$ assume
\begin{equation}\label{eq:framebounds}
  \begin{aligned}
      r_0&\Ge\max(3,\lceil\log(s+2)\rceil),& 1&\Le t\Le r_0,\\
      n_i\lceil\log Q_i\rceil&\Le r_0,& \log|G_i|&\Le C_* n_i^2\log Q_i .
  \end{aligned}
\end{equation}
For $B\subseteq I$ a frame is an ordered list of at most $4t$ marks. Each mark specifies $i\in B$, a choice of $V_i$ or its dual and an element of that space. For a form $\lambda$ put $\lambda^g(v)=\lambda(vg^{-1})$. Allow zero marks, repetitions and the empty frame. A row is a frame followed by an empty test or by an ordered tuple of at most fourteen additional vectors at one named position of $B$, possibly absent from the frame. Use every such row.
\end{definition}

\begin{definition}\label{def:gap}
For a matrix group $Y$ on $V$ write $[V,Y]$ for the span of the differences $vy-v$ and $V^Y$ for the common fixed space. Set
\begin{equation*}
       \operatorname{mov}_V(Y)=\dim[V,Y]+\operatorname{codim}_V V^Y,\qquad
       g_I(Y)=\sum_{i\in I}\operatorname{mov}_{V_i}(\eta_i(Y_i)),
\end{equation*}
where in the second expression $Y$ is a label subgroup with projections $Y_i$. Use each space's own field. Call $Y$ eligible if it is perfect, trivial at all passive positions including the solvable domain, and $g_I(Y)\Le4t$. A label group has the \emph{movement gap} if its only eligible subgroup is trivial.
\end{definition}

These are the frames and movement parameters of \citep[Definitions~18.1, 18.2 and~20.9]{YCL}. For a family of batches we take the indexed tuple of their objects. The label is common. The units used in defining the objects may be chosen independently in different batches.

\begin{lemma}\label{lem:frameseparation}
Let a fixed family of nonempty batches contain every nonempty set of at most $4t$ active positions as a subset of some batch. Suppose $a$ transports the family of objects to its selected target, with full target stabilizer $S$ in $H$. Then every eligible subgroup $Y\Le S$ fixes $X'=(xC)^a$.
\end{lemma}

\begin{proof}
Put $x'=x\rho(a)$. By equivariance the family at $x'$ represents the selected target. At an active position with trivial matrix image the perfect group $Y_i$ lies in a central kernel, hence is trivial. Every other position contributes at least one to $g_I(Y)$. Thus for nontrivial $Y$ its support lies in a batch $B$.

Use the span $U=U_{x'}$ and the corrected data for this batch alone. Its first entry is preserved by $Y$, so $Y\Le H_1\cap K_B$. For $y\in Y$ the whole object is fixed and Lemma~\ref{lem:batchaction} gives
\begin{equation*}
             (x'A_\xi)s(y)=x'A_{\xi^y},\qquad x's(y)\in x'A_{\xi^y}.
\end{equation*}
Choose a member of $A_{\xi^y}$ agreeing with $s(y)$ on $x'$. Both operators commute literally with the original lifts of $D_B^0$ on $U$ by Lemma~\ref{lem:alignspan} and the definition of the row algebras. They therefore agree on the spanning family $x'\rho(D_B^0)$ and are equal. Since $y$ permutes the rows,
\begin{equation}\label{eq:allrows}
                         s(Y)\subseteq\bigcap_\xi A_\xi .
\end{equation}

Use the separation argument of \citep[Lemma~20.10]{YCL} in $\Pi=H_1\cap K_B$. Mark bases of the difference spaces $[V_i,\eta_i(Y_i)]$ and of the annihilators of the fixed spaces $V_i^{\eta_i(Y_i)}$. Their total length is $g_I(Y)$. Let $L$ be the stabilizer of this frame in $\Pi$. For the matrices $y_i,\ell_i$ at a position of $y\in Y$, $\ell\in L$ the two kinds of marks give
\begin{equation*}
                 (y_i-1)(\ell_i-1)=0,\qquad
                 (\ell_i-1)(y_i-1)=0 .
\end{equation*}

Indeed $\ell_i$ fixes the differences pointwise and the image of $\ell_i-1$ lies in the fixed space of $Y_i$. Thus the matrices commute. The common matrix kernel in $\Pi$ is central since all complementary labels are trivial there. For a fixed $\ell$ the label commutator is consequently a homomorphism on $Y$ into an abelian group. Perfection gives $[Y,L]=1$ on labels.

Use the stabilizers in $\Pi$ after all additional tests on this frame as $\cL$, including $L$ itself. If $D\Le L$ surjects onto a nonabelian simple group, its intersection with the common matrix kernel maps trivially by centrality. The map factors through a single matrix projection. Otherwise each projection kernel would have full image by normality, and so would their intersection, by successively taking commutators of normal subgroups with full image. This contradicts the trivial image of the common kernel.

Apply \citep[Lemma~18.5]{YCL} to the image of $D$ at this position with the induced surjection. There is a tuple of at most fourteen vectors whose pointwise stabilizer has proper image. Pull back this test to obtain $L'\in\cL$ cutting down the image of $D\cap L'$. We have the separating family of Definition~\ref{def:tests}. The lifts normalize $A_0$ and multiply modulo its units. For $L'\in\cL$ the algebra $\sum_{\ell\in L'}s(\ell)A_0$ is exactly its row algebra and contains $s(Y)$ by \eqref{eq:allrows}. Proposition~\ref{prop:separation} gives $s(Y)\subseteq A_0^\times$.

Every such unit lifts to a preserving $C$-unit by Lemma~\ref{lem:alignspan}. Undoing the correction gives $x'\rho(y)\in x'C^\times$. Thus $Y$ fixes $X'$. This uses only the chosen batch and needs no common correcting unit across batches.
\end{proof}

\section{Keeping only one remaining problem}

The eligible subgroups need not generate another eligible subgroup. They do generate a normal subgroup that fixes the entire remaining orbit. We compute it from frames, so we need no list of the eligible subgroups.

\begin{lemma}\label{lem:frameresidual}
Assume the family target in Lemma~\ref{lem:frameseparation} was chosen canonically. Let $K$ be generated by all eligible subgroups of $S$. In $2^{O(r_0(t+1))}N^{O(1)}$ bit operations one can compute $K\unlhd S$ and $J\Le S$ with $S=KJ$ and $K\cap J$ nilpotent. Then $J$ has the movement gap. A single cyclic answer for $X'$ in $J$ suffices for the full answer at the current positions.
\end{lemma}

\begin{proof}
Eligibility is preserved by conjugation in $S$ by the movement formula and the passive kernel condition. Thus $K$ is normal and perfect. Take the passive kernel $S_0$ in $S$ and its image $\bar S_0$ on the active matrices, with central kernel. For every frame $\xi$ of length at most $4t$ on all active positions let $U_i$ be the span of its marked vectors and $A_i$ the annihilator of its marked forms at $i$. Form
\begin{equation*}
         \bar S_0[\xi]=\{g\in\bar S_0:V_i(g_i-1)\subseteq U_i,\
                              A_i(g_i-1)=0\text{ for every }i\}.
\end{equation*}
These conditions fix bases of $U_i^\perp$ in the dual and $A_i$ in the original space. The stable derived term is perfect with movement at most the frame length, since each difference space lies in $U_i$ and each fixed space contains $A_i$. Conversely the marks used in Lemma~\ref{lem:frameseparation} put every perfect subgroup of movement at most $4t$ into one such group, hence into its stable derived term. This is the construction of \citep[Lemma~18.3]{YCL}.

Each of these perfect subgroups lifts to a perfect subgroup of the same movement by taking the stable derived term of its preimage in $S_0$. Thus $K$ maps onto the generated subgroup in the matrix image. For its full preimage $D$ in $S_0$, the quotient $D/K$ is an image of the central kernel, hence abelian. The stable derived term of $D$ is therefore exactly $K$.

The vector and dual domains at one position have size at most $2^{r_0}$. By \eqref{eq:framebounds} a mark with its position uses $O(r_0)$ bits, so there are at most $2^{O(r_0(t+1))}$ frames. Use Lemma~\ref{lem:presentation} and Proposition~\ref{prop:structure} for the image, point stabilizers and derived groups. Apply \citep[Proposition~4.17(iii)]{YCL} to $K\unlhd S$ to obtain $J$ within the cost. Every eligible subgroup of $J$ lies in $K\cap J$, and a nilpotent perfect group is trivial.

By Lemma~\ref{lem:frameseparation} we have $K\Le S_{X'}$. For a target $Z$ in the remaining orbit Lemma~\ref{lem:fiber} therefore gives
\begin{equation*}
            (X')^S=(X')^J,\qquad T_H(xC,Z)=a K T_J(X',Z) .
\end{equation*}
Adjoin $K$ to the source stabilizer in $J$, using normality in $S$. Make the choice of $J$ from the fixed descriptions of $S,K$. Different alignment labels give the same remaining $S$-orbit and hence the same $J$-orbit. Finally apply Lemma~\ref{lem:cycliccoordinates} to recover the generator and unit in the original module.
\end{proof}

\section{The recursion on complementary positions}

A small batch may remove too little of the problem. We include a common set of positions in every batch at a node and then add positions to cover all small supports. The mass of the common set determines the depth. As in \citep[Definition~20.8 and Proposition~20.12]{YCL}, the order and the maximum element order enter different parts of this count.

\begin{definition}\label{def:frametree}
At the root with active set $I_{\rm in}$ fix
\begin{equation}\label{eq:treethreshold}
 \begin{aligned}
       A&=\sum_{i\in I_{\rm in}}u_i,&
       e&=\max\bigl(\{0\}\cup\{u_i:i\in I_{\rm in}\}\bigr),\\
       v&=r_0(t+1),&
       M_0&=\max(1,2e,\lceil\sqrt{Av}\rceil).
 \end{aligned}
\end{equation}
Fix these parameters and lists throughout. At each node retain all passive positions and let $I$ be the remaining active set. If $\sum_{i\in I}u_i\Le M_0$, the node is terminal. Otherwise take a fixed order and accumulate positions until their mass first reaches $M_0/2$. This seed has mass at most $M_0$ since $e\Le M_0/2$. Take all batches consisting of the seed and at most $4t$ further active positions, with the rows of Definition~\ref{def:frames}. Their positive-dimensional complementary requests are its children. Settle zero dimensions directly. A residual request or one at a terminal on passive positions alone is outside this tree.
\end{definition}

\begin{proposition}\label{prop:frametree}
At a node of prime dimension $m>0$ assign weight
\begin{equation}\label{eq:linearweight}
                    \Psi=m 2^{c_0+\sum_{i\in I}c_i},
                    \qquad c_0\Ge0,\quad c_i\Ge 2b_i ,
\end{equation}
with fixed coefficients throughout the tree. At each nonterminal node at most one residual request of the same weight is needed, on a group with the movement gap. At each terminal at most $2^{M_0}$ passive requests are needed. Every child has prime dimension at most the parent's, and
\begin{equation}\label{eq:treeweight}
               \sum_{\text{nodes}}\Psi\Le\Psi_{\rm in}\,2^{O(v+Av/M_0)} .
\end{equation}
The work of a node with explicit description of size $N_{\rm node}$ apart from these requests and children takes $2^{O(M_0+te+v)}N_{\rm node}^{O(1)}$ bit operations. All requests ask for canonical images with full transporters.
\end{proposition}

\begin{proof}
At a terminal enumerate the actual image on the active labels, of order at most $2^{M_0}$. Its kernel embeds in the passive product. Use one joint lift per image value to move the input, then ask for a cyclic answer in this kernel on the passive domains. Combine all ties by Lemma~\ref{lem:branches}. This includes the empty active set.

At a nonterminal node take the batch objects of Proposition~\ref{prop:onebatch} and apply Lemma~\ref{lem:namedtable} with trivial permutation of the batch names. This imposes one common label on all records in the actual group. The unit choices in distinct records are independent because each record already denotes a class under one simultaneous unit for its batch. Obtain a joint transporter $a$ and the whole stabilizer $S$ of the resulting family. The batches cover every support in Lemma~\ref{lem:frameseparation}. Lemma~\ref{lem:frameresidual} gives one residual request on the same space and algebra. Recompute all group descriptions from the fixed ordered domains.

Padding the seed extensions gives at most $(s+1)^{4t}$ lists. Each row uses at most $4t$ marks and fourteen further vectors of $O(r_0)$ bits each. Thus there are $2^{O(v)}$ batches and source rows. Since $u(B)\Le M_0+4te$, the batch, table and residual costs give the local bound. We enumerate spans before the row calls and permute rows and blocks only on completed records, so neither enumeration multiplies the child count.

Each child for $B$ deletes the entire batch. By \eqref{eq:rowlinear} the child weights per source row sum to at most
\begin{equation*}
                    2^{2b(B)}m 2^{c_0+\sum_{i\in I\setminus B}c_i}
                             \Le\Psi ,
\end{equation*}
since $2b(B)\Le\sum_{i\in B}c_i$ in \eqref{eq:linearweight}. Each child has dimension at most $m$, and their total weight is at most $2^{O(v)}\Psi$. Each step removes mass at least $M_0/2$, giving depth at most $2A/M_0$. This proves termination with the outside calls supplied. Summing by levels gives \eqref{eq:treeweight}. Recover all transporters in reverse order.
\end{proof}
\chapter{Keeping the total width bounded}\label{ch:widths}

At the end of a calculation in Chapter~\ref{ch:frames} the list of matrix positions may be unchanged. The movement gap now permits the changes of group in \citep[Propositions~21.5 and~22.6]{YCL}. We use their group constructions and prove how to transfer a canonical image, including all its labels, through the resulting maps.

The two changes serve different purposes. When every simple section is small and the listed groups satisfy a local order bound, a constant number of changes will suffice. We can afford a constant factor increase in width at each one. In the general case we use two representations at each active position. One measures movement. The other determines a width whose sum will never increase.

\section{Small simple sections}

Fix the integer $\mathfrak r$ in \eqref{eq:namedweights}. It will stay fixed when testing the sizes of sections in the current algorithm, even if a change gives a different bound $r_0$ for frames.

\begin{definition}\label{def:small}
Put $B_*=\lceil\mathfrak r^{7/4}\rceil$. A group is small at this threshold if each nonabelian simple section $T$ has $\log|T|\Le B_*$. Call a nonabelian simple group above the threshold large. In a small-section input take named matrix positions with every $G_i$ small and with
\begin{equation}\label{eq:smallinput}
        \sum_i w_i\Le W,\qquad w_i\Le\mathfrak r,\qquad
        \lceil\log(s+2)\rceil\Le\mathfrak r,\qquad
        \log|G_i|\Le C_2\mathfrak r^{7/8}w_i,
\end{equation}
for an absolute constant $C_2$.
\end{definition}

The last condition is separate. For example, the upper unitriangular group of degree $\mathfrak r$ over $\F_2$ is solvable and has log order $\mathfrak r(\mathfrak r-1)/2$. We obtain the order bound on the passive positions where we use this algorithm.

Smallness is equivalent to the same size condition on the nonabelian composition factors. Indeed for $N\unlhd G$ and a surjection $D\to T$ from $D\Le G$ to a nonabelian simple group, $D\cap N$ has image either $T$ or $1$. In the first case $T$ is a section of $N$ and in the second the map factors through $DN/N$. Iterate down a composition series. The converse holds since each composition factor is a section. Smallness passes to subgroups, quotients, extensions and finite products.

\begin{lemma}\label{lem:smallchange}
Let a residual group $J$ satisfy the movement gap with all listed positions active and small, as in Definitions~\ref{def:frames} and~\ref{def:gap}. Only the solvable factor is passive. Matrix actions allow central kernels. Write
\begin{equation*}
      w_i=n_i\lceil\log Q_i\rceil,\quad W_a=\sum_i w_i,\quad
      U=\sum_i n_i^2\log Q_i,\quad \lambda=\log(r_0+2).
\end{equation*}
One can find $B\Le J$ of log index $O(W_a(1+\lambda^3/t))$. For each left coset $aB$ a cyclic problem in prime dimension $m$ reduces to cyclic problems in a new product with sum of prime dimensions at most $m$. This product has a solvable passive factor and small active listed groups $G'_j$ with central-kernel actions of dimensions $h_j$ over fields of sizes $Q'_j$ in characteristic $p$. For $w'_j=h_j\lceil\log Q'_j\rceil$,
\begin{equation}\label{eq:smallchange}
 \begin{aligned}
       \sum_j w'_j&=O(W_a),&
       U'=\sum_j h_j^2\log Q'_j&\Le C_3 U/t,\\
       \log|G'_j|&=O(\mathfrak r^{7/8}w'_j),&
       b'_j=\log\max_{g\in G'_j}|g|&=O(w'_j).
 \end{aligned}
\end{equation}
The new active list satisfies the width, log count and order conditions in \eqref{eq:framebounds} with $r'_0=O(r_0)$ and absolute constants. Construction before enumeration and direct work per coset each take $2^{O(r_0^2)}N^{O(1)}$ bit operations.
\end{lemma}

\begin{proof}
Perfect subgroups have trivial solvable image. Thus the gap covers every nontrivial perfect subgroup of $J$. The central kernels, widths and characteristic now permit \citep[Proposition~21.5]{YCL}. Take its subgroup $B$ with the stated index, a normal $p$-subgroup $D$ of $B$ and an epimorphism
\begin{equation*}
                  \alpha:R\times\prod_j G'_j\twoheadrightarrow B/D ,
\end{equation*}
where $R$ is solvable on the current domains. Each listed group covers a nonalternating simple section $T_j$ of $J$ with central kernel. We get the cost, width and log count bounds, contraction of $U$, the bound on $b'_j$ and
\begin{equation*}
            \log|G'_j|=O(\log|T_j|),\qquad
            \log|T_j|\Le h_j^2\log Q'_j\Le64\log|T_j|.
\end{equation*}

By closure the $T_j$ and their central covers are small. The stronger order bound in \eqref{eq:smallchange} follows from
\begin{equation*}
       \log|T_j|\Le\sqrt{B_*}\sqrt{\log|T_j|}
           \Le\sqrt{B_*}\,h_j\sqrt{\log Q'_j}
           =O(\mathfrak r^{7/8}w'_j).
\end{equation*}

Traverse all left cosets $aB$ by Lemma~\ref{lem:index}. Use the fixed coset encoding of Lemma~\ref{lem:presentation} in an ordered dictionary. The key length and $\log[J:B]$ are polynomial in the original data. As in \citep[Proposition~21.5]{YCL}, the work per coset is polynomial in the presentation size. Compress generators as ties occur.

Move the input by $a$ in the original space. Apply Proposition~\ref{prop:centraldescent} on $B$ with $N_1=D$ and $M=1$. For each requested subgroup of $B/D$ take its full preimage under $\alpha$, pulling the action back as in Lemma~\ref{lem:changecover}. Only this preimage needs an action. The sum of dimensions is at most $m$ per coset, with direct work polynomial in the constructed data.

Project the replies and restore the labels of $B$ through the descent. Use Lemma~\ref{lem:branches} on $J$ with the same $B$, epimorphisms and list on every branch. If $D$ moves the original cyclic subspace, that motion has already been handled in the descent before making any quotient request.
\end{proof}

\begin{theorem}\label{thm:smallsections}
For a small-section input the cyclic problem, with all its outputs, has a deterministic algorithm of bit cost $2^{O(W+\mathfrak r^2)}N^{O(1)}$.
\end{theorem}

\begin{proof}
Declare all listed groups active, put $t=\lceil\mathfrak r^{1/8}\rceil$ and start a tree of Definition~\ref{def:frametree}. At each residual request use Lemma~\ref{lem:smallchange} to start new trees, stopping these changes after the eighth along any path. All new listed groups are active. Only the solvable factor is passive. Keep the threshold $B_*$.

Initially $r_0=\mathfrak r$. At most eight constant factor increases give $W_a=O(W)$ and a choice $\mathfrak r\Le r_0=O(\mathfrak r)$ in every tree. Deletions only lower the sums. Initially powers of a matrix in dimension $n_i$ lie in an algebra of dimension at most $n_i$ by Cayley--Hamilton, so faithfulness gives $b_i\Le w_i$. At subsequent changes \eqref{eq:smallchange} gives $b_i=O(w_i)$. The initial order bound of \eqref{eq:smallinput} and its preservation give, for the parameters in \eqref{eq:treethreshold},
\begin{equation*}
       A=O(\mathfrak r^{7/8} W),\qquad
       e=O(\mathfrak r^{15/8}),\qquad v=O(\mathfrak r^{9/8}) .
\end{equation*}
Hence $te=O(\mathfrak r^2)$ and $Av/M_0\Le\sqrt{Av}=O(\mathfrak r\sqrt W)$. Using $2\mathfrak r\sqrt W\Le\mathfrak r^2+W$ gives
\begin{equation*}
                      M_0+te+v+Av/M_0=O(W+\mathfrak r^2).
\end{equation*}

Initially $U_0\Le\mathfrak r W$. On a path making eight changes the new quadratic sum satisfies
\begin{equation*}
              U_8\Le (C_3/t)^8 U_0
                  \Le C_3^8\mathfrak r W/t^8=O(W).
\end{equation*}
The active order condition gives total log order $O(W)$ there. Enumerate the actual active image at this point or at a terminal of an earlier tree, where the image has size at most $2^{M_0}$. Move the entire input by a joint lift for each value. The kernel embeds in the solvable factor. Use Theorem~\ref{thm:solvable} on the ordinary subspace $xC$ with its projective action, combine the ties by Lemma~\ref{lem:branches} and apply Lemma~\ref{lem:cycliccoordinates}. This also settles an empty list.

Take $c_i=2b_i$ and $c_0=0$ in Proposition~\ref{prop:frametree}. In a tree with input dimension $m$ the sum of node dimensions is at most $m2^{O(W+\mathfrak r^2)}$. At each node the one possible change uses at most $2^{O(W)}$ cosets since $\log^3(r_0+2)/t=O(1)$. Per coset its outgoing dimensions sum to at most the node dimension. Thus even the sum of the dimensions through all eight changes is bounded by $m2^{O(W+\mathfrak r^2)}$ in the initial parameters. This also counts the positive-dimensional nodes.

Within each tree keep the retained domains, compress generators and evaluate the new matrices on them. Rebuild the algebra and field in current basis coordinates. A positive prime dimension bounds the absolute degree and matrix dimension. Each description in a tree has length bounded by a fixed polynomial in that tree's initial data, independently of depth. A change rebuilds the solvable domain, lists and action in size $2^{O(\mathfrak r^2)}$ times a fixed polynomial in the current data. Only eight such substitutions are needed, leaving an absolute polynomial exponent. The direct work and all terminal calculations therefore fit the bound. Correctness follows by induction on the number of remaining changes and then the remaining active mass.
\end{proof}

\section{Two representations on the active list}

A constant factor increase in total width at each of $\lceil\log\mathfrak r\rceil$ changes could cost a power of $\mathfrak r$. We will keep the widths of newly passive and newly active positions within the old sum. At the same time we need the quadratic sum measuring the sizes of active groups to decrease.

\begin{definition}\label{def:tworeps}
As in \citep[Definition~22.1]{YCL}, take the actual passive image $P_0$ on the solvable factor and the passive listed groups. Assume $P_0$ small at the original threshold. Give each active position two representations with central kernels in characteristic $p$,
\begin{equation*}
        \psi_i:G_i\to\GL_{a_i}(q_i),\qquad
        \eta_i:G_i\to\GL_{n_i}(Q_i).
\end{equation*}

The first gives the inherited width. Use the second for \eqref{eq:framebounds}, the quadratic sum and the movement gap, testing only perfect subgroups trivial on $P_0$. Write
\begin{equation}\label{eq:twoweights}
     w_i=a_i\lceil\log q_i\rceil\Le\mathfrak r,\quad
     W_a=\sum_i w_i,\quad U=\sum_i n_i^2\log Q_i,\quad
     z=\sum_i\log|\ker\psi_i| .
\end{equation}
These sums refer just to the active list.
\end{definition}

\begin{proposition}\label{prop:twochange}
Let $\mathfrak r$ be sufficiently large, and let the current label subgroup $J$ of the product in Definition~\ref{def:tworeps} have the movement gap. A cyclic problem in prime dimension $m$ reduces to cyclic problems in subgroups of a new product with passive image $P'_0$ and new active groups $G'_j$. The passive image is small. It keeps the old passive positions and adds small faithful matrix positions of widths $v_i\Le\mathfrak r$ and log orders $O(\mathfrak r^{7/8}v_i)$. With primes for the new active data and absolute constants we have
\begin{equation}\label{eq:change}
 \begin{aligned}
     \sum_i v_i+\sum_j w'_j&\Le W_a,& w'_j&\Le\mathfrak r,\\
     n'_j\lceil\log Q'_j\rceil&=O(w'_j),& U'&\Le C_4 U/t,\\
     z'&=O(W_a/\sqrt{\mathfrak r}),& b'_j&=O(w'_j),\\
     \log|G'_j|&=O\bigl((n'_j)^2\log Q'_j\bigr).
 \end{aligned}
\end{equation}

The requests have prime dimensions satisfying
\begin{equation}\label{eq:twosum}
                   \sum_\nu m_\nu\Le 2^{2z+O(W_a/\sqrt{\mathfrak r})}m .
\end{equation}
The answer recovers all original labels and a correcting unit. The remaining bit cost is $2^{O(\mathfrak r^2+z+W_a/\sqrt{\mathfrak r})}N^{O(1)}$.
\end{proposition}

\begin{proof}
We describe precisely the group data we use from \citep[Lemmas~22.4 and~22.5 and Proposition~22.6]{YCL}. The passive image is small, the two actions have central kernels, the first satisfies the width bound in \eqref{eq:twoweights} and the gap on the passive kernel uses the second action. Thus the proposition supplies $H_0\unlhd J$ and
\begin{equation*}
                     \pi:H_0\twoheadrightarrow P'_0\times\prod_j T_j,
\end{equation*}
with large simple $T_j$. For $N_1=\ker\pi$ there is a normal $p$-subgroup $D$ of $H_0$ in $N_1$ with
\begin{equation}\label{eq:groupchange}
 \begin{aligned}
      \log[J:H_0]&=O(W_a/\sqrt{\mathfrak r}),\qquad
      N_1/D\Le Z(H_0/D),\\
      \log|N_1/D|&\Le z+O(W_a/\sqrt{\mathfrak r}).
 \end{aligned}
\end{equation}
At position $i$ the construction uses the actual projection of $J$ and semisimplifies its first matrix image over the original field. The fixed summand for the large components supplies a faithful image $L_i$ of width $v_i$ equal to its dimension times $\lceil\log q_i\rceil$. Omit zero summands. These are precisely the small images with the order bound given by the cited Lemma~22.5. The group $P'_0$ is the joint image of $H_0$ in $P_0\times\prod_i L_i$.

The listed groups $G'_j$ over $T_j$ come with two representations and exactly the bounds in \eqref{eq:change}. The width inequality counts disjoint summands of the first representations. The contraction uses movement in the second ones. We use the construction bound $2^{O(\mathfrak r^2)}N^{O(1)}$ before enumeration. In particular the new product is given by individual domains and generators, with the passive positions still on their joint domains.

Traverse the cosets $aH_0$ by Lemma~\ref{lem:index}. First move the input by $a$. Use Proposition~\ref{prop:centraldescent} on $H_0$ with $M=|N_1/D|$. For each actual image subgroup $Y\Le P'_0\times\prod_j T_j$ use its full preimage under
\begin{equation*}
           \alpha:P'_0\times\prod_j G'_j\twoheadrightarrow P'_0\times\prod_j T_j .
\end{equation*}
Even though the target of $\pi$ is a product, $Y$ can impose new relations between the factors. Only $\alpha^{-1}(Y)$ needs the pulled-back action. Both epimorphisms and the choice of positions are fixed before moving the input. Later subgroups and origins depend on fixed data and the chosen prefixes in that branch.

Project the answers by $\alpha$ and restore the original labels through $\pi$, including the scalar corrections of Proposition~\ref{prop:centraldescent}. Every branch gives a canonical answer for the same $H_0$ action. Combine them by Lemma~\ref{lem:branches} and recover the original unit by Lemma~\ref{lem:cycliccoordinates}. By \eqref{eq:centralcharge} the total dimension is at most
\begin{equation*}
                [J:H_0]\,|N_1/D|^2 m
                    \Le 2^{2z+O(W_a/\sqrt{\mathfrak r})}m ,
\end{equation*}
using \eqref{eq:groupchange}. The other work per coset is polynomial in the constructed data and $M$, as claimed.
\end{proof}

\section{Counting several trees together}

Begin with all positions active and use the given faithful matrices for both representations. Keep $B_*$ fixed. Take an integer $t\Ge\max(1,2C_4)$ and assume $\mathfrak r$ is sufficiently large for Proposition~\ref{prop:twochange} and at least $t$. Put $k=\lceil\log\mathfrak r\rceil$. An entry at level $j<k$ starts a frame tree. Complementary calls stay in the tree. Each residual call uses Proposition~\ref{prop:twochange} and sends its requests to level $j+1$. At a terminal enumerate the remaining active image and use the passive calculation in its kernel. At level $k$ go directly to this enumeration.

At a node $c$ let $W_c$ sum the inherited widths of active positions and the widths of all retained passive listed positions. Use $U_c,z_c$ from \eqref{eq:twoweights} on its active list and write $m_c$ for its prime dimension.

\begin{lemma}\label{lem:levelwidth}
At a node $c$ of level $j$ we have
\begin{equation}\label{eq:levelwidth}
       W_c\Le W,\qquad U_c\Le 2^{-j}\mathfrak r W,\qquad
       z_c=O(W/\sqrt{\mathfrak r}).
\end{equation}
For absolute $C_0,C_1$ the choice $r_0=C_0\mathfrak r$ meets all frame bounds, and at each active position
\begin{equation*}
            2b_i\Le C_1 w_i,\qquad \log|G_i|\Le C_1 n_i^2\log Q_i.
\end{equation*}
Each terminal kernel embeds faithfully in a small-section input of total width at most $W$ with parameter $O(\mathfrak r)$.
\end{lemma}

\begin{proof}
Initially $W_c=W$, $z_c=0$ and $U_c\Le\mathfrak r W$. The local bounds follow by counting matrices and using Cayley--Hamilton for a single matrix. Complementary calls delete the batch and leave the passive positions unchanged. Taking subgroups does not enlarge the lists.

At a residual node use the actual passive projection. It is small by closure. The gap tests exactly the perfect subgroups trivial there. By Proposition~\ref{prop:twochange} the new passive positions are faithful images on fixed summands, small and satisfying the stronger order bound in \eqref{eq:smallinput}. Keep every old passive position. The disjoint width inequality in \eqref{eq:change} gives $W_{\rm next}\Le W_c$, while the new quadratic sum is at most $C_4 U_c/t\Le U_c/2$. The new sum of log kernel orders is $O(W_a/\sqrt{\mathfrak r})$ and replaces the previous one since only the newly constructed groups are active. The local bounds in \eqref{eq:change} have absolute constants independent of the incoming list.

Every listed position has positive width. The number is at most $W\Le s\mathfrak r$ for the initial count $s$, so its rounded log count with two added is $O(\mathfrak r)$. The second matrix widths are bounded by a fixed multiple of the inherited ones. This supplies a single $r_0$ and proves \eqref{eq:levelwidth} by induction.

At enumeration the kernel embeds in the passive product, with the original solvable permutation domain and all retained small positions. Keep its actual image. Treat those listed groups as the active list of Theorem~\ref{thm:smallsections} with parameter
\begin{equation*}
          \mathfrak r_{\rm pass}=\max(\mathfrak r,\lceil\log(W+2)\rceil)
                                  =O(\mathfrak r).
\end{equation*}
Increasing the threshold in this separate calculation preserves smallness and the order bounds.
\end{proof}

\begin{lemma}\label{lem:levelsums}
For initial prime dimension $m_{\rm in}>0$ the sum of the prime dimensions of all nodes through level $k$, including terminals and excluding the separate passive calculations, is at most
\begin{equation*}
                       m_{\rm in} 2^{O(W+\mathfrak r^2)} .
\end{equation*}
\end{lemma}

\begin{proof}
Give node $c$ the weight $\Psi_c=m_c2^{C_1W_c}$ from Lemma~\ref{lem:levelwidth}. Inside a tree the passive width is fixed and contributes the constant exponent $c_0$ in \eqref{eq:linearweight}. Deleting a batch removes at least twice the corresponding sum of the $b_i$ in the exponent. At the root of a tree of level $j<k$ we have
\begin{equation*}
           A=O(2^{-j}\mathfrak r W),\qquad
           e=O(\mathfrak r^2),\qquad v=O(\mathfrak r).
\end{equation*}
Indeed $1+\lceil\log|G_i|\rceil=O(n_i^2\log Q_i)$ and the second widths are $O(\mathfrak r)$. The threshold is fixed within the tree. By \eqref{eq:treeweight} and $Av/M_0\Le\sqrt{Av}$ the total weight in that tree divided by the incoming weight is at most
\begin{equation*}
                 2^{O(v+Av/M_0)}
                       \Le 2^{O(\mathfrak r+2^{-j/2}\mathfrak r\sqrt W)} .
\end{equation*}

At any node there is at most one residual problem. By \eqref{eq:twosum} and \eqref{eq:levelwidth} the sum of all prime dimensions sent to the next level from $c$ is at most $2^{O(W/\sqrt{\mathfrak r})}m_c$, including all cosets and field extensions. Since every new width sum is at most $W_c$, the outgoing weight is at most $2^{O(W/\sqrt{\mathfrak r})}\Psi_c$.

First sum the trees of one level, then multiply their total weight by the outgoing factor to bound the next level's entry weight. The logarithm of the product of all tree and change factors is
\begin{equation*}
       O\Bigl(k\mathfrak r+\mathfrak r\sqrt W
                 \sum_{j=0}^{k-1}2^{-j/2}
                           +k W/\sqrt{\mathfrak r}\Bigr)
                       = O(W+\mathfrak r^2).
\end{equation*}
Here $k=O(\sqrt{\mathfrak r})$ and $2\mathfrak r\sqrt W\Le\mathfrak r^2+W$. Sum over the levels with a further factor $k+1$ and include the initial weight $m_{\rm in}2^{C_1W}$. The weight at every node is at least its prime dimension, giving the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:named}]
For the cyclic problem return zero and all labels if $x=0$. With no listed groups use Theorem~\ref{thm:solvable} on $xC$ and Lemma~\ref{lem:cycliccoordinates}. For $\mathfrak r$ in the bounded initial range excluded above, the log order of all listed groups together is at most $\mathfrak r W=O(W)$. Enumerate their actual joint image and use the solvable kernel on the original permutation domain.

In the remaining range use the levels above. Lemma~\ref{lem:frameresidual} gives the gap required for Proposition~\ref{prop:twochange}. At level $k$, Lemma~\ref{lem:levelwidth} gives $U_c\Le W$, so the active projection has order at most $2^{O(W)}$. Enumerate its actual elements and lift them to the node labels. At earlier terminals use the bound $2^{M_0}$. In both cases the kernel satisfies the hypotheses of Theorem~\ref{thm:smallsections} on the passive positions. Merge its answers by Lemma~\ref{lem:branches}.

Induct on the number of remaining changes and then the active mass. The changes project the auxiliary cover answers and restore the label kernels at the appropriate objects. Lemma~\ref{lem:frameresidual} restores the perfect subgroup omitted in the remaining calculation. Each alignment retains a full target stabilizer. Lemma~\ref{lem:cycliccoordinates} gives the generator and unit. This proves the single-input assertion in the setting of \citep[Theorem~22.9]{YCL}.

For the bit cost rebuild each problem on the solvable domain and the disjoint union of the individual regular domains. Every listed group has size at most $2^{O(\mathfrak r^2)}$ by the passive matrix and active order bounds. There are at most $W$ positions. The original solvable permutation domain stays unchanged until the separate passive calculation. Compress generators on this joint domain by Lemma~\ref{lem:presentation}, evaluate lifts at the caller and supply the new matrices directly. Keep the return maps at the caller.

Store the field by a prime basis and multiplication table, the space in basis coordinates and the commuting algebra by a matrix basis. At a positive node both the absolute field degree and the matrix dimension are at most $m_c$. The description size is therefore bounded by a fixed polynomial in the original data, $2^{O(\mathfrak r^2)}$, $W$ and $m_c$. By Lemma~\ref{lem:levelsums} it is $2^{O(W+\mathfrak r^2)}N^{O(1)}$ directly in the original parameters. The temporary extension degrees in the central calculation are at most $2^{O(W/\sqrt{\mathfrak r})}$ by \eqref{eq:groupchange} and \eqref{eq:levelwidth}.

The frame parameters give $M_0=O(\mathfrak r^2+\mathfrak r\sqrt W)$ and $te=O(\mathfrak r^2)$. Thus the work per node, including changes of group and the entire passive calculation on each terminal branch, fits $2^{O(W+\mathfrak r^2)}N^{O(1)}$. Multiplication by the node bound leaves this form unchanged.

Finally apply Lemma~\ref{lem:stack} for an ordinary subspace. This increases the prime dimension to at most its square at the entrance, without changing the groups or widths. Rank zero is immediate.
\end{proof}

\section{When the larger positions have fixed names}

For the next chapter we allow some names to move. Positions whose matrix widths exceed the logarithmic scale will still be fixed. We explain how to choose an ordinary subspace on a batch that contains all those positions, and how to use that calculation on the span of the complementary translates of one vector.

\begin{definition}\label{def:mixed}
Partition $k$ positions into letter sets $\Omega_i$ of size at least five and sets $\Lambda_j$ of local positions with identical matrix group, field and basis in each type. At each local position use a listed group $G_i\Le\GL_{n_i}(E_i)$ with $n_i\Ge1$ and its regular domain. Write $L_j$ for the common group on $\Lambda_j$. Use the actual subgroup and the ambient group
\begin{equation}\label{eq:mixed}
          H\Le\widehat G=\prod_i\Alt(\Omega_i)\times
                      \prod_j\bigl(L_j\wr\Sym(\Lambda_j)\bigr).
\end{equation}
The wreath factors act by local arrows and permutations of positions. Give a projective action of the entire $\widehat G$ on an $F$-space $V$ with $p=\operatorname{char}F$. Assume lifts of disjointly supported elements in the product of local wreath factors commute as matrices. Use the scalar algebra $F1_V$.

For widths give each letter a trivial group on a binary line. As in \citep[Definition~24.1]{YCL} put
\begin{equation}\label{eq:heavy}
 \begin{aligned}
         w_i&=n_i\lceil\log|E_i|\rceil,& W&=\sum_i w_i,\\
         u&\Ge\max(5,k),&\lambda&=\lceil\log(u+2)\rceil,\\
         \mathfrak r&\Ge\max\bigl(\{3,\lambda\}\cup\{w_i:1\Le i\Le k\}\bigr),&
         \cH&=\{i:w_i\Ge\lambda\}.
 \end{aligned}
\end{equation}
The integers $u,\mathfrak r$ and local data count in $N$. The heavy positions in $\cH$ have separate singleton types and fields of characteristic $p$. Light positions have unrestricted field characteristics.
\end{definition}

For a nonempty $B$ containing $\cH$ and at most $12\mathfrak r\lambda^2$ light positions, let $M_B$ be the product on $B$ of alternating groups on its letter parts and full wreath groups on its local parts. Let $\widehat Y_B$ be the product on the complement of full local wreath groups and alternating groups on complementary letter parts of size at least five. Fix shorter complementary letter parts pointwise. As in \citep[Definitions~6.34 and~6.35]{YCL} use
\begin{equation}\label{eq:batchspan}
 \begin{aligned}
          H_B&=\{h\in H:B^h=B\},\qquad
          H_B^\circ=H\cap(M_B\times\widehat Y_B),\\
          U_B(x)&=\Span_F\{x\rho(v):v\in\widehat Y_B\}.
 \end{aligned}
\end{equation}
The span uses the full ambient complement even if the actual projection there is small.

\begin{corollary}\label{cor:heavy}
A subgroup of the product of fixed heavy matrix groups with a supplied projective action can canonize an ordinary subspace with all its transporting labels in $2^{O(W+\mathfrak r^2)}N^{O(1)}$ bit operations. For any $R\Le M_B$ the corresponding bound is
\begin{equation*}
                         2^{O(W+u+\mathfrak r^2)}N^{O(1)} .
\end{equation*}
For $L\Le H_B^\circ$ the same cost gives a canonical image $U^0$ of $U_B(x)$ under $L$, the full transporter in $L$, the actual target stabilizer $L_{U^0}$ and the ambient stabilizer $P_B=(M_B)_{U^0}$. No complementary calls are needed.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:named} on the heavy product with trivial solvable factor. The widths sum to at most $W$, the log count is bounded by $\lambda$ and the characteristic agrees at every heavy position. Only the actual subgroup needs an action for this assertion.

For $R\Le M_B$ project onto the light positions inside $B$, with both permutations and local arrows. Call the map $\ell$ and let $R_H$ be its kernel. Each light position has local log order at most $w_i^2\Le\lambda^2$ and at most $k$ possible images. As in \citep[Lemma~24.3]{YCL},
\begin{equation*}
            \log|\ell(R)|\Le 12\mathfrak r\lambda^2(\lambda^2+\lambda)
                              =O(\mathfrak r^2+u),
\end{equation*}
using $2\mathfrak r\lambda^4\Le\mathfrak r^2+\lambda^8$ and $\lambda^8=O(u)$. Enumerate this image with lifts to $R$. For each left coset of $R_H$ move the subspace by the entire lift, including its heavy part. The kernel embeds in the heavy product since all its other coordinates are trivial. Use the first assertion in this fixed kernel, retaining all relations between heavy coordinates. With no heavy positions the kernel is trivial. Combine the ties by Lemma~\ref{lem:branches}.

The lifts of the two sides in \eqref{eq:batchspan} commute. Disjoint local moves commute by hypothesis. Across a split letter set the retained complementary alternating group is trivial or perfect, so its scalar commutator character is trivial. For distinct factors involving letters use the original perfect letter factor likewise. Close $Fx$ linearly under the ambient complement generators to obtain $U_B(x)$. For $(g,v)\in L$ we have
\begin{equation*}
                    U_B(x\rho(g,v))=U_B(x)\rho(g),
\end{equation*}
since $v$ permutes the complementary translates up to scalar. Apply the ordinary calculation with $R=\operatorname{pr}_{M_B}L$. Pull the transporter to $U^0$ back to $L$ including the full projection kernel. To move $x$ use an actual joint lift.

Next use $R=M_B$ on input $U^0$. Its source stabilizer gives $P_B$ independently of the second image. The first target stabilizer is
\begin{equation*}
                         L_{U^0}=\{(g,v)\in L:g\in P_B\}.
\end{equation*}
Two joint transporters $h_1,h_2$ to $U^0$ satisfy $h_1^{-1}h_2\in L_{U^0}$. Thus the moved vectors lie in one orbit under this group up to scalar, as needed to continue on the line through the vector.
\end{proof}

For example, take $F=\F_3$, $k=3$, $u=5$ and $\mathfrak r=4$. Give the first position the group of order two generated by $\diag(1,-1)$, and the two remaining positions identical groups $\GL_1(3)$. Their widths are $4,2,2$ and $\lambda=3$. On $V=F^3$ let the respective generators $h,a,v$ change the sign of one coordinate each. Let the light transposition exchange the last two coordinates. Take $H=L=\langle hav\rangle$, let $B$ consist of the first two positions and put $x=(1,1,1)$. The span $U_B(x)$ is the plane generated by $(1,1,0)$ and $(0,0,1)$. The actual projection $\langle ha\rangle$ preserves this plane, while the full batch group moves it by $h$. Even the allowed projected label $ha$, applied alone, changes the line through $x$. Its joint lift $hav$ fixes that line.

If we start in the setwise stabilizer $H_B$, record the sign on the batch part of each cut letter set. For a complementary part of size below five record its full permutation as well. The common kernel is $H_B^\circ$. Each cut contributes at most $2\cdot4!=48$ values. Hence
\begin{equation*}
              [H:H_B]\Le 2^k,\qquad [H_B:H_B^\circ]\Le48^{|B|},
\end{equation*}
as in \citep[Lemma~6.36]{YCL}. The first index counts possible names of the batch. After moving the name to its reference, enumerate the left cosets of $H_B^\circ$ in $H_B$. Since $H_B$ normalizes the ambient complement, apply the same calculation in each coset and merge by Lemma~\ref{lem:branches}. Both indices fit the bound in Corollary~\ref{cor:heavy}.

For later use suppose there are $b\Ge1$ invocations with input lengths at most $(\Qd N_0)^{O(1)}$, where $N_0$ is the original length. If each invocation satisfies
\begin{equation*}
            \log b+W+u+\mathfrak r^2=O(r_d^2+\log N_0),
\end{equation*}
the total cost is $(\Qd N_0)^{O(1)}$. Thus the local exponent can use part of the logarithm of the original size.

\addtocontents{toc}{\protect\NextContentsPage}
\part{Moving positions and affine points}
\chapter{Cyclic subspaces at moving positions}\label{ch:light}

Consider a vector whose translates by a group span the whole space. Any linear map commuting with this group is determined by its value on the vector. We will use this fact to replace an intersection of algebras by a table of smaller problems. We can choose the table image before the final choice on the vector.

\section{The order of a local group}

Use the positions of \eqref{eq:mixed} with an arbitrary listed finite group $L_j$ on each local type. We retain the projective action of the whole ambient group on $V$ and the commutation for disjoint local supports of Definition~\ref{def:mixed}. In place of the scalars allow any unital algebra $C\Le\End_F(V)$ commuting elementwise with the lifts. Give it by a basis. The question concerns the cyclic subspace $xC$ under the actual group $H$. The answer for zero or no positions is immediate.

On the regular fibers a move takes $(i,z)$ to $(i^g,zg_i)$, so that $(gh)_i=g_i h_{i^g}$. A letter has a trivial group. A position is fixed \emph{trivially} if its name is fixed and its arrow is the identity. A subgroup's support consists of positions it does not fix trivially. Let $\ell_i$ be the log order at $i$. As in \citep[Definition~7.25]{YCL}, use
\begin{equation}\label{eq:orderwidth}
          a_i=\max(1,\lceil\ell_i\rceil),\qquad
          h(a)=1+\lfloor\log a\rfloor,\qquad
          \omega=\sum_i h(a_i).
\end{equation}
The largest order enters separately in the following bound.

\begin{theorem}\label{thm:light}
For $k\Ge1$ put $a_{\max}=\max_i a_i$. A full answer for $xC$ under $H$ has deterministic bit cost
\begin{equation*}
                     2^{O(\omega+a_{\max}^3)}N^{O(1)}.
\end{equation*}
There is no condition on the composition factors of $H$.
\end{theorem}

In particular if $u\Ge\max(5,k)$ and $a_{\max}\Le\lceil\log(u+2)\rceil^2$, the cost is $2^{O(\omega+u)}N^{O(1)}$. We first choose several spans. Chapter~\ref{ch:coordinates} uses this method for much larger matrix groups.

\section{The two entries at a batch}

Different cyclic subspaces can give the same span of complementary translates. We retain a second subspace inside that span to restrict the remaining labels.

Let $\cB$ be an $H$-invariant family of nonempty subsets of positions. Call its members batches. Use $M_B,\widehat Y_B,H_B,H_B^\circ,U_B(x)$ from \eqref{eq:batchspan} for any such $B$, without a width condition. Fix the letters of each complementary part of size less than five individually. For the moment abbreviate
\begin{equation*}
           M=M_B,\qquad Y=\widehat Y_B,\qquad
           Q=\operatorname{pr}_M H_B^\circ,\qquad U=U_B(x).
\end{equation*}
The commutation and index arguments after Corollary~\ref{cor:heavy} apply to these groups. In particular $[H_B:H_B^\circ]\Le48^{|B|}$. For $c\in C^\times$ and $h\in H$ we have
\begin{equation}\label{eq:movingspan}
              U_{B^h}(x\rho(h)c)=U_B(x)\rho(h)c .
\end{equation}
Indeed $h^{-1}Yh=\widehat Y_{B^h}$ and scalar factors leave the span unchanged. The same identity holds inside the batch for $h\in M$. We now assume $x\ne0$.

\begin{definition}\label{def:batchtests}
Use the corrected lifts of \citep[Definition~6.37]{YCL}. For one span put
\begin{equation}\label{eq:batchlifts}
 \begin{aligned}
            P=P(U)&=\{g\in M:U\rho(g)c_g=U\text{ for some }c_g\in C^\times\},\\
            C_U&=\{c\in C:Uc\subseteq U\},\qquad A=A(U)=C_U|_U,\\
            s(g)&=(\rho(g)c_g)|_U\qquad(g\in P),\qquad s(1)=1 .
 \end{aligned}
\end{equation}
A test consists of a name $q$ and a subgroup $L_q(U)\Le P_q$. Use a finite nonempty set of names on each batch, transported by $H$ with the batch and by $M$ inside it. The names are fixed by the complement. For $b=\rho(h)c$ as in \eqref{eq:movingspan}, including the actions within the batch, require
\begin{equation*}
                   L_{q^h}(Ub)=h^{-1} L_q(U) h .
\end{equation*}
Require the name laws and this covariance for products of the allowed changes as well. In $\End_F(U)$ put
\begin{equation}\label{eq:testalgebras}
                   D_q=\sum_{\ell\in L_q(U)}s(\ell)A,\qquad
                   D_*=\bigcap_q D_q .
\end{equation}
\end{definition}

\begin{lemma}\label{lem:batchlifts}
The corrected lifts for $g$ form $s(g)A^\times$. They satisfy \eqref{eq:liftlaw} and normalize $A$. Each $D_q$ in \eqref{eq:testalgebras} is a unital algebra containing $A$ and commuting elementwise with the lifts of $Y$ on $U$. Under a change $b:U\to Ub$ as above, conjugation carries $A,D_q,D_*$ to their counterparts on $Ub$, with $q$ replaced by $q^h$. These constructions take polynomial time in the data and test list given generators for $P$ and the $L_q$.
\end{lemma}

\begin{proof}
The action on unit orbits is well defined by commutation. Thus $P$ in \eqref{eq:batchlifts} is the stabilizer of $[U]_C$ in $M$. An ambient unit preserving $U$ has inverse preserving $U$ by dimension. Restriction maps $C_U^\times$ onto $A^\times$ by Lemma~\ref{lem:unitlift}. For two corrections $c_g,c'_g$ we have $c_g^{-1}c'_g\in C_U^\times$, and multiplying on the right by any such unit is possible. Conjugation by $\rho(g)c_g$ preserves $C_U$. A product of corrected lifts is a corrected lift of the product, absorbing the scalar into $C^\times$. This proves the assertions on lifts without interchanging the two corrections.

Consequently $(s(\ell)A)(s(\ell')A)\subseteq s(\ell\ell')A$, giving the algebra assertion. The matrices in each summand commute with the complementary lifts by the cut and by commutation with $C$. Conjugation by $b$ carries $C$ onto itself and the ambient batch group to the new one up to scalars on lifts. It thus takes corrections bijectively to corrections for the conjugate elements. Covariance gives the claim for the sums and intersection.

Compute $C_U$ by making the induced map from $U$ to $V/U$ zero. For any prescribed $g\in P$, Corollary~\ref{cor:subspaces} supplies a correcting unit by comparing $U\rho(g)$ and $U$ to their common image. Close $A$ linearly under left multiplication by corrected generator lifts of $L_q$ and their inverses. The product law gives exactly $D_q$, using at most $(\dim_F U)^2$ independent matrices. Compute the intersection by linear equations.
\end{proof}

Write $[(U,Z)]_C$ for the set of pairs $(Uc,Zc)$ using one common $c\in C^\times$. The outer row with name $B$ is
\begin{equation}\label{eq:outerrow}
                  R_B(x)=\bigl(B,[(U_B(x),xD_*(U_B(x)))]_C\bigr).
\end{equation}
This array is an equivariant function of $xC$. In fact $b=\rho(h)c$ takes the pair to $(Ub,(xD_*)b)$ by \eqref{eq:movingspan} and Lemma~\ref{lem:batchlifts}. The simultaneous unit orbit removes the last unit and any scalar ambiguity. Every change of generator of $xC$ arises from such a unit by Lemma~\ref{lem:unitlift}.

\section{Choosing the array}

Two computations enter the choice of a single row. The first chooses a subspace before any recursion. The second uses the remaining positions. It will be important that the cost of the first computation is paid only once for each group for which we need it in a branch.

For $R=Q$ and $R=M$ assume that we can choose an actual $U^0$ constant on the orbit of $U$ under $R$ and $C^\times$, with a pair $g_0,c_0$ taking $U$ to $U^0$ and all $g\in R$ taking $[U]_C$ to $[U^0]_C$. Fix the representative under the units by Corollary~\ref{cor:subspaces}. The second computation asks for a full canonical answer for a cyclic subspace on $U^0$ with coefficient algebra $D_q(U^0)$, ambient group $Y$ and a specified subgroup of $Y$. We require the tests to be computable in $P$ and the same conditions on a projection to be enforceable in a subgroup of $P\times Y$. We account for the tests separately.

\begin{lemma}\label{lem:batchalign}
After choosing $U^0$ with $R=Q$, the group left for the row under $H_B^\circ$ is
\begin{equation*}
                  J=\{(g,v)\in H_B^\circ:g\in P(U^0)\}.
\end{equation*}
In this fiber the objects are the actual second subspaces. The action of $(g,v)\in J$ in $U^0$ coordinates is
\begin{equation}\label{eq:batchfiber}
                 w D_*\longmapsto (w s(g)\rho(v)) D_* .
\end{equation}
\end{lemma}

\begin{proof}
The complementary coordinate preserves $U$. Lift $g_0$ to a joint $h_0=(g_0,v_0)\in H_B^\circ$ and put $x_0=x\rho(h_0)c_0$. Then $U_B(x_0)=U^0$ by commutation, and the second entry is $x_0D_*(U^0)$. The target stabilizer for the first calculation is $Q\cap P(U^0)$. Its full preimage gives $J$. Use the first calculation once more on $U^0$ with $R=M$. The source stabilizer gives all of $P(U^0)$ for the tests. Neither step requires a general intersection of subgroups.

Now work on $U^0$ and compute the algebras there. A unit preserving $U^0$ acts by $A^\times\Le D_*^\times$ and thus preserves every second subspace $wD_*$. Equality of pair orbits with the first representative fixed is therefore equality of second subspaces. A correction for $(g,v)$ acts as $s(g)\rho(v)$ up to scalar. Lemma~\ref{lem:batchlifts} gives \eqref{eq:batchfiber}.

Suppose two alignments $(h_i,c_i)$ give $x_i=x\rho(h_i)c_i$ on the same $U^0$. Then $h_1^{-1}h_2=(g,v)\in J$ and
\begin{equation*}
        x_2=x_1s(g)\rho(v)e,\qquad
        e=\bigl.(\zeta c_g^{-1}c_1^{-1}c_2)\bigr|_{U^0}\in A^\times
                         \quad(\zeta\in F^\times).
\end{equation*}
Indeed, factor the transition through $\rho(g)c_g\rho(v)$ on the left. Both the transition and this factor preserve $U^0$, so the remaining unit does also. For related inputs first compose their given change with the second alignment. Hence the remaining orbit in its fixed coordinates is independent of the witness.
\end{proof}

\begin{lemma}\label{lem:evaluation}
Let the $Y$-translates of $w$ span $U^0$. Then
\begin{equation}\label{eq:intersection}
                     w D_*=\bigcap_q wD_q,\qquad
                     w D_q=(wD_*)D_q .
\end{equation}
Here a product of spaces means the span of the products. The subspace $wD_*$ and the inner array $(q,wD_q)_q$ determine one another equivariantly under $J$.
\end{lemma}

\begin{proof}
Evaluation at $w$ is injective on the commutant of the complementary lifts. Indeed a map in this commutant vanishing on $w$ vanishes on every $w\rho(v)$ for $v\in Y$. All $D_q$ are in that commutant. An injective linear map on their common ambient space takes their intersection onto the intersection of their images. The second identity follows from $1\in D_*\subseteq D_q$.

The spanning property holds for $x_0$ and persists under $w\mapsto ws(g)\rho(v)$ since $s(g)$ commutes with all complementary lifts. The name $q$ moves to $q^g$, and
\begin{equation*}
                wD_q s(g)\rho(v)=w s(g)\rho(v)D_{q^g}.
\end{equation*}
The error under multiplication of lifts lies in $A^\times$, which preserves each destination subspace. Thus the action on named rows is genuine, and \eqref{eq:intersection} gives equality of all transporters.
\end{proof}

\begin{lemma}\label{lem:complementary}
To obtain a full answer on one named inner row under $J$ takes at most $[P:L_q]$ complementary calls for a reference name $q$.
\end{lemma}

\begin{proof}
Move the name to the first in its orbit, using both coordinates of a transporter. Write $q,w$ for the resulting data. In $J$ form the name stabilizer and the subgroup
\begin{equation*}
         N_q=\{(g,v)\in J_q:g\in L_q\},\qquad
         \pi_q:N_q\twoheadrightarrow Y_q=\operatorname{pr}_Y N_q .
\end{equation*}
Test the indicated conditions in the joint group. The batch projection injects left cosets of $N_q$ in $J_q$ into left cosets of $L_q$ in $P$. Enumerate the former by Lemma~\ref{lem:index}. For $r=(g_r,v_r)$ representing one such coset and $n=(\ell,v)\in N_q$ we have
\begin{equation*}
          (wD_q)^{rn}
             =\bigl(w s(g_r)\rho(v_r)D_q\bigr)\rho(v) .
\end{equation*}
Indeed $g_r$ fixes $q$ and $s(\ell)\in D_q^\times$. Here we used the fact that an invertible matrix in a unital matrix algebra has its inverse in the algebra by Cayley--Hamilton.

Take one complementary call on $w s(g_r)\rho(v_r)$ with algebra $D_q$, subgroup $Y_q$ and the action of the whole $Y$ on $U^0$. Its hypotheses hold by Lemma~\ref{lem:batchlifts}. A different cyclic generator defines the same input subspace. If $T\subseteq Y_q$ is the transporter, take all of $r\pi_q^{-1}(T)$, including the kernel even for trivial $Y_q$. Compare the images in $U^0$ by Lemma~\ref{lem:branches} and restore the name transporter on the left. This argument allows $L_q<P_q$.
\end{proof}

\begin{proposition}\label{prop:outertable}
With the two computations above we can obtain a full answer for the array \eqref{eq:outerrow} under $H$. For each row with reference batch $B$ the number of complementary calls is at most
\begin{equation}\label{eq:complementary}
                   48^{|B|}\max_{U^0}\sum_q [P(U^0):L_q(U^0)],
\end{equation}
where the maximum runs over the aligned spaces of the row. There are two first-span computations per branch. Besides the explicit group, test and algebra calculations we need tables as in Theorem~\ref{thm:listed} on at most $k$ positions with the original local groups.
\end{proposition}

\begin{proof}
Move the batch to the first in its orbit by an element of $H$ and enumerate the left cosets of $H_B^\circ$ in $H_B$. Move the input in each branch. Complete the first choice of Lemma~\ref{lem:batchalign}, merging all its internal branches before proceeding with one vector $x_0$ and the group $J$.

For each inner row use Lemma~\ref{lem:complementary}. For a witness $b$ taking it to the named target $z$, store the record
\begin{equation*}
                         \bigl((z,J_z),J_z b^{-1}\bigr).
\end{equation*}
Use fixed encodings and include the target name. By Lemma~\ref{lem:encode} this table encodes the whole inner array injectively and equivariantly. Represent $J$ on the original positions and regular fibers, with trivial groups on letters. Adjoin the markers in \eqref{eq:listed} and apply Theorem~\ref{thm:listed}. The permutation on the row names may depend on the entire element of $J$. Apply the table witness to the second subspace. By Lemma~\ref{lem:evaluation} the resulting target is definite and the returned transporters are exact.

Restore the first witness on the left. The pair of reduced row bases of $U^0$ and the chosen second subspace encodes the branch target. Indeed the first is normalized under $C^\times$, and its stabilizer among the units fixes the second. Compare these codes and combine the ties by Lemma~\ref{lem:branches}. Also restore the name transporter.

Now encode the outer rows by Lemma~\ref{lem:encode} with group $H$ and apply Theorem~\ref{thm:listed} to their table. This supplies one label moving every batch. Neither table calculation needs further calls for the records already constructed. Each takes $2^{O(k)}M_0^{O(1)}(N')^{O(1)}$ operations for maximum local order $M_0$ or one and explicit table input length $N'$. Conjugate test subgroups have the same index, so moving the names to their references preserves the sum in \eqref{eq:complementary}. The count follows from the cut index.
\end{proof}

\section{Exactness after the table calculation}

Apply a witness for the outer array to $x$ to obtain $x'$, using any lift. Let $S$ be the stabilizer in $H$ of the target array. The following observation will also handle groups with fixed heavy positions.

\begin{lemma}\label{lem:batchsupport}
If $Z\Le S$ lies in $M_B$ for one batch $B$, then on $U=U_B(x')$ we have $Z\Le P$ and $s(Z)\subseteq D_*^\times$. If $s(Z)\subseteq A^\times$, then $Z$ fixes $x'C$.
\end{lemma}

\begin{proof}
For $z\in Z$ the row at $B$ has the same name and pair orbit. A common correcting unit on both entries witnesses $z\in P$ and gives $x's(z)\in x'D_*$, since any two corrected lifts differ on the right by $A^\times$. Both $s(z)$ and the elements of $D_*$ commute with the complementary lifts. Injectivity of evaluation at $x'$ on this commutant gives $s(z)\in D_*$. It is invertible, so it lies in $D_*^\times$. If it is in $A^\times$, lift its inverse to $C_U^\times$ and append this unit to the correction for $z$. The result fixes $x'$, proving the second assertion.
\end{proof}

\begin{lemma}\label{lem:batchrecover}
Suppose $K\unlhd S$ fixes $x'C$ and $R\Le S$ is solvable, both computed from $S$ and the fixed ambient data. The additional cost of a full answer for $xC$ is polynomial in the explicit data and $[S:KR]$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:fiber} the remaining possibilities form the $S$-orbit of $Z=x'C$. Normality implies that $K$ fixes every member of this orbit. In each left coset $rKR$ use Theorem~\ref{thm:solvable} on $Z\rho(r)$ under $R$. The action on these subspaces is induced by the projective lifts. The $R$-orbit here equals the $KR$-orbit. For a transporter $Lw$ with $L\Le R$ in the solvable calculation the complete piece is
\begin{equation*}
                     r K L w=(r K L r^{-1})rw ,
\end{equation*}
since $Z^{rkv}=Z^{rv}$ for $k\in K$ and $v\in R$. Use Lemmas~\ref{lem:index} and~\ref{lem:branches} and restore the array witness on the left.
\end{proof}

\section{Constructing the batches}

To use Lemma~\ref{lem:batchsupport} we want a batch containing each small support. We include extra positions for this purpose. Each batch also contains a set of positions of one width, so the cost of choosing the batch can be charged to positions removed by the recursion. Fix the following numbers throughout the recursion, with $k$ and $a_{\max}$ taken at the root,
\begin{equation}\label{eq:lightbudget}
       u=\max(5,k,a_{\max}^3),\qquad
       \lambda=\lceil\log(u+2)\rceil,\qquad
       t=\max(a_{\max},\lambda^2).
\end{equation}
Thus $t^3=O(u)$ since $\lambda^6=O(u)$. At a descendant keep the local groups of the retained positions even if their actual images have decreased.

\begin{lemma}\label{lem:seed}
With $D\Ge1$ positions take the first nonempty class $E=\{i:a_i=a\}$ in a fixed order, and put
\begin{equation*}
           b=\max(1,\lfloor u/a\rfloor),\qquad f=\min(b,|E|).
\end{equation*}
For the set $F_0$ of the first $f$ positions of $E$, take all distinct batches
\begin{equation*}
              B=F_0^g\cup I,\qquad g\in H,\qquad 1\Le|I|\Le t,
\end{equation*}
with $I$ among current positions. This invariant family covers every nonempty support of size at most $t$. Also
\begin{equation}\label{eq:seedcount}
 \begin{aligned}
              \log|\cB|&=O(fh(a)+t\lambda),\\
              |B|&\Le f+t,\qquad \sum_{i\in B}\ell_i\Le ba+t^2=O(u).
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
The group respects widths and $I$ can be the support itself. When $f<b$ the seed is all of $E$ with one translate. Otherwise $b\Ge u/(2a)$ and
\begin{equation*}
                |F_0^H|\Le\binom ub\Le(\mathrm e u/b)^b
                             \Le(2\mathrm e a)^b ,
\end{equation*}
where $\mathrm e$ is the base of the natural logarithm. A padded list of $t$ positions gives at most $(u+1)^t$ choices for $I$. Enumerate the translates by generator traversal and form the unions. The seed contributes at most $ba\Le u$ to the sum of log orders, and the extras at most $t^2$.
\end{proof}

\begin{lemma}\label{lem:firstbatch}
For each of $R=Q,M$ the first-span computation on such a batch takes $2^{O(u)}N^{O(1)}$ bit operations and no complementary calls.
\end{lemma}

\begin{proof}
Let $R^\circ$ be the subgroup with identity local arrows everywhere. It acts faithfully on the names in $B$. The arrow of $g^{-1}g'$ at $i^g$ is $g_i^{-1}g'_i$, so
\begin{equation*}
       gR^\circ=g'R^\circ\ \Longleftrightarrow\ g_i=g'_i\ \text{for all }i,
                \qquad [R:R^\circ]\Le2^{\sum_{i\in B}\ell_i}.
\end{equation*}
Traverse by left multiplication, using the source arrays for equality. For an edge $sgR^\circ=g'R^\circ$ keep $(g')^{-1}sg$ as a Schreier generator, as in Lemma~\ref{lem:index}.

First move the span by $\rho(g)$ in each branch. Apply Corollary~\ref{cor:commonsubspace} on $V$ to the projective action of $R^\circ$, with its faithful presentation on $|B|$ positions and commuting algebra $C$. Use Corollary~\ref{cor:subspaces} to normalize the target under the units, appending the unit to the witness. The successful labels are unchanged. Merge by Lemma~\ref{lem:branches}. By \eqref{eq:seedcount} the number of branches and the cost factor $2^{O(|B|)}$ both fit the bound. Only one target, one alignment and the full transporter pass to the next calculation.
\end{proof}

For the tests put $\kappa(s)=12\cdot4096(1+\lfloor\log s\rfloor)^3+1$ for $s\Ge1$ as in \citep[Proposition~4.14]{YCL}. Use pairs $(I,J_0)$ of disjoint subsets of $B$ with
\begin{equation}\label{eq:positiontests}
               1\Le |I|\Le t+1,\qquad |J_0|\Le\kappa(|B|).
\end{equation}
In $P$ fix $I$ trivially point by point and $J_0$ pointwise on the names alone. This gives the full family of subgroups in \citep[Definitions~6.26 and~6.37]{YCL}. Indeed we can combine the initial nonempty subset of $B$ of size at most $t$ with the one extra trivial fixation, then discard the overlapping name conditions. Conversely a set of size $t+1$ splits into a set of size $t$ and one extra point. Both kinds of fixation are preserved by conjugation. In particular the tests satisfy Definition~\ref{def:batchtests}.

\begin{lemma}\label{lem:localtests}
The name count and each test index $[P:L_q]$ are at most $2^{O(t^2)}$. The groups and joint constraints in Lemma~\ref{lem:complementary} are computable in time polynomial in this bound and the explicit data.
\end{lemma}

\begin{proof}
Use padded lists for the two sets. Trivial fixation costs at most $u2^t$ per point in index by fixing the identity in its regular fiber. A name alone costs at most $u$. Both logarithms are thus at most
\begin{equation*}
             O\bigl((t+1)(\lambda+t)+\kappa(|B|)\lambda\bigr)
                          =O(t^2).
\end{equation*}
In the joint group first compute $J_q$ by traversing the orbit of the ordered pair of sets by Lemma~\ref{lem:index}. This fixes each set setwise. Use the pointwise conditions inside $J_q$ to obtain $N_q$ by Lemma~\ref{lem:presentation}. Keep the generators on the entire domain. The same pointwise conditions inside $P$ give $L_q$.
\end{proof}

\begin{lemma}\label{lem:positionsupport}
For the array of Lemma~\ref{lem:seed} with tests \eqref{eq:positiontests} define the normal subgroup
\begin{equation*}
       K_t(S)=\langle Z\Le S:Z=[Z,Z],\ |\supp(Z)|\Le t\rangle.
\end{equation*}
It fixes $x'C$. We can construct it and a solvable $R\Le S$ with $[S:K_t(S)R]\Le2^{245D}$ in $2^{O(D)}N^{O(1)}$ bit operations for $D\Ge1$ current positions.
\end{lemma}

\begin{proof}
For nontrivial $Z$ in the definition let $I_0$ be its support. It is nonempty by faithfulness. Choose $B$ containing $I_0$. Every element of $Z$ fixes the complement trivially. Its signs on the batch parts of the cut letter sets are trivial by perfectness. Thus $Z\Le M_B$ even with the short complements frozen. By Lemma~\ref{lem:batchsupport}, $Z\Le P$ and $s(Z)\subseteq D_*^\times$ on $U_B(x')$.

We detail the separation used in \citep[Lemma~6.38]{YCL}. The group $L\Le P$ fixing $I_0$ trivially commutes with $Z$ by disjoint support. Take the tests with $I$ containing $I_0$, including $L$ itself. To apply Proposition~\ref{prop:separation} let $\phi:D_0\to T$ be a surjection from a subgroup of $L$ onto a nonabelian simple group. Let $D_1$ be the kernel of the name action of $D_0$ on $B$. If $\phi(D_1)=1$, apply \citep[Proposition~4.14]{YCL} to the name image. Some set of at most $\kappa(|B|)$ names has pointwise stabilizer with proper image. Omit the names already in $I_0$.

Otherwise $\phi(D_1)=T$. The map on $D_1$ factors through one local position $i$. If all local projection kernels had full image, their iterated commutator would have full image by perfectness and would lie in their trivial intersection. A kernel with proper image maps trivially by simplicity. Each element of $D_0$ fixing $i$ trivially has its commutators with $D_1$ in this kernel, so its image centralizes $T$ and is trivial. Use $I=I_0\cup\{i\}$.

This proves separation. By Lemma~\ref{lem:batchlifts} the lift rule holds, hence Proposition~\ref{prop:separation} gives $s(Z)\subseteq A^\times$. Apply Lemma~\ref{lem:batchsupport} again. The join is normal by transport of supports.

For each set of at most $t$ positions fix all outside fibers pointwise in $S$ and take the last stable term of the derived series. This term is perfect and contains every perfect subgroup supported on that set, by induction down the series. Generate the join over at most $2^D$ sets and compress. By \citep[Lemma~6.23 and Proposition~6.24]{YCL} the desired solvable subgroup exists and is computable on these regular domains. The thresholds $t\Ge1,\log D,\ell_i$ hold by \eqref{eq:lightbudget}. These groups depend only on $S$ and the fixed ambient data.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:light}]
At a nonzero node with positions construct the batches and apply Proposition~\ref{prop:outertable} with Lemmas~\ref{lem:firstbatch} and~\ref{lem:localtests}. For each complementary call recurse with the positions of $Y$, its action on $U^0$, subgroup $Y_q$ and algebra $D_q$. At least $B$ has been removed. The action and algebra satisfy the hypotheses by Lemma~\ref{lem:batchlifts}. This gives induction on $D$. Use Lemmas~\ref{lem:positionsupport} and~\ref{lem:batchrecover} after processing the array.

Let $n$ be the number of children of the current node. By \eqref{eq:complementary}, \eqref{eq:seedcount} and Lemma~\ref{lem:localtests},
\begin{equation*}
                       n\Le2^{O(fh(a)+t^2)}.
\end{equation*}
Enumerating the first span adds no factor. Each child removes a translate of the seed. These charged positions are disjoint along a path, so $\sum fh(a)\Le\omega$. When $f=b$ we have $f\Ge u/(2t)$, hence $t^2=O(f)$ by $t^3=O(u)$. When $f<b$ the entire width class disappears. This happens at most $t$ times and contributes $O(t^3)=O(u)$ in all. By Lemma~\ref{lem:paths} with equal shares and depth at most $k$, the visit count is $2^{O(\omega+u)}$.

Local work at a node outside its children is $2^{O(u)}N^{O(1)}$. Indeed the seed orbit, extra subsets and distinct batches each number at most $2^u$, and each cut contributes at most $48^u$ branches. Each inner table and the outer table use at most $u$ positions with maximum local order at most $2^t$. The explicit records have total length $2^{O(u)}N^{O(1)}$ by the test bounds and compressed group descriptions. The first-span and residual solvable calculations fit the same bound.

Along a path keep the original field, a subspace of the original $V$, restricted matrices and at most $(\dim_F V)^2$ basis matrices for the current algebra. The regular domains only lose positions. Recompute the generator lifts on fixed bases, normalizing projective representatives, and compress the group answers there. Temporary lists and tables stay with the caller. Thus child descriptions have one polynomial bound in the original $N$, independent of depth. Combining the two costs and using $k\Le\omega$ and \eqref{eq:lightbudget} proves the theorem.
\end{proof}
\chapter{Lines and tensor coordinates}\label{ch:coordinates}

The cost in Theorem~\ref{thm:light} depends on the largest local order. A matrix group on a space of width $\mathfrak r$ can already have log order of size $\mathfrak r^2$. For lines we treat all large positions at once. This applies to tensor coordinates where the local groups arise from simple sections of the acting group.

\section{One layer of heavy positions}

Use Definition~\ref{def:mixed} and \eqref{eq:heavy}, now allowing the heavy positions to move among positions of the same type. Put $\cL$ equal to the set of light positions. Write $V_i=E_i^{n_i}$ for a local matrix space, with $n_i\Ge1$. A trivial group may always be placed on a binary line, retaining its type and name permutations. We keep the hypothesis on the characteristic only for the heavy positions. We seek the line through $x$ in the space $V$ of the ambient projective action, with coefficient algebra $F1_V$.

\begin{theorem}\label{thm:lines}
A full answer for $Fx$ under $H$ needs no external requests and has deterministic bit cost
\begin{equation*}
                    2^{O(W+u+\mathfrak r^2)}N^{O(1)}.
\end{equation*}
\end{theorem}

For each position $\ell_i\Le n_i^2\log|E_i|\Le w_i^2$, including the binary convention on letters. On any remaining light positions \eqref{eq:orderwidth} therefore gives
\begin{equation*}
                  a_i\Le\lambda^2,\qquad
                  h(a_i)\Le1+2\log w_i=O(w_i).
\end{equation*}
By Theorem~\ref{thm:light} these positions alone cost $2^{O(W+u)}N^{O(1)}$, even with a general commuting algebra.

When $\cH$ is nonempty the ordered list of all heavy names has orbit size at most
\begin{equation*}
                       k^{|\cH|}\Le2^{|\cH|\lambda}\Le2^W .
\end{equation*}
By Lemmas~\ref{lem:index} and~\ref{lem:branches} we can pass to their pointwise name stabilizer. Invert the orbit representatives to take left cosets, moving the input in each. Give each heavy name its own type, keeping its entire local group. The smaller ambient product has the required action by restriction.

\begin{definition}\label{def:marked}
With nonempty $\cH$ and fixed heavy names set $t=12\mathfrak r\lambda^2$. Use all batches $B=\cH\cup I$ for $I\subseteq\cL$ of size at most $t$, including the empty $I$. For the tests of Definition~\ref{def:batchtests} take the ordered frames of at most $4\mathfrak r$ marks on $\cH$ as in Definition~\ref{def:frames}, using vectors and linear forms alone. In $P(U)$ let $L_q$ fix all marks of the frame $q$ and every position of $B\cap\cL$ trivially. These are the tests of \citep[Definition~24.4]{YCL}.
\end{definition}

The family is invariant. Conjugation transports the marks and preserves trivial fixation on the transported light part, giving the required covariance. An element fixing a frame need not lie in its test subgroup.

\begin{lemma}\label{lem:markedcost}
The calculation of Proposition~\ref{prop:outertable} for the marked tests takes $2^{O(W+u+\mathfrak r^2)}N^{O(1)}$ bit operations, including its complementary calls.
\end{lemma}

\begin{proof}
For the first span $[U]_C$ is just $U$. Use Corollary~\ref{cor:heavy} with $R=Q$ and $R=M$, retaining the actual joint lift in the first calculation. The log order bound for the light projection inside $B$ is $t(\lambda^2+\lambda)=O(\mathfrak r^2+u)$. We need this estimate only inside the batch.

Each mark has at most $2k2^{\mathfrak r}$ choices. Padding the list to $4\mathfrak r$ places gives $2^{O(\mathfrak r^2)}$ frames. Fixing a frame costs at most this count in index. Further trivial fixation costs at most the order of the light projection just bounded. Compute the subgroups by successive point stabilizers on the vector and dual domains and the identity points in the light fibers. In the joint group use the same operations via the batch projection.

There are at most $2^k$ batches. By \eqref{eq:complementary} there are at most $2^{O(u+\mathfrak r^2)}$ complementary calls, all on light positions. Their algebras $D_q$ may be larger than the scalars. By Theorem~\ref{thm:light} each call takes $2^{O(W+u)}N^{O(1)}$ operations, with generators on the original remaining domains and matrices on a subspace. The frame data stay at the caller. There are at most $2^k48^k$ inner tables and one outer table. Each use of Theorem~\ref{thm:listed} has at most $k$ positions, maximum local order at most $2^{\mathfrak r^2}$ and explicit lengths at most $2^{O(u+\mathfrak r^2)}N^{O(1)}$. There is only one layer of heavy positions.
\end{proof}

\begin{lemma}\label{lem:markedseparation}
After applying an array witness let $x'$ be the moved vector and $S$ the target stabilizer. A perfect subgroup $Z\Le S$ fixes $Fx'$ if
\begin{equation}\label{eq:eligible}
           \sum_{i\in\cH}\operatorname{mov}_{V_i}(Z_i)\Le4\mathfrak r,
           \qquad |\cL\cap\supp(Z)|\Le t.
\end{equation}
Here $Z_i$ denotes the local projection at the fixed heavy name $i$.
\end{lemma}

\begin{proof}
Take the batch with light part exactly the light support of $Z$. On a cut letter set the sign is trivial by perfectness. Thus $Z\Le M_B$, and on the span $U=U_B(x')$ Lemma~\ref{lem:batchsupport} gives
\begin{equation*}
                 Z\Le P,\qquad s(Z)\subseteq D_*^\times.
\end{equation*}
Since $A=F1_U$ these lifts are projective.

At each heavy position mark bases of $[V_i,Z_i]$ and of $(V_i^{Z_i})^\perp$ in the dual, using the natural space for the first basis. These give a frame $q$ by \eqref{eq:eligible}. As in the proof of Lemma~\ref{lem:frameseparation}, for $z\in Z$ and $b\in L_q$ we have
\begin{equation*}
                  (z_i-1)(b_i-1)=0,\qquad
                  (b_i-1)(z_i-1)=0 .
\end{equation*}
Trivial fixation on the light part then gives $[Z,L_q]=1$.

For $b\in L_q$ the scalar commutator of $s(z)$ with $s(b)$ is multiplicative in $z$, by scalar cancellation. Perfectness makes it trivial. Thus $s(Z)$ commutes with $D_q$, the span of the $s(b)$. It lies in $D_q$ by $D_*\subseteq D_q$. The perfect abelian projective image of $Z$ is trivial. Hence $s(Z)\subseteq A^\times$. Lemma~\ref{lem:batchsupport} proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lines}]
Return the direct answer at zero. If $\cH$ is empty apply Theorem~\ref{thm:light}. Otherwise fix the heavy names as above and use Lemma~\ref{lem:markedcost}. For the resulting $S$ let $K$ be the join of the perfect subgroups in \eqref{eq:eligible}. By \citep[Definition~18.13, Lemma~18.14 and Proposition~18.16]{YCL} we can construct $K\unlhd S$ and a solvable subgroup $R\Le S$ satisfying
\begin{equation*}
                         [S:KR]\Le2^{O(W)}.
\end{equation*}
The construction takes $2^{O(\mathfrak r^2+u)}N^{O(1)}$ bit operations. Here $S$ preserves types and fixes heavy names, acting on regular domains with widths as in \eqref{eq:heavy}. Light support counts nonidentity arrows at fixed names.

To see why the two conditions give one join, fix all light positions outside a proposed support trivially. For a heavy frame with vector spans $U_i$ and dual spans $F_i$ impose
\begin{equation*}
                 V_i(g_i-1)\subseteq U_i,\qquad F_i^\perp(g_i-1)=0 .
\end{equation*}
These are pointwise fixations of $U_i^\perp$ in the dual and $F_i^\perp$ in the natural space. The last stable derived subgroup of this joint stabilizer has heavy movement bounded by the sum of the dimensions of the two spans. Conversely each group in Lemma~\ref{lem:markedseparation} lies in such a derived subgroup by its basis frame and perfectness. Both $K$ and $R$ can be chosen from $S$ and the ambient data.

By Lemma~\ref{lem:markedseparation} the join fixes $Fx'$. Apply Lemma~\ref{lem:batchrecover} and combine the branches for the heavy names. This gives all the labels and the stated bound.
\end{proof}

\section{A homogeneous representation}

The line algorithm on a homogeneous module requires an action on positions. The chief layers supply these positions at each coordinate of a fourth tensor power. Different coordinates may use different auxiliary groups, but one element of the original group must move them all. We follow \citep[Chapters~7, 23 and~24]{YCL}.

\begin{definition}\label{def:homogeneous}
Let $H\in\Gd$ be a permutation quotient, $d\Ge5$, and let $\rho$ be a genuine absolutely simple linear action of $H$ on an $m$-dimensional space $V$ over a finite field $E$, $m\Ge1$. Thus the action remains simple over an algebraic closure. Fix a chief series and its associated algebras as in \citep[Definition~7.5]{YCL},
\begin{equation*}
       1=N_0<N_1<\cdots<N_c=H,\qquad
       M_i=N_i/N_{i-1},\qquad A_i=\Span_E\rho(N_i).
\end{equation*}
As in Chapter~\ref{ch:solvable}, the action is homogeneous for this series if $\dim_E Z(A_i)=1$ for every $i$. Since $E1_V\subseteq A_i$, this says $Z(A_i)=E1_V$. A layer is active if the centralizer of $A_{i-1}$ in $A_i$ has dimension greater than one. At an active nonabelian layer use one slot $v$ for each simple factor $T_v$ of $M_i$. Write $\mu(T)$ for the least index of a proper subgroup and put
\begin{equation}\label{eq:slotweight}
                         \Sigma=\sum_v\log\mu(T_v).
\end{equation}
Count the original slots with multiplicities, before taking tensor powers or dropping coordinates. Fix all ambient choices from the group and module independently of the vector.
\end{definition}

\begin{lemma}\label{lem:tensorcoordinates}
A homogeneous input gives an explicit extension $F/E$ of degree at most $m$ and surjections
\begin{equation*}
       \pi_\alpha:(F\otimes_E V)^{\otimes4}\longrightarrow W_\alpha,
       \qquad \bigcap_\alpha\ker\pi_\alpha=0 ,
\end{equation*}
with tensor power over $F$. The number of labels and total target dimension are $(m+2)^{O(1)}$. There is an action of $H$ on the labels with invertible linear transitions satisfying
\begin{equation}\label{eq:tensortransitions}
       \pi_\alpha D_{\alpha,g}=\rho(g)^{\otimes4}\pi_{\alpha^g},\qquad
       D_{\alpha,g}D_{\alpha^g,h}=D_{\alpha,gh}.
\end{equation}
All the fixed data and generator transitions can be constructed in $(\Qd N)^{O(1)}$ bit operations.
\end{lemma}

\begin{proof}
Use \citep[Lemmas~7.7 and~7.8 and Proposition~7.9]{YCL}. The successive centralizers give tensor factors of dimension $d_i>1$ for the active elementary abelian layers and of dimension $h_v\Ge2$ for the simple slots, with
\begin{equation*}
                         \prod_i d_i\prod_v h_v=m .
\end{equation*}
The action respects this decomposition up to scalars and permutes slots within a chief layer. The inner simple group acts projectively faithfully and absolutely simply on its factor. Fixed transports to one slot per layer identify the slot arrows projectively with the conjugation image $J_v$ of a slot stabilizer, where
\begin{equation*}
                 \Inn(T_v)\Le J_v\Le\Aut(T_v).
\end{equation*}
For the sections $T_v$ of $H$ use \citep[Lemmas~4.7 and~4.11 and Proposition~4.18]{YCL}. For $T_v=A_b$ with $b\Ge7$ use the natural $b\Le d$ letters with $A_b\Le J_v\Le S_b$. Otherwise use a list, since $|J_v|\Le|T_v|^2\Le\Qd^{1024}$.

Regroup the fourth tensor power by factors. On elementary abelian layers use the permuted direct sum of lines from \citep[Lemma~7.10]{YCL}. For a layer of exponent $\ell$ an extension of degree $\ell$ suffices. Since the layer has order $d_i^2$ we have $\ell\mid d_i$. A common extension of degree the least common multiple of these primes, or one for no primes, has degree dividing $\prod_i d_i$. Projections to the permuted summands give at most $m^4$ choices.

At an alternating slot with $b\Ge7$, apply \citep[Proposition~7.11 and Lemma~7.12]{YCL} in each of its four copies. Choose the size $j$ and the quotient family once at the representative of the layer. Use it in all four copies and transfer it to other slots by the fixed transports. The label is an ordered quadruple of $j$-subsets with
\begin{equation*}
                     j+\log\binom bj\Le32\log h_v .
\end{equation*}
There are at most $h_v^{128}$ choices. Call the slot compressed. The union $R_v$ of its four subsets has size $s_v\Le128\log h_v$. The alternating group on the complement of $R_v$ acts projectively trivially on each of the four quotients. Use every such quadruple. The kernels are transported by the slot arrows.

On the other slots apply the rational refinement of \citep[Definition~7.21 and Lemma~23.16]{YCL}, using the listed stabilizer image and the absolutely simple projectively faithful inner action above. For each type it refines, take one nonzero functional on the fourth power over the current field per selected kernel. The kernels have zero intersection and move under all slot arrows, including the outer actions. The number per slot is at most $(h_v+2)^C\Le h_v^{2C}$ for an absolute constant $C$. Any remaining whole fourth power has $\log|T_v|=O(\log\mu(T_v))$ or a large classical model in the coefficient characteristic.

Tensor the local surjections and take all products of labels. Retain a label even when the vector maps to zero. There are at most $m^{132+2C}$ labels and each target has dimension at most $m^4$. Each local map to the direct sum of all its outputs has a left inverse. Tensoring the left inverses proves joint injectivity. Each product projection is surjective.

As in \citep[Lemma~7.20]{YCL}, transporting kernels gives linear transitions. For a linear section $s_\alpha$ use
\begin{equation*}
                  D_{\alpha,g}=s_\alpha \rho(g)^{\otimes4}\pi_{\alpha^g}.
\end{equation*}
The difference of two sections takes values in the source kernel, which the arrow sends into the destination kernel. This gives the first identity in \eqref{eq:tensortransitions}. Applying it twice and using surjectivity gives the second and invertibility. No scalar is discarded in this calculation. Construct the local lists separately. The cited constructions and linear algebra on these spaces give the stated cost.
\end{proof}

\section{The group at one coordinate}

A coordinate stabilizer acts projectively through a larger explicit group. We need both the map from the actual stabilizer and a second map onto a subgroup of the larger group. For the line choice the latter map gives positions to which Theorem~\ref{thm:lines} applies. For the scalar choice we return to the former map.

\begin{lemma}\label{lem:coordinatecover}
At each label $\alpha$ of Lemma~\ref{lem:tensorcoordinates} a permutation group $P_\alpha$ acts projectively on $W_\alpha$. The actual action on lines factors through a computable map
\begin{equation*}
                     \varphi:H_\alpha\twoheadrightarrow A_\alpha\Le P_\alpha,
\end{equation*}
and we can compute a subgroup $P_\alpha^1\Le P_\alpha$ and a surjection $\theta:\widehat G\twoheadrightarrow P_\alpha^1$. Form the intersection and its preimage
\begin{equation}\label{eq:actualcoordinate}
              A_\alpha^1=A_\alpha\cap P_\alpha^1,\qquad
              \widetilde A_\alpha=\theta^{-1}(A_\alpha^1).
\end{equation}
The pullback to $\widetilde A_\alpha$ meets the hypotheses of Theorem~\ref{thm:lines}. Set $u=u_\star$, where
\begin{equation*}
                  u_\star=\max(64,129\lceil\log(m+2)\rceil).
\end{equation*}
For the least admissible $\mathfrak r$ the parameters satisfy
\begin{equation}\label{eq:coordinatecost}
 \begin{aligned}
       k&\Le129\log m\Le u_\star,\qquad
       \mathfrak r=O\bigl(r_d+\log(2+\log(m+2))\bigr),\\
       \log[A_\alpha:A_\alpha^1]+W&=O(\log m+\Sigma).
 \end{aligned}
\end{equation}
Construction with a transversal takes $2^{O(\log m+\Sigma)}(\Qd N)^{O(1)}$ bit operations. Each separate presentation, local list, generator map and coset representative has length $(\Qd N)^{O(1)}$.
\end{lemma}

\begin{proof}
These are the formal group and cover of \citep[Definition~7.22, Lemma~7.23 and Proposition~24.8]{YCL}. We spell out which elements they retain. At each compressed slot take the image of the quadruple stabilizer in $J_v$ on $R_v$ and the sign on its complement, omitting a vacuous sign. The kernel is the complementary alternating group, acting projectively trivially on all four quotients. Use transports from the actual $J_v$-orbit of the quadruple to identify copies. For a whole uncompressed slot use $J_v$.

Group by chief layer and, for compressed slots, by quadruple orbit. Allow independent local moves and all permutations within each type to obtain $P_\alpha$. Use regular domains for the listed $J_v$ and a dummy point at an otherwise empty formal slot to show its name permutation. As in the convention following \citep[Proposition~7.24]{YCL}, omit the elementary abelian line factors and the whole types refined to lines from the formal group. At this fixed label their tensor action contributes only a scalar, including the permutations of one-dimensional factors. Their labels still occur in $\alpha$ and their scalars in $D_{\alpha,g}$. These rules give $\varphi$ with the stated projective property.

For the cover put $\lambda_\star=\lceil\log(u_\star+2)\rceil$. At compressed slots with $s_v+2\Ge\lambda_\star$ fix the names individually. If there are $l>0$ of them then $l\Le\log m$ and
\begin{equation*}
          \log(l!)\Le l\lambda_\star
                   \Le\sum_v s_v+2l\Le128\log m+2l ,
\end{equation*}
where the sum is over the compressed slots. Within each fixed slot the membership patterns of the four sets partition their union into at most fifteen classes. Keep the independent alternating groups on classes of size at least five. The complementary sign, parities and permutations on smaller classes cost index at most $2(4!)^{15}$ per slot. The retained alternating groups supply the letter sets.

On other compressed slots keep the formal groups with their name permutations. Use permutation matrices on $s_v+2$ binary coordinates, including two sign points fixed when unnecessary. These positions are light, even in odd coefficient characteristic, with local log order at most $1+\log(s_v!)=O(\lambda_\star^2)$.

At a whole uncompressed slot with $\log|T_v|=O(\log\mu(T_v))$, remove the local group at log index at most $2\log|T_v|$ and keep a trivial binary position. On the other whole slots retain the inner group and take its listed classical cover in the coefficient characteristic. The cited cover proposition gives weight $O(\log\mu(T_v))=O(r_d)$ and log index $O(\log\mu(T_v))$. In both cases retain permutations of copies, using identical local models. Only positions with these classical covers can be heavy. Disjoint slot moves have commuting lifts on separate tensor factors. For alternating groups inside one slot the scalar commutators vanish by perfectness.

There are at most $128\log m$ letters and at most $\log m$ other positions. Adding the weights and log indices gives \eqref{eq:coordinatecost}, since the index inside $A_\alpha$ is bounded by the ambient index. At $m=1$ there are no positions.

For the intersection in \eqref{eq:actualcoordinate} traverse right cosets in $A_\alpha$, identifying $g,g'$ exactly when $g(g')^{-1}\in P_\alpha^1$. Membership tests are the prescribed slot restrictions. Lemma~\ref{lem:index} gives the intersection and the transversal with polynomial cost in the index and individual lengths. Lift the resulting generators of $A_\alpha^1$ under $\theta$ and include the entire kernel, generated by the independent local cover kernels. The individual size bounds of the cover proposition include the regular domains. These calculations keep the relations in the actual image even when the ambient group has other composition factors.
\end{proof}

\begin{lemma}\label{lem:coordinatevector}
A vector $z\in W_\alpha$ under $H_\alpha$ with its genuine transitions admits a full canonical answer in $2^{O(\Sigma)}(\Qd N)^{O(1)}$ bit operations without external requests.
\end{lemma}

\begin{proof}
Return the direct answer at zero. For $Fz$ invert the right coset representatives of Lemma~\ref{lem:coordinatecover} to get $tA_\alpha^1$. Move the line by $t$ and use Theorem~\ref{thm:lines} under $\widetilde A_\alpha$ in this branch. All lifts of a given element agree on lines. Elements of $\ker\theta$ may move marks on the heavy positions. They were included in the calculation and preserve every output line.

For the full transporting set $T_t$ in the covering group, the line transporter in $A_\alpha^1$ after the move by $t$ is precisely $\theta(T_t)$. Every allowed element lifts. Apply Lemma~\ref{lem:branches}. The entire transporter in the original group is
\begin{equation*}
                \varphi^{-1}\Bigl(\bigcup_{t\ \mathrm{winning}}t\theta(T_t)\Bigr).
\end{equation*}
The union is a coset in $A_\alpha$. Lift it by Lemma~\ref{lem:presentation}. The kernel $\ker\varphi$ may act by nontrivial scalars on the line.

Move $z$ by the true $D_{\alpha,g}$ of any resulting label. Apply Lemma~\ref{lem:scalar} with the target line stabilizer in $H_\alpha$, using the basis with first nonzero entry one. This basis need not itself be reachable. The choice of multiplier in the actual orbit gives the full answer by Lemma~\ref{lem:fiber}. The cost follows from \eqref{eq:coordinatecost} since
\begin{equation*}
       \log[A_\alpha:A_\alpha^1]+W+u_\star+\mathfrak r^2
                 =O(\Sigma+\log(m+2)+r_d^2).
\end{equation*}
Here $m\Le N$ and $[F:E]\Le m$. The transversal count and cost per branch multiply just once.
\end{proof}

\section{One table on the original group}

We have chosen each coordinate with its scalar. It remains to use a single element on all the coordinates. Once their table is fixed, recovering the original vector will require a choice among at most four vectors.

\begin{proposition}\label{prop:homogeneoustable}
A vector in a homogeneous input has a full canonical answer at local cost $2^{O(\Sigma)}(\Qd N)^{O(1)}$ with at most one table request on $H$ as in Theorem~\ref{thm:tables}. The table has $(m+2)^{O(1)}$ rows with one record each and length $(\Qd N)^{O(1)}$.
\end{proposition}

\begin{proof}
For the fourth tensor power take the rows
\begin{equation*}
                   (\alpha,z_\alpha),\qquad z_\alpha=x^{\otimes4}\pi_\alpha .
\end{equation*}
By \eqref{eq:tensortransitions} the array is equivariant. Move each name to the first one in its orbit by an actual transition, then apply Lemma~\ref{lem:coordinatevector} in that stabilizer. Store the named target and the coset back to the source as in Lemma~\ref{lem:encode}, keeping the reference name even for zero.

Submit one table under $H$ with the original label action. The polynomial number of rows fits the local cost. Only coordinate values, names and compressed permutation data on the original cover are needed. Local lists and earlier branch data stay with the caller.

Apply a realizing label of the table to $x$ over $E$, giving $y$. By injectivity of the records and joint injectivity of the projections the table target determines $y^{\otimes4}$, with target stabilizer $S=H_{y^{\otimes4}}$. Return the direct answer at zero. Otherwise take an $E$-linear form $\eta$ with $\eta(y)=1$ and extend it to $F$. For any other $y'$ in this fiber contract the last three factors of the equal fourth powers to get
\begin{equation*}
                             y=\eta(y')^3y'.
\end{equation*}
Thus the two vectors differ by a fourth root of unity in $E$, also in characteristic two. The orbit $y^S$ has at most four points. Traverse it, take its least member and recover the stabilizer by Lemma~\ref{lem:index}. Lemma~\ref{lem:fiber} restores the initial table witness and gives all transporters. This last choice is made on the original vector over $E$.
\end{proof}
\chapter{Affine points and small conjugacy classes}\label{ch:affine}

The displacement of a point under an affine map is a vector. When both the point and the map are moved by a group element, the translation part cancels from the displacement. We will find a single conjugacy class small enough to use as a set of rows and large enough to distinguish every point of a simple module. For the resulting vector problems the origin of the linear action will control the cost of the tensor coordinates.

\section{The cost of a linear module}

Let $d\Ge5$ and let $G\in\Gd$ be given as a permutation quotient. Supply an affine action as in \eqref{eq:affine} on $\F_p^{n_0}$, with the characteristic counted at value. Only the linear action will be subject to the following size estimate.

\begin{definition}\label{def:source}
A module has a \emph{permutation source on $a$ points} in the sense of \citep[Definition~7.14]{YCL} if it can be obtained as follows. Take $R\Le S_a$, $a\Ge1$, and an elementary abelian section $M=A/B$ with $A$ and $B$ normal in $R$. Start with its prime-field conjugation action
\begin{equation*}
                   (xB)^g=g^{-1}xgB\qquad(x\in A,\ g\in R).
\end{equation*}
Allow restriction to subgroups, passage to acting images, invariant subspaces, module quotients, finite direct sums of copies of the same module and extension or restriction of scalars. Actions through images are read on the corresponding lifted subgroups of $R$.
\end{definition}

Put $L=(n_0+2)^{\log d}$. If the linear module has a permutation source on $a$ points we may use $L=\min\{(n_0+2)^{\log d},a+2\}$ instead. The size $N$ includes $d,p,n_0$ at value and excludes the estimates $a,L$, which enter only the analysis. No source certificate enters the algorithm. A permutation presentation of $G$ alone does not give a source of that same degree for an arbitrary linear representation.

\begin{theorem}\label{thm:affine}
A deterministic algorithm computes a full canonical answer on affine points with
\begin{equation}\label{eq:affinecost}
 \begin{aligned}
             \text{local bit cost}&\Le(\Qd NL)^{O(1)},\\
             \text{number of requests}&\Le(d+n_0+2)^{O(1)},\\
             \text{bit length of each request}&\Le(\Qd N)^{O(1)} .
 \end{aligned}
\end{equation}
Each request asks for the canonical double coset choice of Definition~\ref{def:double} in
\begin{equation}\label{eq:affinerequest}
                 \Lambda\wr W,\qquad W\Le S_q,\qquad W\in\Gd,\qquad
                             1\Le q\Le(d+2)^{O(1)}.
\end{equation}
Here $\Lambda$ is the linear image on a current simple module quotient, supplied as a permutation quotient with its faithful irreducible matrices over $\F_p$ of dimension at most $n_0$. Alternatively all requests can have base $G$.
\end{theorem}

For a source on at most $(\Qd N)^{O(1)}$ points the local cost is polynomial in $\Qd N$. The translation term need not come from the source. The separate count in \eqref{eq:affinecost} will allow a recursion on permutation degree.

\begin{lemma}\label{lem:inherit}
Suppose a homogeneous input of dimension $m\Le n_0$ in Definition~\ref{def:homogeneous} is obtained from the given linear module by the permitted changes in Definition~\ref{def:source}, including recognition of a commuting endomorphism field. Then $\Sigma=O(\log L)$.
\end{lemma}

\begin{proof}
There are at most $\log m$ slots by the product of dimensions in Lemma~\ref{lem:tensorcoordinates}. Each $\mu(T_v)$ is at most $d$ by \citep[Lemma~4.20]{YCL}, which gives the first bound.

Given a source, lift each subgroup to its full preimage in the preceding group. On the last lifted subgroup $K\Le R$ the underlying prime-field space is a subquotient of a sum of copies of $M|_K$. To compose subquotients take preimages. Extension of scalars by degree $e$ gives $e$ copies upon restriction, by a field basis. If a commuting field $E$ is recognized on a prime-field space $V$, use the equivariant $E$-linear surjection
\begin{equation*}
             E\otimes_{\F_p}V\longrightarrow V,\qquad c\otimes v\longmapsto cv .
\end{equation*}
The source degree is unchanged. Apply \citep[Proposition~7.18]{YCL} at the homogeneous input with its current chief series. Its first estimate gives $\Sigma=O(\log(a+2))$ exactly for the original slots of \eqref{eq:slotweight}. This use precedes the fourth tensor power. No new source for the projected spaces is needed.
\end{proof}

\begin{proposition}\label{prop:simplelinear}
Let $H\in\Gd$ act linearly and simply on an $n$-dimensional prime-field module, $1\Le n\Le n_0$, obtained by the changes of Lemma~\ref{lem:inherit}. A full canonical answer on vectors takes $(\Qd NL)^{O(1)}$ local bit operations and at most $2n-1$ tables on subgroups of $H$, including $H$ itself. Each table has $(n+2)^{O(1)}$ rows with one record per row and length $(\Qd N)^{O(1)}$.
\end{proposition}

\begin{proof}
The action algebra is faithful on this simple module by construction. Its radical kills the module and hence vanishes. Only one simple block can act. The commutant is a finite field $E$ and the action algebra is the full endomorphism algebra over $E$. Make these identifications by the algorithms of Chapter~\ref{ch:algebras}. The resulting module is absolutely simple, with relative dimension times $[E:\F_p]$ equal to $n$.

At an absolutely simple node of dimension $m$ over the current $E$, fix a chief series by Proposition~\ref{prop:structure} and compute its algebras by linear closure. At a homogeneous node take the one table of Proposition~\ref{prop:homogeneoustable} with the bound of Lemma~\ref{lem:inherit}.

Otherwise take the first center of dimension $z>1$. Lemma~\ref{lem:centersplit} splits the space over an extension $D$ of degree $e\mid z$ into $z$ summands of dimension $m/z$.

The group is transitive on the summands and each summand is absolutely simple for its stabilizer. We can therefore use the same reference summand for all components of the vector.

For each named component of the extended vector move its name to the common reference summand by the full group matrix. Recursively choose the vector there under the summand stabilizer, with fixed group and field coordinates for every call at that reference. Make the resulting named targets and reverse transporters into records by Lemma~\ref{lem:encode}. Use one table under the current group on these $z$ rows. Apply its witness to the original vector. All components together determine the extended vector, and extension is injective on original vectors. Thus this image is definite, and its transporter is exactly that of the table.

For the table bound $B(m)$ a leaf needs one table. A split has one child per component, giving
\begin{equation*}
                        1+z\bigl(2(m/z)-1\bigr)\Le2m-1 .
\end{equation*}
Thus $B(m)=2m-1$ suffices. Each child's relative dimension times its absolute field degree is at most the parent's product because $e\Le z$. Even before choosing a summand the temporary prime dimension is at most $n^2$. The additional field for tensor coordinates is confined to a leaf.

Keep all subgroups on the initial ordered cover, evaluating generator matrices on the current basis by Lemma~\ref{lem:presentation}. No list from a leaf is passed on. Each child retains the source when there is one. The uniform field and dimension bounds, Lemma~\ref{lem:account} and Proposition~\ref{prop:homogeneoustable} give the local cost and the stated table lengths. In particular $L$ is needed only in the work bound.
\end{proof}

\section{A conjugacy class for the displacement}

Consider a faithful irreducible matrix group $\Lambda\in\Gd$ of dimension $n$ in characteristic $p$. For a nonidentity $t\in\Lambda$ its conjugates generate a nontrivial normal subgroup. Their common fixed space is therefore zero. For the affine problem it will suffice to bound the size of one such class. We first do this inside a simple group.

\begin{lemma}\label{lem:smallclass}
Every finite nonabelian simple group $T$ has a nonidentity element whose orbit under $\Aut(T)$ has size $\mu(T)^{O(1)}$. For such a presented simple section of a member of $\Gd$ we can find such an element in $(\Qd N)^{O(1)}$ bit operations.
\end{lemma}

\begin{proof}
If $T=A_j$ for $j\Ge7$, take a three-cycle. Its automorphism orbit has size $2\binom j3$ and $j=\mu(T)$ by \citep[Lemmas~4.7 and~4.11]{YCL}. Otherwise a small inner class suffices, since $|\Out(T)|\Le3\log\mu(T)$ by \citep[Lemma~4.20]{YCL}. When $\log|T|=O(\log\mu(T))$ with the absolute constant of \citep[Proposition~5.7]{YCL}, any nonidentity element works.

For larger groups use the classical model of \citep[Definition~5.5, Lemma~5.6 and the proof of Proposition~5.7]{YCL}. There is a group $\widetilde T\Le\GL_h(Q)$ with scalar quotient $T$, where $h\log Q=O(\log\mu(T))$. It contains a nonscalar $g$ with $\rk(g-1)\Le2$. In the linear case take an elementary addition. In the other cases use the paired spaces of the cited Lemma~5.6. Take an elementary addition on the first space, its inverse transpose on the second and the identity on the remainder. Entries in the fixed field suffice in the unitary case. This copy of the special linear group is perfect, so in the orthogonal case it lies in the derived isometry group.

Every conjugate of $g$ has the form $1+AB$ with $A$ of size $h$ by two and $B$ of size two by $h$, by rank factorization. Thus even before taking scalar classes there are at most $Q^{4h}=\mu(T)^{O(1)}$ conjugates.

For a presented section, use the natural letters or the list of \citep[Proposition~4.18]{YCL}. In the first case lift a three-cycle by constructive membership. In the other cases scan the multiplication table for a smallest nonidentity conjugacy class, breaking ties in the fixed order. The table has size $(\Qd N)^{O(1)}$ by \citep[Lemma~4.11]{YCL}. The existence proof bounds the selected class without requiring a choice of a classical model by the algorithm.
\end{proof}

\begin{lemma}\label{lem:affineclass}
Let the group $\Lambda$ above act affinely on $V=\F_p^n$ with its given linear part and with no common affine fixed point. In $(\Qd N)^{O(1)}$ bit operations we can find a nonidentity conjugacy class $\cU$ of $\Lambda$ such that
\begin{equation*}
                   |\cU|\Le n^2 d^{O(1)},\qquad V^{\langle\cU\rangle}=0.
\end{equation*}
The fixed space refers to the linear action.
\end{lemma}

\begin{proof}
Every nontrivial normal subgroup has zero fixed space by irreducibility and faithfulness. An abelian minimal normal subgroup $A$ is elementary abelian. If its prime is $p$, counting orbits on $V$ gives a number of fixed vectors divisible by $p$, including zero. Otherwise averaging the affine orbit of zero under $A$ gives an affine fixed point of $A$. Since $V^A=0$, normality makes this unique point fixed by $\Lambda$. Both cases are impossible.

The group is nontrivial with trivial radical. Proposition~\ref{prop:structure} gives a minimal normal subgroup
\begin{equation*}
                           M=T_1\times\cdots\times T_b,
\end{equation*}
with isomorphic nonabelian simple factors permuted transitively. In $\End_{\F_p}(V)$ the centralizers of $T_1\cdots T_i$ decrease strictly as $i$ goes from zero to $b$. Indeed $T_i$ commutes with all earlier factors, and its faithful image is nonabelian. Some matrix in that image leaves the centralizer at step $i$. Hence $b\Le n^2$.

Take $t$ from Lemma~\ref{lem:smallclass} in $T_1$ and traverse $\cU=t^\Lambda$ by Lemma~\ref{lem:index}. Within any one factor the class is contained in a transported automorphism orbit of $t$. Since $\mu(T_1)\Le d$, the number of elements is at most $b d^{O(1)}$. Their generated group is nontrivial and normal, proving the fixed space assertion. The traversal uses fixed encodings on the permutation quotient.
\end{proof}

\begin{proposition}\label{prop:displacements}
In Lemma~\ref{lem:affineclass} suppose the linear module is obtained as in Proposition~\ref{prop:simplelinear}. A full canonical answer on affine points reduces to at most $|\cU|$ calls to that proposition on the same linear module and one additional table with $|\cU|$ rows on $\Lambda$. The additional work and table length are $(\Qd N)^{O(1)}$.
\end{proposition}

\begin{proof}
For a point $v$ use the displacements
\begin{equation*}
                         D_v(t)=v^t-v,\qquad t\in\cU .
\end{equation*}
The array of named vectors $(t,D_v(t))$ is injective as a function of $v$. Equal displacements make the difference of the two points fixed linearly by $\cU$, hence zero. For $t^g=g^{-1}tg$ we have
\begin{equation}\label{eq:displacement}
            D_v(t)\rho(g)=(v^t)^g-v^g
                         =(v^g)^{t^g}-v^g=D_{v^g}(t^g).
\end{equation}
The first equality cancels the common translation of the two images. This is the displacement identity used for three-cycles in \citep[Lemma~7.38]{YCL}.

For a single named vector first choose its vector under \emph{all} of $\Lambda$ by Proposition~\ref{prop:simplelinear}. Conjugate $t$ by the same witness. In the target vector stabilizer choose the first name in its orbit on $\cU$ and retain the full name stabilizer there. Lemma~\ref{lem:fiber} gives a canonical named pair and all maps to it. At the zero displacement the first stabilizer is all of $\Lambda$. The order of the choices matters because restriction to the stabilizer of $t$ could destroy simplicity of the module.

Encode these named pairs by Lemma~\ref{lem:encode}. Include the target name in the type, as it may depend on the displacement orbit. Request one table under $\Lambda$ acting by conjugation on rows. Apply any resulting witness to $v$ by the affine action. Injectivity and \eqref{eq:displacement} give a definite point with exactly the returned transporter. The name, vector and compressed group data meet the length bound.
\end{proof}

\section{Translations and successive quotients}

The preceding construction used a faithful linear action. The kernel on a simple module either permits all translations or acts trivially on the affine space. We handle it before each use of the displacement array.

\begin{proof}[Proof of Theorem~\ref{thm:affine}]
Return the unique point and all labels in dimension zero. At a positive-dimensional step let $H$ be the current subgroup and $V$ the remaining space. Choose a maximal proper submodule $U$ by the algebra algorithms of Chapter~\ref{ch:algebras}. Solve the induced affine problem on $V/U$ with simple linear part.

On this quotient compute the linear kernel $J$ by Proposition~\ref{prop:structure} and apply Lemma~\ref{lem:translations}. In the descended case put $\Lambda=H/J$ and solve $v\rho(g)+f(g)=v$ on generators of $\Lambda$ by fixed linear elimination. If there is a solution, use this fixed origin, apply Proposition~\ref{prop:simplelinear} to the difference from it and translate back. Otherwise apply Proposition~\ref{prop:displacements}. Pull the full answer back to $H$.

Choose a fixed linear section and let $z$ be its value at the quotient target $\bar z$. Move the entire input by a quotient witness to obtain $z+w$ with $w\in U$. For $g\in H_{\bar z}$ the action on $w$ is
\begin{equation*}
               w\longmapsto w\rho(g)+z\rho(g)+f(g)-z .
\end{equation*}
The offset belongs to $U$ and the new action depends only on the fixed data and $\bar z$. By Lemma~\ref{lem:fiber} all choices of witness lead to the same remaining orbit. Continue once on $U$, taking the next simple quotient for the new subgroup. The source, when available, is retained by all restrictions, subquotients and passages to acting images. Changing an origin or taking a displacement preserves the required linear action.

Let the positive simple quotient dimensions be $n_j$. Then $\sum_j n_j=n_0$. At step $j$ there are at most $1+n_j^2d^{O(1)}$ linear calls, each with at most $2n_j-1$ tables, and at most one additional displacement table. Thus the number of tables is $O(n_0^3)d^{O(1)}$ and their row counts are $(d+n_0+2)^{O(1)}$. Every row has one record. All the tables internal to Theorem~\ref{thm:lines} have already been solved locally.

The current general tables use subgroups $B\Le\Lambda$, with $\Lambda$ the image on that simple quotient. Apply Theorem~\ref{thm:tables} with ambient group $B$. For $m'$ rows it uses $(d+m'+2)^{O(1)}$ requests on $B\wr W$. Lemma~\ref{lem:wreath} takes each to one request of the form \eqref{eq:affinerequest}. Since $\Lambda$ is a section of $G$, it also permits the alternative with base $G$. Fix the choice of ambient base for each action. The reductions use all lifts of the two subgroups and project the selected member. The tables recover the transporters.

Keep subgroups and denominators compressed on the original cover. Compute affine data by restriction, elimination and evaluation on lifted generators in prime dimension at most $n_0$. The ordinary calculations keep the length of each table polynomial in $\Qd N$ even when $L$ is large. Each wreath presentation uses at most $(d+2)^{O(1)}$ copies of the ordered cover. The table algorithm multiplies the request count by a polynomial in $d+m'+2$ only. Lemma~\ref{lem:account} now gives \eqref{eq:affinecost}.
\end{proof}

\addtocontents{toc}{\protect\NextContentsPage}
\part{A polynomial exponent independent of the degree}
\chapter{A restriction on a partitioned domain}\label{ch:blocks}

We now return to the double coset problem of Chapter~\ref{ch:intro}. The group acts faithfully on a set of $s$ points. An invariant partition gives an action on its blocks and an action of each block stabilizer within its block. To exploit both actions we need a way to reduce the choices inside the blocks while respecting the relations between them. At each restart we pass to a proper subgroup of the group of pairs. During one search we take quotients of that group by normal subgroups fixing every block.

\section{A pair of maps on the blocks}

After choosing the block permutation, a change on the left determines the required block permutation on the right. Inside the blocks we must keep every pair satisfying this constraint.

Fix $d\Ge5$, $H\Le S_s$ in $\Gd$, $s\Ge1$, and an $H$-invariant partition $\cB$ into nonempty blocks. Put $P=\pi(H)$ for the induced group on $\cB$. For each block $\alpha$ let $L_\alpha$ be the image of its setwise stabilizer $H_\alpha$ on $\alpha$, with the inherited point order. We seek a canonical member of $AxB$ for fixed $A,B\Le H$.

\begin{definition}\label{def:paired}
A paired cover is a subgroup $\widetilde G\Le H^2$ in which the two coordinates of every pair induce the same block permutation. Write $P_0\Le P$ for this common image and $K_0$ for its kernel. Put
\begin{equation}\label{eq:blockkernels}
           F_\alpha=\ker(K_0\longrightarrow L_\alpha^2),\qquad
           \bigcap_{\alpha\in\cB}F_\alpha=1 .
\end{equation}
Indeed a pair in the intersection fixes every point in both copies. These normal subgroups of $K_0$ are permuted by $\widetilde G$ according to the blocks.
\end{definition}

We use the paired presentation of \citep[Definition~8.5 and Lemma~8.6]{YCL}. The initial value on blocks must itself be selected from the input.

\begin{lemma}\label{lem:reset}
One request for $D(P)$ reduces the choice on $AxB$ to a canonical choice on a list of block bijections under a paired cover. The additional work is polynomial in $\Qd N$.
\end{lemma}

\begin{proof}
Select $p$ in $\pi(A)\pi(x)\pi(B)$. By Lemmas~\ref{lem:pairs} and~\ref{lem:presentation} recover a pair in $A\times B$ sending $\pi(x)$ to $p$ and its full target stabilizer $L$ in $A\times B$. The composition factor hypotheses follow from Lemma~\ref{lem:closure}. Move $x$ by the pair to $x_1$. The remaining possibilities over $p$ form the $L$-orbit of $x_1$ by Lemma~\ref{lem:fiber}.

Choose the least lift $r$ of $p$ in $H$ and set
\begin{equation}\label{eq:blockreset}
             z=x_1r^{-1},\qquad
             \widetilde G=\{(a,r b r^{-1}):(a,b)\in L\}.
\end{equation}
Then $z\in\ker\pi$, and $\pi(a)^{-1}p\pi(b)=p$ gives the paired condition. Right multiplication by $r^{-1}$ identifies the remaining action with
\begin{equation*}
                    z\longmapsto a^{-1}z(r b r^{-1}) .
\end{equation*}
The restrictions $z|_\alpha$ are therefore bijections within the blocks, transported together. The chosen list determines the moved $z$, and right multiplication by $r$ restores a member of $AxB$. The group, its presentation and $r$ are common to all orbit inputs because $p$ is common.
\end{proof}

\begin{lemma}\label{lem:blockrecords}
For any fixed paired cover the named restrictions $(\alpha,z|_\alpha)$ admit an injective equivariant encoding by a table with one record per block in $\widetilde G$. There are at most $|\cB|$ requests for $D(L_\alpha^2)$ at reference blocks, with other work polynomial in $\Qd N$.
\end{lemma}

\begin{proof}
Take the first block $\alpha_0$ in each orbit as the common reference. Move each named restriction to its reference by a block transporter in $\widetilde G$. It is now a member of $L_{\alpha_0}$, since it is the restriction of a moved element of $\ker\pi$. In the full stabilizer $\widetilde G_{\alpha_0}$ use the actual joint restriction image $P_{\alpha_0}\Le L_{\alpha_0}^2$. It acts by
\begin{equation*}
                      u\longmapsto a_0^{-1}u b_0,\qquad
                      (a_0,b_0)\in P_{\alpha_0}.
\end{equation*}
Apply Lemma~\ref{lem:pairs} and pull back all maps, including the kernel. A different initial transporter to $\alpha_0$ is absorbed by its stabilizer. For a named target $w$ and total witness $t$ store its type, including $\alpha_0$, and the coset $\widetilde G_w t^{-1}$. The table follows by Lemma~\ref{lem:encode}. Block stabilizers are point stabilizers on the explicit set $\cB$.
\end{proof}

A restriction on this table gives a restriction on $z$ by injectivity and equivariance. Test whether generators fix the table. If they do, the remaining $z$ is determined. Otherwise seek just one strict restriction, move $z$ by its witness and replace $\widetilde G$ by the resulting target subgroup, again a paired cover. Rebuild the table for the new list and group. Lemma~\ref{lem:restart} gives a full answer after at most $2\log|H|$ strict steps, since $|\widetilde G|\Le|H|^2$. This is the restart on the original blocks of \citep[Proposition~8.7]{YCL}. At the end multiply by $r$ from \eqref{eq:blockreset}.

\section{What one search may use}

During the search for one restriction we keep the original block kernels, even when the current table uses a quotient. The intersection in \eqref{eq:blockkernels} will be used before taking this quotient.

\begin{definition}\label{def:blocksearch}
In one search fix $\widetilde G,K_0,P_0$ and the $F_\alpha$. Use
\begin{equation}\label{eq:searchgroup}
           R\unlhd\widetilde G,\qquad R\Le K_0,\qquad
           G=\widetilde G/R,\qquad K=K_0/R,\qquad G/K=P_0 .
\end{equation}
Let $X$ be a table of records $X_i=(\tau_i,U_{\tau_i}a_i)$ in $G$ on a row set $I$, with $G$ acting on the rows through $P_0$. Initially $R=1$ and the rows are those of Lemma~\ref{lem:blockrecords}. The search must give a strict restriction in $G$ or correctly report that $G$ fixes $X$.
\end{definition}

We permit requests of the form
\begin{equation}\label{eq:partitionrequest}
     D\bigl((P\times E)\wr W\bigr),\qquad
       W\Le S_q,\qquad W\in\Gd,\qquad 1\Le q\Le(d+2)^{O(1)} .
\end{equation}
Here $E$ is trivial, equals $L_\alpha^2$ or belongs to $\Gd$ with an explicit faithful action satisfying, for some block $\alpha$,
\begin{equation}\label{eq:vertexdegree}
               \deg E\Le3rd\log d,\qquad 1\Le r\Le2\log|L_\alpha| .
\end{equation}
The top group may be trivial on one position. The exponent on $d+2$ is absolute. By Lemmas~\ref{lem:pullback} and~\ref{lem:wreath} we can also use sections of the displayed groups, including sections of the base with the same top.

\begin{theorem}\label{thm:partition}
For the faithful $H$ with a fixed invariant partition, $D(H)$ reduces deterministically to at most $(s+d+2)^{O(1)}$ requests \eqref{eq:partitionrequest}. The local work and individual request lengths are polynomial in $\Qd N$ and, after compression of the original generating lists, in $\Qd(s+2)$.
\end{theorem}

We prove the theorem in Chapter~\ref{ch:short}. We first give the common steps of a search. Chapters~\ref{ch:links} and~\ref{ch:translations} handle its two cases according to the solvable radical of $K$.

\section{A moving part of the table}

A function $Z$ of the current table that moves equivariantly on its orbit can itself give the desired restriction. We call it a feature of the table. Every table passed to the search, including any table feature below, uses one record per row. It suffices to find a nonconstant feature and choose a value of that feature. In particular the value need not determine the table.

\begin{lemma}\label{lem:feature}
Let $Z$ be a moving equivariant feature of $X$ that is a table in $G$. A canonical image $Z_*$ and a single witness $t$ yield a strict restriction on $X$ in additional time polynomial in $\Qd N$, including the explicit feature data in $N$. This applies also if the choice is made in a fixed subgroup $S\Le G$ with $Z^S=Z^G$.
\end{lemma}

\begin{proof}
Use the entries \eqref{eq:entrytransporter} for the table $Z_*$ as both source and target. Proposition~\ref{prop:transport} gives its stabilizer in all of $G$, including any elements outside $S$ in the equal-orbit case. Thus $tG_{Z_*}$ is the full transporter.

The subgroup is proper because $Z$ moves. On $X^g$ the returned coset is $g^{-1}tG_{Z_*}$ by equivariance and the common choice of target. This is \eqref{eq:restriction}.
\end{proof}

\begin{lemma}\label{lem:rowprojection}
For $1\ne S\unlhd G$ with $S\Le K$ define the table in $G/S$ by
\begin{equation}\label{eq:rowprojection}
           (X/S)_i=(\tau_i,(U_{\tau_i}S/S)\bar a_i).
\end{equation}
It records equivariantly the independent $S$-orbits of the rows. If it moves, one search at the larger denominator given by the preimage of $S$ suffices. If it is fixed, then for each $g\in G$ and $i\in I$ there exists $s^{(i)}\in S$ with
\begin{equation}\label{eq:rowcorrection}
                           X_i^{s^{(i)}g}=X_{i^g} .
\end{equation}
\end{lemma}

\begin{proof}
As in \citep[Lemma~8.3]{YCL}, the preimage of the quotient coset in \eqref{eq:rowprojection} is $U_{\tau_i}a_i S$ by normality. Its members give exactly the possible row cosets obtainable by an independent element of $S$. The row names are fixed by $S$, and projection commutes with right multiplication. A restriction for a moving projection lifts by Lemma~\ref{lem:restart}. The new denominator lies in $K_0$ and properly contains $R$.

For a fixed projection, $X_i^g$ and $X_{i^g}$ belong to the same $S$-orbit. Move the correcting element to the left of $g$ by normality. This gives \eqref{eq:rowcorrection} separately in each row. A common correction need not exist.
\end{proof}

For example, let $a=(1\,2)$ and $b=(3\,4)$ on the two corresponding blocks. Take $H=\langle a,b\rangle$, $\widetilde G=H\times1$, $R=1$ and $z=1$. Identify $G=K$ with $H$. The row stabilizers are $\langle b\rangle$ and $\langle a\rangle$. For $S=\langle ab\rangle$ the projection is fixed. Yet $g=a$ requires $ab$ as the correction in the first row and $1$ in the second.

Apply the same projection to any equivariant table feature $Z$ in $G$ with its rows acted on through $P_0$. If $Z/S$ moves we can descend once on this new table and return the lifted restriction. When $Z$ itself moves and its canonical image is available, Lemma~\ref{lem:feature} ends the search. In particular at $K=1$ the acting group is $P_0\Le P$. If $X$ moves apply Theorem~\ref{thm:tables} to it, and use Lemma~\ref{lem:wreath} with $E=1$ in \eqref{eq:partitionrequest}. Otherwise report fixedness. All tests for movement are made on generators by comparing types and cosets.

\begin{lemma}\label{lem:alphabet}
A table passed to a descendant with $m$ rows needs only $(s+m+2)^{O(1)}$ bits after re-encoding on the original two copies of the domain.
\end{lemma}

\begin{proof}
Sort the distinct types occurring in the table in the fixed order of their data. This set is constant on the orbit. Replace the types by ordered integers and keep the dictionary at the caller. For each subgroup use the fixed presentation of its full preimage on the two copies. A coset uses one further permutation. Compute the row action on compressed generators by Lemma~\ref{lem:presentation}. The partition, paired cover and denominator fit the same bound. The descendant can test movement, act on the records and return a witness and subgroup on this cover. It never needs the history of the type names.
\end{proof}

\section{A largest conjugation image}

Suppose $K\ne1$ has trivial solvable radical. We choose a layer of $K$ that gives a small action on letters at each of its factors. For each selected minimal normal subgroup the corresponding conjugation image will be excluded as a quotient of the group left after removing the layer.

For each minimal nontrivial normal subgroup $D$ of $K$ put
\begin{equation}\label{eq:maxconj}
          C_D=C_K(D),\qquad Q(D)=K/C_D,\qquad
          S=\prod_{D\in\cD}D ,
\end{equation}
where $\cD$ consists of all the $D$ maximizing $|Q(D)|$. Call its members vertices. For $g\in G$ write $g_D:D\to D^g$ for conjugation $a\mapsto g^{-1}ag$. We follow \citep[Lemmas~9.2 and~9.3]{YCL} on the original block kernels.

\begin{lemma}\label{lem:maximal}
The product $S$ is direct, $1\ne S\unlhd G$ and $G$ acts on the vertices through $P_0$. There are at most $\log|K|$ vertices. Each $D\in\cD$ is a product of $r$ isomorphic nonabelian simple factors permuted transitively by $K$. For some original block $\alpha$ we have
\begin{equation}\label{eq:blockimage}
       F_\alpha\Le\ker(K_0\to K\to Q(D)),\qquad
       |D|\Le|Q(D)|\Le|L_\alpha|^2 .
\end{equation}
There is no surjection $K/S\to Q(D)$.
\end{lemma}

\begin{proof}
A minimal normal subgroup has the stated form by the structure of chief factors, since the radical is trivial. Distinct minimal normal subgroups commute and each intersects the product of the others in its center, which is trivial. Conjugation by $G$ preserves the maximizing property and $K$ fixes each vertex. This proves the assertions about the product and action, including the count by order.

Identify $Q(D)$ with the conjugation image on $D$. Every nontrivial normal subgroup of this image contains $\Inn(D)$. Indeed a nontrivial intersection with $\Inn(D)$ gives the whole inner group by minimality. A trivial intersection would centralize $\Inn(D)$ and hence act trivially on the centerless $D$.

For a surjection onto $Q(D)$ suppose a nonempty finite family of normal subgroups of the source has trivial intersection. One of these subgroups lies in the kernel. Otherwise their images all contain $\Inn(D)$, so the successive commutators still have images containing this perfect group, though they lie in the trivial intersection. For one subgroup the claim is immediate.

Apply this to $K_0\to Q(D)$ and \eqref{eq:blockkernels}. The map factors through some $K_0/F_\alpha\Le L_\alpha^2$. The inner group gives the lower bound in \eqref{eq:blockimage}. There is no need for the images of the $F_\alpha$ in $K$ to intersect trivially.

Now take the centralizers $C_E$ of all minimal nontrivial normal subgroups $E$ of $K$. A nontrivial common intersection would contain a minimal normal subgroup and centralize it, which is impossible. A surjection $K/S\to Q(D)$ would therefore induce a surjection from $K$ factoring through some $Q(E)$. By maximality the orders agree. Thus $E$ is selected and $Q(E)\to Q(D)$ is an isomorphism. But $E$ has nontrivial image in $Q(E)$ and trivial image in $K/S$.
\end{proof}

\begin{corollary}\label{cor:vertex}
Write $B_D$ for the image of $G_D$ by conjugation on $D$. There is an explicit embedding
\begin{equation*}
                         G_D/C_D\hookrightarrow P_0\times B_D,
\end{equation*}
with $B_D$ as in \eqref{eq:vertexdegree}. The vertex actions, simple factors and identifications between isomorphic copies can be computed in time polynomial in $\Qd N$.
\end{corollary}

\begin{proof}
The kernel of the joint action is $K\cap C_G(D)=C_D$. By \eqref{eq:blockimage} we have $2^r\Le|D|\Le|L_\alpha|^2$. Use Lemma~\ref{lem:compact} on the disjoint union $\cY_D$ of $r$ letter sets of size at most $3d\log d$ each, with common identifications for each simple type. All actual images are in $\Gd$ by Lemma~\ref{lem:closure}.

Compute the minimal normal subgroups, their factors and centralizers by Proposition~\ref{prop:structure}. Compare conjugates by mutual membership and compute the orders by Lemma~\ref{lem:presentation}. The vertex orbits have size at most $\log|K|$. Only the bound on $r$ uses the original block $\alpha$. Its preservation by $G_D$ is unnecessary.
\end{proof}
\chapter{Links between simple factors}\label{ch:links}

A row in the table of Chapter~\ref{ch:blocks} can constrain two direct factors even when it imposes no condition on either considered separately. For instance the graph of an isomorphism projects onto both of its factors but identifies the choice at one with the choice at the other. We show how to choose a table carrying all such identifications. The main step keeps the actual letter action at one vertex of a connected component and permits changes of coordinates at the others.

\section{The information at one vertex}

Use Definition~\ref{def:blocksearch} with $K\ne1$ of trivial solvable radical. Take $S$ and the vertices $\cD$ of \eqref{eq:maxconj}. Test whether $X$ is fixed and if so report this. If $X/S$ moves, use Lemma~\ref{lem:rowprojection} and end the present search upon return. Henceforth suppose $X/S$ fixed. Write $m=|I|$ and $b=|\cD|$.

For each vertex $D$ form the named object $Y_D$ consisting of $D$ and the table on $I$ whose row $i$ is
\begin{equation*}
                       (\tau_i,U_{\tau_i}a_i C_D).
\end{equation*}
The set in the second entry specifies all the record cosets in the independent $C_D$-orbit of that row. The array $Y=(Y_D)_{D\in\cD}$ is equivariant since $C_D^g=C_{D^g}$. This is the one-factor information used in \citep[Lemmas~9.5 and~9.6]{YCL}. To choose its image we need records in a vertex stabilizer.

\begin{lemma}\label{lem:cosetchart}
At a reference vertex $D$ put $J=G_D$ and $C=C_D$. The contents of $Y_D$ admit an injective equivariant encoding by a table in $J/C$, computable in time polynomial in $\Qd N$.
\end{lemma}

\begin{proof}
The subgroup $C$ is normal in $J$ and fixes all row names. List the at most $b$ left cosets $qJ$ in $G$ with fixed representatives. For an original record $(\tau,Ua)$, $U=U_\tau$, take the least such $q$ with $a\in UqJ$. This depends only on $UaJ$. By intersecting $Ua$ with $qJ$ by Proposition~\ref{prop:transport}, write $a=u q h$ with $u\in U$ and $h\in J$. Give the new record type $(\tau,q)$ and content
\begin{equation*}
                         \bigl((J\cap q^{-1}Uq)C/C\bigr)\bar h .
\end{equation*}
A different expression changes $h$ by left multiplication by a member of $J\cap q^{-1}Uq$. At a common type two contents agree precisely when $h'\in(J\cap q^{-1}Uq)hC$ by normality of $C$ in $J$. This means $U q h'C=U q h C$. Conversely equality of the orbit sets already forces equality of $UqJ$ and hence of the chosen $q$ at equal $\tau$. Right multiplication by $J$ now acts by its image in $J/C$. Use Lemma~\ref{lem:presentation} and Proposition~\ref{prop:transport} for the subgroup and quotient calculations.
\end{proof}

\begin{lemma}\label{lem:individual}
We can represent $Y$ as a table of records in $G$ with one row per vertex, using at most $b(m+d+2)^{O(1)}$ requests \eqref{eq:partitionrequest} and other work polynomial in $\Qd N$. If $Y$ moves we can end the current search with at most one descent, on the vertex set, and no additional local requests.
\end{lemma}

\begin{proof}
Move each named object to the reference vertex of its orbit. Use Lemma~\ref{lem:cosetchart} and apply Theorem~\ref{thm:tables} to the resulting $m$ rows in $G_D/C_D$. By Corollary~\ref{cor:vertex} and Lemma~\ref{lem:wreath} all the requests are permitted. Pull back the full answer to $G_D$, retaining $C_D$. Any map fixing the named target fixes its vertex, so this is its full stabilizer in $G$. Lemma~\ref{lem:encode} gives the records. The permutation of vertices factors through $P_0$.

For moving $Y$ first test $Y/S$. If this projection moves, descend on it and return the lifted restriction. Otherwise each row can be corrected independently by $S$ as in \eqref{eq:rowcorrection}. Every factor of $S$ other than $D$ lies in $C_D$ and fixes the content of the $D$-row. As $S$ fixes the names, any set of independent corrections can be made by one product of their respective $D$-coordinates. Thus $Y^G=Y^S$.

For a row with coset $U v$ choose a fixed $a\in U v S=U S v$, for example the image of its least lifted permutation. This depends only on the projected row. Find $s\in S\cap v^{-1}Ua$ by Proposition~\ref{prop:transport}. To keep only its $D$-coordinate, evaluate a straight-line program for $s$ in the union of the factor generators, replacing generators outside $D$ by the identity. Take the product over the rows. It sends every record to the prescribed $Ua$ of its type. This is an attainable canonical table. Use Lemma~\ref{lem:feature} for $Y$ in the whole of $G$.
\end{proof}

\section{The graph of a row stabilizer}

Suppose now that $Y$ is fixed as well as $X/S$. Write $K_i$ for the stabilizer of the record at $i$ in $K$ and $J_i=K_i\cap S$. Since $K$ fixes row and vertex names, for each $D\in\cD$ the two fixedness conditions give
\begin{equation}\label{eq:individual}
                           K_iS=K,\qquad K_i C_D=K .
\end{equation}
Indeed the image of the row under any $k\in K$ can also be reached by some element of $S$ in the first case or of $C_D$ in the second. Multiply by the inverse of that element on the right.

\begin{lemma}\label{lem:diagonal}
Each $J_i$ projects onto every vertex. For distinct vertices $D,E$ its projection on $D\times E$ is the full product or the graph of an isomorphism $D\to E$. The graph conditions define $J_i$ in $S$, and $N_S(J_i)=J_i$.
\end{lemma}

\begin{proof}
We follow \citep[Lemma~9.8]{YCL}. By \eqref{eq:individual}, $K_i$ maps onto $Q(D)$. Its normal subgroup $J_i$ maps into $\Inn(D)$. A trivial image gives a surjection from $K_i/J_i\simeq K/S$ onto $Q(D)$, excluded by Lemma~\ref{lem:maximal}. By minimality the image is $\Inn(D)$. Since the other factors centralize $D$ and $D$ is centerless, $J_i$ projects onto $D$.

Split the vertices into their simple factors. A subgroup projecting onto each factor of a product of nonabelian simple groups is a product of full diagonals on disjoint classes of the factors. Indeed drop the last factor and apply induction. The kernel in the last factor is normal there. If full, the factor splits off. Otherwise the subgroup is the graph of a surjection from the previous product of diagonals onto this factor. The individual images are commuting normal subgroups, so precisely one is nontrivial and maps isomorphically onto the last factor. Adjoin that factor to its class. A single factor starts the induction.

No class contains two factors of the same vertex by the first paragraph. Between two vertices the classes thus define a partial matching. The relation is intrinsic to $J_i$ and preserved by $K_i$, which normalizes $J_i$. This group is transitive on the simple factors at either end since it maps onto the corresponding conjugation images. A nonempty matching therefore covers both ends. The matched isomorphisms give the isomorphism of the vertices. The pairwise conditions describe precisely the diagonal classes.

If $(a,b)$ normalizes the graph of $\theta:D\to E$, then $\theta(a)b^{-1}$ centralizes $E$, hence is trivial. The graph is self-normalizing. Any element normalizing $J_i$ normalizes each projected graph and so satisfies all its defining conditions. With no conditions $J_i=S$.
\end{proof}

For each graph projection give the directed edge $e=(i,D,E)$ the corresponding isomorphism $\theta_e^X:D\to E$. Include its reverse with inverse label. Parallel edges retain their separate row names. Call the vertices and the incidence data without the isomorphisms the skeleton. Put $e^g=(i^g,D^g,E^g)$.

\begin{lemma}\label{lem:linkcriterion}
The skeleton is common to all $X'\in X^G$ and invariant under $G$. For such $X'$ and $g\in G$,
\begin{equation}\label{eq:linkcriterion}
         X^g=X'\quad\Longleftrightarrow\quad
         \theta_e^X g_E=g_D\theta_{e^g}^{X'}
                 \quad\text{for all }e=(i,D,E).
\end{equation}
Computing the skeleton, its action and the isomorphisms as letter bijections takes time polynomial in $\Qd N$.
\end{lemma}

\begin{proof}
Each row of $X'$ belongs to the same $S$-orbit as the corresponding row of $X$ by fixedness of $X/S$. Their stabilizers in $S$ are conjugate by elements of $S$ independently at the rows. These conjugations preserve the vertices and the difference between full and graph projections. Thus the skeleton is common. Conjugation by $g$ takes the stabilizers of $X$ to those of $X^g$, proving invariance and the forward implication.

Conversely the edge equations give $(J_i^X)^g=J_{i^g}^{X'}$ by Lemma~\ref{lem:diagonal}. Choose $s^{(i)}\in S$ with $X_i^{s^{(i)}g}=X'_{i^g}$ by the same independent-orbit property. As in \citep[Lemma~9.9]{YCL},
\begin{equation*}
                       (J_i^X)^{s^{(i)}g}=J_{i^g}^{X'}=(J_i^X)^g .
\end{equation*}
Cancel $g$. By self-normalization $s^{(i)}\in J_i^X$, so the correction fixes the row, even with no edges.

For each $U a$ compute $J_i=S\cap a^{-1}Ua$ by Proposition~\ref{prop:transport}. Evaluate the direct product projections on the generators. Compare the order on $D\times E$ with $|D||E|$. For a proper image lift generators of $D$ to the graph and take their second coordinates. This gives the isomorphism on generators. Compare transported simple factors by membership and construct the letter bijections on $\cY_D$ and $\cY_E$ by Lemma~\ref{lem:compact}. These represent composition faithfully. There are at most $mb^2$ edges and their permutation action factors through $P_0$.
\end{proof}

\section{Keeping coordinates at one root}

Once a root has been moved to a reference vertex $D_0$, the remaining root maps come from $B_{D_0}$, whose degree satisfies \eqref{eq:vertexdegree}. To stay within that bound we temporarily forget the coordinates at every other vertex of its component. The rooted calculation of \citep[Lemmas~9.11 and~9.12]{YCL} concerns maps between given data. Here we have to choose an image of the rooted data and all the maps to it.

\begin{definition}\label{def:rooted}
For a root $D_0$ use the connected component containing it, with the letter sets $\cY_D$ of Corollary~\ref{cor:vertex}. Write $\theta_e$ also for the bijection representing an edge isomorphism. Add one distinguished identity loop at each vertex. These loops move with the vertices.

The rooted object retains the root name, vertex names and edge names. At any vertex other than the root allow a change of coordinates by an arbitrary letter bijection used on all its incident edges. Take the equivalence class under these changes, with root coordinates fixed. Thus $g$ carries this object to another if it sends the root and skeleton to their indicated images and there are letter bijections $\phi_D$ satisfying
\begin{equation}\label{eq:rootmatch}
             \phi_{D_0}=g_{D_0},\qquad
             \theta_e\phi_E=\phi_D\theta'_{e^g}
                         \quad(e:D\to E).
\end{equation}
Use the faithful letter action for the root map. Write $V_D$ for the object with root $D$ and $V=(V_D)_{D\in\cD}$.
\end{definition}

The array is equivariant by Lemma~\ref{lem:linkcriterion}. The allowed coordinate changes are preserved by the action. For a fixed $g$ the maps in \eqref{eq:rootmatch} are unique if they exist, since a known $\phi_D$ forces
\begin{equation*}
                       \phi_E=\theta_e^{-1}\phi_D\theta'_{e^g}.
\end{equation*}
Reverse edges permit traversal of the whole component. In the original group coordinates the forced maps are group isomorphisms, by this same formula and Lemma~\ref{lem:compact}. Undo any temporary coordinate changes before making this inference. The action at a fixed root factors through $J=G_{D_0}/C_{D_0}$, because $C_{D_0}$ fixes the skeleton and the root letters, and its other actions are allowed coordinate changes.

For radius $j$ take $B_j$ to be the vertices at distance at most $j$ from $D_0$. The old data at step $j$ consist of the rooted class for all edges with tail at distance less than $j$. These edges reach all of $B_j$, starting with just the root and no edges at $j=0$. To encode this class take a shortest path tree by the fixed orders on the named skeleton. For the path map $p_D$ from the root to $D$ write each old label as
\begin{equation*}
                           p_D\theta_e p_E^{-1}.
\end{equation*}
This identifies each old letter set with a copy $Z_D$ of the root letters. All changes away from the root cancel and the tree labels become identities. Equal codes therefore give equivalent data. A transporter need not preserve this chosen tree.

Suppose the old class has been chosen canonically and let $J_j$ be its stabilizer in $J$. For $k\in J_j$ use the maps $\psi_D(k):Z_D\to Z_{D^k}$ forced by the old class. They exist by stabilization and are unique by reachability. The maps for a product satisfy
\begin{equation}\label{eq:oldaction}
                \psi_D(kl)=\psi_D(k)\psi_{D^k}(l)\qquad(k,l\in J_j),
\end{equation}
since the composite solves the same equations with the prescribed root action. Compute them by following old paths using only the chosen class and the root and skeleton actions. At $j=0$ use the root action alone.

\section{Equality at the heads of arrows}

A comparison of two incoming letters plays the role of the comparison of two incidences in Figure~\ref{fig:cycle}. This time a position consists of an edge and a letter at its tail. We know the action on the tail from the old class. Equality at the head can be tested before giving names to any new letters.

Take all $(e,a)$ for $e:D\to E$ with $D\in B_j$ and $a\in Z_D$, including the distinguished loops. Use the old coordinates just chosen and arbitrary coordinates on new endpoints. Write $\eta_e$ for the resulting edge bijection. On ordered pairs of positions with common terminal vertex put
\begin{equation}\label{eq:incoming}
              A_j\bigl((e,a),(f,b)\bigr)
                         =[\,a^{\eta_e}=b^{\eta_f}\,].
\end{equation}
Brackets denote the truth value. Act by $(e,a)^k=(e^k,a^{\psi_D(k)})$ for $k\in J_j$ on each of the two positions. Figure~\ref{fig:incoming} illustrates one part of the string.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
  \fill[Accent!8,rounded corners=3pt] (2.08,-.36) rectangle (2.92,1.96);
  \foreach \i/\y in {1/1.60,2/.80,3/0}{
    \node[gi point,label=left:{$a_{\i}$}] (a\i) at (0,\y) {};
    \node[gi point,fill=Accent!38] (t\i) at (2.5,\y) {};
    \node[gi point,label=right:{$b_{\i}$}] (b\i) at (5,\y) {};
    \draw[gi arrow] (a\i)--(t\i);
  }
  \foreach \i/\j in {1/2,2/3,3/1}{
    \draw[gi arrow] (b\i)--(t\j);
  }
  \node[gi label] at (1.2,2.15) {$e$};
  \node[gi label] at (3.8,2.15) {$f$};
  \node[gi label] at (2.5,-.75) {Incoming letters};
  \begin{scope}[xshift=8.1cm]
    \foreach \i/\x in {1/0,2/.8,3/1.6}{
      \node[gi label] at (\x,2.2) {$b_{\i}$};
      \node[gi label] at (-.73,1.6-\x) {$a_{\i}$};
    }
    \draw[Ink!70] (-.4,-.34)--(-.4,1.9)--(2,1.9);
    \foreach \x/\y/\v in {0/1.6/0,.8/1.6/0,1.6/1.6/1,0/.8/1,.8/.8/0,1.6/.8/0,0/0/0,.8/0/1,1.6/0/0}{
      \ifnum\v=1 \fill[Accent!16] (\x,\y) circle (.26);\fi
      \node[gi label] at (\x,\y) {$\v$};
    }
    \node[gi label] at (.8,-.75) {Equality matrix};
  \end{scope}
\end{tikzpicture}
\space
\caption{Three letters are shown at each of two tails. Their images at a common head determine this submatrix of the equality relation.}
\label{fig:incoming}
\end{figure}

\begin{lemma}\label{lem:incoming}
On the fiber of the chosen old class the binary string \eqref{eq:incoming} is an injective equivariant encoding of the next rooted class. Its full target stabilizer in $J_j$ is the full stabilizer of that next class in $J$.
\end{lemma}

\begin{proof}
A new endpoint coordinate change uses the same bijection for every incoming letter and preserves equality. At an old tail the map between presentations with the chosen prefix is forced. Under $k$ the map at the head is again common to the two incoming letters, so the indicated permutation of positions transports the string. Equation~\eqref{eq:oldaction} gives a genuine action.

For the inverse construction, at each terminal vertex partition the incoming positions by equality of their terminal letters. Since each incoming map is a bijection, every class meets each incoming edge in exactly one position. At an old terminal vertex the distinguished identity loop identifies the class with the corresponding old letter. At a new vertex use the classes themselves as letters, ordering them by their least positions. Each new vertex in $B_{j+1}$ has an incoming edge from $B_j$.

An edge now sends $a$ to the class of $(e,a)$ with these identifications. This recovers the old labels and the next system up to allowed coordinate changes. We can reuse the fixed path coordinates. Any map preserving the next class preserves its old part, hence belongs to $J_j$. Inside this group equivariance and injectivity give exactly the string stabilizer. It can permute the classes, and includes the kernel on positions.
\end{proof}

\begin{proposition}\label{prop:rootrecords}
The rooted objects admit an encoding as a table $V$ in $G$ with one record per vertex and row action through $P_0$. The number of requests \eqref{eq:partitionrequest} is $(s+b+m+d+2)^{O(1)}$. Other work and individual request lengths are polynomial in $\Qd N$.
\end{proposition}

\begin{proof}
Move each root to the first vertex in its orbit. Work there in $J=G_{D_0}/C_{D_0}$, beginning with $J_0=J$. At each radius canonize \eqref{eq:incoming} in $J_j$ by Theorem~\ref{thm:tables} with ordinary colors. Lift the requests by Corollary~\ref{cor:vertex} and Lemma~\ref{lem:wreath}. By Lemmas~\ref{lem:incoming} and~\ref{lem:fiber} retain the full stabilizer. Lift the witness to the original root stabilizer and update the whole object.

Include the step at the maximum distance, when even the edges within the last layer have old tails. For an isolated vertex this uses just its identity loop. Lift the final stabilizer, including $C_{D_0}$, and encode the named result by Lemma~\ref{lem:encode}.

There are at most $b$ roots with at most $b$ steps each and $mb^2+b$ edges including loops. If $r_{\max}$ is the largest number of simple factors in a vertex, the binary domain has size at most
\begin{equation*}
                      \bigl((mb^2+b)\,3r_{\max}d\log d\bigr)^2 .
\end{equation*}
By \eqref{eq:blockimage} we have $r_{\max}\Le2\log(s!)$. Theorem~\ref{thm:tables} gives the claimed count. At each step re-encode the partial class on the current letter sets and the stabilizer on the same cover, retaining an accumulated transporter. Their lengths have a common polynomial bound in the original data.
\end{proof}

\section{From the root to one group element}

For a matching of rooted objects, a change of coordinates away from the root was arbitrary. We now compare such a matching with the solutions already available on individual rows. Along an edge this comparison transports an inner automorphism to an inner automorphism.

\begin{lemma}\label{lem:propagate}
If $X/S$, $Y$ and $V/S$ are fixed, then $X^G=X^S$.
\end{lemma}

\begin{proof}
Fix $g\in G$. By \eqref{eq:rowcorrection} take $s^{(i)}\in S$ correcting row $i$ before $g$. The element $s^{(i)}g$ transports that row stabilizer to the indicated one and hence satisfies the edge equations on the whole row.

In each component choose a root $D_0$. Since $V/S$ is fixed, some $ug$ with $u\in S$ realizes the required match of rooted objects from $D_0$ to $D_0^g$. On the skeleton this map acts by $g$. Use the forced maps $\phi_D$ of \eqref{eq:rootmatch} in the original coordinates. They are group isomorphisms. At the root $\phi_{D_0}g_{D_0}^{-1}$ is inner.

For $e=(i,D,E)$ let $b_D,b_E$ be the endpoint maps of $s^{(i)}g$. The two solutions of the edge equation give
\begin{equation*}
               \theta_e^X(\phi_E b_E^{-1})
                        =(\phi_D b_D^{-1})\theta_e^X .
\end{equation*}
Since $s^{(i)}\in S$, both $b_D g_D^{-1}$ and $b_E g_E^{-1}$ are inner. Conjugation by an isomorphism carries the inner group of one endpoint onto that of the other. The edge equation therefore shows that $\phi_Dg_D^{-1}$ is inner if and only if $\phi_Eg_E^{-1}$ is inner. Connectivity proves this at all vertices, including an isolated root.

Choose $n_D\in D$ inducing $\phi_Dg_D^{-1}$ at each vertex. Their product $n\in S$ gives all the maps $\phi_D$ at once under $ng$. Every edge equation holds, including those on parallel edges, by the rooted match. Thus $X^{ng}=X$ by Lemma~\ref{lem:linkcriterion}, or $X^{g^{-1}}=X^n$. Letting $g$ vary gives the required orbit equality.
\end{proof}

\begin{lemma}\label{lem:innerchoice}
When $X/S$ and $Y$ are fixed, a canonical choice for $X$ under $S$ with a witness costs $(\Qd N)^{O(1)}$ bit operations without requests.
\end{lemma}

\begin{proof}
The group $S$ fixes every row and vertex. It acts by inner automorphisms at each vertex and thus preserves each simple direct factor there. The matching of factors at each edge is constant in the $S$-orbit. Order the edges and their matched pairs by the fixed names.

Represent each simple isomorphism by its letter bijection. By \eqref{eq:linkcriterion} the movement is by the actual joint left and right actions of the current subgroup of $S$ at these two factors. The graph of this bijection is binary data on a domain of size at most $(3d\log d)^2$. By Lemma~\ref{lem:graphs} and Proposition~\ref{prop:short} choose the image of the graph, move $X$ by a witness and retain the full preimage of the target stabilizer. Proceed to the next pair under that subgroup. These operations allow dependence between the two actions.

By \eqref{eq:linkcriterion} with the identity map, all target labels together determine the table within its orbit. With no edges this already holds at the start. Apply Lemma~\ref{lem:fiber}. There are at most $mb^2\log|K|$ simple bijections to consider and each action is evaluated on the fixed cover.
\end{proof}

\begin{proposition}\label{prop:nonabelian}
For $K\ne1$ of trivial solvable radical, one search step needs at most one descent to a strictly larger denominator. The next row set is $I$ or $\cD$ with action through $P_0$. Besides the descent, there are $(s+m+d+2)^{O(1)}$ requests \eqref{eq:partitionrequest}, with other work and individual request lengths polynomial in $\Qd N$.
\end{proposition}

\begin{proof}
If $X$ is fixed, report this. If $X/S$ moves descend on it. Otherwise form $Y$ by Lemma~\ref{lem:individual}, which finishes the step if $Y$ moves. In the remaining case construct $V$ by Proposition~\ref{prop:rootrecords}. If $V/S$ moves descend on it. Any descent returns just the lifted restriction, re-encoding by Lemma~\ref{lem:alphabet}.

If all tested features are fixed, Lemmas~\ref{lem:propagate} and~\ref{lem:innerchoice} canonize $X$ under all of $G$. Recover the restriction in $G$ by Lemma~\ref{lem:feature}. Since $b\Le\log|K|\Le2\log(s!)$, the bounds follow.
\end{proof}
\chapter{A common translation on the rows}\label{ch:translations}

We complete the search of Definition~\ref{def:blocksearch} when the block kernel $K$ has a nontrivial solvable radical. An elementary abelian layer can translate the entries of a table. Each row admits its own translation. Quotienting by the common translations leaves one point with an affine action. To use the small groups in \eqref{eq:partitionrequest} we will read this point on the original blocks. For this purpose it will suffice to take quotients by differences.

\section{Origins for the row orbits}

Test whether $X$ is fixed and report this if it is. We may thus assume that $m=|I|\Ge1$. The solvable radical of $K$ is characteristic in $K$ and normal in $G$. By Proposition~\ref{prop:structure} choose a minimal nontrivial normal subgroup $S$ of $G$ contained in it, using just the fixed group data. This subgroup is abelian since its derived subgroup is characteristic and proper. It is elementary abelian since its primary subgroups and the elements killed by the prime are characteristic. Use additive coordinates over $\F_p$, where $p\Le d$ by Lemma~\ref{lem:closure}.

If $X/S$ moves, descend on it by Lemma~\ref{lem:rowprojection} and return. Otherwise every row has a fixed $S$-orbit across all inputs in the present orbit. We use the construction of \citep[Definition~10.1 and Lemma~10.2]{YCL} with an origin for each such row orbit.

\begin{lemma}\label{lem:origins}
Fixed origins $o_i$ in the row orbits with $J_i=\Stab_S(o_i)$ give unique table coordinates
\begin{equation}\label{eq:tablepoint}
     X_i=o_i^{s_i},\qquad v_X=(s_i+J_i)_i\in U=\bigoplus_{i\in I}S/J_i .
\end{equation}
The action of $G$ on $U$ is affine and that of $t\in S$ is translation by $\delta(t)=(t+J_i)_i$. Origins, coordinates and generator actions can be found in time polynomial in $\Qd N$.
\end{lemma}

\begin{proof}
For $X_i=(\tau,U_\tau a)$ take the least lifted permutation of $U_\tau S a=U_\tau a S$ and write $r_i$ for its image. Set $o_i=(\tau,U_\tau r_i)$. The origin belongs to the row orbit and depends only on the projected row. In multiplicative notation use Proposition~\ref{prop:transport} to find
\begin{equation*}
        J_i=S\cap r_i^{-1}U_\tau r_i,\qquad
        s_i\in S\cap r_i^{-1}U_\tau a.
\end{equation*}
The choices of $s_i$ form one coset of $J_i$. Use Proposition~\ref{prop:structure} for elementary abelian coordinates.

For $j=i^g$ we have $o_i^g=o_j^{u_i(g)}$ with $u_i(g)\in S$ obtained by the same intersection. The stabilizer in $S$ is constant on each row orbit by commutativity, so $J_i^g=J_j$. The update in \eqref{eq:tablepoint} is
\begin{equation*}
                 s_i+J_i\longmapsto s_i^g+u_i(g)+J_j ,
\end{equation*}
using conjugation on $S$. These updates compose because the coordinates identify the product of all row orbits with $U$. Each $t\in S$ fixes the row names and adds $\delta(t)$.
\end{proof}

The linear action respects $\delta(S)$ by the conjugation formula. Put
\begin{equation}\label{eq:commonshift}
              W=U/\delta(S),\qquad w_X=v_X+\delta(S).
\end{equation}
The affine action on $W$ factors through $\bar G=G/S$. Two tables with the prescribed row orbits give equal points exactly when they differ by one element of $S$. In particular, if $w_X$ is fixed then $X^G=X^S$. Choose a lift $v_*$ of the common point by a fixed linear section and solve $\delta(t)=v_*-v_X$. The table moved by $t$ has the prescribed coordinates and is canonical. Lemma~\ref{lem:feature} gives the restriction in $G$ without further selection requests. This includes $W=0$.

\section{A source and a simple quotient}

The source must account for two simultaneous operations. The group permutes rows and conjugates translating elements. Independent copies of the layer on the original domain suffice for both.

\begin{lemma}\label{lem:movingorigin}
The linear part on $W$ has a permutation source on $2sm$ points. As a module on the original paired cover it is a subquotient of $S^I$ with the action permuting indices and conjugating values.
\end{lemma}

\begin{proof}
As in \citep[Lemma~10.3]{YCL}, let $E$ be the preimage of $S$ in $\widetilde G$, so $R\Le E\Le K_0$ and $S=E/R$. Denote by $\Omega$ the disjoint union of the two original point sets. On $I\times\Omega$ take the group generated by the independent copies $E^I$ and the simultaneous permutations
\begin{equation*}
                (i,a)^h=(i^h,a^h)\qquad(h\in\widetilde G).
\end{equation*}
These permutations give a copy of $\widetilde G$ since $I$ is nonempty. Both $E^I$ and $R^I$ are normal in the generated group. The elementary abelian section $E^I/R^I$ carries the required action of the simultaneous group. First quotient by $\bigoplus_i J_i$ and then by $\delta(S)$, using Lemma~\ref{lem:origins} and \eqref{eq:commonshift}. The action descends to $\bar G$. All these operations are allowed in Definition~\ref{def:source}.
\end{proof}

Suppose now $w_X$ moves. We can retain movement on a simple linear subquotient, as in \citep[Lemma~10.4]{YCL}. For a reducible linear part choose a nonzero proper invariant subspace $B$ by the algebra algorithms of Chapter~\ref{ch:algebras}. Test by generators whether the point moves modulo $B$. If so continue in that quotient. Otherwise the orbit lies in one fixed fiber $b+B$. Use a fixed section of the common quotient point to choose $b$. Subtract $b$ and continue on $B$ under $z\mapsto(b+z)^g-b$. The action is affine and movement persists. In either case the dimension decreases, the new action is fixed across the orbit, and the source is preserved. Recompute generator actions in current basis coordinates at each step.

This gives a moving point $v$ on a simple $\F_p\bar G$-module $V$ with
\begin{equation}\label{eq:movingpoint}
             z^g=z\rho(g)+c(g),\qquad c(gh)=c(g)\rho(h)+c(h).
\end{equation}
Set $\bar K=K/S$, $M=\rho(\bar K)$ and $Z=\bar K\cap\ker\rho$. This distinguishes the part of the linear kernel coming from the original block kernel.

\begin{lemma}\label{lem:blocktranslations}
If $c(Z)\ne0$ we obtain a strict restriction by group operations and linear equations. Otherwise $c|_{\bar K}$ descends to a cocycle $c_M$ on $M$. When also $M=1$ a single affine calculation on $P_0$ suffices.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:translations} with $H=\bar G$ and $J=Z$, normal as an intersection of normal subgroups. If $c(Z)\ne0$, we get all maps sending $v$ to zero. The stabilizer is proper since $v$ moves. Lift the restriction by Lemma~\ref{lem:restart}.

When $c(Z)=0$, the offset on $\bar K$ depends only on the linear image, giving $c_M$. If $M=1$ the action factors through $\bar G/\bar K=P_0$. Theorem~\ref{thm:affine} applies by Lemma~\ref{lem:movingorigin}. Use the version with base $P_0$, lifting the requests by Lemma~\ref{lem:wreath} with trivial extra factor. The point moves, so pull back the strict restriction.
\end{proof}

\section{Quotients by the local differences}

Assume $M\ne1$ and $c(Z)=0$. We want a coordinate at block $\alpha$ which is insensitive to the whole kernel $F_\alpha$ of \eqref{eq:blockkernels}. The images of the $F_\alpha$ in $\bar K=K_0/E$ may have nontrivial intersection. We will use the original kernels in a filtration and take quotients only after that calculation.

For every original block let $M_\alpha$ be the image of $F_\alpha$ under $K_0\to\bar K\to M$. It is normal in $M$. For $g\in\bar G$ we have $M_\alpha^{\rho(g)}=M_{\alpha^g}$, using the given action of $\bar G$ on blocks. Put
\begin{equation}\label{eq:differencequotient}
             U_\alpha=[V,M_\alpha],\qquad
             V_\alpha=V/U_\alpha,\qquad \pi_\alpha:V\to V_\alpha .
\end{equation}
These are the quotients corresponding to the block projections of \citep[Definition~10.5 and Lemma~10.6]{YCL}. The difference space is the sum of $V(z-1)$ for the generators $z$ of $M_\alpha$, by expanding products and inverses. All these spaces and quotient maps are computed by linear equations.

\begin{lemma}\label{lem:separateblocks}
The spaces $U_\alpha$ are transported according to the blocks, and
\begin{equation}\label{eq:differenceintersection}
                    \bigcap_{\alpha\in\cB} U_\alpha=0 .
\end{equation}
\end{lemma}

\begin{proof}
Transport follows from conjugation. The intersection is therefore a submodule of the simple $\bar G$-module $V$. It suffices to show that at least one $U_\alpha$ is proper.

Order the blocks as $\alpha_1,\ldots,\alpha_h$. With $E$ from Lemma~\ref{lem:movingorigin} put
\begin{equation*}
                E_0=E,\qquad E_j=E_{j-1}\cap F_{\alpha_j}.
\end{equation*}
These are normal in $K_0$ and $E_h=1$ by \eqref{eq:blockkernels}. We have $[E_{j-1},F_{\alpha_j}]\Le E_j$. Consider the filtration
\begin{equation*}
            S^I=(E_0R/R)^I\Ge(E_1R/R)^I\Ge\cdots\Ge(E_hR/R)^I=0.
\end{equation*}
Since $K_0$ fixes the row names, $F_{\alpha_j}$ acts trivially on the $j$th successive quotient. For $V$ intersect with its numerator and project modulo its denominator. We need this filtration only for $K_0$. It gives
\begin{equation*}
                 V=T_0\Ge T_1\Ge\cdots\Ge T_h=0,\qquad
                 [T_{j-1},M_{\alpha_j}]\Le T_j .
\end{equation*}
At the first strict drop we have $T_{j-1}=V$ and $U_{\alpha_j}\Le T_j<V$. This proves \eqref{eq:differenceintersection}.
\end{proof}

\begin{lemma}\label{lem:killoffset}
For $z\in M_\alpha$ one has $c_M(z)\in U_\alpha$.
\end{lemma}

\begin{proof}
The space $U_\alpha$ is $M$-invariant. Let $D$ be any minimal nontrivial normal subgroup of $M$. If $D\Le M_\alpha$, the whole quotient $V_\alpha$ is fixed by $D$. Otherwise $D\cap M_\alpha=1$ and the two normal subgroups commute. For $h\in D$ compare the cocycle at $zh$ and $hz$ to get
\begin{equation*}
                    c_M(z)(h-1)=c_M(h)(z-1)\in U_\alpha .
\end{equation*}
Hence $c_M(z)\pi_\alpha$ is fixed by $D$ in either case.

The socle of $M$ is nontrivial and characteristic in $M$, hence normal in $\rho(\bar G)$. Its fixed space on $V$ is zero by simplicity and faithfulness of the matrix image. The restriction of $V$ to this socle is semisimple by the translate argument in Proposition~\ref{prop:simplelinear}. Thus it has no trivial constituent, and neither does its quotient $V_\alpha$ under the socle. As the socle is generated by these $D$, the projected vector is zero.
\end{proof}

\begin{lemma}\label{lem:localcoordinates}
The tuple $(v\pi_\alpha)_{\alpha\in\cB}$ is a moving equivariant feature on the original blocks. The action of $\bar G_\alpha$ on $V_\alpha$, pulled back to $\widetilde G_\alpha$, factors through the actual image of
\begin{equation}\label{eq:localpair}
                  \widetilde G_\alpha\longrightarrow P_0\times L_\alpha^2 .
\end{equation}
The linear part has a permutation source on $2sm$ points.
\end{lemma}

\begin{proof}
For $\beta=\alpha^g$ the affine arrow is
\begin{equation*}
                    z+U_\alpha\longmapsto z\rho(g)+c(g)+U_\beta .
\end{equation*}
By Lemma~\ref{lem:separateblocks} this is well defined and the tuple separates vectors. The arrows compose by \eqref{eq:movingpoint}, proving the assertion on movement.

On the original paired cover the kernel of \eqref{eq:localpair} is exactly $F_\alpha$. Each of its elements acts linearly through $M_\alpha$, hence trivially on $V_\alpha$. Lemma~\ref{lem:killoffset} kills the offset as well. This proves descent of the whole action. It is also trivial on $E$ since it already descends from $\bar G$. Neither fact requires $E\Le F_\alpha$.

View $V$ as a subquotient of $S^I$ by Lemma~\ref{lem:movingorigin}. Restrict to $\widetilde G_\alpha$, take the quotient in \eqref{eq:differencequotient} and descend to the joint image. The source degree stays unchanged. The image belongs to $\Gd$ by Lemma~\ref{lem:closure}.
\end{proof}

\section{The search step}

We can now encode the moving point by a row at each block. The action used to choose one row is a local image. The full group $\bar G=G/S$ acts on the resulting table.

\begin{proposition}\label{prop:abelian}
If $K$ has nontrivial solvable radical, a search step descends at most once, to a strictly larger denominator. The next row set is $I$ or $\cB$ with action through $P_0$. Apart from the descent the number of requests \eqref{eq:partitionrequest} is $(s+m+d+2)^{O(1)}$. Other work and individual request lengths are polynomial in $\Qd N$.
\end{proposition}

\begin{proof}
Return immediately for a fixed $X$ and descend if $X/S$ moves. Otherwise form \eqref{eq:commonshift} and solve directly when its point is fixed. For a moving point take \eqref{eq:movingpoint} and apply Lemma~\ref{lem:blocktranslations}. Any proper restriction on the moving feature lifts by Lemma~\ref{lem:restart}.

In the remaining case use Lemma~\ref{lem:localcoordinates}. Move each named block to the common reference of its orbit under $\bar G$. Choose the coordinate in the actual joint image \eqref{eq:localpair} by Theorem~\ref{thm:affine}. Lift all maps to the original block stabilizer and project back to the stabilizer in $\bar G$. This gives exactly the required maps since the kernel of the latter projection already fixes the coordinate. Use Lemma~\ref{lem:encode} to obtain a table in $\bar G$ with one record per original block. The tuple moves and its encoding is injective. Re-encode by Lemma~\ref{lem:alphabet}, descend on this table and return the lifted restriction. There is no second descendant.

As in the block calculation of \citep[Proposition~10.7]{YCL}, the prime dimension at an affine call is at most
\begin{equation*}
                   m\log|S|\Le 2m\log(s!) .
\end{equation*}
The linear source on $2sm$ points gives $L\Le2sm+2$ in Theorem~\ref{thm:affine}. Thus the local cost is polynomial in $\Qd N$ on the original data. There is at most one call on $P_0$ or at most one per block on the joint image. With the starting-group version of \eqref{eq:affinerequest} each request lifts by Lemma~\ref{lem:wreath} to \eqref{eq:partitionrequest}. The count follows from \eqref{eq:affinecost}. Movement tests and group operations on the fixed covers fit the same bounds.
\end{proof}
\chapter{Reduction to strings of bounded length}\label{ch:short}

We finish the reduction relative to a partition. It will be used twice on the way to a smaller faithful action. One of the two groups left by the second use can have many points but has small logarithmic order. Choice on a group of logarithmic order $\ell$ requires only strings of length polynomial in $d+\ell+2$. In particular, if $\ell$ is short in the sense of Definition~\ref{def:short}, we can avoid the recursion on degree.

\section{Two chains of subgroups}

The group shrinks in two ways during a block search. A quotient removes a normal subgroup of the block kernel. A restart shrinks the group of pairs on the original domain. It matters that a quotient step has at most one descendant and that the new row set has a bound in terms of the original group.

\begin{proof}[Proof of Theorem~\ref{thm:partition}]
Start with Lemma~\ref{lem:reset}, using \eqref{eq:partitionrequest} with extra factor and top trivial. Use Lemma~\ref{lem:blockrecords} each time the table of block bijections is constructed. The requests on $L_\alpha^2$ lift to $P\times L_\alpha^2$ by Lemma~\ref{lem:pullback}. For requests on sections of the base with a nontrivial top use Lemma~\ref{lem:wreath}. Each lift costs one request. This gives the selection counterpart of the reduction in \citep[Proposition~11.2]{YCL}.

For a fixed paired cover we prove correctness of the search by induction on $|K|$ in \eqref{eq:searchgroup}. Return the fixedness report when the table is fixed. If $K=1$, use Theorem~\ref{thm:tables} on $P_0$ and Lemma~\ref{lem:feature}. Otherwise compute the solvable radical by Proposition~\ref{prop:structure}. If it is trivial apply Proposition~\ref{prop:nonabelian}, and if it is nontrivial apply Proposition~\ref{prop:abelian}. Each gives a strict restriction or specifies a moving table in a strictly smaller quotient. In the latter case use induction and return the lifted restriction by Lemma~\ref{lem:restart}. After each strict restriction in the original group of pairs move the member and restart on the original blocks. The final list of block bijections determines the chosen member by \eqref{eq:blockreset}.

Put $c=2s\lceil\log(s+2)\rceil$. Since $|\widetilde G|\Le(s!)^2$, there are at most $c+1$ successive quotients for each paired cover, including the initial group. By Lemma~\ref{lem:restart} there are at most $c+1$ constructions of the original table. Every visit uses at most $c$ rows. Indeed it inherits the preceding row set, uses the original blocks, or uses at most $\log|K|$ vertices. The two propositions and Theorem~\ref{thm:tables} therefore give a total count polynomial in $s+d+2$ over all visits.

By Lemma~\ref{lem:alphabet} we re-encode before each descent. On return the witness and subgroup are represented on the two original copies. Recompute compressed presentations before each restart by Lemma~\ref{lem:presentation}. Thus each visit starts on data of size polynomial in $s+d+2$ once the input has been compressed. Summing the local costs over at most $(c+1)^2$ visits proves both length and work estimates, since $d\Le\Qd$ and the initial compression costs polynomial time in $N$.
\end{proof}

\section{A permutation action on the summands}

The number of points moved by a group can be large even when each chief factor has few simple factors. We bound the length of a string in terms of this latter number. We work with a permutation quotient $J$ in $\Gd$ whose cover need not belong to $\Gd$. Each string request asks for a full answer. The following form will be useful both before and after the proof of Theorem~\ref{thm:strings}.

\begin{theorem}\label{thm:orderstrings}
Fix a chief series of $J$ with $h$ factors, each a product of at most $k$ simple groups. For any fixed subgroup of pairs in $J^2$ acting by $x\mapsto a^{-1}xb$ on $J$, a canonical image and the full transporter reduce to at most $h(d+k+2)^{O(1)}$ binary string requests. Each is on a domain of size $(d+k+2)^{O(1)}$ under a group in $\Gd$. The local work and individual request lengths in bits are polynomial in $\Qd N$.
\end{theorem}

We first need a version for a linear image. Suppose $\Lambda\in\Gd$ is supplied as a permutation quotient with faithful irreducible matrices on $\F_p^m$, where $m\Ge1$ and $p\Le d$. For a permutation group $W\Le S_q$ in $\Gd$ with $q\Ge1$ consider $H=\Lambda\wr W$. We adapt \citep[Lemmas~11.5 and~11.7]{YCL} by choosing each residue and retaining all maps to it. The proof will use a large ambient wreath product to describe coordinates. Every actual group acting on a string will be an image of a subgroup of $H^2$.

\begin{lemma}\label{lem:summands}
One can compute a decomposition into $b$ summands of dimension $u$, with $bu=m$, and an embedding $\Lambda\to U\wr S_b$. Here $U\in\Gd$ is the faithful linear image of the stabilizer on one summand, given as a permutation quotient. There are normal subgroups $A\Le C$ of $U$ with $A$ cyclic and $|C/A|\Le u^2$. One can compute these subgroups and a permutation action of $U$ with kernel $C$. The degree of this action is at most
\begin{equation*}
                     u+u^2+3d(\log d)u^2\log p+1 .
\end{equation*}
All these computations use only the fixed data and take $(\Qd N)^{O(1)}$ bit operations.
\end{lemma}

\begin{proof}
Apply \citep[Lemma~11.6]{YCL}. It gives the stated kernel and action or a direct decomposition into at least two summands permuted transitively, each irreducible for its stabilizer. In the latter case use Proposition~\ref{prop:structure} to factor the stabilizer of one summand by its linear kernel there. The image is a section of $\Lambda$ and belongs to $\Gd$ by Lemma~\ref{lem:closure}. Repeat on this image.

Transport each new decomposition to all translates of the parent summand. It is independent as a set of the transporter, since the parent stabilizer permutes the parts. Each smaller summand determines its parent because distinct parents intersect trivially. Thus its stabilizer preserves the parent and the asserted irreducibility applies. The representative dimension at least halves at each split. Use the original cover restricted to the current stabilizer and recompute the matrices on its subspace. The input lengths at successive splits are polynomial in the original size by Lemma~\ref{lem:presentation}, giving the claimed cost.

At termination fix transporters $r_i$ from the first summand to summand $i$. For $g\in\Lambda$ the local coordinate at $i$ is the image of $r_i g r_{i^g}^{-1}$ on the first summand. The intermediate transporters cancel as in \eqref{eq:wreath}. The coordinates and summand permutation determine the matrix, so the map is injective.
\end{proof}

\section{Removing the cyclic kernel}

The small action in Lemma~\ref{lem:summands} can forget a cyclic group of large order. We can recover the missing information one quotient at a time. A fixed lift of a chosen tuple may be taken in an ambient product. The elements that move the input must always come from the remaining group of pairs.

\begin{lemma}\label{lem:tuplereset}
Let $B'\Le B$ be normal subgroups of $U$. Suppose a group of pairs acts on $B^t$ by
\begin{equation}\label{eq:tuplereset}
          k\longmapsto a^{-1}k\widehat b=k^a e,\qquad
          e=a^{-1}\widehat b\in B^t ,
\end{equation}
where both coordinates are homomorphisms into $U\wr S_t$ and $k^a=a^{-1}ka$. A single binary string request on $t|B/B'|$ points chooses the tuple modulo $(B')^t$. For the full stabilizer of this choice the action in new coordinates has the same form with $B'$ in place of $B$. The other work is polynomial in the data size and the displayed domain size.
\end{lemma}

\begin{proof}
Conjugation by $a$ takes the copy at $i$ to the copy at $j=i^a$ and induces an isomorphism $\theta_{i,a}$ on their quotient values. Record a tuple by the subset containing $(i,v_i)$ at each position, where $v_i=k_i B'$. The action on the disjoint union of the copies of $B/B'$ is
\begin{equation*}
                    (i,v)\longmapsto (j,v^{\theta_{i,a}}\bar e_j).
\end{equation*}
This is an action since \eqref{eq:tuplereset} composes on the full product and each quotient value occurs at its position in some tuple. The formula therefore also works when only some tuples come from the original input group.

Enumerate the quotient values with lifts by Lemmas~\ref{lem:index} and~\ref{lem:presentation}. Choose the image of the indicator string and lift the transporter in the given pair group. Move the actual input by the witness. With $k$ now denoting the moved tuple, choose a fixed lift $k_0\in B^t$ of the selected residues and write $w=k k_0^{-1}$. The remaining pairs act by
\begin{equation*}
             w\longmapsto a^{-1}w(k_0\widehat b k_0^{-1}).
\end{equation*}
Stabilization of the chosen residues gives $a^{-1}k_0\widehat b k_0^{-1}\in(B')^t$. Conjugating the second coordinate by a fixed element preserves the homomorphism property. Lemma~\ref{lem:fiber} gives the required remaining group.
\end{proof}

\begin{proposition}\label{prop:linearstrings}
For the above $H=\Lambda\wr W$ and any subgroup of pairs in $H^2$, a canonical image on $H$ and the full transporter reduce to at most $2+m^2\log p$ binary string requests under groups in $\Gd$. The domains have size polynomial in $m+q+d+2$. The local work and individual request lengths are polynomial in $\Qd N$.
\end{proposition}

\begin{proof}
Using Lemma~\ref{lem:summands} embed $H$ in the wreath product on $t=bq$ copies of $U$. Use the small action of $U$ at each position and markers for the $t$ positions and the $q$ outer copies. The degree is at most
\begin{equation*}
         q+bq\bigl(2+u+u^2+3d(\log d)u^2\log p\bigr).
\end{equation*}
The kernel in $H$ is $H\cap C^t$. Choose the projected permutation by Lemma~\ref{lem:graphs} for the image of the actual pairs. Move the member by a witness and keep the full preimage of the target stabilizer.

Let $x$ be the moved member and $x_0\in H$ a fixed lift of its selected permutation. Then $k=x x_0^{-1}\in C^t$. For a retained pair $(a,b_1)$ put $\widehat b=x_0 b_1 x_0^{-1}$. Its action on $k$ is \eqref{eq:tuplereset} since $a^{-1}\widehat b\in C^t$. Apply Lemma~\ref{lem:tuplereset} first to $C,A$, using $|C/A|\Le u^2$.

Starting at $B=A$, for nontrivial cyclic $B$ choose the least prime $l$ dividing $|B|$. It is at most $d$ by Lemma~\ref{lem:closure}. Take $B'=B^l$, which is characteristic in $B$, normal in $U$ and of index $l$. Compute the prime by trial division. On the cover of $U$ take the $l$th powers of lifts of generators of $B$ and adjoin the denominator. Apply Lemma~\ref{lem:tuplereset} and continue with $B'$. There are at most $\log|A|\Le u^2\log p$ of these steps since $U\Le\GL_u(p)$.

The last tuple is the identity. Reversing the fixed changes of origin determines the moved member uniquely by injectivity of the embedding. The lifted witnesses and final subgroup give all maps to this member by Lemma~\ref{lem:fiber}. Throughout, combine the changes of origin in the ambient product on the same covers of $U$, and compress the current pair subgroup on the original cover of $H^2$. Every action used in a string request is given by a subgroup of this pair group. This proves the class assertion and the cost bounds.
\end{proof}

\section{One coset at a time}

Each chief factor of $J$ is a product of simple groups. On a nonabelian factor we can read the next residue in a small permutation action. On an elementary abelian factor the residue has an affine action with a source on two copies of the original cover. This is where the option to retain the linear image in Theorem~\ref{thm:affine} is used.

\begin{proof}[Proof of Theorem~\ref{thm:orderstrings}]
Write $J=Y/R$ on a cover of degree $a$. Take the given series or compute one by Proposition~\ref{prop:structure}. At a link $D>D'$ suppose the coset modulo $D$ has been chosen, $x$ is the current member and $P$ is the full subgroup of pairs preserving that coset. Initially $D=J$ and all pairs are available. We choose $xD'$ in its $P$-orbit and keep the full target stabilizer. This uses the chief factor construction of \citep[Definition~12.1 and Lemmas~12.2--12.3]{YCL}.

If $D/D'$ is nonabelian, it is a product of nonabelian simple groups and its radical is trivial. Apply Proposition~\ref{prop:structure} to $D/D'$ itself to list its simple direct factors. Represent the conjugation action of $J$ on $D/D'$ by permutations $\kappa(g)$ of at most $3kd\log d$ letters by Lemma~\ref{lem:compact}. For members of the chosen coset, equality of the permutations is equivalent to equality modulo $D'$. Indeed their ratio is in $D$, and it acts trivially precisely when its class belongs to the center of $D/D'$, which is trivial. Choose $\kappa(x)$ under the projected pairs by Lemma~\ref{lem:graphs}. Lift the full answer to $P$.

Suppose $D/D'$ is elementary abelian. Choose the least lift of the common coset and let $r\in J$ be its image. With $z=x r^{-1}$ the update under $(a_1,b_1)\in P$ is
\begin{equation*}
        zD'\longmapsto(z^{a_1}D')(a_1^{-1}r b_1 r^{-1}D').
\end{equation*}
The second factor is a residue in $D/D'$ by preservation of the coset. The first is linear. Proposition~\ref{prop:structure} gives prime-field coordinates in dimension at most $k$, of characteristic at most $d$. For the source take the full preimages $\widetilde D,\widetilde D'$ in $Y$. In $Y^2$ use the elementary abelian section
\begin{equation*}
       (\widetilde D\times1)/(\widetilde D'\times1).
\end{equation*}
Restrict its conjugation action to the preimage of $P$ and descend to $P$. This gives the linear part and hence a source on $2a$ points even if $Y$ has other composition factors.

Apply Theorem~\ref{thm:affine} to $zD'$ with this source. In \eqref{eq:affinerequest} keep the faithful irreducible linear images. Their dimensions are at most $k$ and their top degrees are polynomial in $d+2$. Proposition~\ref{prop:linearstrings} therefore converts each double coset request to $(d+k+2)^{O(1)}$ binary requests on sets of size $(d+k+2)^{O(1)}$. There are at most $(d+k+2)^{O(1)}$ such double coset requests. Local work is polynomial in $\Qd N$ since the source gives $L\Le2a+2$ for the cost parameter in \eqref{eq:affinecost}. Right multiplication by $r$ recovers the desired coset.

In either case move $x$ by a lifted witness. Lemma~\ref{lem:fiber} proves the induction, ending with a singleton coset. For $J=1$ there are no links and the entire pair group is returned. On each link use the original series and the updated member and compressed subgroup on the original cover. The number of links is at most $\log(a!)$. The local estimates thus sum to the asserted bound by Lemma~\ref{lem:account}. The string counts add over the links.
\end{proof}

\begin{corollary}\label{cor:shortorder}
If each chief factor in the given series has a short number of simple factors, the entire selection under pairs takes deterministic time $(\Qd N)^{O(1)}$. In particular this holds if $\lceil\log|J|\rceil$ is short.
\end{corollary}

\begin{proof}
Use Proposition~\ref{prop:short} for the strings in Theorem~\ref{thm:orderstrings}. Use the larger of the original and request sizes as the size bound. This keeps each domain short and each cost polynomial in $\Qd N$. The number of calls is polynomial in $N$, since we can take $k,h\Le\log|J|$ and $\log|J|\Le\log(a!)$ on a cover of degree $a$.
\end{proof}
\chapter{The recursion on permutation degree}\label{ch:degree}

We now prove Theorems~\ref{thm:strings} and~\ref{thm:main}. The recursive problem is $D(H)$ for a faithful permutation group. The first partition bounds the sizes of the blocks. The second collects siblings so that there are few blocks and the action inside each has small logarithmic order. Each request from the second partition leaves at most one candidate for recursion. We solve it directly if the degree has not fallen far enough.

\section{The two partitions}

Take $H\Le S_s$ in $\Gd$, with $s>d\Ge5$. Compress $H$, the two subgroups $A,B\Le H$ and the member $x$ as in Chapter~\ref{ch:choices}. Pass only $d$, an ordered domain, three lists and a permutation. The bit length is
\begin{equation*}
              O\bigl((s+2)^3\log(s+2)+\log(d+2)\bigr).
\end{equation*}
The caller keeps all maps to earlier domains. We count only the cost after compression in analyzing the recursion. Write $\sigma_s=(d+2)(1+\log(s+2))$.

The first partition is the square-root partition of \citep[Lemma~12.5]{YCL}. To obtain it, stop the forest of Lemma~\ref{lem:blockforest} upon reaching a node of size at most $\sqrt s$. Write $\cB$ for the terminal nodes, $P$ for the permutation group induced on them and $L_\alpha$ for the action of $H_\alpha$ inside $\alpha\in\cB$. A terminal node which is an entire orbit has a fixed name in $P$. Delete just these names, retaining a faithful action of $P$.

The remaining names form sets of siblings $C_\beta$ indexed by their parents $\beta$. All children of such a parent are terminal since they have equal size. The parents are therefore disjoint and each has more than $\sqrt s$ points. Thus their number $h$ is at most $\sqrt s$. The parent stabilizer induces a primitive group $R_\beta$ on $C_\beta$. It is a section of $H$. Its composition factors have order at most $d!$, so \citep[Lemma~4.12]{YCL} gives
\begin{equation}\label{eq:parentorder}
             \log|R_\beta|\Le14\lceil\log(d!)\rceil\log(s+2).
\end{equation}

\begin{lemma}\label{lem:secondcut}
Apply Theorem~\ref{thm:partition} to $\cB$. Each group $G=(P\times E)\wr W$ of \eqref{eq:partitionrequest} has a faithful model of degree polynomial in $s+2$ with an invariant partition $\cC$ satisfying
\begin{equation}\label{eq:secondcut}
    b=|\cC|\Le\sqrt s\,\sigma_s^{O(1)},\qquad
    \log|L'_\gamma|\Le14\lceil\log(d!)\rceil\log(s+2)
                       \quad(\gamma\in\cC),
\end{equation}
where $L'_\gamma$ is the group induced on $\gamma$ by its stabilizer.
\end{lemma}

\begin{proof}
Use a faithful action on $a_E$ letters for $E$. Take none for the trivial group. For $L_\alpha^2$ use two copies of $\alpha$, so $a_E\Le2\sqrt s$. In the other case \eqref{eq:vertexdegree} gives
\begin{equation*}
           a_E\Le6d(\log d)\log|L_\alpha|
                \Le6d(\log d)\sqrt s\log(s+2).
\end{equation*}
Use the remaining names for $P$, these $a_E$ letters for $E$ and a marker at each of the $q$ positions of $W$. This is faithful even if both sets of letters are empty. The degree is at most $q(s+a_E+1)$, polynomial in $s+2$ since $q\Le(d+2)^{O(1)}$ and $s>d$.

At each position use one block per sibling set and a singleton for every other point, including the marker. These blocks are permuted as a family. Their number is $q(h+a_E+1)$, giving the first bound in \eqref{eq:secondcut}. The stabilizer of a sibling set fixes its position. The induced action comes from the stabilizer in $H$ of the parent, the union of the siblings. Apply \eqref{eq:parentorder}. Singletons have trivial internal action.
\end{proof}

\section{Which projection to choose first}

Let $Q$ be the permutation group on the $b$ new blocks. The second use of Theorem~\ref{thm:partition} is asymmetric. Its block image gives the candidate for recursion. Its extra factor admits selection even under dependent pairs by Corollary~\ref{cor:shortorder}. Thus we can use the freedom of the two independent sides on the first projection.

\begin{proposition}\label{prop:degrees}
For $s>d$ the compressed problem $D(H)$ reduces to at most $(s+2)^{O(1)}$ faithful problems of the same kind on degrees $v$ satisfying
\begin{equation}\label{eq:proposal}
                     v\Le\sqrt s\,\sigma_s^{C_1},
\end{equation}
for an absolute positive integer $C_1$. The local bit cost is polynomial in $\Qd(s+2)$.
\end{proposition}

\begin{proof}
For each first request apply Theorem~\ref{thm:partition} to $\cC$ from Lemma~\ref{lem:secondcut}. Lift any request on a section by Lemma~\ref{lem:pullback}. The new group and its two projections have the form
\begin{equation*}
  H'=(Q\times E')\wr W',\qquad M=Q\wr W',\qquad J=E'\wr W',
\end{equation*}
where $W'\Le S_{q'}$ with $q'\Le(d+2)^{O(1)}$. All three groups belong to $\Gd$. The projections record the same outer permutation and together determine every base component, so the map into $M\times J$ is injective.

By \eqref{eq:secondcut} the logarithmic order of $E'$ is bounded by $\sigma_s^{O(1)}$ if $E'=(L'_\gamma)^2$. In the conjugation case its degree is at most $6d(\log d)\log|L'_\gamma|$, also bounded by $\sigma_s^{O(1)}$. The logarithm of the factorial of this degree has the same type of bound. The trivial case is immediate. Hence
\begin{equation*}
               \log|J|\Le q'\log|E'|+\log(q'!)\Le\sigma_s^{O(1)}.
\end{equation*}

For a double coset in $H'$ choose the projection in $M$ first. The subgroup of pairs on this projection is the product of the two projected subgroups. One call to $D(M)$ therefore suffices by Lemma~\ref{lem:pairs}. The marked action of $M$ has degree
\begin{equation*}
                v=q'(b+1)\Le\sqrt s\,\sigma_s^{C_1} .
\end{equation*}
Here $C_1$ is an absolute constant. Recover the full transporter, lift it, move the original member and retain the full preimage of the target stabilizer. Its image on the other projection may contain dependent pairs. Apply Corollary~\ref{cor:shortorder} to these pairs in $J$, using a size bound that includes $s$. By Lemma~\ref{lem:fiber} and injectivity the two choices determine a canonical member. Only the call on $M$ remains to be implemented.

This is the degree reduction of \citep[Lemma~12.6]{YCL} with the projections ordered for selection. The first application of Theorem~\ref{thm:partition} produces polynomially many requests in $s+2$. Each faithful degree in Lemma~\ref{lem:secondcut} is polynomial in $s+2$, so the second count per request is also polynomial in $s+2$. Multiply these counts by Lemma~\ref{lem:account}. The individual bit lengths may be polynomial in $\Qd(s+2)$. A fixed number of substitutions and compressions on the new domains keeps the local work within that same bound.
\end{proof}

\section{Summing the recursive costs}

A proposed degree in \eqref{eq:proposal} need not be smaller than $s$ for every $d$. We use a direct test on the actual degree. Its decision is independent of the constants in the estimates.

\begin{theorem}\label{thm:faithful}
For $d\Ge5$ and $H\Le S_s$ in $\Gd$ there is a deterministic algorithm for $D(H)$ of bit cost $(\Qd N)^{O(1)}$. On a fixed ordered domain its choice depends only on $d,H,A,B$ and the double coset.
\end{theorem}

\begin{proof}
Compress the input by Lemma~\ref{lem:presentation}. If $s\Le d$, use the graph of the permutation by Lemma~\ref{lem:graphs} and Proposition~\ref{prop:short}. This includes the trivial domains of size zero and one. Otherwise use Proposition~\ref{prop:degrees}. For a proposal of degree $v$ use its permutation graph on $v^2$ ordered pairs and Proposition~\ref{prop:short} if the following test fails. Recurse precisely when
\begin{equation}\label{eq:dispatch}
                              v^4\Le s^3 .
\end{equation}
For a fixed parent degree and parameter this installs the same choice rule for every occurrence of a given faithful problem. In particular the decision does not use the member to be moved. The recursive calls have strictly smaller degree. By induction they supply the required choices, and the direct cases do so by the graph encoding. All subsequent group data in the reductions are computed from the fixed inputs and the chosen targets. A witness used to reach a target can vary because we retain the full stabilizer there. Proposition~\ref{prop:degrees} proves correctness, including independence of the initial generating lists.

To bound the direct cases, a failure of \eqref{eq:dispatch} implies by \eqref{eq:proposal} that
\begin{equation*}
        s^{1/4}<(d+2)^{C_1}\bigl(1+\log(s+2)\bigr)^{C_1}.
\end{equation*}
The last factor is at most $c_1s^{1/8}$ for an absolute $c_1$. Thus $s\Le(d+2)^{O(1)}$, and \eqref{eq:proposal} gives the same bound on $v$. The string on $v^2$ points is short. The cost of all direct choices belongs to the local bound.

Write $T_d(s)$ for the maximum charged cost before the final simulation on compressed faithful inputs of degree at most $s$. A child receives only its compressed data and returns one permutation. The caller pays for its use and all action maps on the old domain. For an absolute integer $c>0$ and $s>d$ we obtain
\begin{equation}\label{eq:recurrence}
        T_d(s)\Le\Qd^c(s+2)^c+(s+2)^c T_d\bigl(\lfloor s^{3/4}\rfloor\bigr).
\end{equation}
For $s\Le d$ the first term alone suffices after increasing $c$. The coefficient of the recursive term is the bound on the number of requests in Proposition~\ref{prop:degrees}.

To sum \eqref{eq:recurrence} consider an actual path with internal degrees $s_0,s_1,\ldots$. Since $\log s_{i+1}\Le(3/4)\log s_i$ for successive internal degrees, a path with an internal root satisfies
\begin{equation*}
             \sum_i\log s_i\Le4\log s_0,\qquad
             \sum_i\log(s_i+2)\Le8\log s_0 .
\end{equation*}
The height is $O(1+\log(1+\log(s_0+2)))$. Divide weight equally among actual children. The second inequality bounds the sum of logarithms of the branching numbers by $8c\log s_0$. By Lemma~\ref{lem:paths} the tree has at most $(s_0+2)^{O(1)}$ vertices. A terminal root stands alone. At each vertex the local cost is at most $\Qd^c(s_0+2)^c$, giving the claim after initial compression and one bit simulation as in Chapter~\ref{ch:choices}.
\end{proof}

\section{From the choice of a permutation to the choice of a graph}

We can now use Theorem~\ref{thm:tables} on a faithful group without any outstanding double coset requests. To use it on a string we need just one record at each position. There is a benefit to passing first to the actual permutation group on the positions. It makes the selected string independent of the presentation of the kernel.

\phantomsection\label{proof:strings}\begin{proof}[Proof of Theorem~\ref{thm:strings}]
Let $H$ be the permutation image of $J=L/R$ on $\Omega$. Use its fixed presentation from Lemma~\ref{lem:presentation}. Lemma~\ref{lem:closure} puts it in $\Gd$. Set $s=|\Omega|$. For an empty string return the identity and full group. Otherwise use $G=H$ in Definition~\ref{def:table}, with $U_\tau=H$ for each color. Now \eqref{eq:table} is the string action.

Theorem~\ref{thm:tables} asks for at most $(d+s+2)^{O(1)}$ choices in \eqref{eq:table-request}. The marked domain of $H\wr W$ is faithful of degree $q(s+1)$ and the group lies in $\Gd$ by Lemma~\ref{lem:wreath}. Use Theorem~\ref{thm:faithful} on each. The individual sizes are polynomial in $\Qd N$, so Lemma~\ref{lem:account} gives the same cost bound for the completed procedure.

The returned string belongs to the original orbit, which equals the $H$-orbit. Lift the witness to $L$ and take the full preimage in $L$ of the stabilizer of the returned string. Lemma~\ref{lem:presentation} includes every element of the kernel on $\Omega$ in this subgroup. The chosen string depends only on the fixed parameter, the ordered domain, the image group and the orbit.
\end{proof}

\Needspace{15\baselineskip}
\phantomsection\label{proof:main}\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:graphcost} now gives a single algorithm with the bound \eqref{eq:strict} for all $n,d\Ge0$. It reads only the graph. Its output is an isomorphic copy independent of the presentation, a map onto it and the prescribed generators. If two outputs agree on the graph, $\lambda_G\lambda_H^{-1}$ is an isomorphism of the inputs.

For $d\Ge2$ we have $\lceil\log(d+2)\rceil\Le\log d+2\Le3\log d$, whence
\begin{equation*}
            2^{a\lceil\log(d+2)\rceil^2}\Le d^{9a\log d}.
\end{equation*}
For $d=1$ the left side is constant. Since $n+2\Le2n$ for $n\Ge2$, all fixed constants can be absorbed in a power of $n$. Thus for absolute positive integers $a',b'$,
\begin{equation*}
            T(n,d)\Le d^{a'\lceil\log d\rceil}n^{b'}
                      \qquad(n\Ge2,\ d\Ge1).
\end{equation*}
This proves the asserted running time, with degree factor one when $d=1$.
\end{proof}

\begin{corollary}\label{cor:window}
For any fixed $c>0$ the algorithm of Theorem~\ref{thm:main} runs in polynomial time on graphs satisfying
\begin{equation*}
                    \log(\Delta(G)+2)\Le c\sqrt{\log(n+2)} .
\end{equation*}
It does not require $c$ as input.
\end{corollary}

\begin{proof}
In \eqref{eq:strict} set $d=\Delta(G)$. Since $\log(n+2)\Ge1$ we have $\lceil\log(d+2)\rceil^2\Le(c+1)^2\log(n+2)$. The cost is at most $C_0(n+2)^{C+a(c+1)^2}$.
\end{proof}

\section{Selection in a permutation quotient}

We can now remove the restriction on the number of simple factors in Corollary~\ref{cor:shortorder}. This also answers the double coset requests made by the table and affine algorithms on arbitrary permutation covers.

\begin{corollary}\label{cor:allquotients}
For any permutation quotient $J\in\Gd$, selection on $J$ under any fixed subgroup of pairs in $J^2$ has a deterministic algorithm of cost $(\Qd N)^{O(1)}$ returning a canonical image and the full transporter. In particular the same bound holds for $D(J)$.
\end{corollary}

\begin{proof}
On a cover of degree $a$ we may take $h,k\Le\log(a!)$ in Theorem~\ref{thm:orderstrings}. Use Theorem~\ref{thm:strings} for all its binary string requests. Their sizes and their number give the bound by Lemma~\ref{lem:account}. For $D(J)$ take the direct product of the two subgroups.
\end{proof}

\begin{corollary}\label{cor:fullactions}
The full answer for tables in Theorem~\ref{thm:tables} takes $(\Qd N)^{O(1)}$ bit operations. For affine points in Theorem~\ref{thm:affine} it takes $(\Qd NL)^{O(1)}$ bit operations with the same choices of $L$.
\end{corollary}

\begin{proof}
All the groups in \eqref{eq:table-request} and \eqref{eq:affinerequest} lie in $\Gd$ by Lemma~\ref{lem:wreath}. Use Corollary~\ref{cor:allquotients} in both reductions. The number of requests is polynomial in $N$ and each size is polynomial in $\Qd N$. Add the local costs, using \eqref{eq:affinecost} for the affine action.
\end{proof}

\addtocontents{toc}{\protect\NextContentsPage}
\part{Color refinement and smaller parameters}
\chapter{Canonical images of families of subsets}\label{ch:moments}

A refinement step can separate one color class into many new classes. The neighbor counts that distinguish these classes are indexed by old classes, whose names may still be permuted. In particular we have no preferred order in which to process the new classes. We will choose the whole family of count profiles at once, using a result for an arbitrary listed family of subsets.

\begin{theorem}\label{thm:families}
Let $H\in\Gd$, $d\Ge5$, be a permutation quotient acting on a finite ordered set $I$. Given a listed family of subsets of $I$, possibly repeated and with fixed color names, we deterministically compute a canonical image, a witness and generators of the full target stabilizer on the original cover in $(\Qd N)^{O(1)}$ bit operations.
\end{theorem}

Here the order of listing has no meaning. The group moves the points of $I$ and preserves the color names. A canonical family can be written as a sorted list. We follow the weight and incidence moment arguments of Ye, Chu and Zhang~\citep[Appendix~B]{YCZ}. In that comparison the two families are available when the field and coordinates are chosen. We need coordinates on a single input in which a choice made at one stage will apply to every member of its orbit at the next stage.

\section{Coprime linear images}

The compressed moments will be vectors on spaces for which we have no small permutation source. We can choose the characteristic to be prime to the group order. First we record why this suffices even for an affine calculation with translations.

\begin{lemma}\label{lem:coprime}
In a homogeneous action of dimension $m$ over a finite field of characteristic $p$ with $p\nmid|H|$, the weight \eqref{eq:slotweight} satisfies $\Sigma=O(\log m)$.
\end{lemma}

\begin{proof}
Let $h_v$ be the dimension of the projective factor at slot $v$ in Lemma~\ref{lem:tensorcoordinates}. The simple group $T_v$ is a section of $H$. Its conjugation action on the endomorphism space of this factor is a faithful genuine representation since the projective action is faithful. By averaging in characteristic prime to $|T_v|$, it has a nontrivial simple constituent over the algebraic closure.

Put $T=T_v$. Write $D_0(T)$ for the least degree of a nontrivial irreducible complex representation of $T$. We claim $D_0(T)\Le h_v^2$. Each irreducible complex character $\chi$ gives a primitive central idempotent
\begin{equation*}
               e_\chi=\frac{\chi(1)}{|T|}\sum_{x\in T}\chi(x^{-1})x .
\end{equation*}
The coefficients belong to $\Z[\zeta,1/|T|]$ for a primitive $|T|$th root of unity $\zeta$, since the eigenvalues of every $x$ are powers of $\zeta$. Reduce at a prime over $p$ into $\overline{\F}_p$. The characteristic polynomial of multiplication by $e_\chi$ on the regular module is
\begin{equation*}
                      X^{|T|-\chi(1)^2}(X-1)^{\chi(1)^2}.
\end{equation*}
The two multiplicities do not change on reduction. Thus the reduced idempotents are nonzero and orthogonal, with the same ranks. They are still primitive since the class sums form a basis of the center over either field. Both group algebras are split semisimple, so the simple degrees are the square roots of the ranks. The idempotent of the trivial representation still projects onto the constants. The nontrivial constituent above now gives the degree bound.

We next bound $\mu(T)$ by an absolute power of $e=D_0(T)$ using the families of \citet[Proposition~4.6]{YCL}. A nontrivial representation of $T$ is faithful. In $\Alt(j)$ take $\lfloor j/3\rfloor$ disjoint three-cycles. The characters occurring on their elementary abelian group must separate its elements. Hence $e\Ge\lfloor j/3\rfloor$ and $\mu(T)\Le j$.

For a classical model of dimension $l\Ge16$ and field parameter $q$, take the subgroup arising from $\SL_j(q)$ with $j\Ge(l-2)/2$ in \citet[Definition~5.5 and the proof of Lemma~5.6]{YCL}. The first-row unipotent subgroup $\F_q^{j-1}$ embeds in $T$. For a fixed nontrivial additive character $\psi$ of $\F_q$ its nontrivial characters are the maps $x\mapsto\psi(xz)$ with $z$ a nonzero column. Distinct columns give distinct characters since a nonzero linear form is onto. The lower block $\SL_{j-1}(q)$ acts transitively on these columns. Faithfulness forces one such character to occur, hence all occur. The action on projective points over a field of size at most $q^2$ has a nontrivial orbit. Consequently
\begin{equation*}
                  e\Ge q^{j-1}-1,\qquad \mu(T)\Le q^{2l}\Le(e+1)^8 .
\end{equation*}
The remaining Lie families have bounded rank, so $|T|\Le e^{O(1)}$ by \citet[equation~(5.8)]{YCL}. The finite list of exceptions is absorbed since $e\Ge2$. For an absolute $c$ we obtain
\begin{equation*}
                 \log\mu(T_v)\Le c\log D_0(T_v)\Le 2c\log h_v .
\end{equation*}
Sum over the original slots, using $\prod_v h_v\Le m$ from the proof of Lemma~\ref{lem:tensorcoordinates}.
\end{proof}

\begin{proposition}\label{prop:coprime}
Let $H\in\Gd$ be a permutation quotient acting affinely on a given finite vector space of characteristic $p$. Suppose the linear image has order prime to $p$. A full canonical answer on points takes deterministic time $(\Qd N)^{O(1)}$, with $p$ counted at value. The affine image may have order divisible by $p$.
\end{proposition}

\begin{proof}
Restrict scalars to $\F_p$ and use the successive simple quotients in the proof of Theorem~\ref{thm:affine}. At each stage the linear image is a section of the initial linear image. Passage to a fixed fiber changes only the translation term and restricts the linear maps. Apply Lemma~\ref{lem:translations} with the full linear kernel. Either the translations solve the current quotient or the affine action descends to its linear image $\Lambda$.

In the latter case averaging the images of zero over $\Lambda$ gives a fixed point. Indeed $|\Lambda|$ is invertible and affine maps preserve averages of this form. Find a fixed point by solving the generator equations. Translate to that origin and apply the construction of Proposition~\ref{prop:simplelinear} on $\Lambda$. Here $L$ only bounds the work at a homogeneous node. The acting group at each homogeneous node is a subgroup of $\Lambda$, so its order is prime to $p$. Thus Lemma~\ref{lem:coprime} in Proposition~\ref{prop:homogeneoustable} makes that work polynomial in $\Qd N$.

For positive prime dimension $u$, the successive quotient dimensions $u_j$ sum to $u$. We use at most $\sum_j(2u_j-1)\Le2u-1$ tables by Proposition~\ref{prop:simplelinear}. Solve them by Corollary~\ref{cor:fullactions}. All data are recomputed on the original cover and spaces of polynomial dimension as in Theorem~\ref{thm:affine}. Lift the full answer at each stage and use Lemma~\ref{lem:fiber}. Dimension zero is immediate.
\end{proof}

\section{How many moments distinguish a family?}

Let $h=|I|$. For now take a family $\cA$ of $r$ distinct uncolored subsets of $I$. The cases $r=0$ and $r=2^h$ are fixed. For $0<r<2^h$ set
\begin{equation}\label{eq:momentorder}
        w=\min\{r,2^h-r\},\qquad l=1+\lfloor\log w\rfloor .
\end{equation}
In particular $1\Le l\Le h$. The minimum $w$ can be computed with $h+1$ bits. We need not list missing subsets.

\begin{definition}\label{def:moments}
Adjoin a fixed coordinate and put $u_A=(1,\mathbf 1_A)$ for $A\subseteq I$. The incidence moment of order $j$ and the row matrix at order $s$ are
\begin{equation}\label{eq:moments}
            M_j=\sum_{A\in\cA}u_A^{\otimes j},\qquad
            B_s=(u_A^{\otimes s})_{A\in\cA}.
\end{equation}
Use $M_0=r$. The matrix has one row for each set, in any order. We use integer entries or reduce them in the field in question. Grouping the first $s$ and the last $s$ indices gives $M_{2s}=B_s^{\mathsf T}B_s$.
\end{definition}

\begin{lemma}\label{lem:exactmoment}
Over every field the least order $j$ for which $M_j$ distinguishes all families of $r$ distinct subsets of an $h$-element set is $l$ in \eqref{eq:momentorder}, for $0<r<2^h$.
\end{lemma}

\begin{proof}
Two such families have symmetric difference of size at most $2w$, by considering both the families and their complements in the power set. To isolate one member, proceed as follows. If the difference is nonempty, while more than one set remains choose a point separating two of them and keep the smaller nonempty side, breaking ties arbitrarily. After at most $\lfloor\log(2w)\rfloor=l$ tests one set remains. Multiply the tested coordinate functions or their complements according to the chosen sides. The sums of this polynomial on the two families differ by $1$ or $-1$. Its degree is at most $l$. The fixed coordinate in \eqref{eq:moments} pads every monomial to any order $j\Ge l$, proving separation.

For necessity take all subsets of $l$ fixed points, separating the even sets from the odd sets. Each family has size $2^{l-1}$. For a tensor entry of order $j<l$ there is an unused point among these $l$. Toggling that point pairs the two families without changing the entry. Thus all lower moments agree over the integers. Add the same $r-2^{l-1}$ other sets to both families. This is possible since $2^{l-1}\Le w$ gives
\begin{equation*}
              0\Le r-2^{l-1}\Le2^h-2^l .
\end{equation*}
The resulting distinct families still agree at every smaller order.
\end{proof}

\section{A field chosen from the orbit}

Use stages $s=1,2,4,\ldots$ through the first with $2s\Ge l$. The first tensor $M_2$ is a string on a set of size $(h+1)^2$. The full arrays at later stages may be too large to store. We need a field over which the small span of the rows of $B_s$ can be recovered from $M_{2s}$. This ensures that once the moment is chosen the space for the next choice is common to all orbit inputs.

\begin{lemma}\label{lem:momentprime}
Choose the least prime $p>h$ for which at every stage
\begin{equation}\label{eq:momentprime}
           \rk_{\F_p}(B_s^{\mathsf T}B_s)=\rk_{\F_p}B_s .
\end{equation}
This prime exists, is invariant under permutations of $I$ and of the list, and has value polynomial in $h+r+2$. It can be found in polynomial time.
\end{lemma}

\begin{proof}
Testing the ranks themselves gives an invariant choice. Permutations of $I$ and of the list only permute the columns and rows of $B_s$. Over a trial field let $C$ be a column basis and write $B_s=CR$ with $R$ of full row rank. Since $R$ has a right inverse, \eqref{eq:momentprime} holds exactly when $C^{\mathsf T}C$ is nonsingular. Start with the columns of $B_1$. At each doubling the products of pairs of basis columns, taken entry by entry and including squares, span the next column space by bilinearity. Thus at most $r^2$ columns of length $r$ are needed for a doubling.

Over the rationals take at each stage a basis of actual zero-one columns. Its Gram determinant is a positive integer at most $r^r$ by the Gram determinant inequality. The product $\Delta$ of these determinants has polynomial bit length since there are $O(1+\log\log(r+2))$ stages. A prime avoiding $\Delta$ passes every test. The chosen Gram minors stay nonsingular and the ranks of $B_s$ cannot increase on reduction.

Put $b=h+1+\lceil\log\Delta\rceil$ and $a=8(b+1)^2$. At most $b$ primes are at most $h$ or divide $\Delta$. In the factorial formula for the valuation of $\binom{2a}a$ at a prime, each power of the prime through $2a$ contributes at most one. Hence with $\pi(x)$ the number of primes at most $x$ we have
\begin{equation*}
          2^a\Le\frac{2^{2a}}{2a+1}\Le\binom{2a}a
                       \Le (2a)^{\pi(2a)}.
\end{equation*}
As $a/\log(2a)>b$, a prime up to $2a$ works. Test primes in increasing order without computing $\Delta$.
\end{proof}

Over this field the row inclusion and \eqref{eq:momentprime} imply
\begin{equation}\label{eq:momentrow}
           U_s=\operatorname{row}B_s=\operatorname{row}M_{2s}.
\end{equation}
The rank condition matters even for $p$ larger than $h$ and $r$. For instance, take the empty set, all four singletons and the whole set on four points as in \citep[Remark~B.9]{YCZ}. The first five rows of $B_1$ form a basis over every field. The row sums of $M_2$ are $14,7,7,7,7$, so it is singular in characteristic seven.

\section{Doubling in common coordinates}

Pass to the image $J$ of $H$ on $I$. It is the order of this image that divides $h!$, a fact we use at every choice in the compressed spaces. The homomorphism onto $J$ is kept for lifting at the end.

\begin{lemma}\label{lem:momentdouble}
Suppose the moments through stage $s$ have been chosen with common stabilizer $K\Le J$. We are given the current family and the coordinates of its rows $u_A^{\otimes s}$ in the common basis of $U_s$. If there is a next stage, $M_{4s}$ can be chosen under $K$ by one vector calculation in dimension at most $r^4$. A witness, the full new stabilizer and the coordinates for the following stage take $(\Qd N)^{O(1)}$ bit operations.
\end{lemma}

\begin{proof}
We keep the rows $u_A^{\otimes s}$ as coordinate rows $a_A$ in a common basis of $U_s$. At $s=1$ take the reduced row basis of the chosen $M_2$ by \eqref{eq:momentrow}. A common basis means that its construction uses only the chosen moments and the preceding fixed coordinates. The group $K$ preserves the span and need not fix its basis.

To compress the next moment, form
\begin{equation}\label{eq:momentvector}
                 Z=\sum_{A\in\cA}a_A^{\otimes4}\in U_s^{\otimes4}.
\end{equation}
With the restricted action on the row span the coordinate inclusion is $K$-equivariant. Its fourth tensor power is injective since a linear retraction tensors to a retraction. It sends $Z$ to $M_{4s}$. Thus all maps between compressed tensors are exactly the maps between their full moments. We have $\dim U_s\Le r$, $K\in\Gd$ and $p\nmid|K|$ by $p>h$. Use Proposition~\ref{prop:coprime} to choose $Z$. Move the sets and the coordinate rows by its witness and retain the full target stabilizer in $K$.

Flatten the selected tensor, again called $Z$, into a matrix with two indices on each side. If $D$ denotes the row embedding of $U_s^{\otimes2}$ in the original coordinates, then
\begin{equation*}
                         M_{4s}=D^{\mathsf T}ZD .
\end{equation*}
Since $D$ has a right inverse, $Z$ and $M_{4s}$ have equal rank. By \eqref{eq:momentrow} at $2s$ this is the dimension of the span of the moved rows $a_A^{\otimes2}$, since $D$ embeds those rows as the rows of $B_{2s}$. Every row of $Z$ belongs to that span by \eqref{eq:momentvector}. The reduced row basis of $Z$ thus gives a common basis of $U_{2s}$ in the old coordinates.

Express the new rows in this basis. Restrict to their span the tensor square of the old action of the retained group. To obtain the old matrices on new generators use Lemma~\ref{lem:presentation}. We construct only the compressed matrices just described. The maps into the original tensor powers serve to prove the identities. All stored dimensions and the sizes of the generator lists are polynomial in $h+r+2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:families}]
For each distinct set take the vector of multiplicities of its colors in the list. Use one color for uncolored input. Group the sets by equal vectors and process the classes in lexicographic order of the vectors, using the ordered dictionary of occurring colors. These data are constant on the orbit. Move the whole list after each choice and continue in the target stabilizer by Lemma~\ref{lem:fiber}. Thus it suffices to treat an uncolored family of distinct subsets. Empty and full families are fixed, even for an empty ground set.

For the remaining case use the invariant prime of Lemma~\ref{lem:momentprime}. Choose $M_2$ over $\F_p$ as a string on ordered pairs of the augmented set by Theorem~\ref{thm:strings} in the actual image on $I$. Move the family by the witness and retain the target stabilizer. Apply Lemma~\ref{lem:momentdouble} through the last stage. By Lemma~\ref{lem:exactmoment} the last moment determines the family uniquely. Return the moved family without inverting a moment map.

Every permutation fixing this family fixes all its moments. Conversely every element of the final stabilizer fixes the family by separation. Lift the witness and this full subgroup by Lemma~\ref{lem:presentation}. The number of classes and stages is polynomial in $N$. At each stage recompute generators on the original point set and use the bounded coordinate arrays of Lemma~\ref{lem:momentdouble}. The total cost follows by Lemma~\ref{lem:account}.
\end{proof}
\chapter{A parameter from color refinement}\label{ch:refinement}

The parameter controlling the symmetric groups at a vertex can be much smaller than its degree. For instance, when all but two vertices of a given color are neighbors, it suffices to specify the two exceptions. We first make this choice for every pair of stable colors. We then allow the colors to change as we distinguish small classes. The resulting parameter is computable in polynomial time and can be two even when the degree and the number of nonneighbors of every vertex tend to infinity.

\section{Complementation between color classes}

Babai and Luks~\citep[Proposition~4.5]{BL83} gave a polynomial-time canonization algorithm at each fixed color valence. We use the same choice between neighbors and nonneighbors within each color, excluding the vertex itself. We will obtain an absolute polynomial exponent even as the color valence grows.

Start with the uniform coloring of $G$. In one round give each vertex the record consisting of its old color and the numbers of its neighbors in the old colors in order. Rank the different records lexicographically and repeat until the partition is stable, meaning that another round would split no class. Use the resulting ordered partition $\cP$ throughout the graph, including in different components.

\begin{definition}\label{def:colordegree}
For $A,B\in\cP$ let
\begin{equation}\label{eq:colorcounts}
  d_{AB}=|N_G(v)\cap B|\quad(v\in A),\qquad
  m_{AB}=|B|-\mathbf 1_{\{A=B\}} .
\end{equation}
Stability makes the first number independent of $v$. Put
\begin{equation}\label{eq:colordegree}
     b(G)=\max_{A,B\in\cP}\min\{d_{AB},m_{AB}-d_{AB}\},\qquad
     P_{AB}=\mathbf 1_{\{2d_{AB}>m_{AB}\}}.
\end{equation}
Take $b(G)=0$ for the empty graph. Keep the global colors and toggle adjacency of distinct vertices in $A,B$ when $P_{AB}=1$. Write $F$ for this colored graph.
\end{definition}

\begin{lemma}\label{lem:restore}
The matrix $P$ is symmetric, each vertex of $F$ has at most $b(G)$ neighbors per color, and
\begin{equation}\label{eq:restore}
       b(G)\Le\min\{\Delta(G),\Delta(\overline G)\},\qquad
       \Aut(G)=\Aut_{\mathrm{col}}(F).
\end{equation}
Given the matrix $P$ and a full canonical answer for the colored graph $F$, one obtains a full answer for $G$ with polynomial additional work.
\end{lemma}

\begin{proof}
For $A\ne B$ we have $|A|d_{AB}=|B|d_{BA}$ by counting edges. Thus the densities agree in both directions. On the diagonal \eqref{eq:colorcounts} excludes self-pairs. The rule \eqref{eq:colordegree} leaves ties unchanged and takes the smaller count for each pair of colors. The degree inequalities follow.

Every graph isomorphism preserves the ranks at every round and carries the matrix $P$ to the same matrix. Conversely, on the entire colored vertex set the same toggles recover $G$. This gives the group equality. On a canonical colored copy of $F$ apply these toggles even across different components, then forget the colors. The result is invariant under input isomorphisms and is reached by the same labeling. The ranks, the matrix and the reconstruction require only polynomial time.
\end{proof}

Already the flags in Chapter~\ref{ch:graph} give a bound in terms of $b(G)$ alone. The subset algorithm of Chapter~\ref{ch:moments} will allow a further improvement.

\begin{corollary}\label{cor:colordegree}
On input $G$ one can compute the outputs of Theorem~\ref{thm:main} in at most the number of bit operations on the right of \eqref{eq:strict} with $d=b(G)$, for suitable absolute constants.
\end{corollary}

\begin{proof}
Use $D=\max\{5,b(G)\}$ and the global colors for all components of $F$. At each old vertex in Lemma~\ref{lem:extend} use a separate set of flags for each color of a new endpoint. Its size is the total number of neighbors of that color less the number already in the ball. The total is determined by the two global colors by \eqref{eq:colorcounts} and \eqref{eq:colordegree}. It is unchanged when restricted to the component since all neighbors lie there.

The old group preserves these sizes, so it lifts by matching local numbers within each color. Each independent symmetric group has degree at most $b(G)$. Every rooted colored isomorphism of larger balls induces an allowed flag bijection, and the string of Lemma~\ref{lem:extend} recovers the next ball with its full group. When $b(G)=0$ all components are singletons.

Use Lemmas~\ref{lem:roots} and~\ref{lem:disconnected} and then Lemma~\ref{lem:restore}. There are at most $n$ colors and $n^2$ flags per step. The calculation of Proposition~\ref{prop:graphcost} with the modified parameter gives the bound.
\end{proof}

\section{A history of the color classes}

The stable colors used in $F$ had fixed names. We now create new classes by splitting small classes into singletons. Which singleton receives which name is immaterial until the edges impose conditions. We must allow all permutations of the new names compatible with what we have recorded.

\begin{definition}\label{def:threshold}
Let $B$ be a nonempty graph on $b$ vertices with fixed ordered colors and a marked root $r$. Let $0\Le t\Le b$ be an integer. Begin with the partition by color and root mark. Use the procedure of \citep[Definition~17]{Neuen} with the mark in the initial colors, constant arc color and empty auxiliary set. We specify the operations on partitions.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item Refine all classes simultaneously by neighbor counts into each current class until stable.
\item At stability split every class of size at most $t$ simultaneously into its singletons. Leave larger classes unchanged. If the partition changes, return to refinement.
\end{enumerate}
Stop with success as soon as the partition is discrete. Stop with failure if a stable nondiscrete partition is unchanged by splitting. In particular $t=0$ permits refinement alone. Write $t(B,r)$ for the least successful threshold. It exists since $t=b$ succeeds.
\end{definition}

For a calculation within $B$ use ranks in $[b]$ for the distinct colors occurring there, retaining their order. The caller keeps the original dictionary. There are at most $b-1$ proper changes of the partition.

\begin{definition}\label{def:history}
The history has one layer of nodes for the initial classes and a new layer for every proper change. Record the sizes of all nodes and the initial colors and root mark. Each new layer records the operation and the surjection from its nodes to their parents. Even an unchanged class has a child. For a refinement round, record at each new node $C$ the counts for all old nodes $j$,
\begin{equation}\label{eq:childcounts}
                  a_C(j)=|N_B(v)\cap j|\qquad(v\in C).
\end{equation} A split records no counts. An isomorphism of histories gives bijections on all layers preserving this information, with each count coordinate moved by the preceding bijection.
\end{definition}

Parent surjections recover earlier maps from the last. We keep a canonical numbered history, a map of the actual history onto it and its full automorphism group $K$ acting faithfully on the last layer $I$. In every layer the root node comes first, numbered zero. The history need not determine the edges of $B$.

\begin{lemma}\label{lem:round}
Let $d=\max\{5,t\}$. For $K\in\Gd$ a proper refinement round updates the history, map and group in $(\Qd(b+2))^{O(1)}$ bit operations. The new group is isomorphic to a subgroup of $K$.
\end{lemma}

\begin{proof}
Name old classes by their current numbers. Record a child $C$ with parent $i_C$ by the set
\begin{equation*}
       \{(0,i_C),(1,|C|)\}\ \cup\
              \{(2,j,a_C(j)):j\in I\}.
\end{equation*}
The tags give disjoint domains. Sizes range from one to $b$ and counts from zero to $b$, so the domain has $O((b+2)^2)$ points. Let $K$ move the names $i_C,j$ only. The records are distinct since two children of one parent differ in \eqref{eq:childcounts}.

A change of the current identification changes this family by an element of $K$. Apply Theorem~\ref{thm:families}. Compose the old map with the witness, extending the witness to earlier layers by the parent maps. Sort the chosen records with the root first. This gives the numbered layer and the map from the actual children.

Every element of the family stabilizer in $K$ extends uniquely to the children by distinctness of the records. Conversely a history automorphism restricts to this stabilizer. Its action on the children is faithful by surjectivity of the parent map. Thus the new group belongs to $\Gd$ by Lemma~\ref{lem:closure}. Compress its generators by Lemma~\ref{lem:presentation}. At most $b$ sets occur and all data have polynomial length in $b+2$.
\end{proof}

\begin{lemma}\label{lem:simultaneous}
With the same $d$ a simultaneous split updates the history, map and group in polynomial time in $b+2$, preserving membership in $\Gd$.
\end{lemma}

\begin{proof}
For a parent $i$ of size $c_i$ make $c_i$ singleton children if $c_i\Le t$ and one child otherwise. Order by parent and then by local serial number, assigning the actual members of a split class to these numbers arbitrarily. The numbered history is determined by sizes and parentage.

Each element of $K$ preserves sizes and lifts by keeping local numbers unchanged. The kernel on parents consists exactly of independent permutations of the children of each split class. Hence the full new group is
\begin{equation}\label{eq:splitgroup}
             \biggl(\prod_{i\in I:\ c_i\Le t}S_{c_i}\biggr)\rtimes K .
\end{equation}
All changes of the temporary numbering lie in the product. Use adjacent transpositions and the lifted generators of $K$ and apply Lemmas~\ref{lem:closure} and~\ref{lem:presentation}.
\end{proof}

\section{The edges on the final layer}

Even when the last layer consists entirely of singletons there may be more permutations in its history group than there are automorphisms of the graph. On a five-cycle with one root and uniform original color, refinement gives the root and the pairs at distances one and two. Splitting both pairs at threshold two gives the group $S_2\times S_2$ by \eqref{eq:splitgroup}. As shown in Figure~\ref{fig:history}, the edges between the pairs form a matching. Only the identity and the simultaneous exchange preserve it.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  pointname/.style={gi point,minimum size=16pt,text=Ink,font=\small},
  nodegroup/.style={draw=Ink,rounded corners=3pt,inner sep=4pt,text=Ink,font=\small},
  tag/.style={font=\small,text=Accent},
  crossedge/.style={draw=Accent,line width=1.45pt,line cap=round}]
\node[pointname,fill=Accent,text=white,draw=Accent] (root) at (0,1.2) {$r$};
\node[pointname] (a) at (-1.15,.35) {$a$};
\node[pointname] (b) at (1.15,.35) {$b$};
\node[pointname] (c) at (-.8,-1.04) {$c$};
\node[pointname] (d) at (.8,-1.04) {$d$};
\draw[gi edge] (a)--(root)--(b) (c)--(d);
\draw[crossedge] (a)--(c) (b)--(d);
\node[tag] at (3.25,1.87) {Stable classes};
\node[tag] at (6.6,1.87) {Singletons};
\foreach \pair/\y/\fst/\snd in {1/.15/a/b,2/-1.2/c/d}{
  \node[nodegroup] (parent) at (3.25,\y) {$\{\fst,\snd\}$};
  \node[pointname] (first) at (6.6,{\y+.325}) {$\fst$};
  \node[pointname] (second) at (6.6,{\y-.325}) {$\snd$};
  \draw[gi arrow] (parent)--(first);
  \draw[gi arrow] (parent)--(second);
}
\node[nodegroup] (rclass) at (3.25,1.23) {$\{r\}$};
\node[pointname,fill=Accent,text=white,draw=Accent] (rs) at (6.6,1.23) {$r$};
\draw[gi arrow] (rclass)--(rs);
\end{tikzpicture}
\space
\caption{The last split on a rooted five-cycle. The two highlighted edges join the distance classes.}
\label{fig:history}
\end{figure}

\begin{proposition}\label{prop:rootedhistory}
Fix a successful threshold $t$ and supply the local color ranks in $[b]$. For this $t$ a deterministic algorithm computes a canonical labeled copy with root zero, a witnessing map and generators of the full rooted color-preserving automorphism group in $(\Qd(b+2))^{O(1)}$ bit operations, where $d=\max\{5,t\}$. The caller retains the original color dictionary.
\end{proposition}

\begin{proof}
Order the initial classes by color and mark with the root first. Their names are distinct, so the starting group is trivial. Apply Lemmas~\ref{lem:round} and~\ref{lem:simultaneous}. Omitting a round with no change is invariant under isomorphism. At success the map to the last layer is a bijection from the vertices onto $[b]$.

Every rooted colored isomorphism induces a history isomorphism, by induction using the class sizes and the counts in \eqref{eq:childcounts}. In the final numberings it thus belongs to the common last-layer group $K$. Use Theorem~\ref{thm:strings} for the adjacency string on ordered pairs under $K$. Compose the vertex labeling with its witness. The history gives the root and all vertex colors. Isomorphic inputs give the same rooted colored copy.

The target stabilizer preserves adjacency, root and colors. Conversely a rooted colored automorphism of the selected copy pulls back to one of the input and hence preserves its history. Conjugating back by the labeling shows that it lies in $K$ and in the target stabilizer. Pull the generators back to the input and compress them. There are at most $b-1$ proper changes. Each new call receives a group on at most $b$ nodes and fresh data of length polynomial in $b+2$, which proves the bound.
\end{proof}

\section{Choosing the root and the threshold}

A less symmetric root can make a smaller threshold sufficient. For each component we will try just the roots minimizing the threshold there. This still allows us to recover the entire unrooted group.

\begin{definition}\label{def:refinement}
For the colored graph $F$ of Definition~\ref{def:colordegree} set
\begin{equation}\label{eq:bestroot}
         t_B=\min_{r\in V(B)}t(B,r),\qquad
         t(G)=\max_{B\in\operatorname{Comp}(F)}t_B .
\end{equation}
Keep the global colors in each component $B$, and put $t(G)=0$ for the empty graph.
\end{definition}

\begin{lemma}\label{lem:rootbound}
The parameter $t(G)$ is isomorphism invariant. Isomorphisms carry the minimizing roots to the corresponding minimizing roots. All these data can be computed in polynomial time, and
\begin{equation}\label{eq:rootbound}
              t(G)\Le b(G)\Le\min\{\Delta(G),\Delta(\overline G)\}.
\end{equation}
\end{lemma}

\begin{proof}
All partitions in Definition~\ref{def:threshold} are preserved by the corresponding rooted isomorphisms. Each trial has at most $|V(B)|-1$ changes. In fact one can use binary search for the least threshold. Refinement preserves the relation of one partition refining another, since counts into a coarse class are sums of counts into fine classes. The same holds for stabilization by iteration. If the finer partition uses a threshold at least as large, splitting preserves this relation as well. Iterate stabilization followed by splitting on both partitions, repeating a terminal partition unchanged. Thus success persists as the threshold increases. Trying every root now gives \eqref{eq:bestroot} and the minimizing sets in polynomial time.

Suppose $\{v\}$ is a singleton in a stable partition of $B$. Every class lies entirely inside or entirely outside $N_F(v)$ by the count into $\{v\}$. Each neighbor class lies in a single global color and hence has size at most $b(G)$ by Lemma~\ref{lem:restore}. For $t=\min\{b(G),|V(B)|\}$ all neighbors are therefore singletons after the split. Starting from the marked root, induction on distance gives success. The last inequalities are \eqref{eq:restore}.
\end{proof}

\begin{theorem}\label{thm:refined}
Given a finite simple undirected graph $G$ of order $n$, a deterministic algorithm returns a canonical labeled copy, a witnessing labeling and at most $(n+1)^2$ generators of $\Aut(G)$ with bit cost at most
\begin{equation*}
               C_0\,2^{a\lceil\log(t(G)+2)\rceil^2}(n+2)^C ,
\end{equation*}
where $C_0,a,C$ are absolute positive integers. The algorithm requires neither a threshold nor a root as input.
\end{theorem}

\begin{proof}
Compute the data of Lemma~\ref{lem:rootbound}. For each component $B$ apply Proposition~\ref{prop:rootedhistory} at threshold $t_B$ to every minimizing root. Use local color ranks in the order of the global names and restore the global names on all candidates before comparing them.

Isomorphic colored components have equal thresholds, and isomorphic rooted trials give identical rooted copies. Compare the unmarked copies with the root still in position zero, as in Lemma~\ref{lem:roots}. Every color-preserving automorphism of $B$ sends a winning root to a minimizing root which must also win. Therefore the rooted group and the maps between tied trials generate the full color-preserving group on $B$ by the same argument. Assemble the components by Lemma~\ref{lem:disconnected} and recover $G$ by Lemma~\ref{lem:restore}. This includes the specified empty answer.

There are at most $n$ rooted labeling trials with parameter $\max\{5,t_B\}\Le\max\{5,t(G)\}$. The computations of thresholds, color dictionaries and the final group operations add polynomial work. The input and output lengths are polynomial in $n+2$ by the proof of Lemma~\ref{lem:coding}. For $D_*=\max\{5,t(G)\}$ we have
\begin{equation*}
       \lceil\log(D_*+2)\rceil^2\Le 9+\lceil\log(t(G)+2)\rceil^2 .
\end{equation*}
Absorbing the constant factor gives the stated bound.
\end{proof}

The two inequalities in \eqref{eq:rootbound} can behave quite differently on regular graphs. In the next family complementation leaves all adjacencies unchanged. A single root suffices to reduce the threshold to two.

\begin{proposition}\label{prop:cyclepower}
For $m\Ge1$ join distinct vertices of a cycle of length $4m+1$ whenever their cyclic distance is at most $m$. The resulting graph $G$ satisfies
\begin{equation*}
                     \Delta(G)=\Delta(\overline G)=b(G)=2m,
                     \qquad t(G)=2 .
\end{equation*}
\end{proposition}

\begin{proof}
The uniform coloring is stable by regularity. Every vertex has $2m$ neighbors and $2m$ other vertices to which it is not adjacent. The tie gives $F=G$ with uniform color. Mark any root. The first round separates its neighbors from its nonneighbors other than the root. For a vertex at cyclic distance $j$ the number of common neighbors with the root is
\begin{equation*}
                 \begin{cases}
                    2m-j-1,& 1\Le j\Le m,\\
                    2m+1-j,& m< j\Le 2m .
                 \end{cases}
\end{equation*}
For lifts $0$ and $j$ the integer intervals $[-m,m]$ and $[j-m,j+m]$ intersect in $[j-m,m]$, of size $2m+1-j$. No other translate contributes as $4m+1-j\Ge2m+1$. Remove both centers exactly when $j\Le m$.

These counts distinguish all distances within each of the two classes. Reflection fixing the root interchanges the two vertices at each positive distance, so refinement alone cannot separate them. Thresholds zero and one fail, and two succeeds at every root. Thus the same uniform algorithm of Theorem~\ref{thm:refined} runs in polynomial time throughout the family.
\end{proof}

\part{Permutations of the attachment vertices}
\chapter{Separating two permutation groups}\label{ch:marks}

Suppose we have numbered the vertices where a component meets the rest of a graph. Some changes of numbering extend to automorphisms of the component. Others may still be possible on the rest of the graph. How can we recognize even one distinction between the two groups without listing the numberings?

For example, a square on four numbered vertices distinguishes its two diagonals from its four sides. The set of diagonals is preserved by the symmetries of the square and moved by some permutations of the four vertices. There need be no such distinction on pairs. The alternating and symmetric groups of degree $b$ have the same orbits on tuples of length at most $b-2$. In that example we can introduce two new letters, the two parities of a numbering, and mark one of them.

We use the construction of Ye, Chu and Zhang~\citep[Sections~6--8]{YCZ}. We give the argument here using the group and module algorithms already used in this paper. We will also need to prescribe a normal subgroup which fixes every new letter.

\section{A chief factor}

Write $R\Le S_b$ on a fixed ordered set. We are given a proper subgroup $\Theta<R$ and a normal subgroup $D\unlhd R$ contained in $\Theta$. Put $B=\max\{5,b\}$. In this chapter we call a construction \emph{small} if it takes $(Q_B N)^{O(1)}$ deterministic bit operations, including the cost of writing its output.

\begin{definition}\label{def:mark}
A \emph{separating mark} consists of a finite ordered set $\Omega$ with an action of $R$ specified on generators and a listed set $Z$ of ordered tuples in $\Omega$ such that
\begin{equation}\label{eq:mark}
              D\Le\ker(R\longrightarrow\Sym(\Omega)),\qquad
              \Theta\Le\Stab_R(Z)<R .
\end{equation}
The action on tuples applies the same permutation to each entry, keeping all positions fixed. A subset of $\Omega$ gives a set of one-letter tuples.
\end{definition}

We list only the tuples belonging to $Z$. The order on $\Omega$ specifies coordinates and need not be preserved by $R$. We make all choices from the ordered data $(R,\Theta,D)$, first replacing generating lists by the fixed lists of Lemma~\ref{lem:presentation}. In most applications $D=1$.

Compute a chief series of $R/D$ by Proposition~\ref{prop:structure} and lift it to
\begin{equation*}
                         D=R_0<R_1<\cdots<R_c=R.
\end{equation*}
Let $h$ be the first index for which $\Theta R_h=R$. We can test this by group orders since each term is normal. Put
\begin{equation}\label{eq:markfactor}
        K=R/R_{h-1},\qquad M=R_h/R_{h-1},\qquad
        P=\Theta R_{h-1}/R_{h-1},\qquad L=P\cap M .
\end{equation}
Thus $K=PM$, $P<K$ and $L<M$, with $L\unlhd P$. The minimal normal subgroup $M$ of $K$ is elementary abelian or a direct product of isomorphic nonabelian simple groups~\citep[Lemma~4.2]{YCL}.

It suffices to find a small $K$-set and a small set of tuples on it preserved setwise by $P$ and moved by $M$. Indeed its stabilizer is proper in $K$ and we can pull the action back to $R$, killing $R_{h-1}$ on every letter. In specifying an action of $K$ we can give the permutations first on generators from $\Theta$ and $R_h$. Once we have proved the action law, constructive membership in their product $R$ gives the permutations on the original generators by Lemma~\ref{lem:presentation}.

\section{Scalars on an abelian factor}

Suppose $M$ is elementary abelian of exponent $p$. Write $V=M$ additively over $\F_p$ and let $R$ act by conjugation. Since $M$ centralizes $L$ and $P$ normalizes $L$, we have $L\unlhd K$. Hence $L=1$ by minimal normality. The cosets $P x$ for $x\in M$ therefore give an affine space on which $P$ fixes the origin. Its size $|M|$ can be too large. We will mark the origin by a family of linear equations.

The tensor coordinates of Chapter~\ref{ch:coordinates} will give us a line of forms over an extension field. We have to bound how many different forms can occur on this one line.

\begin{lemma}\label{lem:markscalars}
Every eigenvalue of every element of $R$ on $V$ or $V^*$ over the algebraic closure has multiplicative order at most $b^2$.
\end{lemma}

\begin{proof}
Fix $g\in R$ and let $U$ be a Sylow $p$-subgroup of $R_h$. Its image in $V$ has index a power of $p$ dividing $[R_h:U]$, so is all of $V$. As $R_h$ is normal in $R$, Sylow conjugacy gives $a\in R_h$ with $U^a=U^{g^{-1}}$. Now $s=ag$ normalizes $U$ and has the same action as $g$ on $V$, since $R_h$ acts trivially there.

Represent $R$ by permutation matrices on $W=\F_p^b$. In the algebra spanned by $U$ let $I$ be the ideal spanned by the differences $u-1$ for $u\in U$. A finite $p$-group acting on a nonzero prime-field space in characteristic $p$ fixes a nonzero vector by counting orbits. Repeating this on quotients puts $U$ in unitriangular form. Thus $I^b=0$, and $s$ preserves $I$ by conjugation.

Set $U_j=U\cap(1+I^j)$ for $1\Le j\Le b$. We have $U_1=U$ and $U_b=1$. For $1\Le j<b$ the map
\begin{equation*}
            U_j/U_{j+1}\longrightarrow I^j/I^{j+1},\qquad
            uU_{j+1}\longmapsto u-1+I^{j+1}
\end{equation*}
is an equivariant additive injection because $I^{2j}\subseteq I^{j+1}$. In particular the group on the left is a prime-field space. It maps onto the corresponding successive quotient of the images of the $U_j$ in $V$.

It follows that every eigenvalue on $V$ occurs on $\End(W)$ under conjugation by $s$. This action permutes the $b^2$ matrix units. On a cycle of length $k$ all eigenvalues satisfy $X^k=1$, even if $p$ divides $k$. Duality inverts the eigenvalues and preserves their orders.
\end{proof}

\section{One orbit of equations}

We need only one orbit of nonzero forms, since the simplicity of $V$ will then give the spanning property. First allow multiplication of a form by a nonzero scalar.

\begin{lemma}\label{lem:markline}
Put $u=\dim_{\F_p} V$. There is a small construction of a finite extension $E/\F_p$ of degree at most $u$ and a nonzero $\F_p$-linear map $f:V\to E$ such that the line $Ef$ has at most $Q_B^{O(1)}$ images under $R$. The action on forms is by inverse substitution.
\end{lemma}

\begin{proof}
Minimal normality makes $V$ a simple $R$-module. Its permutation source in Definition~\ref{def:source} is precisely the section $R_h/R_{h-1}$ on $b$ points. We have $p\Le b$ and $u\Le\log(b!)$. Obtain coordinates by Proposition~\ref{prop:structure}.

Follow one path in Proposition~\ref{prop:simplelinear}. Over its endomorphism field $E_0$ the module $V$ is absolutely simple. At a nonscalar center of dimension $z$ extend the field by degree at most $z$, project to one of the $z$ summands of Lemma~\ref{lem:centersplit} and restrict to its stabilizer of index $z$. The dimension falls by the factor $z$.

At a homogeneous leaf $X$ of dimension $m$ over $E$ for $Y\Le R$, the dimension drops give
\begin{equation*}
                    [E:\F_p]m\Le u,\qquad [R:Y]m\Le u .
\end{equation*}
Extending all the projections to $E$ and composing gives a $Y$-equivariant surjection $E\otimes_{E_0}V\to X$. The image of $1\otimes V$ spans $X$ over $E$. By Lemma~\ref{lem:inherit} the weight $\Sigma$ of \eqref{eq:slotweight} on this leaf is $O(\log(b+2))$.

Use the tensor decomposition over $E$ of \citet[Lemmas~7.7--7.8 and Proposition~7.9]{YCL}, as in the proof of Lemma~\ref{lem:tensorcoordinates} before taking tensor powers. The nontrivial factors consist of one space for each contributing elementary abelian layer and one for each simple slot. Their dimensions multiply to $m$. Fixing the names of all simple slots costs index at most $\lfloor\log m\rfloor!$. The resulting subgroup acts projectively on the individual factors and normalizes each corresponding projective image by conjugation. We choose a line in the dual of each factor and count its possible images.

For an elementary abelian layer $A$ with factor dimension $a>1$, the projective lifts $B_x$ for $x\in A$ form a basis of the matrix algebra, with $|A|=a^2$. The normalizer of this projective group in $\PGL_a(E)$ has order at most $|\Aut(A)|\,|A|$. Indeed an element in the kernel of the action on $A$ conjugates each $B_x$ to $c_xB_x$. The $c_x$ form a character because $B_xB_y$ is proportional to $B_{xy}$. A trivial character means that a lift centralizes the full matrix algebra and so is scalar. There are at most $|A|$ characters, and an automorphism is determined on at most $\log |A|$ generators. Thus any dual line has at most $2^{O(\log^2 a)}$ images.

For a simple slot $T$ with factor dimension $e$, the projective representation is faithful and absolutely simple, and the lifts span the full matrix algebra. The same argument injects the projective normalizer into $\Aut(T)$ since $T$ is perfect. Unless $T=A_j$ for $j\Ge7$, we may take any dual line, since
\begin{equation*}
                |\Aut(T)|\Le |T|^2=2^{O(\log^2\mu(T))}
\end{equation*}
by \citet[Lemmas~4.7 and~4.11]{YCL}.

For $A_j$ with $j\Ge7$ use \citet[Proposition~4.18]{YCL} to identify the natural letters and lift generators to the given projective action. Proposition~7.11 of \citet{YCL} gives a dual line over $E$ invariant under the alternating group on the complement of $s\Le32\log e$ prescribed letters. The normalizer embeds in $S_j$ and contains the inner action. The index of the indicated alternating group in $S_j$ is at most $2j^s$. This also bounds the number of images under any subgroup of the normalizer. Here $j=\mu(A_j)\Le b$ by Lemma~\ref{lem:closure} and \citet[Lemma~4.11]{YCL}.

Take the tensor of representatives of the chosen lines. When $m=1$ take any nonzero form on $X$. The intersection of the individual line stabilizers preserves the tensor line, so we can multiply the orbit bounds even when different factors move together. Adding their logarithms, including the cost of fixing the slots, gives a logarithmic orbit size for the resulting line under $Y$ of at most
\begin{equation*}
     O\bigl(\log^2(m+1)+\Sigma^2+\log(b+2)\log m\bigr)
               =O(\log^2(b+2)).
\end{equation*}
Here we used the product of the dimensions for the elementary abelian and alternating factors and the sum of the weights for the other simple slots.

Pull the form back to $E\otimes_{E_0}V$ and restrict to $1\otimes V$. The result is nonzero by the spanning property. Both operations commute with $Y$, and passage to $R$ increases the orbit bound by at most $[R:Y]\Le u$. The algebra calculations of Chapter~\ref{ch:algebras} and the cited tensor and line constructions on this one path have small cost. The fields at the successive nodes have absolute degree at most $u$, and we need no enumeration of their elements.
\end{proof}

\begin{lemma}\label{lem:markequations}
For abelian $M$ we can construct a small mark with stabilizer in $R$ the preimage of $P$.
\end{lemma}

\begin{proof}
The stabilizer of the line $Ef$ from Lemma~\ref{lem:markline} acts on the line by a cyclic subgroup of $E^\times$. A generator of this subgroup occurs as an eigenvalue on $E\otimes_{\F_p}V^*$ for an element of $R$. By Lemma~\ref{lem:markscalars} there are at most $b^2$ scalars. Thus the orbit of $f$ has size at most $b^2|(Ef)^R|$.

Choose a prime-field coordinate of $f$ nonzero on some basis vector of $V$. Taking this coordinate commutes with inverse substitution, so the orbit $\cL$ of the resulting form is no larger. List it by Lemma~\ref{lem:index}. It spans $V^*$, since its annihilator is a proper invariant subspace of the simple module $V$.

Write $M=\{n_x:x\in V\}$ with row coordinates. Since $P\cap M=1$, every $g\in K$ has a unique expression $g=y n_{a_g}$ with $y\in P$. Define $D_g$ by $n_{xD_g}=g^{-1}n_xg$. The right action on $P n_x$ sends $x$ to $xD_g+a_g$, so
\begin{equation*}
               D_{gh}=D_gD_h,\qquad a_{gh}=a_gD_h+a_h .
\end{equation*}
Generators from $\Theta$ have zero translation and those from $R_h$ give their translations in the coordinates of $V$.

A pair $(\lambda,c)$ in $\Omega=\cL\times\F_p$ stands for the equation $x\lambda=c$, with $\lambda$ a column. Take
\begin{equation}\label{eq:markequations}
          (\lambda,c)^g=(D_g^{-1}\lambda,\ c+a_gD_g^{-1}\lambda),
          \qquad Z=\cL\times\{0\}.
\end{equation}
The displayed rule takes each equation to its image under the affine action. The two identities for $D$ and $a$ give the right action law on the pairs themselves. An element fixes $Z$ precisely when its translation annihilates every form in $\cL$, hence precisely when it belongs to $P$. Pull back this action on $p|\cL|$ letters to $R$.
\end{proof}

\section{Pairs from simple factors}

Now let $M=\prod_{i\in I}T_i$ with $T_i$ nonabelian simple. Put $r=|I|$ and let $L_i$ be the projection of $L$ to $T_i$.

Give each $T_i$ its own block $\Omega_i$ of letters. For $T_i\simeq A_j$ with $j\Ge7$ take the $j$ natural letters. In all other cases take the elements of $T_i$. Put $\Omega=\coprod_i\Omega_i$. Each $g\in K$ acts between blocks by the letter maps of the isomorphisms $x\mapsto g^{-1}xg$ between factors.

\begin{lemma}\label{lem:markblocks}
This is a small action of $K$. Each $T_i$ acts faithfully on its own block and trivially elsewhere. The projections $L_i$ are all trivial, all full, or all nontrivial and proper.
\end{lemma}

\begin{proof}
The factors are the minimal normal subgroups of $M$ by the proof of Lemma~\ref{lem:compact}. The solvable radical of $M$ is trivial, so Proposition~\ref{prop:structure}(ii) applied to $M$ lists them. Conjugate their generators and test membership to identify the resulting factors. Conjugation by $K$ permutes them transitively since the product over any orbit is normal in $K$. Already $P$ is transitive, since $K=PM$ and $M$ fixes the indices. As $P$ normalizes $L$, it carries the projections to one another.

On natural blocks use Lemma~\ref{lem:compact}. Elsewhere enumerate the elements and apply the factor isomorphisms themselves. Indeed $r\Le\log(b!)$ and each $T_i$ embeds in $S_B$ by Lemma~\ref{lem:closure}, so the order bound of \citet[Lemma~4.11]{YCL} makes this enumeration small. The letter maps respect composition by uniqueness on natural blocks and by definition on element blocks. Inner automorphisms act faithfully since the factors have trivial center. Distinct factors commute.
\end{proof}

The projections do not alone tell us whether two blocks can move independently. With full projections a correlation between two factors can already be seen on a pair of letters.

\begin{lemma}\label{lem:markpairs}
Suppose some $L_i$ is nontrivial. Either $M$ moves a $P$-orbit on $\Omega^2$, or all blocks are natural alternating blocks and the $P$-orbit of any ordering of one block has size at most $rQ_B^{512}$ and is moved by $M$.
\end{lemma}

\begin{proof}
Suppose all projections are full. Since $L<M$, for some distinct $i,j$ the projection of $L$ to $T_i\times T_j$ is the graph of an isomorphism $\phi:T_i\to T_j$~\citep[Proposition~4.4]{YCL}. To see this, let $N_i$ be the kernel of the $i$th projection on $L$. Equal kernels give such an isomorphism. If all kernels are distinct, then for fixed $i$ each $N_j$ with $j\ne i$ maps onto $T_i$ by maximal normality of the kernels. Their intersection still maps onto $T_i$ by taking successive commutators and using perfectness. This puts $T_i$ in $L$ for every $i$, a contradiction.

Let $\bar\phi$ be the induced letter bijection. Choose $x\in\Omega_i$ so that $y=x^{\bar\phi}$ is moved by some $m\in T_j$. If $(x,y)^p=(x,y)^m$ for $p\in P$, then $p$ fixes $x$ and preserves the two blocks individually. Its factor maps intertwine $\phi$ because it normalizes $L$. Their letter maps therefore intertwine $\bar\phi$, forcing $p$ to fix $y$. This proves the assertion in the full case.

Now suppose all projections are nontrivial and proper and $M$ preserves every pair orbit of $P$. On an element block take any $x\in L_i$. For each $m\in T_i$ the pair $(x,x)^m$ equals $(x,x)^p$ for some $p\in P$ preserving the block. Such a $p$ preserves $L_i$, so $L_i$ would be normal in $T_i$. This is impossible.

On a natural block of size $j\Ge7$ let $F\Le S_j$ be the action of its stabilizer in $P$. It normalizes $L_i$ on the natural letters, so cannot contain $A_j$. The factor $T_i$ is transitive on ordered pairs of distinct letters. By the pair hypothesis the same holds for $F$. In particular $F$ is primitive.

Apply the primitive order alternative of \citet[Lemma~4.10]{YCL}. A product action on two or more coordinates preserves Hamming distances. An action on $k$-subsets of $v$ letters for $2\Le k\Le v/2$ preserves intersection sizes. In either case there is more than one orbit on ordered pairs of distinct points. The remaining natural case would contain $A_j$. We conclude that
\begin{equation*}
                            \log |F|\Le512\log^2 j .
\end{equation*}
An ordering of the block has $|F|$ images in the block and as many in each of the $r$ blocks by transitivity. Since $j\Le b$ this gives the required bound. An even permutation outside $F$ moves that ordering outside its $P$-orbit.
\end{proof}

\section{Constructing the mark}

If the pair and ordering tests both fail, the two groups $P$ and $M$ intersect trivially. In that case we can use the same letters twice, changing only the action on the second copy.

\begin{theorem}\label{thm:separate}
Let $D\unlhd R\Le S_b$ and $D\Le\Theta<R$. With $B=\max\{5,b\}$ we can construct a separating mark in $(Q_B N)^{O(1)}$ deterministic bit operations. Its action on letters factors through $R/D$.
\end{theorem}

\begin{proof}
Form \eqref{eq:markfactor}. If $M$ is abelian apply Lemma~\ref{lem:markequations}. Otherwise construct the blocks of Lemma~\ref{lem:markblocks}. Test every $P$-orbit on ordered pairs under the generators of $M$. Take any orbit they move as $Z$.

On natural blocks also try the ordering of the first block given by its coordinates. Stop the orbit traversal if the number of images exceeds $rQ_B^{512}$. Only if the traversal finishes within the bound do we test whether $M$ moves the orbit. If it does, use the orbit as $Z$. Each tuple has length at most $b$ and all traversals have small cost by Lemma~\ref{lem:index}.

If no mark was found, Lemma~\ref{lem:markpairs} gives $L=1$, even if the traversal was stopped. Hence $P\to K/M$ is an isomorphism. Use two tagged copies of $\Omega$. Let $K$ act as before on the first and on the second through
\begin{equation*}
                            K\longrightarrow K/M\simeq P .
\end{equation*}
The actions agree on $P$ and the second kills $M$. On the given generators from $\Theta$ and $R_h$ the second action is therefore immediate. Mark the ordered pairs consisting of the two copies of the same letter. The group $P$ preserves this set and every nonidentity element of $M$ moves it by faithfulness on the first copy. Pulling back to $R$ gives \eqref{eq:mark} in all cases.
\end{proof}
\chapter{A common numbering for overlapping boundaries}\label{ch:attachments}

In Figure~\ref{fig:boundaries} the three vertices $a,b,c$ form a distinguished set. Removing them leaves two paths. Each path has one vertex next to each of $a,b,c$. We may exchange its ends, but we must remember which vertex is next to its middle. On the left the two paths distinguish the same vertex. On the right they distinguish different vertices. No permutation of $a,b,c$ identifies the two sides, even if we exchange the paths.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  boundary/.style={gi point,minimum size=16pt,text=Ink,font=\small},
  pathvertex/.style={gi point,minimum size=6pt,fill=Ink},
  middle/.style={pathvertex,minimum size=8pt,draw=Accent,fill=Accent},
  incident/.style={gi edge,draw=Accent,line width=1.2pt}]
\foreach \j in {0,1}{
  \begin{scope}[xshift=\j*6.7cm]
    \foreach \i/\name in {0/a,1/b,2/c}{
      \node[boundary] (v\i) at (1.85*\i,0) {$\name$};
      \coordinate (t\i) at (1.85*\i,.98);
      \coordinate (s\i) at (1.85*\i,-.98);
      \draw[gi edge] (t\i)--(v\i)--(s\i);
    }
    \draw[gi edge] (t0)--(t1)--(t2) (s0)--(s1);
    \draw[incident] (t1)--(v1);
    \ifnum\j=0
      \draw[gi edge] (s1)--(s2);
      \draw[incident] (v1)--(s1);
    \else
      \draw[gi edge] (s0) .. controls +(.72,-.8) and +(-.72,-.8) .. (s2);
      \draw[incident] (v0)--(s0);
    \fi
    \foreach \i in {0,1,2}{
       \node[pathvertex] at (s\i) {};
       \node[pathvertex] at (t\i) {};
    }
    \node[middle] at (t1) {};
    \ifnum\j=0
      \node[middle] at (s1) {};
    \else
      \node[middle] at (s0) {};
    \fi
  \end{scope}
}
\end{tikzpicture}
\space
\caption{Two paths on the same boundary. The highlighted edges show where their middles attach.}
\label{fig:boundaries}
\end{figure}

The paths have the same type and the same set of attachment vertices in all four occurrences. To specify an occurrence we give a map from the three positions along a path into $\{a,b,c\}$, allowing reversal. We use the formulation of \citet[Theorem~B]{Ganz}, allowing arbitrary subgroups on the positions. We first bound the cost in terms of the number of positions in a record. We use the coordinates on occupied cosets of \citet[Section~6]{YCZ}, with a common choice of coordinates after each projection.

\section{Injections up to a position group}

Fix a permutation quotient $H\in\Gd$ acting on an ordered set $I$, where $d\Ge5$. A type $\tau$ has a fixed name, an ordered set $[s_\tau]$ of positions and a group $\Theta_\tau\Le S_{s_\tau}$ given by generators. The group $H$ acts on the values of the injections and leaves the type names fixed.

\begin{definition}\label{def:injections}
A \emph{record} of type $\tau$ is a pair $(\tau,\Theta_\tau x)$ where $x:[s_\tau]\hookrightarrow I$ is an injection. We are given an unordered multiset of records. The action is
\begin{equation*}
                 (\tau,\Theta_\tau x)^g=(\tau,\Theta_\tau xg)
                 \qquad(g\in H).
\end{equation*}
One representative injection suffices for each listed record. Multiplicities may be given in binary. We discard zero multiplicities.
\end{definition}

The set $\Theta_\tau x$ consists of all injections obtained by permuting the positions before applying $x$. We call such a set a coset of injections. Its members have the same image. Different cosets may have equal or overlapping images. The cover, the action on $I$ and all type data are fixed. A full answer gives a canonical multiset, a witness and the full preimage of the target stabilizer on the original cover. We encode a coset by its least injection in lexicographic order. Sort the output by type name and then by this injection, combining repetitions and writing the positive total multiplicity in binary.

\begin{theorem}\label{thm:shortinjections}
If every type has at most $d$ positions, we can compute a full answer for the multiset in Definition~\ref{def:injections} in $(Q_d N)^{O(1)}$ deterministic bit operations. Overlaps and multiplicities are unrestricted.
\end{theorem}

The proof will also apply when each type has an ordered partition into small invariant blocks and we can construct the separating marks. We first describe how a mark, itself a set of tuples, can be used with the subset algorithm of Chapter~\ref{ch:moments}.

\section{Tuple sets with moving markers}

A set of tuples may belong to one among several possible image sets. We distinguish these by markers which the acting group may permute.

\begin{lemma}\label{lem:tuplemarks}
Let $K\in\Gd$ be a permutation quotient acting on disjoint ordered sets of markers and letters. Given a multiset of pairs $(c,A)$, where $c$ is a marker and $A$ a finite set of tuples of letters, we can compute a full answer in $(Q_d N)^{O(1)}$ deterministic bit operations. Tuple positions stay fixed. The pairs may have fixed colors and binary multiplicities.
\end{lemma}

\begin{proof}
For any multiset of colored subsets we can consolidate equal subset and color pairs by adding their multiplicities and attaching the positive sum to the color. This is an invertible equivariant encoding. The bit lengths increase by at most one plus the logarithm of the number of summands. Thus Theorem~\ref{thm:families} applies without expanding binary multiplicities.

Take the union of all tuple sets, discarding repetitions. For maximum length $l$, zero for an empty union, use the product of $\{1,\ldots,l\}$ and the alphabet. Represent a tuple of length $k$ by the subset
\begin{equation*}
                    \{(j,w_j):1\Le j\Le k\}.
\end{equation*}
This distinguishes all tuples, including the empty tuple and tuples with repeated letters. Apply Theorem~\ref{thm:families} to choose the union, move all the pairs by its witness and keep the full inverse image of the target stabilizer on the original cover.

The sorted list of tuples now present gives a fixed domain. The retained group acts on it by lookup. Form its disjoint union with the markers. Encode a pair by a subset containing its marker and the entries of the list belonging to its tuple set. Use Theorem~\ref{thm:families} again. Lift the target stabilizer inside the retained group. A permutation fixing all tuples may still move markers, so it must act in the second calculation.

The union was a projection of the input and the second encoding is injective on the chosen fiber. Lemma~\ref{lem:fiber} gives the full answer. Both domains have polynomial size in the input length, even when the set of all tuples of length $l$ is much larger.
\end{proof}

\section{Coordinates in an occupied coset}

Fix one type and suppress its name. Write $s=s_\tau$ and $\Theta=\Theta_\tau$. We begin by allowing more permutations of the positions than $\Theta$. In the example of Figure~\ref{fig:boundaries} we can start by allowing all six permutations. The first choice then records only the multiset of image sets.

\begin{definition}\label{def:occupied}
For $\Theta\Le R\Le S_s$ call $C=Rx$ the \emph{parent} of $\Theta x$ at $R$. Give it the sum of the multiplicities of the records with this parent. Call it \emph{occupied} if the sum is positive. Once the parent multiset has been chosen, write $K$ for its full stabilizer within the group allowed before the choice.
\end{definition}

Order the occupied parents by their least injections $\rho_C$. For $g\in K$ both $\rho_C g$ and $\rho_{C^g}$ lie in $C^g$, so
\begin{equation}\label{eq:parentaction}
                   k_C(g)=\rho_C g\rho_{C^g}^{-1}\in R .
\end{equation}
Here and below an inverse injection is used only on its image. The permutation $k_C(g)$ is the change of position coordinates within a moving parent.

\begin{lemma}\label{lem:parentcoordinates}
Let $(\Omega,Z)$ be a separating mark for $\Theta<R$ and put $J=\Stab_R(Z)$. There is an explicit action of $K$ on the occupied parents and on a copy of $\Omega$ for each such parent, in which the following map on the $Jx$ over occupied parents
\begin{equation}\label{eq:parentmark}
                 Jx\longmapsto (C,Z^{x\rho_C^{-1}}),\qquad C=Rx ,
\end{equation}
is well defined, injective and equivariant. The tuples on the right use the copy belonging to $C$. The actions and the images of the listed records take polynomial time in the input and the explicit mark.
\end{lemma}

\begin{proof}
Two injections $x,y$ lie in the same parent exactly when their image sets agree and $xy^{-1}\in R$. To compute $\rho_C$ start with any representative $x$. At the first position $i$ minimize $x(j)$ over $j$ in its $R$-orbit. Multiply $x$ on the left by a permutation in $R$ taking $i$ to the chosen $j$. Continue with the stabilizer of that position. By injectivity the remaining choices are exactly the pointwise stabilizer of the treated positions. Lemma~\ref{lem:presentation} gives polynomial cost. The same calculation works for the final group $\Theta$.

Cancellation on the common image in \eqref{eq:parentaction} gives
\begin{equation*}
                       k_C(gh)=k_C(g)k_{C^g}(h).
\end{equation*}
Take $C$ as a marker and send it to $C^g$. Send $(C,w)$ to $(C^g,w^{k_C(g)})$. This is a right action. Evaluate the permutations of $\Omega$ by constructive membership in $R$. The data of the action depend only on the chosen parent multiset and the fixed data.

We have $x\rho_C^{-1}\in R$. Multiplication on the left by $J$ leaves the tuple set in \eqref{eq:parentmark} unchanged. Conversely for $x,y$ over $C$ the two tuple sets agree exactly when
\begin{equation*}
                  (x\rho_C^{-1})(y\rho_C^{-1})^{-1}=xy^{-1}\in J .
\end{equation*}
Different parents have different markers. Finally
\begin{equation*}
                   (x\rho_C^{-1})k_C(g)=xg\rho_{C^g}^{-1}
\end{equation*}
proves equivariance. We may start with any representative of the original record because $\Theta\Le J$.
\end{proof}

For the two paths take $R=S_3$ and let $\Theta$ fix the middle position and exchange the ends. We can mark the middle position in the natural action. Then $J=\Theta$. If both paths have the same parent, \eqref{eq:parentmark} records two letters in a single copy of the three positions. Equality of the letters is preserved by every change of coordinates. This distinguishes the two sides of Figure~\ref{fig:boundaries}.

\section{Successive choices of parents}

For the general procedure a type can have many positions. What matters at the first step is the size of a block which can be permuted freely.

\begin{lemma}\label{lem:parentdescent}
Let $q\Ge d$. For each type fix an ordered partition of its positions into $\Theta$-invariant blocks of size at most $q$. Write $R_0$ for the product of the full symmetric groups of the blocks. Suppose that for each $\Theta<R\Le R_0$ a separating mark can be constructed from the fixed position data and $R$ in $(Q_qN)^{O(1)}$ deterministic bit operations. Then the multiset of records has a full answer within the same time bound.
\end{lemma}

\begin{proof}
Process types in order of their fixed names, working at every step inside the full target stabilizer of all preceding choices. Apply each witness to the entire multiset of original records. Lemma~\ref{lem:fiber} allows us to retain all choices already made. Empty injections are fixed.

For a nonempty type start with $R=R_0$. Encode $Rx$ by the subset
\begin{equation*}
                    \{(B,x(i)): B\text{ a block},\ i\in B\}.
\end{equation*}
Equality of these subsets is exactly equality of the parents since the positions within each block can be permuted freely. With the block names fixed, choose this multiset of subsets by Theorem~\ref{thm:families}, consolidating counts as in Lemma~\ref{lem:tuplemarks}. Keep its full target stabilizer $K\Le H$, represented by the full preimage on the original cover. The group in $\Gd$ is $K$ and its preimage can have other composition factors.

If $\Theta<R$, construct the prescribed mark and compute $J=\Stab_R(Z)$. For the latter calculation encode the tuples by position-tagged subsets as in Lemma~\ref{lem:tuplemarks}. Apply Theorem~\ref{thm:families} under $R$. If $Z^a=Z_*$ is the chosen image, take $J=a\Stab_R(Z_*)a^{-1}$. This is permitted since $R\in\widehat\Gamma_q$ by Lemma~\ref{lem:closure}. We have $\Theta\Le J<R$.

Now form \eqref{eq:parentmark} for the listed records and choose the resulting multiset under $K$ by Lemma~\ref{lem:tuplemarks}. Move the records and compute their $J$-parents directly from them. By Lemma~\ref{lem:parentcoordinates} these parents are determined by the chosen multiset and have exactly its stabilizer in $K$. They determine the preceding $R$-parents, so we retain every allowed map stabilizing the new ones. Replace $R$ by $J$ and repeat with the new stabilizer.

Each strict step at least halves the order. After at most $\log(s!)$ steps we have $R=\Theta$, when the parents are the required records. The composed witness and the last group give a full answer by Lemma~\ref{lem:fiber}.

At any stage the number of occupied parents is at most the original list length. Keep the position groups on the original $s$ positions and the acting group on the original cover, normalizing their presentations by Lemma~\ref{lem:presentation}. For each new mark start again from these data. Compute the new action from the original action restricted to the current group. In particular the next mark construction receives no tuple list or alphabet from an earlier step. The auxiliary domains within a step have size polynomial in $N$ and the size of that mark. There are a bounded number of nested calls per step. By Lemma~\ref{lem:account} the polynomial numbers of types and steps preserve the stated bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:shortinjections}]
Take one block for each nonempty position set and start with $S_s$. At a strict step apply Theorem~\ref{thm:separate} with $D=1$. Since $s\Le d$ we can use Lemma~\ref{lem:parentdescent} with $q=d$.
\end{proof}

\addtocontents{toc}{\protect\NextContentsPage}
\part{Excluding a topological minor}
\chapter{One core for each piece}\label{ch:cores}

If we start at the center of a large star, the first layer can have arbitrarily many vertices. Taking the center as our core leaves one component per leaf, each attached to a single vertex of the core. We shall choose a set of vertices, called the core, so that each remaining component has a small set of attachment vertices. We will then be able to use Chapter~\ref{ch:attachments}.

Two choices have different roles here. We choose the core as a set before we try any numberings. We may have to try several vertices to number that set. The components outside it will be the same for all these trials. This is the reason for using one expansion per piece as in \citet[Section~4]{YCZ}. We describe the cuts first and then give the numbering procedure, following the single-input method of \citet[Section~8]{Ganz}.

\section{Two closures}

The process of Definition~\ref{def:threshold} can stop with classes of size greater than the threshold. We now use the singleton classes even when this happens. We will need to distinguish between refinement on the edges of a graph and refinement on all pairs of its vertices.

\begin{definition}\label{def:twoclosures}
Fix an integer $t\Ge5$. In a graph with vertex colors and colors on both orientations of each edge, start with the vertex color classes and separate every member of a seed set $A$ into its own singleton. Keep the old class of each vertex and count its neighbors in each old class by the ordered pair of outgoing and incoming arc colors. Refine all classes by these counts simultaneously until stable. Then split all classes of sizes from two through $t$ into singletons simultaneously and repeat. At stability under both operations the union of the singleton classes is the \emph{closure}.

Write $\cl_t(P,A)$ for the ordinary closure in an uncolored graph $P$. Given a coloring $\chi$ of all ordered pairs of vertices of $W$, write $\cl_t(W,\chi,A)$ for the closure in the complete graph on $V(W)$ with vertex colors $\chi(v,v)$ and arc colors
\begin{equation*}
                 \bigl(\mathbf 1_{\{v,w\}\in E(W)},\chi(v,w)\bigr)
                           \qquad(v\ne w).
\end{equation*}
\end{definition}

Thus nonneighbors also contribute to the second calculation. Both operations preserve the refinement order on partitions. Indeed counts for a coarser class are sums over its parts, and each part of a class of size at most $t$ has size at most $t$. Consequently every common stable refinement of the starting partition refines each successive partition. The final partition is the coarsest such refinement. Each proper change increases the number of classes, and both the partition and its singleton set are preserved by isomorphisms.

For a nonempty connected graph $W$ use three-dimensional Weisfeiler--Leman refinement. The initial color of a triple records all equalities and adjacencies among its entries. Given the current coloring $\xi$, keep the old color of $(u,v,w)$ and append the multiset
\begin{equation*}
        \bigl\{\!\bigl\{(\xi(a,v,w),\xi(u,a,w),\xi(u,v,a)):
                                      a\in V(W)\bigr\}\!\bigr\}.
\end{equation*}
The same vertex supplies all three replacements. Sort each multiset and rank the signatures lexicographically. At the first stable partition let $\xi_\infty$ be the resulting coloring and put
\begin{equation}\label{eq:paircolors}
                            \chi_W(v,w)=\xi_\infty(v,w,w).
\end{equation}
We call the nonempty classes of $v\mapsto\chi_W(v,v)$ the \emph{diagonal classes} and order them by this value. Isomorphisms respect that order. There are at most $|V(W)|^3$ proper refinements, each of polynomial cost.

\Needspace{10\baselineskip}
\begin{lemma}\label{lem:closurebounds}
Suppose the graphs in the following assertions contain no subdivision of $K_h$, where $h\Ge3$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item For $t\Ge3h^3$ and any $A\subseteq V(P)$, put $D=\cl_t(P,A)$. Each component of $P-D$ has fewer than $h$ neighbors in $D$.
\item There is an absolute constant $c_*$ such that for $t\Ge c_*h^5$ and $W$ nonempty and connected, some diagonal class $X$ satisfies
\begin{equation*}
             X\subseteq\cl_t(W,\chi_W,\{v\})\qquad\text{for every }v\in X.
\end{equation*}
\end{enumerate}
\end{lemma}

\begin{proof}
For (i) use the proof of Grohe, Neuen and Wiebking~\citep[Theorem~4.1 and Lemma~4.3]{GNW}, also stated for ordinary closure in \citet[Theorem~3.3]{NeuenTop}. We refer to the numbering in the full versions of both papers. Let $Z$ be a component of $P-D$. Let $V_2$ be the union of all final classes meeting $Z$, and put $V_1=N_P(V_2)$. Each class in $V_2$ has size greater than $t$. If a vertex of $V_1$ in a nonsingleton class has a neighbor in a class meeting $Z$, then by stability some vertex of that class in $Z$ has a neighbor in the same nonsingleton class. This neighbor would be in $Z$, contrary to the definition of $V_1$. Thus
\begin{equation*}
                        N_P(Z)\subseteq V_1\subseteq D .
\end{equation*}
On $P[V_1\cup V_2]$ the restricted coloring is still equitable since we retained whole classes. The graph on the classes in $V_2$, joining classes linked by an edge, is connected since $Z$ is connected. If $|V_1|\Ge h$, the cited Lemma~4.3 now gives a subdivision of $K_h$ in this induced subgraph, a contradiction.

For (ii) we use the proof of \citet[Theorem~4.1]{NeuenTop}, with the threshold of equation~(1) there. We give the details that concern stopping. A round of refinement can leave the partition unchanged even when a subsequent small-class split changes it. For example, after selecting a vertex of a triangle, the other two vertices remain equivalent under refinement, and the split separates them. Throughout we use stability under both operations, as required by the class size estimates in the proof of \citet[Lemma~4.12]{NeuenTop}.

Put $D(u)=\cl_t(W,\chi_W,\{u\})$. On $V(W)$ form the directed graph $H$ with arcs $uv$ for $v\ne u$ in $D(u)$. We verify that the pair coloring $\chi_W$ is stable under two-dimensional refinement on $H$. This is the closure graph property established in \citet[Theorem~4.6 and Claims~4.7--4.8]{NeuenTop}.

Write $\xi=\xi_\infty$. The color $\xi(u,v,w)$ determines the color of every permutation of the three entries. This follows inductively since permuting the positions permutes the three replacement coordinates. It also determines the color obtained by copying one entry to another position. In the replacement multiset pick the replacement equal to the retained entry, which is recognized by equality in the new triple. Thus $\chi_W$ determines equality, adjacency and the multiset of pairs
\begin{equation*}
           \bigl\{\!\bigl\{(\chi_W(u,a),\chi_W(a,v)):a\in V(W)\bigr\}\!\bigr\}
\end{equation*}
at $(u,v)$ by the replacements in $(u,v,v)$.

Run one refinement round followed by one split, repeating this pair of operations $|V(W)|$ times for every $u$. This reaches the same coarsest common stable refinement by the partition comparison above. We claim that at each stage the relation $E(u,v,w)$ saying that $v,w$ are in the same class for seed $u$ is determined by $\xi(u,v,w)$. This holds initially by the diagonal colors and equality tests. A split only requires the size of the class of $v$, obtained by counting $a$ with $E(u,v,a)$ in the replacement multiset.

For refinement, fix a vertex $z$ representing an old class. The color $\xi(u,v,z)$ gives the counts from $v$ into this class, separated by the two arc colors. Indeed the simultaneous replacements give $\xi(u,a,z)$ to test $E(u,a,z)$ and $\xi(u,v,a)$ to obtain the arc colors at $(v,a)$ and $(a,v)$, omitting $a=v$. The replacement multiset at $(u,v,w)$ gives $\xi(u,v,z)$ and $\xi(u,z,w)$ together for each $z$. Hence it tells us whether the counts for $v,w$ agree into every class. This proves the claim.

Now $\xi(u,v,v)$ detects whether the final class of $v$ has size one. Thus $\chi_W$ also determines the arcs of $H$, which proves the asserted stability. If $v\in D(u)$ then $D(v)\subseteq D(u)$, since the final partition for $u$ is a common stable refinement of the initial one for $v$. Moreover $\cl_t(W,D(u))=D(u)$. Indeed the final vertex partition in the pair closure for $u$ is stable for ordinary neighbor counts by the adjacency bit, and has no nonsingleton class of size at most $t$. It refines the ordinary initial partition with seed set $D(u)$, so the ordinary closure produces no further singletons. Consequently (i) supplies the boundary bound for these $D(u)$ as well. Also, for $x\in D(u)$ each set $\{y:\chi_W(x,y)=c\}$ is a union of final classes by the counts into the singleton $\{x\}$. If it has size at most $t$, it is contained in $D(u)$.

These are the closure properties used in the proof of \citet[Corollary~4.10, Observation~4.11, Lemma~4.12 and Remark~4.13]{NeuenTop}. Take a diagonal class $X$ meeting a strongly connected component of $H$ with no outgoing arc. Stability makes every vertex of $X$ belong to such a component. By transitivity of closure, $D(v)$ for $v\in X$ is its component. Thus two of these sets are equal or disjoint. The cited Lemma~4.12 excludes the disjoint case in the absence of a subdivision of $K_h$.\footnote{In the layer argument of \citet[Section~4.4, p.~20]{NeuenTop}, for minimum distance $p$ between distinct sets, read $r=\lfloor(p-1)/2\rfloor$ in the definition of the disjoint layers. This is the largest integer with $2r<p$. The two end segments of length $r$ on a shortest path then leave a middle edge for odd $p$ and a middle vertex for even $p$, as in the two cases of the proof of Lemma~4.28 there.} All the sets agree and each contains its seed, proving (ii).
\end{proof}

\section{Choosing the cuts}

At the root the whole connected graph is available for choosing a starting set. Deeper in the construction some vertices are shared with the preceding core. We mark them as a set and choose the starting set in the remaining connected graph.

\begin{definition}\label{def:piece}
A \emph{piece} $(P,S)$ consists of a connected induced subgraph $P$ and a marked set $S\subseteq V(P)$, its \emph{boundary}, such that the interior $W=P-S$ is nonempty and connected. Isomorphisms carry the boundary onto the boundary and may permute its vertices. If the input has vertex and arc colors with fixed names, isomorphisms also preserve those colors. The boundary mark is an extra bit.
\end{definition}

The roots of our forest are the connected components, each with empty boundary. We test a single integer $t$ throughout the forest, using only the underlying uncolored graphs and the boundary sets. In particular the colors in \eqref{eq:paircolors} are always computed afresh on the uncolored interior.

\begin{definition}\label{def:coretest}
Reject $t$ at $(P,S)$ if $|S|>t$. In $W$ try $V(W)$ first and then the diagonal classes in their order. Choose the first candidate $X$ with nonempty \emph{trial set}
\begin{equation}\label{eq:trials}
           B_X=\{v\in X:X\subseteq\cl_t(W,\chi_W,\{v\})\}.
\end{equation}
Reject if no candidate succeeds. Compute one ordinary closure on the piece, using the whole candidate. Its \emph{core} is
\begin{equation}\label{eq:core}
                            D=\cl_t(P,S\cup X).
\end{equation}
For each component $Z$ of $P-D$, identified with its vertex set, put
\begin{equation}\label{eq:piecechild}
                U_Z=N_P(Z),\qquad P_Z=P[Z\cup U_Z],
\end{equation}
where $N_P(Z)$ consists of all vertices outside $Z$ having a neighbor in $Z$. Test $(P_Z,U_Z)$ as a child. Its only boundary mark is that of $U_Z$.

Success requires every piece to pass. Write $\tau_{\mathrm{size}}(G)$ for the least successful $t\Ge5$.
\end{definition}

To test all candidates at a piece we need at most $|V(W)|$ single-seed closures, since we can reuse them across candidates. The test in \eqref{eq:trials} needs only one successful vertex for a given $X$. The graph algorithm will try all successful vertices of this first $X$. The set used in \eqref{eq:core} never depends on which vertex we are trying.

\begin{lemma}\label{lem:pieceforest}
For fixed $t$ the outcome of the test is invariant under isomorphism. On success the sets $X$, trial sets, cores and children correspond under isomorphisms of pieces. We test at most $n$ pieces even on a failed run. On a successful run
\begin{equation}\label{eq:trialsum}
                         \sum_{(P,S)} |B_X|\Le n .
\end{equation}
\end{lemma}

\begin{proof}
The candidate order and the seed tests are intrinsic. Thus isomorphisms carry $X$ and $B_X$ onto their counterparts, and then do the same for $D$ and the components outside it. Each $U_Z$ is contained in $D$. The child is connected since every boundary vertex has a neighbor in $Z$. Its interior is $Z$.

The old interior is the disjoint union of $D\setminus S$ and the child interiors. The first part contains $B_X\subseteq X$ and is nonempty. In particular the interior strictly decreases even if $P_Z=P$. The sets $D\setminus S$ at all expanded pieces are pairwise disjoint. If the test fails, each unexpanded piece still has a nonempty interior, disjoint from the other such interiors and from all sets already removed. Count one vertex per piece, or all of $B_X$ at each piece on a successful run.
\end{proof}

\begin{proposition}\label{prop:sizethreshold}
The isomorphism invariant $\tau_{\mathrm{size}}(G)$ is computable in polynomial time. For all $G$,
\begin{equation*}
                  \tau_{\mathrm{size}}(G)\Le\max\{5,\Delta(G)\}.
\end{equation*}
If $G$ contains no subdivision of $K_h$ then $\tau_{\mathrm{size}}(G)=O(h^5)$.
\end{proposition}

\begin{proof}
At $t\Ge\Delta(G)$ a single seed reaches its whole connected component. At joint stability any class containing a neighbor of a singleton lies within its neighborhood by the counts into that singleton. Thus its size is at most $t$, so it too is a singleton. Propagate along paths. In pair closure the adjacency bit gives the same conclusion. Hence the first candidate at every root succeeds and the core is the whole component. For the empty graph there is nothing to test.

Now suppose $G$ excludes the subdivision and take an integer
\begin{equation*}
                         t\Ge\max\{5,3h^3,c_*h^5,h\}.
\end{equation*}
At each piece the interior $W$ and the graph $P$ inherit the exclusion. Part (ii) of Lemma~\ref{lem:closurebounds} ensures that some candidate succeeds. Part (i) applied to the ordinary closure gives $|U_Z|<h$ for each child. Since roots have empty boundary, induction on the decreasing interior size proves success.

Test the integers from $5$ through $\max\{5,n\}$ in order, stopping at the first success. By Lemma~\ref{lem:pieceforest} each test takes polynomial time. We use no monotonicity of the test in $t$ and perform no group calculations at rejected thresholds.
\end{proof}

For instance, let a star have at least seven leaves and take $t=5$. Even after we select a leaf, the remaining leaves are indistinguishable and too numerous to split. Thus the whole vertex set and the diagonal class of leaves both fail as candidates. The center alone succeeds. The center is the core and forms the boundary of each child edge. This vertex occurs in every child, but only the root counts it in \eqref{eq:trialsum}.

\section{Families of numberings}

We now have one core per piece. For each core we need a family of numberings allowing all changes induced by isomorphisms. Chapter~\ref{ch:assembly} imposes the graph and attachment conditions.

\begin{definition}\label{def:covariance}
A numbering of $A$ is a bijection $\alpha:A\to I$ to an ordered interval of size $|A|$. A numbering family is $\alpha H$ for $H\Le\Sym(I)$. Fix a class of isomorphisms $f$ of the data, each sending $A$ onto the corresponding set $A'$. The families are \emph{covariant} if for every such $f$ the target intervals agree and
\begin{equation}\label{eq:covariance}
                         \alpha H=(f|_A)\alpha' H'.
\end{equation}
\end{definition}

Taking differences of numberings on the target gives $H=H'$. Conversely for equal groups it suffices that the two representatives in \eqref{eq:covariance} differ on the right by a group element. This allows an individual numbering to depend on arbitrary choices. The group can be larger than the group induced by automorphisms. When restricting to an ordered subset of $k$ positions, renumber it increasingly onto $[k]$ and transport the group along this bijection. A fixed position then refers to its corresponding position in the new order.

\begin{lemma}\label{lem:numberingsubset}
Suppose $\alpha H$ is covariant on $A$ with $H\in\widehat\Gamma_t$. If all the specified isomorphisms carry $Y\subseteq A$ onto its counterpart, a covariant family on $Y$ with group in $\widehat\Gamma_t$ can be computed in $(Q_t N)^{O(1)}$ bit operations.
\end{lemma}

\begin{proof}
Choose the single subset $Y^\alpha$ by Theorem~\ref{thm:families}, move $\alpha$ by the witness and retain the full set stabilizer of the chosen subset in $H$. Corresponding subsets started in one orbit, so the selected subsets agree. The two representatives after this choice differ, upon transport by the isomorphism, by an element of that stabilizer. Restrict the maps to $Y$ and take the permutation image of the stabilizer on the selected subset, using its inherited order. Lemmas~\ref{lem:presentation} and~\ref{lem:closure} give the cost and group bound. A point of $Y$ with a fixed position under the old group still has a fixed position.
\end{proof}

\section{Following the singleton classes}

In Chapter~\ref{ch:refinement} we numbered a history starting at one fixed root and ending in a discrete partition. Here the seeds themselves may move, and the final partition may contain large classes.

At any stage of either closure keep the actual partition and a covariant family $\beta K$ numbering its classes. Require corresponding states to have the same class sizes in the numbered positions and require $K$ to preserve sizes. Retain the parent maps between consecutive numbered layers. Every allowed permutation projects along these maps to an allowed permutation of the preceding layer. In particular each initial seed has a unique singleton descendant, and their positions are distinguished as a set.

\begin{lemma}\label{lem:seedstart}
Given a covariant family on the seeds with group in $\widehat\Gamma_t$, we can number the initial classes as above with group in $\widehat\Gamma_t$ inducing only allowed actions on the seeds. The cost is $(Q_t N)^{O(1)}$ bit operations.
\end{lemma}

\begin{proof}
Use the seed positions first. Choose the initial vertex colors on these positions as a family of colored singletons by Theorem~\ref{thm:families}. Move the seed numbering by the witness and retain the full stabilizer in the given seed group. For nonseeds use one position per nonempty initial color class in color order. Extend the group trivially to those positions.

All seed classes have size one, and each other class has a fixed color. The selected string of colors agrees on corresponding inputs by covariance. After the choice the induced bijection on seed positions belongs to the retained group by Lemma~\ref{lem:fiber}. All other positions correspond identically. The group bound follows by Lemma~\ref{lem:closure}.
\end{proof}

\begin{lemma}\label{lem:seedround}
A proper refinement round or a simultaneous split on a numbered partition with $K\in\widehat\Gamma_t$ gives another such numbered partition in $(Q_t N)^{O(1)}$ bit operations.
\end{lemma}

\begin{proof}
For refinement use the rows of Lemma~\ref{lem:round} with arc colors. Write $I$ for the old positions and $\cP$ for the ordered set of pairs of opposite arc colors occurring on oriented edges of the graph used in the closure. For pair closure this graph is complete. Let $i_C$ be the old parent position of a new class $C$. Form the row
\begin{equation}\label{eq:seedrow}
     \{(0,i_C),(1,|C|)\}\ \cup\
       \{(2,j,\ell,a_C(j,\ell)): j\in I,\ \ell\in\cP\},
\end{equation}
where $a_C(j,\ell)$ counts neighbors of any vertex of $C$ in class $j$ with ordered arc color pair $\ell$. Include zero counts. Only $i_C$ and $j$ move. The parent and the counts distinguish the rows.

By covariance on the parents, an isomorphism on the given data carries this row family to the corresponding family up to $K$. Choose the family by Theorem~\ref{thm:families}, moving the old numbering by the witness. Sort the selected rows and number their actual classes accordingly. The retained group acts on these rows by lookup. Its image preserves sizes and projects to the old group by the parent tags. Indeed every parent has a child, so the row permutation determines the parent permutation. After both choices the induced bijection on the parents lies in the common stabilizer of the chosen rows. Distinctness forces its action on the children to be exactly the bijection obtained by lookup. This proves covariance.

For a split use Lemma~\ref{lem:simultaneous}. Replace a position of size $a$ with $2\Le a\Le t$ by an interval of $a$ singletons and every other position by one successor. Arrange the intervals in parent order. Number the singletons in each interval arbitrarily. Lift each old generator by matching equal offsets in corresponding intervals and adjoin independent symmetric groups on the split intervals. Every lift of a permitted parent permutation differs from the equal-offset lift by these internal permutations. This gives covariance for all choices of the orders. The kernel is a product of symmetric groups of degrees at most $t$.

Both new groups belong to $\widehat\Gamma_t$ by Lemma~\ref{lem:closure}. Whenever the representative of an old numbering changes, project the change to all earlier layers along the recorded parent maps. All domains and counts have polynomial size in the explicit graph data. Use Lemma~\ref{lem:presentation} to take images and compress on the new positions.
\end{proof}

\begin{proposition}\label{prop:numberclosure}
For either closure, a covariant family on the seeds with group in $\widehat\Gamma_t$ extends to a covariant family on the closure with group in $\widehat\Gamma_t$. Identify seed positions with their singleton descendants. Each output numbering then restricts to a member of the given seed family. The cost is $(Q_t N)^{O(1)}$ bit operations.
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:seedstart} and then Lemma~\ref{lem:seedround} at each proper change. Corresponding inputs undergo the same operations. A round making no change can be omitted. At joint stability the positions of size one form an invariant set. Restrict to them in the inherited order and take the permutation image. Each seed has a unique descendant and every intervening permutation respects the parent maps. This proves the assertion on restrictions. In particular a seed with fixed position has a fixed descendant.

There are at most as many changes as vertices. Each layer has at most that many positions, with a compressed group on those positions. Lemma~\ref{lem:account} makes the exponent in the bound independent of the number of changes.
\end{proof}

\section{A family for each trial}

For each successful trial vertex we use the two closures in succession. The first gives the numbering of $X$ needed as part of the input to the second.

\begin{proposition}\label{prop:coretrials}
For a piece in a successful forest and each $v\in B_X$ we can construct a numbering family $\alpha_v H_v$ on $D$ with $H_v\in\widehat\Gamma_t$ fixing the position of $v$. Every marked isomorphism $f:(P,S)\to(P',S')$ sends the trials bijectively to the trials of the other piece, with
\begin{equation}\label{eq:corecovariance}
                      \alpha_v H_v=(f|_D)\alpha'_{v^f}H'_{v^f}.
\end{equation}
The cost per trial is $(Q_t N)^{O(1)}$ bit operations. No child labeling is needed.
\end{proposition}

\begin{proof}
Lemma~\ref{lem:pieceforest} gives the bijection of trials. On $W$ use Proposition~\ref{prop:numberclosure} for $\chi_W$ and the single seed $v$ in its unique position. Its closure contains $X$ by \eqref{eq:trials}. Apply Lemma~\ref{lem:numberingsubset} to $X$. The position of $v$ stays fixed. This family is covariant for isomorphisms sending the trial vertex to its counterpart.

On $S$ allow all numberings. Its full symmetric group in target coordinates belongs to $\widehat\Gamma_t$ since $|S|\Le t$. Use successive intervals for $S$ and $X$ in that order, with the product group. The sets are disjoint and Lemma~\ref{lem:closure} gives the group bound. Apply Proposition~\ref{prop:numberclosure} again, now to the ordinary closure of $S\cup X$ in $P$. This gives \eqref{eq:corecovariance} and preserves the fixed position of $v$.
\end{proof}
\chapter{Assembling the labeled pieces}\label{ch:assembly}

Fix a successful threshold $t$. For each piece we know the core $D$, its trial set $B_X$ and the children $(P_Z,U_Z)$ of \eqref{eq:piecechild}. Consider a map on $D$. If it extends to the whole piece, then it gives a matching of the children. The converse needs more than a matching by isomorphism type. The child maps must agree with the given map on their boundaries, which may overlap. We express this extra condition by one multiset on $D$.

We use the boundary comparison of \citet[Section~5]{YCZ} and the single-graph construction of \citet[Section~8]{Ganz}. Theorem~\ref{thm:shortinjections} will choose the multiset and give its full stabilizer. We will lift the stabilizer to the piece and account separately for automorphisms fixing the core pointwise.

\section{What a child permits on its boundary}

\begin{definition}\label{def:pieceanswer}
An \emph{answer} for $(P,S)$ consists of a labeled copy of $P$ on $[|V(P)|]$ with its boundary bit and all original colors, a labeling onto that copy and generators of $\Aut(P,S)$ on the original vertices. This group preserves $S$ as a set. The copy must depend only on the marked isomorphism type and $t$. For the \emph{pointed} answer at $v\in B_X$, give $v$ a second bit distinguishing it and require the same outputs with this bit preserved.
\end{definition}

Compare copies by a fixed encoding of their order, adjacency, marks and colors. Include the colors on both orientations of every edge. We may use local ranks for a calculation, but restore the original names before comparing copies or sending a type to the parent. For uncolored input a single fixed color suffices.

Suppose all the children have answers. For a child with interior $Z$, denote its canonical marked copy by $T$, the marked set of $T$ by $S_T$ and the labeling by $\lambda_Z:P_Z\to T$. Let $s=|S_T|$ and let $\beta_T:[s]\to S_T$ be increasing in the labels of $T$. Define
\begin{equation}\label{eq:childrecord}
 \begin{aligned}
       \Theta_T&=\{\theta\in S_s:
               \theta\beta_T=\beta_T a\text{ for some }a\in\Aut(T)\},\\
       y_Z&=\beta_T\lambda_Z^{-1}:[s]\longrightarrow U_Z\subseteq D,\\
       R_Z&=(T,\Theta_T y_Z).
 \end{aligned}
\end{equation}
Here $\Aut(T)$ preserves the mark. Use the entire labeled copy $T$ as the type name. This is a record of Definition~\ref{def:injections} with $s\Le t$ by the test at the child. Include one occurrence for every child.

\begin{lemma}\label{lem:childgroup}
The type, position group and record in \eqref{eq:childrecord} are independent of the labeling onto the canonical marked copy. From the child answer we can compute $\Theta_T$, lift its elements to $\Aut(T)$ and generate the subgroup of $\Aut(T)$ fixing $S_T$ pointwise in polynomial time.
\end{lemma}

\begin{proof}
Conjugating the child group gives $\Aut(T)=\lambda_Z^{-1}\Aut(P_Z,U_Z)\lambda_Z$. Its restriction to the marked vertices in the coordinates of $\beta_T$ is a homomorphism onto $\Theta_T$. Use the image, lifting and kernel operations of Lemma~\ref{lem:presentation}, with the fixed generating list on $[s]$. Another labeling onto $T$ has the form $\lambda_Z a$ with $a\in\Aut(T)$. If $\theta\beta_T=\beta_T a$, the new injection is $\theta^{-1}y_Z$, giving the same record.
\end{proof}

\begin{lemma}\label{lem:childextension}
Consider two pointed pieces at the same threshold with answers for their children. An isomorphism $f$ between the induced cores preserving the old boundary, the trial vertex and the original colors extends to an isomorphism of the pointed pieces if and only if postcomposition by $f$ carries one child multiset to the other, including multiplicities.
\end{lemma}

\begin{proof}
An extension carries the intrinsic cuts to one another by Lemma~\ref{lem:pieceforest}. Each child is sent to one with the same marked copy $T$. For a matched pair $Z,Z'$ a child isomorphism has the form $\lambda_Z a\lambda_{Z'}^{-1}$ for some $a\in\Aut(T)$. Its agreement with $f$ on $U_Z$ is equivalent to
\begin{equation}\label{eq:childmatch}
                 y_Z f=\theta y_{Z'},\qquad \theta\beta_T=\beta_T a .
\end{equation}
Indeed precomposing the child map by $y_Z$ gives $\beta_T a\lambda_{Z'}^{-1}$. This proves necessity.

Conversely, match the occurrences by equality of the transported records. For each match take $\theta=y_Z f y_{Z'}^{-1}$ on the common image and lift it by Lemma~\ref{lem:childgroup}. Use $\lambda_Z a\lambda_{Z'}^{-1}$ on the child. These bijections agree with $f$ on every overlap since all overlaps lie in $D$. Their interiors partition the vertices outside $D$ and there are no edges between distinct interiors. Every neighbor of $Z$ in $D$ lies in $U_Z$, which $f$ maps onto $U_{Z'}$. Thus the maps together preserve adjacency, nonadjacency and every arc color. The child mark is local to the child. The old boundary and the trial vertex lie in $D$, so the assembled map respects both bits.
\end{proof}

\section{One choice on the core}

For $v\in B_X$ use the numbering family $\alpha_vH_v$ of Proposition~\ref{prop:coretrials}. We enforce all constraints on $D$ at once. In the coordinates of $\alpha_v$ take the following three kinds of records, using disjoint type names for the three kinds.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item For each vertex of $D$ include a singleton of type given by its original color, old boundary bit and trial bit.
\item For each orientation of each edge in $P[D]$ include the ordered pair of endpoints of type given by its arc color.
\item For each child include $(T,\Theta_T y_Z\alpha_v)$.
\end{enumerate}
The first two kinds have trivial position groups. Choose this multiset under $H_v$ by Theorem~\ref{thm:shortinjections}. Apply the witness to $\alpha_v$ to get $\gamma:D\to[|D|]$. Write $K\Le H_v$ for the target stabilizer.

\begin{lemma}\label{lem:corechoice}
The selected multiset depends only on the pointed isomorphism type and $t$. The image of the pointed automorphism group on $D$ is
\begin{equation}\label{eq:coregroup}
                        \Aut(P,S)_v|_D=\gamma K\gamma^{-1}.
\end{equation}
From the selected multiset we obtain a canonical pointed copy and a labeling $F_v$ onto it extending $\gamma$.
\end{lemma}

\begin{proof}
A pointed isomorphism matches child occurrences and transports their records by Lemma~\ref{lem:childextension}, independently of the child witnesses by Lemma~\ref{lem:childgroup}. By \eqref{eq:corecovariance} the two multisets in the initial core coordinates lie in one orbit of the same target group. Use its fixed presentation from Lemma~\ref{lem:presentation}. The types and the position groups in their ordered coordinates agree exactly. Each record has at most $t$ positions and $H_v\in\widehat\Gamma_t$, so Theorem~\ref{thm:shortinjections} makes the same choice.

Every pointed automorphism induces an element of $H_v$ in the coordinates of $\gamma$ by covariance. It preserves all three kinds of records, hence induces an element of $K$. Conversely for $k\in K$ the permutation $\gamma k\gamma^{-1}$ preserves the induced colored core and both bits by the first two kinds. By the third kind and Lemma~\ref{lem:childextension} it extends. This proves \eqref{eq:coregroup}.

Place the core first. Expand each selected child record according to its multiplicity. The sum of these multiplicities is the number of children. For each occurrence take its least injection $x$ as in Lemma~\ref{lem:parentcoordinates}. Sort by $(T,x)$ and put the unmarked vertices of each $T$ in a fresh consecutive interval in their label order. Identify $\beta_T(i)$ with the core position $x(i)$. Keep the two bits from the core, setting them to zero outside it. Discard the child boundary bits. Equal records give identical copies on successive intervals with the same attachments, regardless of which occurrence is assigned to which interval.

For an occurrence from $Z$ assigned to $(T,x)$, write $x=\theta y_Z\gamma$ and lift $\theta$ to $a$ with $\theta\beta_T=\beta_T a$. Use $\lambda_Z a^{-1}$ before identifying the marked vertices. Indeed
\begin{equation*}
              y_Z\lambda_Z a^{-1}=\theta^{-1}\beta_T,\qquad
              \theta^{-1}x=y_Z\gamma .
\end{equation*}
Thus after identification the map agrees with $\gamma$ on the boundary. The maps together define a labeling $F_v$ onto the indicated copy. Edges and colors on overlaps agree since they are images of the same core data. When there are no children the core itself gives the copy.
\end{proof}

\section{Automorphisms and ties}

The group on the core has the required composition factors. The group of the whole piece may already have a large symmetric quotient from the exchanges of equal children. We recover these permutations after making the choice on the core.

\begin{lemma}\label{lem:piecekernel}
One lift of each generator of $\gamma K\gamma^{-1}$, the individual child groups fixing their boundaries pointwise and exchanges of equal child records generate $\Aut(P,S)_v$. These additional calculations take polynomial time in the piece, child and group data.
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:corechoice} and the constructive part of Lemma~\ref{lem:childextension} for the lifts. It remains to generate the kernel of restriction to $D$. Each of its elements permutes only children with identical records in the original core coordinates. For each class of equal records exchange one chosen occurrence with each other occurrence in turn. For an exchange use the identification given by \eqref{eq:childmatch} with $f=1_D$ in one direction and its inverse in the other. Extend by the identity elsewhere.

These transpositions generate every permutation of the class. After correcting its permutation of the children, an element of the kernel acts separately on each child and fixes its boundary pointwise. Conversely all these actions extend independently by the identity. Obtain generators by Lemma~\ref{lem:childgroup} and conjugate back to the child vertices. All matching, lifting and group calculations have polynomial cost by Lemma~\ref{lem:presentation}.
\end{proof}

The trial set need not be a single orbit. Moreover two trial copies might become equal only when the trial bit is removed. We retain all these ties.

\begin{proposition}\label{prop:pieceanswer}
Given the successful cut at $(P,S)$ and the child answers, we can compute the answer for $(P,S)$ in $(Q_tN)^{O(1)}$ deterministic bit operations. Here $N$ includes the explicit piece, threshold and child answers. The procedure makes no recursive calls on children.
\end{proposition}

\begin{proof}
For each $v\in B_X$ apply Proposition~\ref{prop:coretrials} and Lemmas~\ref{lem:corechoice} and~\ref{lem:piecekernel}. Keep the old mark, remove the trial bit and choose the least resulting labeled graph. A marked isomorphism pairs the trials by Lemma~\ref{lem:pieceforest} and preserves the list up to order. The choice is canonical. Use $F_v$ for any winning trial $v$.

To its pointed group adjoin the maps $F_v F_w^{-1}$ for all winning $w$. Each is a marked automorphism since the unpointed copies coincide. Conversely, let $u\in\Aut(P,S)$ and put $w=v^u$. The vertex $w$ is a trial and $u$ gives an isomorphism of the two pointed inputs. Thus their outputs agree even at the distinguished position. In particular $w$ wins and
\begin{equation*}
         u F_w F_v^{-1}\in\Aut(P,S)_v,\qquad
         u=(u F_w F_v^{-1})(F_v F_w^{-1}).
\end{equation*}
This proves completeness without requiring that every tie arise from an isomorphism of pointed pieces.

Compress the generators on $V(P)$ by Lemma~\ref{lem:presentation}. There are at most $|V(P)|$ trials. Their types and position groups come directly from the child answers. The only acting group needed for the choice on the core is $H_v$. Theorem~\ref{thm:shortinjections} and Lemma~\ref{lem:account} give the asserted bound.
\end{proof}

\section{One computation per piece}

We can now specify the algorithm on an arbitrary graph $G$. Use the graph words and bit machine of Chapter~\ref{ch:choices}. On the empty graph return the empty answer. Otherwise compute $t=\tau_{\mathrm{size}}(G)$ and the corresponding forest. Keep the same $t$ throughout. Process the pieces in order of increasing interior size, computing one answer per occurrence of a piece. Sort the labeled connected components and put them on consecutive intervals.

\begin{proposition}\label{prop:forestcost}
The algorithm returns a canonical labeled graph, a labeling onto it and at most $(n+1)^2$ generators of the full automorphism group on the input vertices. Its deterministic bit cost, including the explicit input and output, is
\begin{equation}\label{eq:forestcost}
                        \bigl(Q_{\tau_{\mathrm{size}}(G)}(n+2)\bigr)^{O(1)}.
\end{equation}
\end{proposition}

\begin{proof}
For fixed $t$ a successful piece requires no data from its ancestors beyond its own marked graph. By Lemma~\ref{lem:pieceforest} its cuts are invariant and each child has smaller interior. Starting with the empty child list at the leaves, Proposition~\ref{prop:pieceanswer} proves by induction that every piece receives a correct answer. The trials at a parent reuse the same answers for its children. At a root remove the constant boundary bit.

Isomorphic input graphs have the same $t$ by Proposition~\ref{prop:sizethreshold}. Apply Lemma~\ref{lem:disconnected} at this common threshold. Use internal generators and exchange equal components via their labelings. Tied components may receive their intervals in any order. The resulting graph is invariant under input isomorphisms and is reached by the returned labeling. Equality of the selected graphs therefore characterizes isomorphism. Lemma~\ref{lem:presentation} gives the claimed generator count.

A child returns an actual graph on at most $n$ vertices, a boundary bit at each vertex, a bijection and a compressed list of permutations on those vertices. Its type includes neither the computation tree nor the alphabets used for earlier choices. There are at most $n$ pieces, with at most $n$ trials in all by \eqref{eq:trialsum}. Even copying every child graph in full at its parent takes polynomial space and time in $n+2$. The measured threshold is at most $\max\{5,n\}$.

Each application of Proposition~\ref{prop:pieceanswer} thus starts with data of length polynomial in $n+2$. Its cost covers all the trials on the core and all lifts. The completed computations at the children are charged once each. Summing these costs gives \eqref{eq:forestcost} by Lemma~\ref{lem:account}. The threshold search takes polynomial time.

Apply the machine simulation of Chapter~\ref{ch:choices} once to the entire calculation. The input and output estimates of Lemma~\ref{lem:coding} are polynomial in $n+2$ for arbitrary maximum degree. This gives the asserted bit bound, also for the empty graph.
\end{proof}

\section{Proof of the second bound}

We first give the bound for every order and every presentation. The exclusion is used only to estimate the threshold found by the algorithm.

\begin{proposition}\label{prop:topstrict}
There are absolute positive integers $C_0,a,C$ such that for all $n\Ge0$ and $h\Ge3$, on every presentation of an $n$-vertex graph containing no subdivision of $K_h$, the program uses at most
\begin{equation}\label{eq:topstrict}
                        C_0\,2^{a\lceil\log(h+2)\rceil^2}(n+2)^C
\end{equation}
charged steps.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:sizethreshold} there is an absolute integer $c\Ge1$ with $t=\tau_{\mathrm{size}}(G)\Le c h^5$. Hence
\begin{equation*}
 \begin{aligned}
       \lceil\log(t+2)\rceil
          &\Le\lceil\log(c+2)\rceil+5\lceil\log(h+2)\rceil\\
          &\Le\bigl(5+\lceil\log(c+2)\rceil\bigr)\lceil\log(h+2)\rceil .
 \end{aligned}
\end{equation*}
Use $Q_t=2^{\lceil\log(t+2)\rceil^2}$ in \eqref{eq:forestcost}. The constants are independent of the order, the excluded graph size and the presentation.
\end{proof}

\phantomsection\label{proof:topological}\begin{proof}[Proof of Theorem~\ref{thm:topological}]
Proposition~\ref{prop:forestcost} gives all three outputs from the graph alone. For $h\Ge3$ we have $\lceil\log(h+2)\rceil\Le3\log h$, so
\begin{equation*}
                   2^{a\lceil\log(h+2)\rceil^2}\Le h^{9a\log h}.
\end{equation*}
For $n\Ge2$ use $n+2\Le2n$ in \eqref{eq:topstrict} and absorb the absolute constant into a power of $n$. The same program satisfies the asserted bit bound for every admissible $h$.
\end{proof}

\begin{corollary}\label{cor:forbidden}
If a simple graph on $h\Ge3$ vertices is excluded as a topological minor, the same algorithm runs in $h^{O(\log h)}n^{O(1)}$ bit operations for $n\Ge2$. It takes polynomial time whenever $\log h=O(\sqrt{\log n})$.
\end{corollary}

\begin{proof}
A subdivision of $K_h$ contains a subdivision of every simple graph on $h$ vertices. Keep all branch vertices and only the paths for the required edges. Apply Theorem~\ref{thm:topological}. In the stated range $\log^2 h=O(\log n)$, so the parameter factor is polynomial in $n$.
\end{proof}

\begin{corollary}\label{cor:topdegree}
On graphs of maximum degree at most $d\Ge1$, the algorithm of Theorem~\ref{thm:topological} takes $d^{O(\log d)}n^{O(1)}$ bit operations for $n\Ge2$.
\end{corollary}

\begin{proof}
Every branch vertex of a subdivision of $K_{d+2}$ has at least $d+1$ neighbors. Set $h=d+2$ and use $\log(d+2)\Le2\log d$ for $d\Ge2$. For $d=1$ the parameter factor is absolute and $n\Ge2$. This recovers the running time of Theorem~\ref{thm:main}. The two procedures may choose different copies.
\end{proof}

\begin{corollary}\label{cor:topcolors}
For graphs with fixed vertex color names and a named color on each orientation of each edge, the same outputs respecting colors can be computed in $2^{O(\log^2(h+2))}N^{O(1)}$ bit operations when $K_h$ is excluded as a topological minor. Here $N$ includes the graph and the explicit color names.
\end{corollary}

\begin{proof}
Run the structural tests on the underlying graph. Use the colored answers of Proposition~\ref{prop:pieceanswer} and sort components including both arc colors on each edge. Rank and restore names by sorting. Every answer passed between pieces has length polynomial in $N$, so the counting argument of Proposition~\ref{prop:forestcost} and the parameter estimate of Proposition~\ref{prop:topstrict} apply.
\end{proof}
\chapter{Large boundaries and relations of arbitrary arity}\label{ch:extensions}

A boundary may contain many vertices while its automorphisms have only small orbits there. For instance a path of arbitrary length allows at most two images of any vertex. We first replace the number of positions in Theorem~\ref{thm:shortinjections} by the largest orbit length of a position group. This will allow us to test boundary classes separately. We finish with an application of Theorem~\ref{thm:topological} to relational structures.

\section{The first unequal projection}

A position group may link permutations on many blocks. For instance it could allow flips of pairs of positions provided an even number of pairs are flipped. Omitting any one pair loses this condition. We will detect the first difference between two groups on successive unions of blocks, using two copies of the last block as the permutation domain for Theorem~\ref{thm:separate}. The resulting alphabet may be larger.

\begin{lemma}\label{lem:prefixmark}
Let $\Theta<R\Le\prod_{i=1}^l\Sym(O_i)$ on disjoint ordered blocks of sizes at most $k$. A mark for $\Theta<R$ with trivial prescribed subgroup can be found in $(Q_{\max\{5,k\}}N)^{O(1)}$ deterministic bit operations.
\end{lemma}

\begin{proof}
First replace the given blocks by the orbits of $R$ in order of their least positions. These refine the given partition and still have size at most $k$. Write $O_1,\ldots,O_l$ for the resulting list. Choose the first $j$ where the projections of $\Theta$ and $R$ to the first $j$ blocks differ. Such a $j$ exists since the full action on the positions is faithful. Write $a$ for restriction to the preceding blocks and $b$ for restriction to $O_j$, allowing $a$ to be trivial. Put $P=(a,b)(\Theta)$.

For each $r\in R$ we can choose a member of $\Theta$ agreeing with $r$ on the preceding blocks because $a(\Theta)=a(R)$. Keep its action $c$ on $O_j$ alongside $b(r)$. Form the group and maps
\begin{equation}\label{eq:prefixgroups}
 \begin{aligned}
      L&=\{(r,c)\in R\times\Sym(O_j):(a(r),c)\in P\},\\
      p(r,c)&=r,\qquad \psi(r,c)=(b(r),c),\\
      U&=\psi(L),\qquad V=\psi(p^{-1}(\Theta)),\qquad D=\psi(\ker p).
 \end{aligned}
\end{equation}
Now $p$ is onto, $D\unlhd U$ and $D\Le V$. Taking any lift of $r$ in $L$ and applying $\psi$ modulo $D$ gives a well-defined epimorphism $\pi:R\to U/D$.

We claim that
\begin{equation}\label{eq:prefixpreimage}
           \pi^{-1}(V/D)=\{r\in R:(a(r),b(r))\in P\}.
\end{equation}
Indeed let $a_0=a(r)$ and $b_0=b(r)$ and choose a lift $(r,c)$. If $(a_0,b_0)\in P$, replace $r$ by a member of $\Theta$ having this same prefix and keep $c$. This gives $(b_0,c)\in V$.

Conversely $\pi(r)\in V/D$ implies $(b_0,c)\in V$ since $D\Le V$. Some $a'$ then satisfies $(a',c),(a',b_0)\in P$. Together with $(a_0,c)\in P$ this gives
\begin{equation*}
                  (a_0,c)(a',c)^{-1}(a',b_0)=(a_0,b_0)\in P .
\end{equation*}
Thus \eqref{eq:prefixpreimage} holds. Its right side contains $\Theta$ and is proper in $R$ by the choice of $j$, proving $V<U$.

The groups $U,V,D$ act on two copies of $O_j$. Apply Theorem~\ref{thm:separate} to $D\Le V<U$. The action on letters factors through $U/D$ even if its kernel strictly contains $D$. Pull it back along $\pi$. Surjectivity makes the stabilizer of the pulled-back mark proper in $R$, and \eqref{eq:prefixpreimage} shows that it contains $\Theta$.

We can find the first unequal projections by comparing orders. For each generator $r$ of $R$ lift $a(r)$ to $\theta\in\Theta$ and take $c=b(\theta)$. Adjoin generators of
\begin{equation*}
                       \ker p=\{1\}\times b(\Theta\cap\ker a).
\end{equation*}
These generate $L$ since they generate its image under $p$ and its kernel. For $p^{-1}(\Theta)$ use $(\theta,b(\theta))$ for the generators of $\Theta$ and the same kernel. Use Lemma~\ref{lem:presentation} for the images, kernels and lifts. Evaluating the letter action on the chosen lifts supplies the desired action of $R$. Finally $Q_{\max\{5,2k\}}\Le Q_{\max\{5,k\}}^{O(1)}$.
\end{proof}

\begin{theorem}\label{thm:positionorbits}
Let $H\in\Gd$ act on the target of the injections of Definition~\ref{def:injections}. Let $k$ be the largest orbit length of the groups $\Theta_\tau$ on their respective positions, with $k=0$ if there are no positions. We can compute a deterministic full answer in
\begin{equation*}
                        (Q_{\max\{d,k\}}N)^{O(1)}
\end{equation*}
bit operations. The number of positions in each injection is unrestricted.
\end{theorem}

\begin{proof}
Use the orbits of each $\Theta_\tau$ in order of their least positions as the initial blocks in Lemma~\ref{lem:parentdescent}. All subsequent position groups lie inside the product of symmetric groups on those blocks. Lemma~\ref{lem:prefixmark} supplies the mark at each strict step, so $q=\max\{d,k\}$ suffices.
\end{proof}

\section{Full labeling cosets}

When a single record meets the entire ground set, we can use it to supply the first numbering. Its position group then controls the group on the target as well.

\begin{corollary}\label{cor:fulllabelings}
For a multiset of records on $m$ points in which every injection is a bijection, the group acting on the target may be the full symmetric group $S_m$. A canonical multiset, a labeling onto it and generators of its full automorphism group can be computed in $(Q_{\max\{5,k\}}N)^{O(1)}$ deterministic bit operations, with $k$ the largest position orbit length.
\end{corollary}

\begin{proof}
The empty multiset allows all labelings. Otherwise take the least occurring type and write $\Theta$ for its position group. For each distinct record $\Theta x$ of this type use $x^{-1}$ to number the common ground set by $[m]$. Exactly the labelings in $x^{-1}\Theta$ send this record to $\Theta$. In this branch apply Theorem~\ref{thm:positionorbits} to the whole numbered multiset with $\Theta$ acting on $[m]$. It embeds in a product of symmetric groups of degrees at most $k$, so Lemma~\ref{lem:closure} permits $d=\max\{5,k\}$.

Changing the representative changes the numbered input only by $\Theta$. Relabeling the ground set permutes the trials up to the same action. Choose the least resulting multiset. It contains the record $\Theta$ of the chosen type. Every labeling onto this multiset must send some tried record to that occurrence. The corresponding branch has the winning output in its orbit, hence also as its canonical image. Thus all the labelings onto the selected multiset are exactly the union of the winning branch answers.

Write a winning branch answer as $A_i t_i$ in source coordinates, conjugating the returned group if necessary. Fix a winning labeling $t$. Right multiplication of the union by $t^{-1}$ gives the source automorphism group. It is generated by the $A_i$ and the maps $t_i t^{-1}$. Indeed it contains $t_i t^{-1}$ and all $a t_i t^{-1}$ with $a\in A_i$, hence contains $A_i$. Conversely the indicated generators produce every translated coset. There are at most as many trials as listed records.
\end{proof}

\begin{remark}\label{rem:cosetcomparison}
For a set of full labeling cosets with one common position group, inversion of the maps gives the convention of \citet[Definition~5.10 and Theorem~5.11(2)]{WiebkingDiss}. In this case Corollary~\ref{cor:fulllabelings} replaces the factor $2^{O(k)}$ by $2^{O(\log^2(k+2))}$. For partial injections Theorem~\ref{thm:positionorbits} charges for both $d$ and $k$. The algorithm of \citet[Theorem~B]{Ganz} allows arbitrary position groups in time $N^{O(\log d)}$.
\end{remark}

\section{The stable classes on a boundary}

We can test large boundaries before computing any child automorphisms. An ordered partition preserved by those automorphisms supplies an upper bound on the lengths of their orbits.

\begin{definition}\label{def:boundaryclasses}
In each piece $(P,S)$ start ordinary color refinement with just the boundary bit. Refine to stability without splitting, ranking the signatures lexicographically at every round. Let $\cB(P,S)$ be the resulting ordered list of classes inside $S$, empty if $S=\varnothing$.

In Definition~\ref{def:coretest} replace the test $|S|\Le t$ by the requirement that every member of $\cB(P,S)$ have size at most $t$. Keep all other choices unchanged. Write $\tau(G)$ for the least successful $t\Ge5$ under this rule.
\end{definition}

\begin{theorem}\label{thm:boundaryclasses}
The parameter $\tau(G)$ is a polynomial-time computable isomorphism invariant satisfying $\tau(G)\Le\tau_{\mathrm{size}}(G)$. On every graph a canonical labeled copy, a labeling and generators of the full automorphism group can be computed in
\begin{equation*}
                          \bigl(Q_{\tau(G)}(n+2)\bigr)^{O(1)}
\end{equation*}
deterministic bit operations.
\end{theorem}

\begin{proof}
The new test depends only on the marked piece. At fixed $t$ the cuts stay the same wherever both tests pass, and every success for the size test gives success for the class test. Thus the search and counting arguments of Lemma~\ref{lem:pieceforest} and Proposition~\ref{prop:sizethreshold} apply.

In Proposition~\ref{prop:coretrials} number the boundary using consecutive intervals for its ordered classes. Allow all permutations within each class and no exchange of classes. This is covariant since marked isomorphisms respect the ordered partition. The product group belongs to $\widehat\Gamma_t$ by Lemma~\ref{lem:closure}, even when $|S|>t$.

For a child with marked copy $T$ its boundary group $\Theta_T$ preserves each class of $\cB(T,S_T)$ in the position coordinates of $\beta_T$. Thus its position orbits have size at most $t$. Keep the actual group $\Theta_T$ in \eqref{eq:childrecord}, since the permutations on different classes can be constrained by one another. Apply Theorem~\ref{thm:positionorbits} to the full trial data in place of Theorem~\ref{thm:shortinjections}. The cost remains $(Q_t N)^{O(1)}$. The extension criterion of Lemma~\ref{lem:childextension}, the kernel calculation of Lemma~\ref{lem:piecekernel} and the removal of the trial bit in Proposition~\ref{prop:pieceanswer} use only the exact record action. Proposition~\ref{prop:forestcost} now gives the stated bound by the same count.
\end{proof}

\section{A separation of the thresholds}

The gain from testing the classes separately can be unbounded even when the parameter from Chapter~\ref{ch:refinement} is large. We give an example in which the boundary has all the vertices of a long path.

\begin{proposition}\label{prop:boundexample}
Let $m\Ge8$. Join every vertex of a path $P_m$ to every vertex of an independent set $U$ of size $m$. Add two nonadjacent vertices $a,b$, each adjacent to the entire path and to its own $m$ private leaves. The resulting graph $G_m$ satisfies
\begin{equation}\label{eq:boundexample}
       \tau(G_m)=5,\qquad \tau_{\mathrm{size}}(G_m)\Ge m-1,\qquad
                         t(G_m)\Ge m-1 .
\end{equation}
Both $G_m$ and its complement contain subdivisions of complete graphs of unbounded order as $m$ increases.
\end{proposition}

\begin{proof}
The path vertices have degrees $m+3$ and $m+4$. The other degrees are $m$ on $U$, $2m$ at the two centers and one at the leaves. Ordinary refinement separates the path by distance to its nearer endpoint, successively distinguishing pairs from the ends. The two centers form a class of size two. The diagonal colors of \eqref{eq:paircolors} distinguish degrees by counting adjacent replacements. Since an automorphism exchanges the two centers, they also form a diagonal class. Either center as seed brings both into its pair closure. Thus there is a successful candidate.

For $5\Le t<m-1$, any one seed leaves at least $m-1$ interchangeable vertices in $U$ and in each private leaf set. Within each such set all transpositions of the remaining vertices preserve the initial pair colors and fix every vertex outside the set. These vertices stay in one class during refinement, and a split at this threshold cannot separate them. In particular the whole interior fails, as does every diagonal class containing leaves or vertices of $U$.

The selected $X$ therefore consists of path vertices or centers. The ordinary core consists exactly of the path and the two centers. Indeed giving $X$ singleton colors can only refine the path and center classes already described. Each has size at most two before the split. The untouched sets of twins cannot split. Every vertex of $U$ now gives a child with the entire path as boundary. Every leaf gives a child with its center as boundary.

At $t=5$ the boundary bit distinguishes the path in each child arising from $U$. Its stable boundary classes again have size at most two. Every child has just one interior vertex, so the class test succeeds. In contrast, for every $5\Le t<m-1$ a child boundary of size $m$ fails the size test.

Consider next the graph $F$ of Definition~\ref{def:colordegree}. All edges between the centers and the path disappear. The leaves have one stable color by symmetry. The density between centers and leaves is exactly one half, so their edges remain. Two components of $F$ are therefore stars with $m$ leaves. Every choice of root in either star leaves at least $m-1$ indistinguishable leaves. This gives the lower bound for $t(G_m)$ by \eqref{eq:bestroot}.

Finally let $q\Le m$ satisfy $\binom q2\Le m$. Choose $q$ path vertices and join each pair by a path of length two through a different vertex of $U$. These paths give a subdivision of $K_q$. In the complement $U$ itself is a clique.
\end{proof}

\section{Listed relational structures}

A tuple may have many entries but only a few distinct ones. What allows the graph decomposition to work for tuples is that all the distinct entries of one tuple form a clique in the Gaifman graph. We use the graph construction of \citet[Corollary~9.1]{Ganz}.

\begin{definition}\label{def:listedrelations}
A finite relational structure has an explicit universe and an ordered signature of named relations with their arities. Each relation is a set of explicitly listed tuples. Isomorphisms preserve the names and all tuple positions. The \emph{Gaifman graph} on the universe joins distinct elements occurring together in a tuple. Include the universe, the signature even for empty relations, all tuple entries and the nullary data in the input length $N\Ge2$. A canonical copy uses the universe $[n]$ and retains the full signature.
\end{definition}

\begin{corollary}\label{cor:listedrelations}
Let $h\Ge3$. Given a listed structure whose Gaifman graph excludes a subdivision of $K_h$, we can find a canonical copy, a labeling onto it and generators of the full automorphism group in
\begin{equation*}
                        2^{O(\log^2(h+2))}N^{O(1)}
\end{equation*}
deterministic bit operations. The arities are unrestricted and the algorithm is independent of $h$.
\end{corollary}

\begin{proof}
Build the Gaifman graph in polynomial time and use the size test of Proposition~\ref{prop:sizethreshold}. Keep the signature and the truth values of nullary relations globally. At each piece retain the induced subgraph of the original Gaifman graph. An edge in it may have been witnessed only by a tuple containing a vertex outside the piece. Keep all nonnullary tuples supported in the piece. A child type now includes this marked graph and the retained relations, and its group preserves both.

Use the three kinds of records from Chapter~\ref{ch:assembly} with these richer child types. After the choice on the core, consider the nonnullary tuples supported entirely in the core, in the selected coordinates. Encode each tuple $(x_1,\ldots,x_l)$ by the subset
\begin{equation*}
                            \{(i,x_i):1\Le i\Le l\}
\end{equation*}
with its relation name as a fixed color. Only the second coordinate moves. Use the maximum length of a tuple present on the core for the position range. This allows repeated entries and avoids allocating positions for a large arity specified only by an empty relation.

If there are no such tuples, keep the existing stabilizer. Otherwise use its fixed presentation on the ordered core by Lemma~\ref{lem:presentation}. It belongs to $\widehat\Gamma_t$ by Lemma~\ref{lem:closure}. Apply Theorem~\ref{thm:families} and use the witness also on the core numbering and all earlier data. Lemma~\ref{lem:fiber} gives the exact target stabilizer for the combined data.

The support of a nonempty tuple is a clique. If it meets an interior $Z$ outside the core, all its vertices lie in $Z\cup U_Z$. Otherwise the support is in the core. Thus the proof of Lemma~\ref{lem:childextension} applies to the combined data in both directions. On overlaps take the union of the tuple sets. Duplicates agree because each piece retained every tuple supported there. Use the new stabilizer in Lemmas~\ref{lem:corechoice} and~\ref{lem:piecekernel}. Compare the full relational data when removing the trial bit and sorting components.

Every automorphism of the original structure preserves its Gaifman graph. Discarding the auxiliary graph at the end therefore leaves the full required group. Append the global nullary data even on an empty universe. Each answer has length polynomial in $N$, and the additional choice costs $(Q_t N)^{O(1)}$ per trial. The count in Proposition~\ref{prop:forestcost} and the estimate of Proposition~\ref{prop:topstrict} give the bound.
\end{proof}
\phantomsection
\addcontentsline{toc}{part}{Declaration of AI use}
\section*{Declaration of AI use}
The author used GPT-6.3~Astra to develop the algorithm and its proof and to prepare this manuscript. The author takes full responsibility for the paper.
\clearpage
\phantomsection
\addcontentsline{toc}{part}{References}
\renewcommand{\bibname}{References}
\bibliographystyle{plainnat}
\bibliography{references}
\newcommand{\IndexHeading}[2]{%
  \clearpage
  \phantomsection
  \addcontentsline{toc}{part}{#1}%
  \chapter*{#1}\label{#2}%
  \markboth{#1}{}}
\newcommand{\IndexBlock}[1]{%
  \multicolumn{3}{@{}l@{}}{\rule{0pt}{1.8em}\large\bfseries\color{Ink}#1}\tabularnewline*}
\newcommand{\Notation}[3]{\(#1\) & #2 & \pageref{#3}\tabularnewline}
\newenvironment{NotationList}{%
  \small
  \setlength{\tabcolsep}{6pt}%
  \renewcommand{\arraystretch}{1.34}%
  \begin{longtable}{@{}>{\raggedright\arraybackslash}p{112pt}>{\raggedright\arraybackslash}p{305pt}r@{}}
    \toprule
    \textbf{Notation}&\textbf{Meaning in this setting}&\textbf{Page}\\
    \midrule
    \endhead
    \bottomrule
    \endfoot
}{\end{longtable}}
\newcommand{\AlgorithmBlock}[1]{%
  \multicolumn{4}{@{}l@{}}{\rule{0pt}{1.8em}\large\bfseries\color{Ink}#1}\tabularnewline*}
\newcommand{\Procedure}[4]{%
  \hyperref[#4]{#1} & #2 & #3 & \pageref{#4}\tabularnewline}
\newenvironment{ProcedureList}{%
  \small
  \setlength{\tabcolsep}{6pt}%
  \renewcommand{\arraystretch}{1.3}%
  \begin{longtable}{@{}>{\raggedright\arraybackslash}p{103pt}>{\raggedright\arraybackslash}p{133pt}>{\raggedright\arraybackslash}p{172pt}r@{}}
    \toprule
    \textbf{Calculation}&\textbf{Input}&\textbf{Output}&\textbf{Page}\\
    \midrule
    \endhead
    \bottomrule
    \endfoot
}{\end{longtable}}
\newcommand{\SubjectLetter}[1]{%
  \par\addvspace{.65\baselineskip}%
  \noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newcommand{\SubjectEntry}[2]{%
  \par\noindent\hangindent=1.3em\hangafter=1\relax
  #1\nobreak\hspace{.45em}\dotfill\hspace{.45em}\mbox{#2}\par}
\newcommand{\Topic}[2]{\SubjectEntry{#1}{\pageref{#2}}}
\newcommand{\NextSubjectPage}[2]{%
  \ifnum\getpagerefnumber{#1}=\getpagerefnumber{#2}\relax\else, \pageref{#2}\fi}
\newcommand{\TopicPair}[3]{\SubjectEntry{#1}{\pageref{#2}\NextSubjectPage{#2}{#3}}}
\newcommand{\TopicTriple}[4]{\SubjectEntry{#1}{\pageref{#2}\NextSubjectPage{#2}{#3}\NextSubjectPage{#3}{#4}}}
\IndexHeading{Index of notation}{idx:notation}
The symbols below are grouped by the problem under consideration. For example, $d$ controls the size of composition factors in the string theorem, whereas $s$ is the degree of a faithful permutation action in the recursion. The page numbers link to the places where the symbols are used.

\begin{NotationList}
\IndexBlock{Graphs, strings and group actions}
\Notation{[n],\Delta(G)}{The set of labels starting at zero and the maximum degree}{thm:main}
\Notation{C(G),\lambda_G}{Canonical labeled graph and a bijection onto it}{thm:main}
\Notation{T(n,d),D}{Worst bit cost at degree at most $d$ and working degree bound}{eq:strict}
\Notation{\Gd}{Groups with all composition factors isomorphic to subgroups of $S_d$}{eq:qd}
\Notation{r_d,\Qd}{Rounded logarithm of $d+2$ and the factor $2^{r_d^2}$}{eq:qd}
\Notation{J=L/R,N}{Acting quotient and explicit input size}{thm:strings}
\Notation{x^g,c(x)}{Translated string and canonical member of the orbit}{thm:strings}
\Notation{T_G(x,z),G_z}{Transporter from $x$ to $z$ and stabilizer of the target}{eq:transport}
\Notation{C(x)=t_xK_x}{Coset of allowed moves in a strict restriction}{def:restriction}
\Notation{H=L/R,\pi}{Permutation presentation and quotient map}{def:quotient}
\Notation{T_{ij}}{Entry of a compatible table for prescribed targets}{def:compatible}
\Notation{D(H),c_{A,B}(x)}{Double coset problem and a chosen member of $AxB$}{def:double}
\Notation{P\Le H^2}{Group of pairs acting by $x\mapsto a^{-1}xb$}{lem:pairs}
\Notation{H\wr W}{Wreath product with top group $W$ on the copies}{eq:wreath}
\Notation{B_i,k_v,F,w_f}{Rooted ball, number of edges leaving at $v$, flags and new endpoint of a flag}{eq:flags}
\IndexBlock{Records and tables}
\Notation{\tau,U_\tau a}{Type and right coset of a record}{def:table}
\Notation{X_i,(X^g)_{i^g}}{Row before and after simultaneous movement of rows and records}{eq:table}
\Notation{q,W}{Number of copies and group permuting the copies in a table request}{eq:table-request}
\Notation{A,C,\Delta}{Active set, common set and their union in a family of labels}{def:label}
\Notation{L_B(\gamma)}{Restrictions to $B$ of the injections in a label}{eq:labels}
\Notation{F_r(X)}{Array of fragments with common restriction $r$}{eq:fragment}
\Notation{Y/D,A_j,I_j}{Quotient, listed group and positions of type $j$}{eq:listed}
\IndexBlock{Algebras and their units}
\Notation{A^\times,C_A(x_*)}{Units of an algebra and the algebra centralizing a chosen point}{thm:units}
\Notation{C,U,z,w}{Current algebra, residual space, reference and current conjugate}{def:partial}
\Notation{\rho(g),f(g)}{Linear part and translation of an affine action}{eq:affine}
\Notation{\cL}{Family of subgroups separating nonabelian simple quotients of subgroups}{def:tests}
\Notation{[x],H}{Class under the two unit groups and group of labels}{eq:unitclass}
\Notation{\Pi_A,\Pi_B}{Groups of labels with lifts at the two ends of a component}{def:component}
\Notation{\mu}{Dimension of the space of entries over the ground field}{eq:component}
\Notation{A_1,Y(x)}{Smaller algebra on the right and allowed coset on that side}{eq:side}
\Notation{u,w,p,\ell}{Centers, leaves per center, rank at a center and degree of its field}{def:leaf}
\Notation{C_z^\times V_z,S_i}{Coset carried by a leaf and common change at its center}{eq:leaf}
\Notation{E_z}{Algebra of pairs intertwining the model entry}{eq:edgealgebra}
\Notation{N_z,\pi_z}{Current arrow and prescribed surjection at a parent}{def:arrow}
\Notation{T_z,d_{z,h}}{Free and prescribed factors of a map on the arrow target}{eq:arrow}
\Notation{D_i,E_i,U_i,V_i}{Algebras and spaces retained at the $i$th stage}{def:stage}
\Notation{\cR,C}{Algebra of paired lifts agreeing modulo $J^r$ and their common image}{eq:joint}
\IndexBlock{Fixed positions and subspaces}
\Notation{P,G_i,H}{Solvable group, listed groups and actual subgroup of their product}{def:namedlabels}
\Notation{m,xC}{Dimension over the prime field and a cyclic subspace}{def:namedlabels}
\Notation{w_i,W,\mathfrak r}{Widths, their sum and a bound on widths and log number of positions}{eq:namedweights}
\Notation{N_1,D,M}{Kernel, normal $p$-subgroup and order bound on the central quotient}{eq:centralkernel}
\Notation{u(B),b(B)}{Sums on a batch from group orders and maximum element orders}{def:batch}
\Notation{K_B,D_B}{Subgroups supported on the batch and on its complement}{def:batch}
\Notation{D_B^0,U_x}{Complementary subgroup with commuting lifts and span of translates of $x$}{def:batch}
\Notation{\eta_i,V_i}{Local representation and space at an active position}{def:frames}
\Notation{\operatorname{mov}_V(Y)}{Dimension of the difference space plus codimension of the fixed space}{def:gap}
\Notation{B_*}{Threshold on the log order of a nonabelian simple section}{def:small}
\IndexBlock{Moving positions and affine points}
\Notation{\widehat G,H}{Ambient product of alternating and wreath factors and the given subgroup}{eq:mixed}
\Notation{\lambda,\cH}{Width threshold and positions of at least this width}{eq:heavy}
\Notation{a_i,h(a_i),\omega}{Rounded log order at least one, bit length and total bit length}{eq:orderwidth}
\Notation{P(U),A(U),s(g)}{Stabilizer of the span up to units, restricted algebra and corrected lift}{eq:batchlifts}
\Notation{L_q(U),D_q,D_*}{Test subgroup, test algebra and intersection of the algebras}{def:batchtests}
\Notation{\cH\cup I,t}{Heavy positions with selected light positions and the size limit on $I$}{def:marked}
\Notation{M_i,A_i}{Chief factor and algebra spanned by the corresponding normal subgroup}{def:homogeneous}
\Notation{\mu(T),\Sigma}{Least proper subgroup index and sum of log indices over original slots}{eq:slotweight}
\Notation{n_0,a,L}{Prime dimension, source degree when available and linear cost factor}{thm:affine}
\Notation{\cU,D_v(t)}{Conjugacy class and displacement of a point by a member of the class}{eq:displacement}
\IndexBlock{Blocks and the recursion on degree}
\Notation{\cB,P,L_\alpha}{Partition, action on blocks and induced group within a block}{def:paired}
\Notation{\widetilde G,P_0,K_0}{Paired cover, common action on blocks and its kernel}{def:paired}
\Notation{F_\alpha}{Kernel of restriction to the two copies of a block}{eq:blockkernels}
\Notation{G,K,R}{Search group, block kernel and denominator on the paired cover}{eq:searchgroup}
\Notation{E,W}{Extra group and top group in a request from a partition}{eq:partitionrequest}
\Notation{e,\theta_e^X}{Directed edge with a row name and the isomorphism it carries}{lem:linkcriterion}
\Notation{\phi_D,V_D}{Map at a vertex and object rooted there}{eq:rootmatch}
\Notation{A_j}{Equality string comparing incoming maps at one distance}{eq:incoming}
\Notation{o_i,J_i,v_X}{Row origin, its stabilizer in $S$ and point of the table in the direct sum}{eq:tablepoint}
\Notation{W,w_X}{Space modulo common translations and the image of the point}{eq:commonshift}
\Notation{U_\alpha,V_\alpha}{Space of differences at a block and corresponding quotient}{eq:differencequotient}
\Notation{h,k}{Number of chief factors and bound on the number of simple factors in each}{thm:orderstrings}
\Notation{s,\sigma_s}{Faithful degree and the scale $(d+2)(1+\log(s+2))$}{ch:degree}
\Notation{C_\beta,R_\beta}{Siblings with a common parent and its primitive group on these siblings}{eq:parentorder}
\Notation{v}{Proposed degree tested before a recursive call}{eq:dispatch}
\IndexBlock{Families of subsets and graph refinement}
\Notation{h,r,w,l}{Set size, family size, smaller count of present or absent sets, required order}{eq:momentorder}
\Notation{u_A,M_j,B_s}{Augmented incidence vector, incidence moment and matrix of tensor rows}{def:moments}
\Notation{d_{AB},m_{AB}}{Actual and possible numbers of neighbors in $B$ of a vertex in $A$}{eq:colorcounts}
\Notation{b(G),P,F}{Bound per color, matrix of toggles and resulting colored graph}{eq:colordegree}
\Notation{t(B,r)}{Least successful splitting threshold at a specified root}{def:threshold}
\Notation{t_B,t(G)}{Best threshold in a component and maximum over components of $F$}{eq:bestroot}
\IndexBlock{Positions and separating marks}
\Notation{R,\Theta,D}{Position group, prescribed subgroup and normal subgroup fixing letters}{def:mark}
\Notation{\Omega,Z}{New alphabet and marked set of tuples}{eq:mark}
\Notation{K,M,P,L}{Chief quotient, minimal normal subgroup, supplement and their intersection}{eq:markfactor}
\Notation{\cL}{Orbit of prime-field forms specifying the affine equations}{eq:markequations}
\Notation{I,\tau,s_\tau,\Theta_\tau x}{Ground set, type name, number of positions and coset of injections}{def:injections}
\Notation{C,\rho_C,k_C(g)}{Occupied parent, least injection and change of coordinates in a parent}{eq:parentaction}
\Notation{J}{Stabilizer of the mark, giving the next position group}{eq:parentmark}
\Notation{k}{Maximum length of an orbit on positions of one type}{thm:positionorbits}
\IndexBlock{Cores and labeled pieces}
\Notation{K_h}{Complete graph whose subdivision is excluded}{thm:topological}
\Notation{\cl_t(P,A)}{Ordinary closure of the seed set $A$ at threshold $t$}{def:twoclosures}
\Notation{\cl_t(W,\chi,A)}{Closure on the complete graph with the pair colors and adjacency bit}{def:twoclosures}
\Notation{\xi_\infty,\chi_W}{Stable triple colors and induced pair colors on the interior}{eq:paircolors}
\Notation{P,S,W}{Induced graph of a piece, its marked boundary and its interior}{def:piece}
\Notation{X,B_X,D}{First successful candidate, its trial set and the core of the piece}{eq:trials}
\Notation{Z,U_Z,P_Z}{Interior, boundary and induced graph of a child}{eq:piecechild}
\Notation{\tau_{\mathrm{size}}(G)}{Least successful threshold using the boundary size test}{prop:sizethreshold}
\Notation{\alpha_v H_v}{Family of numberings of the core at trial vertex $v$}{eq:corecovariance}
\Notation{T,S_T,\beta_T}{Canonical marked child copy, its boundary and the increasing map onto it}{eq:childrecord}
\Notation{\Theta_T,y_Z,R_Z}{Induced boundary group, injection into the core and child record}{eq:childrecord}
\Notation{\gamma,K,F_v}{Selected numbering of the core, target stabilizer and pointed labeling}{lem:corechoice}
\Notation{\cB(P,S),\tau(G)}{Stable classes on the marked boundary and the threshold using their sizes}{def:boundaryclasses}
\end{NotationList}
\IndexHeading{Index of algorithms}{idx:algorithms}
Each link leads to the hypotheses or the construction. A full answer for an orbit gives a chosen image, one map to it and generators determining all such maps. Transport to a prescribed target may fail. In reductions we count requests separately.

\begin{ProcedureList}
\AlgorithmBlock{From a graph to strings}
\Procedure{Degree algorithm}{One graph in adjacency lists}{Canonical copy, labeling and generators of the automorphism group}{proof:main}
\Procedure{One more layer}{Labeled rooted ball, its group and the next layer}{Enlarged labeled ball, witnessing map and full new group}{lem:extend}
\Procedure{Removing a root}{A connected graph and its rooted answers}{Unrooted copy and all labelings onto it}{lem:roots}
\Procedure{Disjoint union}{Full answers on the components}{Ordered copies and maps including exchanges of equal components}{lem:disconnected}
\Procedure{String selection}{Action of a quotient and one string}{Canonical string, lift of a witness and full target stabilizer on the cover}{proof:strings}
\AlgorithmBlock{Choices and permutation groups}
\Procedure{Projection}{Full answer for an equivariant projection}{Remaining orbit under the stabilizer of the projection}{lem:fiber}
\Procedure{Subgroup change}{Full answers on translates indexed by cosets}{Least chosen image and all maps to it from the tied branches}{lem:branches}
\Procedure{Restart}{Restrictions for successive subgroups}{Canonical image and full transporter}{lem:restart}
\Procedure{Permutation cover}{Generators and specified images}{Membership programs, fixed encodings, kernels and lifts}{lem:presentation}
\Procedure{Coset traversal}{Subgroup membership test}{Generators and one representative per coset}{lem:index}
\Procedure{Prescribed target}{Cosets, compatible constraints or two strings}{Intersection or full set of maps satisfying the constraints}{prop:transport}
\Procedure{Pairs}{Member of $H$ and subgroup of $H^2$}{Choice from one double coset calculation in $H^2$}{lem:pairs}
\Procedure{Short domain}{String on a small ordered set}{Full answer on the original cover}{prop:short}
\Procedure{Bijections}{Bijection and a group acting at its two ends}{One binary string problem on pairs of points}{lem:graphs}
\Procedure{Simple factors}{Simple nonabelian sections with isomorphisms}{Faithful actions on letters and compatible bijections}{lem:compact}
\AlgorithmBlock{Tables of records}
\Procedure{Ordered records}{Tuple of right cosets}{Full answer by successive double coset choices}{lem:ordered}
\Procedure{Named record}{Full answer on an object with a moving name}{Equivariant record from which the object is recovered}{lem:encode}
\Procedure{Few rows}{Table on at most $(d+2)^c$ rows}{One double coset request in a wreath product}{prop:smalltable}
\Procedure{Ordered factors}{Product of symmetric groups on short domains, with fixed factor order}{Choice and full transport under a subgroup of pairs in a quotient}{prop:orderedfactors}
\Procedure{Fragments}{Labels with a common restriction}{Subproblems for the smaller group and recovery of ties}{lem:fragments}
\Procedure{Arbitrary rows}{Table under a supplied row action}{Full answer using double cosets with small top groups}{thm:tables}
\Procedure{Listed groups}{Wreath factors with individually listed local groups}{Selection under pairs or on the tables specified in the theorem}{thm:listed}
\AlgorithmBlock{Unit groups and solvable groups}
\Procedure{Conjugation}{Point of a bimodule}{Chosen conjugate, witnessing unit and centralizer algebra}{thm:units}
\Procedure{Subspace tuple}{Subspaces in fixed order and a matrix algebra}{Chosen tuple under units and stabilizer algebra}{cor:subspaces}
\Procedure{Solvable group}{Affine point or projective action on subspaces}{Full answer for the given permutation group}{thm:solvable}
\Procedure{Two unit groups}{Vector, two commuting algebras and projective labels}{Chosen vector, witnesses and all labels reaching its unit class}{thm:twounits}
\Procedure{Normalization}{Permutation group on the labels' domain}{Subgroup with disjoint supports and large alternating series}{prop:normalization}
\Procedure{Leaf comparisons}{Leaf cosets at common centers}{Restriction or new leaf family with reference cosets on permutations}{lem:leafpairs}
\Procedure{Synchronization}{Leaf family satisfying the dimension bounds}{Restriction of a side or of the labels}{prop:synchronize}
\Procedure{Component}{Semisimple algebras at the two ends of an entry}{Certificate of fullness, label restriction or side restriction}{thm:component}
\Procedure{First residue}{A stage on two parts}{Restriction, smaller stage or alignment modulo the radical}{prop:firstresidue}
\Procedure{Next radical layer}{Aligned data modulo a radical power}{Restriction, smaller stage or alignment to the next power}{prop:advancelayer}
\Procedure{Subspace class}{Subspace with a commuting algebra and projective labels}{Canonical image up to units and the transporting labels}{cor:commonsubspace}
\AlgorithmBlock{Fixed and moving positions}
\Procedure{Named positions}{Matrix positions, a solvable factor and an action}{Full answer for a cyclic or an ordinary subspace}{thm:named}
\Procedure{Ordinary subspace}{Subspace in a projective action}{Irreducible requests of no greater total charge}{lem:ordinary}
\Procedure{Kernel with central quotient}{Cyclic problem and a quotient with the specified kernel}{Cyclic problems in the quotient with total prime dimension at most $M^2m$}{prop:centraldescent}
\Procedure{Common span}{Cyclic input and a fixed batch}{Aligned span, stabilizer and corrected lifts}{lem:alignspan}
\Procedure{One batch}{A span and its family of rows}{Full answer using cyclic problems on complementary positions}{prop:onebatch}
\Procedure{Small sections}{Cyclic input with small simple sections and the local order bound}{Full answer with fixed position names}{thm:smallsections}
\Procedure{Changing groups}{Active positions with a movement gap}{New cyclic requests with reduced group parameters}{prop:twochange}
\Procedure{Outer table}{Named batches with a pair of subspaces modulo a common unit}{Full answer using span and complementary calculations}{prop:outertable}
\Procedure{Listed local groups}{Cyclic input with the ambient action on moving positions}{Full answer with cost controlled by the local group orders}{thm:light}
\Procedure{Line selection}{Projective action with heavy positions movable within types}{Full answer on the span of one vector}{thm:lines}
\Procedure{Homogeneous case}{Vector and homogeneous representation}{Full answer with at most one table request}{prop:homogeneoustable}
\Procedure{Affine selection}{Affine action on a prime field space and a point}{Full answer using tables and double coset requests}{thm:affine}
\Procedure{Displacements}{Simple affine case without a fixed point after removing the linear kernel}{Linear problems indexed by a conjugacy class and one table}{prop:displacements}
\AlgorithmBlock{Reduction of the faithful degree}
\Procedure{Block action}{Double coset and invariant partition}{List of block bijections under a paired cover}{lem:reset}
\Procedure{Block records}{Named restrictions of the bijection}{One record per block for the group of pairs}{lem:blockrecords}
\Procedure{Partition}{Faithful problem and invariant partition}{Requests on the block image with an extra factor and a small top group}{thm:partition}
\Procedure{Rooted links}{Skeleton and isomorphisms on edges}{Table with one record per vertex}{prop:rootrecords}
\Procedure{Trivial radical}{Moving table with nontrivial block kernel of trivial radical}{Restriction or descent with rows indexed by old rows or vertices}{prop:nonabelian}
\Procedure{Row origins}{Table with fixed row orbits under translations}{Point of a direct sum and affine action on it}{lem:origins}
\Procedure{Nontrivial radical}{Moving table with nontrivial radical in the block kernel}{Restriction or descent with rows indexed by old rows or blocks}{prop:abelian}
\Procedure{Chief factors}{Quotient with a chief series and specified pairs}{Binary domains controlled by $d$ and the maximum multiplicity}{thm:orderstrings}
\Procedure{Two partitions}{Compressed faithful instance of degree $s>d$}{Faithful instances of degree at most $\sqrt s\,\sigma_s^{C_1}$}{prop:degrees}
\Procedure{Faithful selection}{Two subgroups of a faithful group and one member}{Canonical member of the double coset}{thm:faithful}
\Procedure{Quotient selection}{A member of a quotient and a group of pairs}{Canonical image and full transporter}{cor:allquotients}
\AlgorithmBlock{Families of subsets and color refinement}
\Procedure{Set family}{List of subsets with fixed color names}{Canonical family, witness and target stabilizer}{thm:families}
\Procedure{Coprime image}{Affine point with linear image of order prime to the characteristic}{Full answer independent of a permutation source}{prop:coprime}
\Procedure{Prime selection}{Augmented incidence rows}{First prime above the ground set size passing every rank test}{lem:momentprime}
\Procedure{Doubling}{Current family, row coordinates, chosen moments and common stabilizer}{Next chosen moment and updated coordinates and stabilizer}{lem:momentdouble}
\Procedure{Complementation}{Stable color partition and graph}{Colored graph with bounded degree per color and a matrix for recovery}{lem:restore}
\Procedure{Refinement round}{Numbered history and a proper refinement}{Extended history and its full group by a family of subsets}{lem:round}
\Procedure{Splitting}{Classes at or below the threshold}{Extended history and its full group including independent permutations}{lem:simultaneous}
\Procedure{Final adjacency}{Rooted colored graph and a successful threshold}{Rooted copy, labeling and full group}{prop:rootedhistory}
\Procedure{Threshold method}{Graph without a threshold}{Full graph answer with $t(G)$ as parameter}{thm:refined}
\AlgorithmBlock{Choosing overlapping attachments}
\Procedure{Separating mark}{Groups $D\unlhd R$ and $D\Le\Theta<R$}{Letters fixed by $D$ and a tuple set preserved by $\Theta$ and moved by $R$}{thm:separate}
\Procedure{Tuple sets}{Markers and tuple sets}{Full answer by two subset choices}{lem:tuplemarks}
\Procedure{Finer parents}{Occupied parents and a mark}{Equivariant encoding of finer cosets}{lem:parentcoordinates}
\Procedure{Short injections}{Multiset of records with at most $d$ positions each}{Canonical multiset, witness and full stabilizer on the cover}{thm:shortinjections}
\Procedure{First unequal projection}{Groups on small blocks}{Mark from two copies of one orbit}{lem:prefixmark}
\Procedure{Long injections}{Records with orbit bound $k$}{Full answer with parameter $\max\{d,k\}$}{thm:positionorbits}
\Procedure{Full labelings}{Multiset of bijection cosets}{Full answer under the symmetric group}{cor:fulllabelings}
\AlgorithmBlock{Excluding a topological minor}
\Procedure{Threshold search}{Underlying graph}{Least size threshold and forest of pieces}{prop:sizethreshold}
\Procedure{Partial closure}{Graph and a covariant family on the seeds}{Covariant numbering family on all final singleton classes}{prop:numberclosure}
\Procedure{Trial numberings}{Marked piece and trial vertex}{Allowed group and numbering of the core}{prop:coretrials}
\Procedure{Boundary action}{Labeled child and full group}{Position group, lifts and pointwise kernel}{lem:childgroup}
\Procedure{Extension}{Core isomorphism and child answers}{Matching and lift, or failure}{lem:childextension}
\Procedure{Pointed piece}{Core and all child records at a trial vertex}{Canonical pointed copy and image of its group on the core}{lem:corechoice}
\Procedure{Recovering the kernel}{Pointed core group and child answers}{Full group fixing the trial vertex}{lem:piecekernel}
\Procedure{Removing the trial bit}{Marked piece and its child answers}{Canonical marked copy, labeling and full group}{prop:pieceanswer}
\Procedure{Canonical labeling}{Graph without an exclusion parameter or decomposition}{Full graph answer with the bound of Theorem~\ref{thm:topological}}{proof:topological}
\Procedure{Boundary classes}{One graph}{Full graph answer with parameter $\tau(G)$}{thm:boundaryclasses}
\Procedure{Relations}{Explicit tuples, signature and universe}{Canonical structure, labeling and full automorphism group}{cor:listedrelations}
\end{ProcedureList}
\IndexHeading{Subject index}{idx:subject}
\begingroup
\small
\setlength{\columnsep}{24pt}
\begin{multicols}{2}
\raggedcolumns
\SubjectLetter{A}
\TopicPair{Abelian chief factor}{prop:abelian}{thm:orderstrings}
\Topic{Active positions}{def:frames}
\Topic{Active set of a label}{def:label}
\TopicTriple{Affine action}{eq:affine}{thm:affine}{cor:fullactions}
\Topic{Affine action, coprime linear image}{prop:coprime}
\Topic{Affine action, solvable group}{thm:solvable}
\Topic{Algebra, centralizer}{thm:units}
\TopicPair{Algebra, common}{lem:commonalgebra}{eq:joint}
\Topic{Algebra of an edge}{eq:edgealgebra}
\Topic{Alternating series}{def:normalized}
\Topic{Arrow at a parent}{def:arrow}
\TopicPair{Attachments, overlapping}{def:injections}{eq:childrecord}
\Topic{Automorphisms of a simple group}{lem:compact}
\TopicTriple{Automorphisms of one graph}{thm:main}{lem:roots}{lem:disconnected}
\TopicPair{Automorphisms of a piece}{lem:piecekernel}{prop:pieceanswer}

\SubjectLetter{B}
\Topic{Ball about a root}{eq:flags}
\TopicPair{Batch of arrows}{eq:arrow}{lem:batchvector}
\TopicPair{Batch of positions}{def:batch}{def:batchobject}
\Topic{Bijection, binary encoding}{lem:graphs}
\TopicPair{Binary strings}{prop:short}{thm:orderstrings}
\TopicTriple{Bit complexity}{eq:strict}{lem:account}{eq:recurrence}
\Topic{Block bijections}{lem:reset}
\TopicPair{Block kernel}{def:paired}{eq:searchgroup}
\TopicPair{Block partition}{thm:partition}{lem:secondcut}
\TopicPair{Boundary, marked}{def:piece}{def:pieceanswer}
\TopicPair{Boundary classes}{def:boundaryclasses}{thm:boundaryclasses}
\Topic{Boundary group}{lem:childgroup}
\Topic{Branches with equal targets}{lem:branches}

\SubjectLetter{C}
\TopicTriple{Canonical labeling}{thm:main}{prop:graphcost}{proof:main}
\TopicTriple{Canonical labeling, excluded topological minor}{thm:topological}{prop:forestcost}{proof:topological}
\TopicPair{Canonical string}{thm:strings}{proof:strings}
\Topic{Center field}{lem:centers}
\Topic{Central quotient of the label kernel}{def:centralkernel}
\TopicPair{Central quotient, descent}{lem:centralsplit}{prop:centraldescent}
\Topic{Change of groups}{prop:twochange}
\TopicPair{Charge, prime dimension}{def:charge}{prop:primedimension}
\Topic{Chief factor multiplicity}{thm:orderstrings}
\Topic{Child record}{eq:childrecord}
\TopicPair{Class under two unit groups}{def:units}{thm:twounits}
\TopicPair{Closure, ordinary and pair}{def:twoclosures}{lem:closurebounds}
\Topic{Closure, partial numbering}{prop:numberclosure}
\TopicPair{Color names}{cor:colored}{def:colordegree}
\TopicPair{Color refinement}{def:threshold}{thm:refined}
\TopicPair{Common span}{lem:alignspan}{eq:batchspan}
\Topic{Compatible table}{def:compatible}
\TopicPair{Complementation by colors}{def:colordegree}{lem:restore}
\Topic{Complementary positions}{lem:complementary}
\TopicPair{Component, algebraic}{def:component}{thm:component}
\TopicPair{Components, graph}{lem:disconnected}{def:refinement}
\TopicPair{Composition factors}{eq:qd}{lem:closure}
\TopicPair{Compression, generators}{lem:presentation}{ch:degree}
\Topic{Compression, moments}{lem:momentdouble}
\Topic{Conjugacy class, small}{lem:affineclass}
\Topic{Conjugation by units}{thm:units}
\TopicPair{Core of a piece}{eq:core}{lem:corechoice}
\TopicPair{Corrected lifts}{lem:alignspan}{lem:batchlifts}
\TopicPair{Correlated pairs}{lem:pairs}{cor:allquotients}
\Topic{Coset intersection}{prop:transport}
\TopicPair{Coset of injections}{def:injections}{lem:parentcoordinates}
\Topic{Coset traversal}{lem:index}
\TopicPair{Covariant family}{def:covariance}{prop:coretrials}
\Topic{Cycle powers}{prop:cyclepower}
\TopicPair{Cyclic subspace}{def:namedlabels}{thm:light}

\SubjectLetter{D}
\TopicPair{Degree of a faithful action}{prop:degrees}{eq:dispatch}
\Topic{Degree per color}{cor:colordegree}
\Topic{Diagonal class}{eq:paircolors}
\TopicPair{Diagonal subgroup}{eq:diag}{lem:diagonal}
\TopicPair{Difference spaces}{eq:differencequotient}{lem:separateblocks}
\Topic{Disconnected graph}{lem:disconnected}
\Topic{Displacement of an affine point}{eq:displacement}
\TopicTriple{Double cosets}{def:double}{thm:faithful}{cor:allquotients}

\SubjectLetter{E}
\TopicPair{Edge isomorphism}{lem:linkcriterion}{eq:rootmatch}
\Topic{Elementary abelian coordinates}{prop:structure}
\Topic{Endpoint models}{lem:models}
\Topic{Enumeration, small images}{cor:enumerate}
\Topic{Equivariant encoding}{lem:encode}
\Topic{Exact moment order}{lem:exactmoment}
\TopicPair{Excluded subdivision}{thm:topological}{cor:forbidden}
\Topic{Extension across a boundary}{lem:childextension}
\Topic{Extension by one layer}{lem:extend}

\SubjectLetter{F}
\TopicPair{Faithful permutation presentation}{def:quotient}{thm:faithful}
\Topic{Families with repetitions}{thm:families}
\Topic{Fiber of a chosen image}{lem:fiber}
\Topic{Field splitting for a kernel with central quotient}{lem:centralsplit}
\TopicPair{Fixed names}{def:named}{thm:named}
\TopicTriple{Fixed-parameter bound}{thm:main}{eq:strict}{proof:main}
\TopicPair{Fixed-parameter bound, topological minor}{thm:topological}{eq:topstrict}
\Topic{Flags}{eq:flags}
\Topic{Forest of blocks}{lem:blockforest}
\TopicPair{Forest of pieces}{lem:pieceforest}{prop:forestcost}
\Topic{Fragments of a label}{lem:fragments}
\TopicTriple{Frames}{def:frames}{lem:frameseparation}{prop:frametree}
\Topic{Full answer}{eq:transport}
\Topic{Full labeling cosets}{cor:fulllabelings}
\Topic{Fullness of a unit class}{eq:unitrestriction}

\SubjectLetter{G}
\Topic{Gaifman graph}{def:listedrelations}
\Topic{Generator bound}{lem:presentation}
\TopicPair{Graph isomorphisms}{thm:main}{proof:main}
\Topic{Group of a history}{def:history}

\SubjectLetter{H}
\TopicPair{Heavy positions}{eq:heavy}{def:marked}
\TopicPair{Homogeneous module}{def:homogeneous}{prop:homogeneoustable}

\SubjectLetter{I}
\Topic{Identity words}{eq:identityword}
\Topic{Incidence moments}{def:moments}
\TopicPair{Incoming maps}{fig:incoming}{lem:incoming}
\TopicPair{Injections, typed}{thm:shortinjections}{thm:positionorbits}
\Topic{Inner automorphisms, propagation}{lem:propagate}
\Topic{Intersection of test algebras}{eq:testalgebras}
\Topic{Irreducible ordinary requests}{lem:ordinary}

\SubjectLetter{K}
\Topic{Kernel of a linear action}{lem:translations}
\Topic{Kernel on a block}{eq:blockkernels}
\Topic{Kernel on a core}{lem:piecekernel}

\SubjectLetter{L}
\TopicPair{Labels on injections}{def:label}{prop:sparse}
\TopicPair{Layers of a radical}{prop:firstresidue}{prop:advancelayer}
\TopicTriple{Leaf cosets}{def:leaf}{lem:leafpairs}{prop:synchronize}
\Topic{Lifting from a quotient}{lem:pullback}
\TopicPair{Light positions}{eq:heavy}{thm:lines}
\Topic{Linear image, irreducible}{prop:linearstrings}
\Topic{Lines in a projective action}{thm:lines}
\TopicPair{Listed groups}{thm:listed}{thm:light}
\Topic{Local coordinates at a block}{lem:localcoordinates}

\SubjectLetter{M}
\Topic{Marked copies}{eq:wreath}
\Topic{Matching of children}{lem:childextension}
\TopicTriple{Maximum degree}{thm:main}{eq:strict}{cor:window}
\Topic{Moment matrix, rank test}{lem:momentprime}
\TopicPair{Movement of subgroups}{def:gap}{eq:eligible}
\Topic{Moving name}{eq:named}

\SubjectLetter{N}
\Topic{Named matrix positions}{def:named}
\TopicPair{Nonabelian simple sections}{lem:compact}{def:small}
\Topic{Normalization of labels}{prop:normalization}

\SubjectLetter{O}
\Topic{Occupied parent}{def:occupied}
\Topic{Orbit of a projection}{lem:fiber}
\Topic{Ordered factors}{prop:orderedfactors}
\Topic{Ordered tuple of records}{lem:ordered}
\TopicPair{Ordinary subspaces}{lem:stack}{lem:ordinary}
\Topic{Origins in row orbits}{lem:origins}
\Topic{Outer table}{prop:outertable}

\SubjectLetter{P}
\Topic{Paired cover}{def:paired}
\Topic{Parent action}{eq:parentorder}
\Topic{Path count}{lem:paths}
\Topic{Paths between endpoints}{eq:patheq}
\TopicPair{Perfect subgroups}{lem:perfectorbit}{lem:positionsupport}
\Topic{Permutation quotient}{def:quotient}
\TopicPair{Permutation source}{def:source}{lem:inherit}
\TopicPair{Piece with marked boundary}{def:piece}{prop:pieceanswer}
\Topic{Pointed copy}{lem:corechoice}
\Topic{Polynomial range of degrees}{cor:window}
\Topic{Position orbit}{thm:positionorbits}
\Topic{Prefix of a position action}{eq:prefixgroups}
\Topic{Prescribed target}{prop:transport}
\Topic{Prime dimension}{def:charge}
\Topic{Primitive group on siblings}{eq:parentorder}
\TopicPair{Projective action}{def:units}{def:namedlabels}

\SubjectLetter{Q}
\TopicPair{Quotient selection}{thm:orderstrings}{cor:allquotients}

\SubjectLetter{R}
\TopicPair{Records}{def:table}{lem:blockrecords}
\TopicPair{Recursion on the degree}{prop:degrees}{eq:recurrence}
\Topic{Recursion on unit classes}{lem:unitcount}
\TopicPair{Refinement history}{def:history}{prop:rootedhistory}
\Topic{Relational structures}{cor:listedrelations}
\TopicPair{Restriction, strict}{def:restriction}{lem:restart}
\Topic{Restriction of one side}{def:side}
\TopicPair{Root, choice of}{lem:roots}{eq:bestroot}
\TopicPair{Rooted links}{def:rooted}{prop:rootrecords}
\Topic{Row action}{eq:table}
\Topic{Row orbits}{lem:rowprojection}

\SubjectLetter{S}
\Topic{Search on blocks}{def:blocksearch}
\TopicPair{Seeds, movable}{lem:seedstart}{prop:numberclosure}
\Topic{Selection under a subgroup of pairs}{cor:allquotients}
\TopicPair{Separating mark}{def:mark}{thm:separate}
\TopicPair{Separation by tests}{def:tests}{prop:separation}
\TopicPair{Short domain}{def:short}{cor:shortorder}
\Topic{Simple factors in a chief series}{thm:orderstrings}
\Topic{Simultaneous split}{lem:simultaneous}
\Topic{Slot weight}{eq:slotweight}
\TopicPair{Small sections}{def:small}{thm:smallsections}
\Topic{Solvable group}{thm:solvable}
\TopicPair{Solvable radical}{prop:nonabelian}{prop:abelian}
\Topic{Stage of a unit calculation}{def:stage}
\TopicPair{String selection}{thm:strings}{proof:strings}
\Topic{Subgroup change}{lem:branches}
\Topic{Subsets with colors}{thm:families}
\Topic{Subspace modulo units}{cor:commonsubspace}
\Topic{Synchronization at a center}{prop:synchronize}

\SubjectLetter{T}
\TopicTriple{Table of records}{def:table}{thm:tables}{cor:fullactions}
\Topic{Tensor coordinates}{lem:tensorcoordinates}
\TopicPair{Test subgroup}{def:batchtests}{eq:positiontests}
\TopicTriple{Threshold for splitting}{def:threshold}{lem:rootbound}{thm:refined}
\TopicPair{Threshold for the boundary}{prop:sizethreshold}{thm:boundaryclasses}
\Topic{Ties between roots}{lem:roots}
\Topic{Topological minor}{thm:topological}
\TopicPair{Translations}{lem:translations}{eq:commonshift}
\Topic{Transporter coset}{eq:transport}
\TopicTriple{Trial vertex}{eq:trials}{prop:coretrials}{prop:pieceanswer}
\Topic{Tuple sets with markers}{lem:tuplemarks}
\Topic{Tuples in a table}{cor:tupletables}
\Topic{Two commuting algebras}{thm:twounits}

\SubjectLetter{U}
\TopicPair{Units of an algebra}{thm:units}{lem:unitlift}

\SubjectLetter{V}
\Topic{Vector in a simple module}{prop:simplelinear}
\Topic{Vertex of a link graph}{lem:maximal}

\SubjectLetter{W}
\Topic{Weisfeiler--Leman refinement}{eq:paircolors}
\TopicPair{Width of a position}{eq:namedweights}{eq:heavy}
\Topic{Witness, graph labeling}{thm:main}
\TopicPair{Wreath product}{eq:wreath}{lem:wreath}
\end{multicols}
\endgroup
\end{document}